\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=23pt,headsep=12pt,footskip=32pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=0.91]{helvet}
\usepackage{microtype,booktabs,array,enumitem,xcolor,fancyhdr}
\usepackage[explicit]{titlesec}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
pdftitle={A deterministic polynomial-time algorithm for discrete logarithms in finite fields of characteristic two},
pdfauthor={Kaiyi Zhang},pdfdisplaydoctitle=true,bookmarksnumbered=true,
pdfsubject={Discrete logarithms in finite fields of characteristic two},
pdfkeywords={finite fields, discrete logarithms, elliptic curves, polynomial time, Lean 4}]{hyperref}
\usepackage[nameinlink,noabbrev,capitalize]{cleveref}
\definecolor{ink}{HTML}{152D40}
\definecolor{teal}{HTML}{00635A}
\definecolor{muted}{HTML}{526676}
\color{ink}
\titleformat{\section}{\large\bfseries\sffamily\color{ink}}{\textcolor{teal}{\thesection}}{.75em}{#1}
\titleformat{\subsection}{\normalsize\bfseries\sffamily\color{teal}}{\thesubsection}{.65em}{#1}
\titleformat{\subsubsection}[runin]{\bfseries}{}{0pt}{#1.}
\titlespacing{\section}{0pt}{2.5ex plus .6ex minus .3ex}{1ex}
\titlespacing{\subsection}{0pt}{1.9ex plus .5ex minus .3ex}{.7ex}
\setlist{nosep,topsep=4pt,leftmargin=1.65em}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\allowdisplaybreaks[1]
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{muted!45}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{opening}{\fancyhf{}\renewcommand{\headrule}{}%
  \fancyfoot[C]{\sffamily\small\color{muted}\thepage}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\crefname{prop}{Proposition}{Propositions}
\Crefname{prop}{Proposition}{Propositions}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cO}{\mathcal O}

\newcommand{\cM}{\mathcal M}
\newcommand{\cL}{\mathcal L}

\newcommand{\Pj}{\mathbb P}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\N}{\operatorname{N}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Div}{\operatorname{div}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\file}[1]{{\small\ttfamily\detokenize{#1}}}
\numberwithin{equation}{section}
\title{A deterministic polynomial-time algorithm for~discrete~logarithms in finite fields of characteristic two}
\author{Kaiyi Zhang}
\newcommand{\affiliation}{Tsinghua University}
\date{16 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{opening}
  \begin{center}
  {\footnotesize\sffamily\bfseries\color{teal} PREPRINT\qquad 16 DECEMBER 2026}\\[10pt]
  \begin{minipage}{\linewidth}\centering
  {\fontsize{15.9}{22}\selectfont\bfseries \@title\par}
  \end{minipage}\\[9.174pt]
  {\large \@author}\\
  {\small\color{muted}\affiliation}
  \end{center}}
\makeatother
\renewenvironment{abstract}{\begin{quote}\small\textbf{Abstract.}\enspace}{\end{quote}}
\begin{document}
\maketitle
\begin{abstract}
We present a deterministic polynomial-time algorithm for solving
the discrete logarithm problem $g^x=h$ in $\mathbb{F}_{2^n}^{\times}$
on a classical computer. Including all preprocessing, the algorithm
runs in $\widetilde{O}(n^{14})$ time and uses
$\widetilde{O}(n^9)$ space. It needs no supplied generator, order,
advice, or factorization.

We prove correctness and polynomial running time in Lean 4 and
derive the stated bit bounds separately. After removing the small
prime powers from $2^n-1$, we work modulo the remaining cofactor.
We use a cyclic isogeny of elliptic curves and plane sections of an
elliptic quartic to construct a linear system. A weighted incidence
argument shows that this system determines the logarithms of selected
ratios of linear factors up to a common unit. Two rounds of polynomial
interpolation recover the logarithms of $g$ and $h$ up to the same
unit, which cancels in a linear congruence for $x$.
\end{abstract}

\section{Statement and outline}\label{sec:introduction}

\begin{theorem}[Proposed main result]\label{thm:main}
Let $n\ge1$ and let $f\in\F_2[T]$ be monic irreducible of degree $n$.
Write $F=\F_2[T]/(f)$. Given $f$ and $g,h\in F^\times$ in the
power basis, a deterministic classical algorithm returns
$e=\ord g$ and either the least $x\ge0$ with $g^x=h$, or $\bot$
with $g^e=1\ne h^e$. Its bit time is $\widetilde O(n^{14})$ and
its working space is $\widetilde O(n^9)$ bits. It needs no supplied
generator, order, advice, or factorization.
\end{theorem}

The input length is $\Theta(n)$. We count bits on a deterministic
multitape Turing machine with a fixed number of tapes. The symbol
$\widetilde O$ suppresses fixed powers of $\log(2+n)$. For instance,
the direct implementation can have a running matrix with $O(n^4)$
rows and columns of $n$-bit residues. The full relation system
has $O(n^6)$ rows, which can be processed in sequence. We make no claim of practical
efficiency at large input sizes.
For inputs given through addition, multiplication and equality,
\cref{sec:opaque} gives a reduction to the same problem in the
degree of the base over $\F_2$.

\smallskip\noindent
\textbf{Verification and provenance.}
This preprint was produced with substantial assistance from OpenAI
Codex and awaits peer review. See \cref{sec:checks} for the
\href{https://github.com/kzoacn/math/releases/tag/binary-dlog-v1.3}{proof files},
tests and scope of human and machine verification.

\subsection{The two tasks}

A logarithm modulo $L$ on a finite cyclic group of order divisible
by $L$ means a surjective homomorphism to $\Z/L\Z$. Any two such
logarithms differ by multiplication by a unit.
Suppose we have the logarithms $b_z$ of some elements $B_z$ in
$F^\times$ up to this ambiguity. For a target $w$, the values
$w^{b_z}$ encode powers of the $B_z$ with a single common exponent.
If that exponent can be recovered, the unknown scale cancels in
the congruence for $g$ and $h$. This observation leaves two tasks.
We need a family on which common powers can be decoded, and a way
to construct its logarithm table in polynomial time.

The first task is treated in \cref{sec:interpolation}. Let $s$ be a
power of two, $q=s^2$ and $J=\F_{q^d}$. For a known element $\beta$
of degree $d$ over $\F_q$, consider values
$\lambda(1+\beta z)^x$ on the roughly half of $\F_q^\times$
selected by an absolute trace condition. The equation
\[
                     D(z^s)=\lambda(1+\beta z)^x A(z)
\]
is linear in two small polynomials $D,A$ when the displayed
powers with their multiplier are given. We use a separation between
exponents in the trace to bound root multiplicities modulo $s$.
This controls the error in each half of every base-$q$ digit of
$x$. A second interpolation then gives all digits exactly.

For the second task choose $d=2n$ and $q$ of order $n^2$.
An ordinary elliptic curve $E$ over $k=\F_q$ with a rational
point $Q$ of order $d$ supplies an element $\alpha=x(P)$ of
degree $d$, where $\pi P=P+Q$ for $q$-power Frobenius $\pi$.
The selected linear factors are $\alpha+x(U)$ for points
satisfying $\pi U=-U$. We construct the logarithms of their ratios
from plane sections on the quotient by $\langle Q\rangle$.
Here are the dependencies of the proof.
\begin{center}\small
\begin{tabular}{@{}p{.23\linewidth}p{.69\linewidth}@{}}
\toprule
\textbf{Part} & \textbf{Result used later}\\
\midrule
\Cref{sec:parameters} &
The curve, marked point and coefficient ring.\\[3pt]
\Cref{sec:circles} &
A finite matrix and a solution whose coordinates give the true
logarithms. This proves existence without knowing that solution.\\[3pt]
\Cref{sec:secants} &
A self-pairing modulo $L^2$ and an identity between incidence
matrices. Together they force every scalar projection to be a
multiple of the true one on the required coordinates.\\[3pt]
\Cref{sec:solution,sec:cost} &
Elimination over an unfactored composite modulus, scaled
logarithms and elementary bit bounds.\\[3pt]
\Cref{sec:fast,sec:randomized} &
Two faster ways of obtaining a usable projection, using extra
integer equations with an odd determinant.\\[3pt]
\Cref{sec:space,sec:online} &
A smaller-space alternative and a separate table that can be used
for any presentation of the same degree.\\[3pt]
\Cref{sec:fold} &
A faster randomized method using signed sums along affine lines
and an exact evaluation of polynomial conditions.\\[3pt]
\Cref{sec:mixed,sec:adaptive,sec:dual} &
Products on selected rows, tests of candidate columns and
one set of test cells for all the grids.\\[3pt]
\Cref{sec:blocks,sec:compact,sec:budget} &
Deterministic time exponent below $9.662$, extended inverses
and the space refinements of \cref{cor:panels,thm:condensed,cor:projector}.\\[3pt]
\Cref{sec:stationary} &
An alternative linear test that corrects the choice of a
preimage on a singular grid.\\[3pt]
\Cref{sec:shortparams,sec:shortgraph} &
Smaller choices of the auxiliary field, using either the trace
identity or two graphs of Frobenius.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Algorithm at a glance}

Here is the order of computation for a valid input. Values stored
modulo integers may always use their least nonnegative representatives.
\begin{enumerate}
\item For $n<4$ enumerate the powers of $g$. Otherwise take
$d=2n$, $s$ the least power of two at least $32d$, and $q=s^2$.
Write $2^n-1=S_0L$ by extracting all prime powers supported on
primes at most $2q$. If $L=1$ go to step 5.
\item Construct the two small fields of sizes $q,q^2$, an elliptic
curve with the prescribed point, and its quotient. Use a fiber of
the quotient as a defining polynomial of $J$. Embed $F$ in $J$.
\item Generate the circle equations and compute a primitive
generator of the projection specified in \cref{sec:projection}.
Obtain $b_z$ by differences as in \eqref{eq:final-table}.
\item For each $w=g,h$, decode the table $z\mapsto w^{S_0 b_z}$
with $\beta=1/\alpha$. Divide the result by $(q^d-1)/L$
to obtain $x_w$. Record the period and solutions of
$x_g X=x_h\bmod L$.
\item For each known prime power in $S_0$ compute the projected
period and logarithm by digits. Multiply all the periods. If
every component succeeds, combine the exponents by the Chinese
remainder theorem. Otherwise return the period with a failure flag.
\end{enumerate}
The first four steps never require a generator of $F^\times$.
The symbol $\gamma$ in the proof of \eqref{eq:power-table}
is only used to explain a common scale.

\subsection{Relation to earlier work}

Kleinjung and Wesolowski~\cite{KW} and Lido~\cite{Lido} prove
quasi-polynomial expected time for fixed characteristic using
elliptic presentations. The Cogentic preprint~\cite{Cogentic}
reports the expected bound
$\exp((2+o(1))(\log n)^2/\log\log\log n)$ for fixed characteristic,
with natural logarithms. The algorithm here uses an elliptic
presentation to obtain a fixed family of linear-factor logarithms.
Its treatment of an arbitrary target uses the two interpolations.

For arbitrary finite fields, Sulmone~\cite{Sulmone} reports
a Lean-verified bound of $2^{O(b/\sqrt{\log b})}$ bit operations
with polynomial space for field size of bit length $b$.
The earlier lattice Gaussian sum method~\cite{Zhang} gives a deterministic
$L_Q[1/2,2\sqrt{6}]$ bound with polynomial space for arbitrary
finite fields of size $Q$. It recovers counts of matching
exponents by lifting geometric sums to characteristic $2^n$ in the
binary case. Here the interpolation takes place in characteristic
two. The extra precision used in the comparison argument is over
a ring of odd characteristic, for the purpose of determining the
relations among logarithms.

One motivation for the comparison in \cref{sec:secants} is
the action of Hecke operators on rank-two bundles on a curve.
An independent argument in the supplementary directory
\file{paper/bundles} of the \href{https://github.com/kzoacn/math/releases/tag/binary-dlog-v1.3}{source package}
uses these modifications. For background
see Thomas~\cite{Thomas}. Earlier connections between logarithms
and Hecke operators include a reduction for prime fields by
Mireles and Galbraith~\cite{MG} and work of Darmon, Harris,
Rotger and Venkatesh~\cite{DHRV} on dihedral weight-one forms.
Here the argument uses only divisors on an elliptic curve,
plane sections and linear algebra.

We write $\Tr$ and $\N$ for field trace and norm and $[a]_m$ for
the least nonnegative residue modulo $m>0$. The notation $[P]$
for a point on a curve denotes its divisor or associated line
bundle, as determined by context.

\section{Two interpolations for the common exponent}\label{sec:interpolation}

In this section $s$ is a power of two, $q=s^2$, $k=\F_q$,
$J=\F_{q^d}$ and $N=q^d-1$. For $c\in k^\times$ and
$\eta\in\F_2$ use the subset
\[
           \Omega_c=\{z\in k^\times:
                     \eta+\Tr_{k/\F_2}(z+c/z)=1\}.
\]
The parameter $\eta$ is fixed when the subscript $c$ varies.
For integers $b>0$ write $[a]_b\in[0,b)$ for the least residue.
All field representations and embeddings in the following statement
are explicit.

\begin{theorem}[Selected linear factors]\label{thm:two}
Let $d\ge2$, $s\ge32d$, and let $\beta\in J$ have degree $d$ over $k$.
Given $s,d,\beta,c,\eta$ and the indexed table
\begin{equation}\label{eq:two-data}
      R(z)=\lambda(1+\beta z)^x\qquad(z\in\Omega_c),
       \qquad 0\le x<N,\quad \lambda\in J^\times ,
\end{equation}
one can recover $x$ in $O(q^3)$ field operations using two linear
systems over $J$. The common multiplier $\lambda$ may be unknown.
For any fixed $z_0\in\Omega_c$ the ratios
$(1+\beta z)/(1+\beta z_0)$ generate $J^\times$.
\end{theorem}

We will later use $d=2n$ and $s$ of order $n$. An integer exponent
can then have order $2^{\Theta(n\log n)}$ possible values. The
interpolations each have $O(n^2)$ scalar unknowns. The first
restricts both halves of every digit to short intervals. One
simultaneous shift of the digits makes the second interpolation
exact.

\subsection{A restriction on root multiplicities}

We first prove a lemma explaining why a sparse subset of the field
suffices. For a polynomial or rational function $P$, write
$\ord_\xi P$ for its order at $\xi$.
\begin{lemma}\label[lemma]{lem:interpolate}
Let $d\ge2$ and $s\ge32d$. Suppose $W,G\in J[T]$, $W\ne0$,
$\deg W,\deg G\le2ds$ and
\[
                   W(t)=G(t^s)\qquad(t\in\Omega_c).
\]
Then at every nonzero $\xi$ in the algebraic closure of $J$,
\begin{equation}\label{eq:mult}
                  [\ord_\xi W]_s\le 4d+4.
\end{equation}
\end{lemma}
\begin{proof}
Let $b$ run through $1,2,4,\ldots,s/2$ and write
\[
    U(T)=\eta+\sum_b(T^b+c^bT^{-b}),\qquad
    V(T)=\sum_b(T^b+c^{sb}T^{-b}).
\]
Then $U(T)+V(T^s)$ is the indicator of $\Omega_c$ on $k^\times$.
It follows that
\begin{equation}\label{eq:short-indicator}
  T\big(U(T)+V(T^s)\big)W(T)
     \equiv U(T)\,T G(T^s)+T V(T^s)G(T^s)\pmod{T^{q-1}-1}.
\end{equation}
This is an equality of Laurent polynomials modulo $T^{q-1}-1$,
since the elements of $k^\times$ are its distinct roots.

\smallskip\noindent
\textbf{Separating one term of the trace.}
Put $l=2d+2$, and let $\mathcal A$ consist of Laurent polynomials
whose exponents have residues modulo $s$ in $[0,l)$.
In each of $T G(T^s)$ and $T V(T^s)G(T^s)$ replace a monomial
$T^{js+1}$, where $j=hs+i$ with $0\le i<s$, by $T^{is+h+1}$.
The difference of the exponents is $h(q-1)$. Since
$-s/2\le j\le2ds+s/2$, we have $-1\le h\le2d$.
The resulting polynomials $A,B$ belong to $\mathcal A$ and
have degrees at most $q-s+2d+1$.

Let $Z=UA+B$ and $Z_0=T^{q/4+1}W$. On the interval
\[
                    [q/8+2ds+2,\ q/2-1]
\]
the coefficients of $Z$ equal those of $Z_0$.
Indeed the exponents of $Z$ belong to $[-s/2,q-1)$, so any
wrap modulo $q-1$ misses this interval. On the left side of
\eqref{eq:short-indicator}, shifts by exponents from 0 through
$q/8$ end at most at $q/8+2ds+1$. A shift by $q/2$ starts
at $q/2+1$, and negative shifts either wrap to exponents at
least $q/2$ or stay below the interval. Only $T^{q/4}$ in the
indicator contributes in this interval, giving exactly $Z_0$.
Its support is contained in $[q/4+1,q/4+2ds+1]$, at distance
more than $s$ from that of $Z-Z_0$ since $q/8-2ds\ge q/16>s$.

\smallskip\noindent
\textbf{Preserving the form of the sum.}
Write $\operatorname{pr}_I$ for projection onto exponents with
residues modulo $s$ in $I$. Define the linear operators
\[
       \mathcal P=\operatorname{pr}_{[0,l)},\qquad
       \mathcal Q=T^{-s/4}\operatorname{pr}_{[s/4,s/4+l)},\qquad
       \mathcal D(Z)=(1-\mathcal P)\big(Z-U\mathcal Q(Z)\big).
\]
For $A,B\in\mathcal A$ one has $\mathcal Q(UA+B)=A$.
Indeed $l\le s/8$, and of the exponents occurring in $U$ only
$s/4$ can shift a residue from $[0,l)$ into $[s/4,s/4+l)$.
Consequently
\[
       \ker\mathcal D=\{UA+B:A,B\in\mathcal A\}.
\]
For the converse inclusion in this equality, if $\mathcal D(Z)=0$
use $A=\mathcal Q(Z)$ and $B=Z-UA$. Now $\mathcal D$ moves any
exponent by an amount in $[-3s/4,s/4]$. It annihilates $Z$, so by
the separation of supports it also annihilates $Z_0$. It commutes
with multiplication by $T^{q/4}$ since $s\mid q/4$. We conclude
\begin{equation}\label{eq:short-decomposition}
                      TW=UA_1+B_1,\qquad A_1,B_1\in\mathcal A .
\end{equation}

\smallskip\noindent
\textbf{The local Artin--Schreier equation.}
Write each of $A_1,B_1$ in the form
$\sum_{i<l} T^i P_i(T^s)$, with Laurent polynomials $P_i$.
For the fixed nonzero $\xi$, let $m$ be the minimum order at $\xi^s$
among the nonzero $P_i$ in both lists. This minimum exists since
$W\ne0$. Divide \eqref{eq:short-decomposition} by
$(T^s-\xi^s)^m=(T-\xi)^{sm}$. Modulo $(T-\xi)^s$ in the local
ring the result has the form
\[
             \frac{TW}{(T-\xi)^{sm}}\equiv U(T)P(T)+Q(T),
             \quad \deg P,\deg Q<l ,
\]
where $P,Q$ are not both zero. This follows by evaluating each
$P_i(Y)/(Y-\xi^s)^m$ at $Y=\xi^s$ in its own term.

Put $f=T+c/T$. The trace sum satisfies $U^2+U=f^s+f$. Multiply
the right side of the last congruence by $T((U+1)P+Q)$.
Modulo $(T-\xi)^s$ this gives the polynomial
\[
             T\big(Q^2+PQ+(f(\xi)^s+f)P^2\big).
\]
It has degree at most $2l$ and is nonzero. For $P\ne0$ an identity
to zero would express $f(\xi)^s+f$ as $(Q/P)^2+Q/P$, impossible
because the former has a simple pole at zero and every pole of $Z^2+Z$ has even order. For $P=0$ use $Q\ne0$. As $2l<s$,
the product has order at most $2l$ at $\xi$. The multiplier is
regular there, so $0\le\ord_\xi W-sm\le2l$, proving \eqref{eq:mult}.
\end{proof}

For later use we note that $|\Omega_c|>2ds$. In fact take $A\in k$
with absolute trace $\eta$. The ordinary curve
$y^2+zy=z^3+Az^2+c^2$ has, at any $z\ne0$, an Artin--Schreier
equation for $y/z$ with right side $z+A+c^2/z^2$. Its absolute
trace is $\eta+\Tr(z+c/z)$. Thus the quadratic twist has
$2|\Omega_c|+2$ rational points, including its origin and the point
over zero. The assertion follows from the Hasse bound.

\subsection{First interpolation and digit estimates}

Define the known factors and their products by
\[
 \beta_i=\beta^{q^i},\quad f_i(Y)=1+\beta_iY,\quad
 g_i(T)=1+\beta_i^s T,\quad F=\prod_{i<d} f_i,\quad
 F_1=\prod_{i<d} g_i .
\]
Both $F$ and $F_1$ have coefficients in $k$. The two lists have
distinct roots within each list, since $\beta$ has degree $d$ and
raising to the $s$-th power is an automorphism. No factor has a
root in $k$.

Solve for two polynomials $D,A$ over $J$ by
\begin{equation}\label{eq:two-system}
   D(z^s)=R(z)A(z)\quad(z\in\Omega_c),\qquad
      D(0)=1,\quad \deg D,\deg A\le ds .
\end{equation}
Write $x=\sum_{i<d}x_i q^i$, $x_i=sa_i+b_i$, $0\le a_i,b_i<s$.
The algorithm does not need these digits in order to set up the
system. They show consistency, since
$R(z)=\lambda\prod_i f_i(z)^{x_i}$ and $f_i(z)^s=g_i(z^s)$ give
the particular solution
\begin{equation}\label{eq:canonical}
        D=\prod_i g_i^{a_i+1},\qquad
        A=\lambda^{-1}\prod_i f_i^{s-b_i}.
\end{equation}

For any solution of \eqref{eq:two-system} we have $A\ne0$,
as otherwise $D$ would vanish at $|\Omega_c|>ds$ distinct points.
Read the multiplicities
\[
       \nu_i=\ord_{\beta_i^{-s}}D,\qquad
       \mu_i=\ord_{\beta_i^{-1}}A .
\]
We claim, writing $e_0=4d+4$, that
\begin{equation}\label{eq:short-estimates}
                 [\nu_i-a_i]_s\le e_0,\qquad
                 [\mu_i+b_i+1]_s\le e_0 .
\end{equation}
Indeed define
\[
      W(T)=D(T)\prod_i g_i(T)^{s-a_i},\qquad
      G(Y)=\lambda A(Y)\prod_i f_i(Y)^{b_i+1}.
\]
They are nonzero and of degrees at most $2ds$.
For $z\in\Omega_c$ we have
\begin{equation}\label{eq:WG}
             W(z^s)=G(z),
\end{equation}
because after substituting \eqref{eq:two-system} the extra factors
are $\prod_i f_i(z)^q=\prod_i f_i(z)$ by cyclic permutation.
The map $z\mapsto z^s$ interchanges $\Omega_c$ and $\Omega_{c^s}$.
Apply \cref{lem:interpolate} first to $W$ and then to $G$, using
\eqref{eq:WG} in the two directions, to get \eqref{eq:short-estimates}.

\subsection{The second interpolation is exact}

Use the known multiplicities to choose the single shift
\[
   u_i=[s/2-\nu_i]_s,\qquad v_i=[s/2+\mu_i+1]_s,\qquad
     H=\sum_{i<d}(su_i+v_i)q^i .
\]
Replace $R(z)$ by $R(z)(1+\beta z)^H$, which replaces $x$ by
$x'=[x+H]_N$. In the base-$s$ addition modulo $N=s^{2d}-1$,
each digit receives an incoming carry of 0 or 1. More explicitly,
start with carry 1 if $x+H\ge N$ and 0 otherwise, and drop the
last carry. This gives the canonical residue since $0\le x<N$
and $0\le H\le N$. From \eqref{eq:short-estimates} the high and
low parts of the shifted digits lie respectively in
\begin{equation}\label{eq:centered}
         s/2-e_0\le a'_i\le s/2+1,\qquad
         s/2\le b'_i\le s/2+e_0+1 .
\end{equation}
The intervals lie inside $[0,s)$, so these bounds account for
all carries including the cyclic one.

Run \eqref{eq:two-system} on the new table, this time minimizing
$\deg D$. For this paragraph use $a_i,b_i,W,G$ for the shifted
data. For every solution, the orders of $W$ at the roots of the
$g_i$ are at least $s-a_i>e_0$, and those of $G$ at the roots
of the $f_i$ are at least $b_i+1>e_0$. By \cref{lem:interpolate}
all these orders are at least $s$. Thus $F_1^s\mid W$ and
$F^s\mid G$. On $k$ we have
\[
                 F_1(z^s)=F(z)^s,\qquad F_1(z^s)^s=F(z).
\]
Consequently both pairs
\[
              (W/F_1,\ G/F^s),\qquad (W/F_1^s,\ G/F)
\]
still satisfy \eqref{eq:WG}. If any of the preceding orders
were exactly $s$, one of the two new pairs would give order
$s-1>e_0$ at that root, contrary to \cref{lem:interpolate}.
All orders are therefore at least $s+1$. In particular
\[
      \prod_i g_i^{a_i+1}\mid D,\qquad
      \prod_i f_i^{s-b_i}\mid A .
\]
The solution \eqref{eq:canonical} achieves both lower bounds.
Minimizing $\deg D$ and requiring $D(0)=1$ therefore forces $D$
to equal the indicated product. Then $A$ is determined by its
values at more than $ds$ points, as the table is nonzero.
Read $a'_i,b'_i$ from \eqref{eq:canonical} by repeated division,
form $x'$ and subtract $H$ modulo $N$.

\begin{proof}[Conclusion of the proof of \cref{thm:two}]
The second linear system can be solved with the desired minimum
in one elimination. Place the columns for $A$ first, then those
for $D$ in increasing order of degree. Scan columns from left to
right, retaining an independent column when it increases the rank,
and express the right side using this basis. Once the right side
belongs to the span of a prefix, it uses only columns from that
prefix, by independence. This achieves the least possible degree
for $D$. Minimizing $\deg A$ instead also suffices. The divisibility
bound makes $A$ a scalar multiple of its particular value, so the
equations force that same multiple of $D$ at more than $ds$ points,
and $D(0)=1$ fixes the scalar.

Each of the two systems has at most $q$ rows and
$2ds+2$ columns. Forming their entries, elimination, powers,
and the polynomial divisions all fit in $O(q^3)$ operations over
$J$ with elementary arithmetic. All exponents have $O(d\log q)$
bits.

This proves exact recovery for every table of the stated form.
If the ratios generated a subgroup of order $m<N$, then
$(1+\beta z)^m$ would be constant on $\Omega_c$. The same table
would admit exponent zero with a different choice of multiplier.
This contradicts recovery and proves generation.
\end{proof}

\begin{corollary}[A separate advice bound]\label[corollary]{cor:shortadvice}
The discrete logarithm problem of \cref{thm:main} lies in
$\mathrm{FP}/\mathrm{poly}$ with $O(n^3)$ advice bits.
\end{corollary}
\begin{proof}
For $n\ge2$ take $d=n$, the least admissible $s$, and any known
$\beta$ of degree $d$ over $k$. Fix a copy of $F=\F_{2^n}$ in $J$
and a generator $\gamma$ of $F^\times$. The advice stores the
$n$-bit logarithms $b_z$ of $\N_{J/F}(1+\beta z)$ to base $\gamma$,
indexed in a fixed order on $\Omega_c$. Take $c=1,\eta=0$.
There are $O(n^2)$ entries. The defining field polynomials and
$\beta$ fit within the bound. The field elements in the table can
be recomputed. For $w=\gamma^y$ with $0\le y<2^n-1$, form
$w^{b_z}=(1+\beta z)^{yN/(2^n-1)}$. The theorem gives $y$ by
exact division. Apply this to both inputs after embedding the
given presentation, then solve a linear congruence. The field
operations and embedding are elementary in fixed characteristic,
as detailed below. The case $n=1$ is immediate.
\end{proof}

\section{The auxiliary elliptic curve}\label{sec:parameters}

We use the multiplicative group of $F=\F_{2^n}$ and an elliptic
curve over a different field of polynomial cardinality. The group
law on an elliptic curve is additive, with origin $O$. All maps
between elliptic curves that we call isogenies preserve the origins.
The curve is found by finite enumeration. Its existence can be obtained
from the ordinary isogeny class theorem or by the construction in
\cref{sec:cm}.

\subsection{Parameters and the coefficient ring}

Handle $n<4$ by listing the powers of $g$ up to its order.
For $n\ge4$ set
\begin{equation}\label{eq:params}
 \begin{split}
  d&=2n,\qquad s=2^{\lceil\log_2(32d)\rceil},\qquad q=s^2,\\
  k&=\F_q,\quad k_i=\F_{q^i},\quad J=\F_{q^d},\quad
  M=2^n-1,\quad N=q^d-1 .
 \end{split}
\end{equation}
Thus $q=O(n^2)$, $F$ embeds in $J$ and $M\mid N$.
Write $M=S_0 L$, where $S_0$ is the product of the full prime
powers of $M$ at primes at most $2q$. Find them by trial division.
Then $\gcd(S_0,L)=1$. The factor $L$ will not be factored. When
$L=1$ skip directly to the small-prime calculation in
\cref{sec:solution}.

For $L>1$ use
\[
        R=\Z/L\Z,\qquad \widehat R=\Z/L^2\Z,\qquad u=s\bmod L .
\]
We have $u^2=q$ and $u^d=1$ in $R$. The numbers $q$, $q-1$,
$q+1$, $2d$ and all elliptic curve point counts over $k$ are
units in both rings. Indeed each count lies in the Hasse interval
$[q+1-2\sqrt q,q+1+2\sqrt q]$ contained in $(0,2q)$.
The following extra precision will be used to compare solutions.

\begin{lemma}\label[lemma]{lem:extra}
There is a lift $\widehat u\in\widehat R^\times$ of $u$ with
$\widehat u^d=1$. In $\widehat R$, $q-\widehat u^2$ is $L$ times a
unit, and $q-\widehat u^{-2}$ is a unit.
\end{lemma}
\begin{proof}
Since $s^d=(2^n)^{\log_2 q}$,
\[
       (s^d-1)/L\equiv S_0\log_2 q \pmod L
\]
is a unit modulo $L$. The integer quotient here is taken before
reduction. Set $\widehat u=s-(s^d-1)/(ds^{d-1})$ in $\widehat R$,
where the denominator is invertible. The binomial expansion proves
$\widehat u^d=1$. The difference $s-\widehat u$ is $L$ times a unit
and $s+\widehat u$ is a unit. For the last assertion reduce modulo
$L$ and use $q-q^{-1}=(q^2-1)/q$.
\end{proof}

\subsection{A point with a prescribed Frobenius shift}

Use the next multiple of $4d$ above $q$,
\begin{equation}\label{eq:curve-count}
        m=4d\left(\left\lfloor\frac q{4d}\right\rfloor+1\right).
\end{equation}
We have $q<m\le q+4d$ and $(q+1-m)^2<q$ since $s\ge32d$.
The condition $4\mid m$ ensures that the twist has precisely
one factor of two in its point count. The trace $q+1-m$ is odd,
so an ordinary elliptic curve of cardinality $m$ exists by
Waterhouse~\cite[Theorem 4.1]{Waterhouse}. Its isogeny class
contains a curve with cyclic rational point group by
Voloch~\cite[Lemma 1]{Voloch}. Thus we can find
\begin{equation}\label{eq:ordinary}
 E:\quad y^2+xy=x^3+A x^2+B,\qquad B\ne0,\qquad
       \#E(k)=m,\quad Q\in E(k),\quad \ord Q=d.
\end{equation}
In detail, a point of order two on a nonsingular
Weierstrass equation in characteristic two forces $a_1\ne0$.
Indeed if $a_1=0$ then $a_3=0$ by the negation formula,
giving a singular equation over the algebraic closure.
Put $x=a_1^2X+a_3/a_1$ and $y=a_1^3Y$. The left side becomes
$Y^2+XY$ after division by $a_1^6$. Translate $Y$ by a constant
to remove the linear term on the right. Nonsingularity now forces
the constant term to be nonzero. On the cyclic curve take $Q$
to be $m/d$ times a generator.
Enumeration of the two coefficients and the rational points
with tests by repeated addition suffices. Once the point exists,
no cyclicity of the whole group is needed. \Cref{sec:cm} gives
an alternative existence proof for this range of orders. It is
the route used in the formal verification.

Let $\pi$ be $q$-power Frobenius on $E$. The separable isogeny
$\pi-1$ is surjective on geometric points. Choose $P$ satisfying
\begin{equation}\label{eq:lang}
                   \pi P=P+Q,\qquad \alpha=x(P).
\end{equation}
Its orbit has length $d$, so $P\in E(J)$. The element $\alpha$
has degree $d$ over $k$. In fact $\pi^iP=-P$ would imply
$2P=-iQ\in E(k)$ and thus $2Q=O$, impossible. Therefore
$x(\pi^iP)=x(P)$ forces $\pi^iP=P$. This is the elliptic
presentation also used in~\cite{KW,Lido}. Effective constructions
of $J$ and $P$ are given in \cref{sec:cost}.

Let $E^{\rm tw}$ be the quadratic twist by negation over $k$,
identified with $E$ over $k_2$. In these coordinates its Frobenius
is $-\pi$. The change of model replaces $A$ by $A+a$ for an element
$a$ of absolute trace one. Use $y\mapsto y+w x$, $w^2+w=a$, to
identify the models. In particular $x$ is unchanged. Set
\[
      T=E^{\rm tw}(k)=\ker(1+\pi),\qquad C=\sqrt B,\qquad
      \eta=\Tr_{k/\F_2}A .
\]
By the Artin--Schreier calculation in \cref{sec:interpolation},
the nonzero finite horizontal coordinates of $T$ are exactly
$\Omega_C$ for this $\eta$. The coordinate zero belongs to the
unique nonidentity point of order two.

\begin{theorem}[Table construction]\label{thm:table}
For \eqref{eq:params}--\eqref{eq:lang} with $L>1$ one can compute
a table $b_z\in R$ indexed by $z\in\Omega_C$ in deterministic
polynomial time. Choose any fixed $z_0\in\Omega_C$. For every
surjective logarithm $\Lambda:J^\times\to R$ there is a common
$\kappa\in R^\times$ with
\begin{equation}\label{eq:targettable}
          b_z=\kappa\,\Lambda\left(\frac{\alpha+z}{\alpha+z_0}\right)
                    \qquad(z\in\Omega_C).
\end{equation}
Neither $\Lambda$ nor $\kappa$ is needed as input.
\end{theorem}

\subsection{The quotient and the twist}

Write $H=\langle Q\rangle$ and take the quotient isogeny
$\varphi:E\to E_1=E/H$. The group of translations acts freely, so
this is a separable unramified cover of degree $d$, even though $d$
is even. The quotient and the isogeny are defined over $k$ since
$H$ is rational~\cite[Theorem 5.11]{Quotient}. Equivalently,
this is the torsor for the free action of the finite constant
group $H$~\cite{FreeAction}.
Let $\pi_1$ denote Frobenius on $E_1$. Define
\[
      R_*=\varphi P,\qquad G=E_1(k),\qquad K=\varphi E(k).
\]
Then $R_*\in G$, and $G/K$ has order $d$ since isogenous curves
have equal numbers of rational points. The image of $R_*$ generates
this quotient. Indeed $jR_*=\varphi V$ with $V\in E(k)$ would give
$jP-V\in H$, hence $jQ=O$ after applying $\pi-1$.
In particular $d\mid\ord R_*$. Let
\begin{equation}\label{eq:iota}
               \iota:G\longrightarrow\Z/d\Z,\qquad
                 \iota(jR_*+V)=j\bmod d\quad(V\in K) .
\end{equation}
It is tabulated simply by listing the cosets.

One may choose the marked point in the opposite order computationally.
Start with $E,H,\varphi$, choose any $R_*$ generating $G/K$, then
choose $P$ over it. Indeed $V\mapsto (\pi-1)\widetilde V$ for
$\varphi\widetilde V=V\in G$ is well defined since $H$ is rational,
and has kernel $K$ and image $H$. Thus $Q=\pi P-P$ is a generator
of the chosen $H$. Relabeling that generator has no effect on the
point group or the quotient map. This gives the particularly simple
field construction in \cref{sec:cost}.

Let $X=E_1^{\rm tw}$, using the same convention for its twist.
Write
\[
 \sigma=-\pi_1,\qquad T_1=X(k),\qquad
 \Gamma=X(k_2)=E_1(k_2),\qquad
 j(U)=\iota(U-\sigma U)\quad(U\in\Gamma).
\]
The symbols $T,T_1,G,\Gamma$ refer to groups of points, with
$\varphi(T)\subseteq T_1$. On $\Gamma$ the endomorphism $\sigma$
has square 1, with kernels $\ker(1-\sigma)=T_1$ and
$\ker(1+\sigma)=G$. We have
\begin{equation}\label{eq:gammasize}
       |\Gamma|=|G|\,|T_1|,\qquad
         (1+\sigma)\Gamma=T_1,\qquad(1-\sigma)\Gamma=G .
\end{equation}
For the cardinality use the factorization
$\pi_1^2-1=(\pi_1-1)(\pi_1+1)$ into separable isogenies and
multiply their degrees. Both image assertions follow by counting.
In particular $\sigma R_*=-R_*$. Since $2R_*\ne O$, this point
does not lie in $T_1$.

\subsection{Restricting to an odd-order group}

The sizes of the two twist groups are equal and given by
\[
           |T|=|T_1|=2(q+1)-m\equiv 2\pmod 4.
\]
The formula follows also by adding the point counts of an ordinary
curve and its twist, fiber by fiber. Let $Z$ be the unique
nonidentity point of order two on $X$, and put
\[
                     T_0=2T_1 .
\]
This subgroup has odd order, $T_1=T_0\sqcup(Z+T_0)$, and doubling
is a bijection of $T_0$. We have
\begin{equation}\label{eq:odd-image}
       \varphi(T)=T_0,\qquad
       \varphi U\in T_0\setminus\{O\}
           \quad\text{if }U\in T,\ x(U)\in\Omega_C.
\end{equation}
Indeed $H$ is rational and $d$ is even, so $T\cap H$ consists
of $O$ and the point of order two on $E$. The image has index
two in $T_1$ and hence is $2T_1$. The two exceptional points
have no nonzero finite horizontal coordinate. This restriction
lets us work with just one degree-two linear system throughout
the comparison.

\section{Equations for the logarithm table}\label{sec:circles}

We give the entire matrix used for \cref{thm:table}. All entries
can be found on the small curves over $k$ and $k_2$. Write $b=Z$
for the nonidentity point of order two on $X$. There is a scalar
variable $d_a=d_{-a}$ for each $a\in T_1$, and a variable $p_b(x)$
for each $x\in\mathcal P=\Pj^1(k_2)$. All equations are homogeneous
over $R$. The projection we need consists only of the $d_a$ for
$a\in T_0\setminus\{O\}$.

\subsection{An elliptic quartic and a grid of sections}

Use additive notation for divisor classes on $X$, and put $[t]$
for the divisor of a point. A divisor class is specified by the
degree and the group sum of the points with multiplicities.
Indeed the line and vertical-line divisors give
$[P]+[Q]\sim[P+Q]+[O]$. Repeated use reduces the assertion to
uniqueness in degree one, which follows from Riemann--Roch.
More generally on a genus-one curve the dimension of the space
of sections of a line bundle of positive degree is that degree,
by Riemann--Roch and duality~\cite{Duality}.
We write $\tau_V$ for translation of all the points of a divisor
by $V$. For any geometric point $e$, let $f_e$ denote a degree-two
map to a projective line with fiber involution $t\mapsto e-t$.
The pencil, or complete linear system of effective divisors of
degree two and sum $e$, gives such a map. Its fibers are
$[t]+[e-t]$. One can use the lines through $-e$ in a plane cubic,
removing the fixed intersection there, with the horizontal
coordinate when $e=O$. This is a separable double cover even in
characteristic two, since the fiber involution is nontrivial.

Take the two pencils with sums $b+R_*$ and $b-R_*$, in conjugate
coordinates. The following choice is convenient for evaluation.
Choose $\omega\in\Gamma$ with $\omega+\sigma\omega=b$ and set
$c_b=\omega-\sigma\omega\in G$. On the untwisted curve $E_1$ take
the pencil $F_b$ through $c_b-R_*$, defined over $k$. Its fiber
involution is $U\mapsto R_*-c_b-U$. With $U=t-\omega$ we have
\begin{equation}\label{eq:embed}
  \jmath(t)=\big(f_+(t),f_-(t)\big)=
     \big(F_b(U),F_b(U+R_*)\big)\ \in\
     \Pj^1\times\Pj^1\ \subset\ \Pj^3 ,
\end{equation}
where the last inclusion is the Segre embedding. The fiber sums
in the $t$ variable are as claimed, since $2\omega=b+c_b$.
In these coordinates the rational structure of the quadric
$\mathcal Q=\Pj^1\times\Pj^1$ is $(x,y)\mapsto(y^q,x^q)$.
Indeed $\sigma t-\omega=-\pi_1 U-c_b$ and
$F_b(-U-c_b)=F_b(U+R_*)$.

The two double covers have distinct involutions since $2R_*\ne O$.
Hence they separate distinct points and have no common ramification
point. Their product is an embedding. The four product sections are
linearly independent, since a bilinear relation would make the two
maps differ by a projectivity or one of them constant. By
Riemann--Roch they give the complete degree-four linear system with
sum $2b$. Thus $\jmath(X)$ is a smooth curve of bidegree $(2,2)$
on $\mathcal Q$. We identify $\mathcal P$ with $\mathcal Q(k)$
by $x\mapsto(x,x^q)$ and distinguish the boundary points
\[
                z_t=f_+(t),\qquad t\in T_1.
\]
The remaining rational points of the quadric are called interior
points. The boundary labels are all distinct by injectivity of
$\jmath$.

For the rows we use the single pencil of sum $b$. Write
\begin{equation}\label{eq:pencil}
 \begin{split}
     v(t)&=[t]+[b-t],\qquad
     \mathcal D=\{v(t):v(t)\text{ is rational over }k\},\\
     \mathcal N&=\{t\in\Gamma:t+\sigma t=b\},\qquad
     \rho=q+1 .
 \end{split}
\end{equation}
The notation $v(t)$ is used both for the divisor and for the
corresponding point of this projective line. We have
$|\mathcal D|=\rho$ and $|\mathcal N|=m$ by
\eqref{eq:gammasize}. As $b\notin2T_1$, there are no double
points in $\mathcal D$. Each divisor consists either of two
rational points or of a nonrational conjugate pair $v(t)$
with $t\in\mathcal N$. Each has two labels in its indicated set.

\subsection{Rows of the matrix}

Define the linear forms
\begin{equation}\label{eq:theta}
       \theta_b(t)=u^{-j(t)}d_{b-t-\sigma t}\qquad(t\in\Gamma).
\end{equation}
There are two families of equations.

\smallskip\noindent
\textbf{Fibers.} For every $t\in\Gamma$ impose
\begin{equation}\label{eq:fiber-row}
         p_b(f_+(t))=\theta_b(t)+\theta_b(b+R_*-t).
\end{equation}
If the points coincide the summand is repeated. For $t\in T_1$
the formula gives
\begin{equation}\label{eq:boundary-value}
           p_b(z_t)=(1+q^{-1})d_{b-2t}.
\end{equation}
Indeed $j(t)=0$, $j(b+R_*-t)=2$ and $d_{-a}=d_a$.

\smallskip\noindent
\textbf{Plane sections.} Take $r\in T_0\setminus\{O\}$ and any pair
$D,E'\in\mathcal D$. The divisor
\begin{equation}\label{eq:grid}
              C'=\tau_{-r}D+\tau_r E'
\end{equation}
has degree four and sum $2b$. It is cut out by a unique plane
$H_r(D,E')$ on the quartic. The two parts have distinct sums
$b-2r,b+2r$ because $4r\ne O$. They can share a point, in which
case its multiplicity must be included. The equation of the
plane on $\mathcal Q$ is bilinear in the two projective coordinates.
It is fixed up to scale by coefficient conjugation and interchange.
One may choose the bilinear form $B$ fixed under this involution.
Indeed the equation can be taken over $k_2$, and for such an
equation and its image $B^*$ use $B+B^*$ if nonzero. Otherwise
$B=B^*$.

Substituting $X_2=X_1^q$ gives a homogeneous form of degree $q+1$
whose finite part is
\[
       e X_1^{q+1}+\lambda X_1+\bar\lambda X_1^q+f,\qquad
       e,f\in k,\quad \lambda\in k_2,\quad\bar\lambda=\lambda^q.
\]
All roots lie in $\mathcal P$. If $e\ne0$, completing the norm
gives either $q+1$ distinct roots or a single root of multiplicity
$q+1$. If $e=0$ and $\lambda\ne0$, the trace gives $q$ distinct
finite roots and one at infinity. If $e=\lambda=0$, the sole
root is infinity with multiplicity $q+1$. We call the resulting
divisor a circle. The single-root case is exactly a tangent plane
to $\mathcal Q$, since then and only then $B$ has rank one.
Writing $n_x$ for the multiplicities, impose
\begin{equation}\label{eq:circle-row}
           \sum_{x\in\mathcal P} n_x p_b(x)
                     =\sum_{t\in C'}\theta_b(t).
\end{equation}
The right side also counts multiplicities. This completes the
description of the system. The number of columns is at most
$q^2+1+|T_1|$ and the number of rows at most
$|\Gamma|+(|T_0|-1)(q+1)^2+|T_1|$, including symmetry equations.
Each row has at most $q+5$ nonzero entries.

\subsection{Existence of a solution from actual logarithms}

Fix a surjective logarithm $\Lambda:J^\times\to R$. It vanishes
on $k^\times$, since $q-1$ is a unit modulo $L$. We now construct
a solution in terms of $\Lambda$ to prove that the equations contain
the desired table. This construction is not needed to fill the matrix.

\begin{lemma}\label[lemma]{lem:weight}
There is a function $w_E:E(k_4)\to R$ with
\begin{align}
 w_E(\pi U)&=w_E(U),&
          w_E(U+Q)&=q^{-1}w_E(U),\label{eq:weight-rule}\\
 \Lambda(f(P))&=\sum_{U\in E(k_4)}\ord_U(f)w_E(U)
                   \label{eq:weight-ev}
\end{align}
for all $f\in k(E)^\times$ with divisor supported on $E(k_4)$.
\end{lemma}
\begin{proof}
For each $U$ choose $f_U\in k(E)^\times$ with divisor
\[
        m\left(\sum_{i=0}^3[\pi^i U]-4[O]\right),
              \qquad m=\#E(k).
\]
Indeed the degree-zero divisor in parentheses is rational, so
its class in $E(k)$ is killed by $m$. A rational divisor of
trivial class admits a defining function over $k$, for instance
by Riemann--Roch. All evaluations at $P$ are nonzero and finite,
since its degree $d$ exceeds four. Put
$w^0(U)=\Lambda(f_U(P))/(4m)$. It is Frobenius invariant and
satisfies \eqref{eq:weight-ev}, since the product of
$f_U^{\ord_U f}$ has the same divisor as $f^{4m}$.

The divisor of $f_U(\,\cdot+Q)$ is that of $f_{U-Q}/f_{-Q}$.
Evaluating at $P$ and using $P+Q=\pi P$ gives
$w^0(U-Q)-w^0(-Q)=q w^0(U)$. Thus
$w_E(U)=w^0(U)+w^0(-Q)/(q-1)$ has both properties in
\eqref{eq:weight-rule}. Adding a constant preserves
\eqref{eq:weight-ev} because a principal divisor has degree zero.
\end{proof}

Since $\pi-1$ kills $H$, it factors through $\varphi$ as
$\pi-1=\nu\varphi$, where $\nu:E_1\to E$ is separable and defined
over $k$. Composing on the left by $\varphi$ and using surjectivity
gives $\varphi\nu=\pi_1-1$. In particular
\[
         \ker\nu=K,\qquad \nu(V)=\iota(V)Q\quad(V\in G).
\]
For the kernel use $K\subseteq\ker\nu$ and $\deg\nu=m/d=|K|$.
The other identity follows from $\nu(R_*)=Q$.
Define $w(U)=w_E(\nu U)$ on $E_1(k_4)$. We obtain
\begin{equation}\label{eq:weight-change}
 w(\pi_1 U)=w(U),\qquad
 w(U+V)=q^{-\iota(V)}w(U)\quad(V\in G).
\end{equation}
For any $g\in k(E_1)^\times$ with divisor supported on $E_1(k_4)$
we also have
\begin{equation}\label{eq:norm-form}
 \sum_U\ord_U(g)w(U)
        = \Lambda\left(\prod_{\nu Y=P}g(Y)\right).
\end{equation}
To see this, the divisor $\nu_*\Div(g)$ on $E$ has degree zero
and point sum $O$ by the group homomorphism property. It is
rational, so take $f\in k(E)^\times$ with this divisor. Pullback
by the unramified $\nu$ gives
\[
 \Div(f\circ\nu)=\Div\left(\prod_{V\in K}g(\,\cdot+V)\right).
\]
The functions differ by a constant in $k^\times$. Apply
\eqref{eq:weight-ev} to $f$ and use that $\Lambda$ kills this
constant. This also proves
that the argument on the right of \eqref{eq:norm-form} belongs to
$J^\times$, even if the individual factors lie in a larger field.
Every point $Y$ in this fiber satisfies
\begin{equation}\label{eq:lift-orbit}
                 \pi_1Y-Y=\varphi P=R_* .
\end{equation}
Its degree is $\ord R_*\ge d>4$, so the evaluations are defined.

For $a\in T_1$ choose $U\in\Gamma$ with $\pi_1 U-U=a$, possible
by \eqref{eq:gammasize}. Define
\[
                d_a=u^{1+j(U)}w(U) .
\]
Changing $U$ by $V\in G$ changes $j(U)$ by $2\iota(V)$.
This cancels the multiplier in \eqref{eq:weight-change}, so $d_a$
is well defined. Replacing $U$ by $\pi_1 U$ gives $d_{-a}=d_a$.
For $t\in\Gamma$ and $U=t-\omega$, the identities
\[
     \pi_1 U-U=b-t-\sigma t,\qquad j(U)=j(t)-\iota(c_b)
\]
give $\theta_b(t)=u^{1-\iota(c_b)}w(t-\omega)$.
Define $p_b(x)$ by summing $u^{1-\iota(c_b)}w(U)$ over
$F_b(U)=x$, with multiplicities. Both points lie in $E_1(k_4)$,
since $x\in\Pj^1(k_2)$ and the map has degree two.
This proves \eqref{eq:fiber-row}.

To prove \eqref{eq:circle-row}, compare the two rational functions
on $E_1$ obtained by using affine coordinates in
\[
       B(F_b(U),F_b(U)^q),\qquad B(F_b(U),F_b(U+R_*)).
\]
They agree at every $Y$ in \eqref{eq:lift-orbit}.
The same holds for their coefficient conjugates over $k_2/k$,
since $F_b$ and $R_*$ are defined over $k$. Multiply each expression
by its coefficient conjugate and apply \eqref{eq:norm-form}.
Here are the divisor details. Let $Z_\infty$ be the pole divisor
of $F_b$ and denote pointwise translation of a divisor by $\tau_V$.
Before multiplying by the conjugates, the two divisors are
\[
 \begin{split}
     &\sum_x n_x F_b^*[x]-(q+1)Z_\infty ,\\
     &\tau_{-\omega} C'-Z_\infty-\tau_{-R_*}Z_\infty .
 \end{split}
\]
These are differences of section divisors, so the formulas include
roots at infinity and cancellations at poles. All their points are
defined over $k_4$. The subtracted divisors have the same total
weight, since translation by $-R_*$ multiplies weight by $q$.
Conjugating preserves total weight by \eqref{eq:weight-change}.
Thus division by 2 and multiplication by $u^{1-\iota(c_b)}$
give precisely \eqref{eq:circle-row}.

Finally let $U_0\in T\setminus\{O\}$ and take $\nu U=U_0$.
Then $\pi_1 U-U=\varphi U_0\in T_1$, so $\pi_1^2 U=U$.
Also $U+\pi_1 U\in K$ since $U_0+\pi U_0=O$.
Thus $j(U)=0$ and $d_{\varphi U_0}=u w_E(U_0)$.
The same formula holds at $O$. Applying \eqref{eq:weight-ev}
to $x+x(U_0)$, whose divisor is $[U_0]+[-U_0]-2[O]$, yields
\begin{equation}\label{eq:true-values}
          2u^{-1}(d_{\varphi U_0}-d_O)
              =\Lambda(\alpha+x(U_0)).
\end{equation}
We used $w_E(-U_0)=w_E(\pi U_0)=w_E(U_0)$, also valid when the
two zeros coincide. This proves existence of a solution giving the
true logarithms. To complete \cref{thm:table} we must control the
projections of \emph{all} solutions.

\section{A comparison by incidences on one quadric}\label{sec:secants}

The following is the main rank argument. It uses the same grid
$\mathcal D\times\mathcal D$ for every $r\in T_0\setminus\{O\}$.
A column at an interior point will be the graph of a projectivity.
Two such graphs usually meet in at most two points. If they coincide,
the additional contribution to their inner product is exactly
matched by tangent planes with the two parameters interchanged.

\begin{prop}[Comparison]\label[prop]{prop:comparison}
For any two solutions $(d,p_b)$ and $(d',p'_b)$ of
\eqref{eq:fiber-row}--\eqref{eq:circle-row}, with the scalar
symmetries imposed, we have
\begin{equation}\label{eq:minor}
               d_a d'_{a'}=d_{a'}d'_a\pmod L
          \qquad(a,a'\in T_0\setminus\{O\}).
\end{equation}
\end{prop}

\subsection{Tangent planes and the common vector}

For a geometric point $t$ define a point of the quadric by
\begin{equation}\label{eq:special-point}
              P_r(t)=(f_+(t-r), f_-(b-t-r)).
\end{equation}
Call the following pairs of grid coordinates special:
\[
          \mathcal S=\{(v(t),v(t-R_*)):t\in\mathcal N\}.
\]
Here $t-R_*\in\mathcal N$ since $\sigma R_*=-R_*$. The $m$ pairs
are distinct. Equality of first entries for different parameters
would interchange $t$ with $\sigma t=b-t$. Equality of the second
entries would then force $2R_*=O$.

\begin{lemma}\label[lemma]{lem:tangency}
$H_r(D,E')$ is tangent to $\mathcal Q$ exactly for
$(D,E')\in\mathcal S$. For the pair indexed by $t\in\mathcal N$
the point of tangency is $P_r(t)$, a rational interior point.
\end{lemma}
\begin{proof}
For any geometric $t$ the plane attached to $v(t),v(t-R_*)$
cuts out the two rulings through $P_r(t)$ on the quadric. Indeed
its four intersections with the quartic, grouped by ruling, are
\begin{equation}\label{eq:two-rulings}
    \{t-r,\ b+R_*-t+r\},\qquad
    \{b-t-r,\ t-R_*+r\}.
\end{equation}
Together they give \eqref{eq:grid}, with all multiplicities.
When $t\in\mathcal N$ the two rulings are conjugate, and all four
points of \eqref{eq:two-rulings} are nonrational. This gives the
assertion in one direction.

Conversely a rational tangent plane cuts out two conjugate rulings.
A rational point on the quartic lying on either ruling must lie on
both, hence occurs at least twice in the section. Neither of the
two translated divisors in \eqref{eq:grid} has a double point.
Thus a rational point would belong to both divisors, forcing
all four points to be rational. This is impossible since the
two points on the first ruling sum to $b+R_*\notin T_1$.
It follows that each translated divisor is a conjugate pair.
One point of $\tau_{-r}D$ lies on the first ruling and its conjugate
on the second. Write this point $t-r$. Then $t\in\mathcal N$.
The fiber sums force the other two intersections to be those
of \eqref{eq:two-rulings}, giving $E'=v(t-R_*)$.
\end{proof}

Let $W$ be the diagonal matrix on the grid with weights
$W_{D,E'}=1+q[(D,E')\in\mathcal S]$. We use brackets for indicators.
Work over $\widehat R$ and put
\[
      \chi(t)=\widehat u^{-j(t)},\qquad z_*=\widehat u^2.
\]
We have $\chi|_{T_1}=1$, $\chi(\sigma t)=\chi(t)^{-1}$ and
$\chi(R_*)=z_*^{-1}$, since $j(R_*)=2$. For exponents
$i=\pm1,\pm2$,
\begin{equation}\label{eq:charzero}
                  \sum_{t\in\mathcal N}\chi(t)^i=0 .
\end{equation}
Indeed translating by $R_*$ permutes $\mathcal N$ and multiplies
the sum by $z_*^{-i}$, whose difference from $1$ is a unit
by \cref{lem:extra} and invertibility of $q^2-1$.

On the pencil and on the grid define
\begin{equation}\label{eq:common}
 h_0(D)=\sum_{\substack{t\in\mathcal N\\v(t)=D}}\chi(t),
 \qquad \Psi(D,E')=\frac{h_0(D)+h_0(E')}{W_{D,E'}}.
\end{equation}
Thus $h_0$ is zero on a pair of rational points and is
$\chi(t)+\chi(t)^{-1}$ on a conjugate pair. In particular
$\sum_D h_0(D)=0$ and $\sum_D h_0(D)^2=m$. For the square,
the diagonal terms sum to zero by \eqref{eq:charzero}, and
each $t\in\mathcal N$ contributes one ordered cross term equal
to $1$.

\subsection{The matrices of incidences}

Write $M_r$ for the matrix with rows $(D,E')\in\mathcal D^2$
and columns $x\in\mathcal P$ defined as follows.
For $x$ interior take the ordinary incidence
$[x\in H_r(D,E')]$, viewing $x$ as a point of $\mathcal Q(k)$.
At a boundary point $x=z_t$, $t\in T_1$, take
\begin{equation}\label{eq:boundary-column}
    M_r(D,E';z_t)=\frac{I+J'}{\rho}-I J',\qquad
     I=[D=v(t+r)],\quad J'=[E'=v(t-r)].
\end{equation}
These coefficients are in $\widehat R$ and also reduce to $R$.
The row of a tangent plane has just one $1$, at its point
of tangency.

\begin{lemma}\label[lemma]{lem:secant-equation}
Every solution of the original system satisfies
\begin{equation}\label{eq:secant-equation}
                      M_r p_b=d_{2r}\Psi \quad\text{over }R .
\end{equation}
\end{lemma}
\begin{proof}
First suppose the plane is not tangent. Its incidence at $z_t$
is $I+J'-IJ'$, whereas the multiplicity of $t$ in the quartic
section is $I+J'$. Each such occurrence contributes
$d_{b-2t}=q p_b(z_t)/\rho$ on the right of \eqref{eq:circle-row}
by \eqref{eq:boundary-value}. Moving these terms to the left
gives exactly \eqref{eq:boundary-column}. If $D=v(t)$ is a
nonrational pair, the two terms of $\tau_{-r}D$ contribute
$d_{2r}h_0(D)$. Here $j(t-r)=j(t)$ and
$b-(t-r)-\sigma(t-r)=2r$. For $E'$ use $d_{-2r}=d_{2r}$.
This gives the asserted equation. In the tangent case there
are no boundary terms, and the one root has multiplicity
$\rho$. Divide that row by $\rho$ to obtain \eqref{eq:secant-equation}.
\end{proof}

We need the following three identities over $\widehat R$:
\begin{align}
      M_r^{\mathsf T}W\Psi&=0,\label{eq:orthogonal}\\
      \Psi^{\mathsf T}W\Psi
         &=\frac{2m}{\rho}(q-z_*)(q-z_*^{-1}),\label{eq:normexact}\\
      M_r^{\mathsf T}W M_{r'}&=M_{r'}^{\mathsf T}W M_r
                       \qquad(r'\ne\pm r).\label{eq:secant-gram}
\end{align}
Their proofs are independent of any assumption on solutions.
In particular the first identity holds at the higher precision,
although \eqref{eq:secant-equation} need only hold modulo $L$.

For \eqref{eq:normexact}, summing $(h_0(D)+h_0(E'))^2$ on the
whole grid gives $2\rho m$. The correction at special pairs is
\[
  -\frac q\rho\sum_{t\in\mathcal N}
      \big((1+z_*)\chi(t)+(1+z_*^{-1})\chi(t)^{-1}\big)^2
             =-\frac{2qm}{\rho}(2+z_*+z_*^{-1}),
\]
by \eqref{eq:charzero}. Addition gives \eqref{eq:normexact},
which is $L$ times a unit by \cref{lem:extra}. More explicitly,
setting $a=s^d-1$ gives $a^2=0$ in $\widehat R$ and
$q-z_*=2qa/d$. Replacing $q-z_*^{-1}$ by $(q^2-1)/q$ modulo $L$
therefore gives
\[
               \Psi^{\mathsf T}W\Psi
                  =\frac{4m(q-1)}{d}(s^d-1)
                         \qquad\text{in }\widehat R.
\]

\subsection{The evaluation matrices}

Use homogeneous coordinates on the pencil $\mathcal D$, also over
the algebraic closure. For each geometric $t$ let $\ell(t)$ be
the linear form, up to scale, vanishing at $v(t)$. The condition
that $x$ lie in $H_r(D,E')$ is bilinear in the pencil coordinates
of $D,E'$. More precisely there is a linear isomorphism $F_r$
from the four-dimensional coordinate space of the ambient
$\Pj^3$ to $2$-by-$2$ matrices over $k$ such that
\begin{equation}\label{eq:linear-matrix}
 \begin{split}
 x\in H_r(D,E')&\ \Longleftrightarrow\
                  D^{\mathsf T}F_r(x)E'=0,\\
 F_r(\jmath(t))&\ \sim\ \ell(t+r)\otimes\ell(t-r).
 \end{split}
\end{equation}
The symbol $\sim$ on matrices denotes equality up to nonzero scale.

Indeed translate the two copies of the pencil by $-r$ and $r$,
respectively. The multiplication map on their section spaces has
as target the four-dimensional space of plane sections of the
quartic. It is an isomorphism because the two translated pencils
have different sums $b-2r$ and $b+2r$, just as in \eqref{eq:embed}.
Both translations and the identification of the product line
bundle with the hyperplane bundle can be taken over $k$.
Dualizing gives $F_r$, and evaluating the product at a point
of the curve gives the second formula.

The smooth quadric $\det F_r=0$ contains $\jmath(X)$ and differs
from $\mathcal Q$. Otherwise their two rulings would induce the
same pair of pencils on $X$, impossible since $R_*\notin T_1$.
Consequently $\det F_r$ restricts on $\mathcal Q$ to a nonzero
section of bidegree $(2,2)$ with divisor exactly $\jmath(X)$,
which itself has bidegree $(2,2)$. Thus $F_r(x)$ is invertible
at every interior point. Its column in $M_r$ is the indicator
of the graph of a projectivity of the pencil, since each $D$
specifies a unique $E'$ by \eqref{eq:linear-matrix} and conversely.

This already proves \eqref{eq:orthogonal}. Every interior column,
regarded as a function on the grid, has row sums and column sums
equal to $1$. By \eqref{eq:boundary-column} these sums at a boundary
column are all $1/\rho$. Pairing either column with
$W\Psi=h_0(D)+h_0(E')$ therefore gives zero.

\subsection{Two symmetric expressions}

For matrices over $k$ or its algebraic closure write
\[
         B_0(F,G)=\det(F+G)-\det F-\det G.
\]
Take $r,r'\in T_0\setminus\{O\}$ with $r'\ne\pm r$.
For any fixed linear lifts in \eqref{eq:linear-matrix} we have
\begin{align}
 B_0(F_r(x),F_{r'}(y))&=B_0(F_{r'}(x),F_r(y)),\label{eq:polar}\\
 \det F_r(x)\det F_{r'}(y)&=\det F_{r'}(x)\det F_r(y)
                  \qquad(x,y\in\mathcal Q).\label{eq:det-cross}
\end{align}
The second identity follows since the two determinant sections
on $\mathcal Q$ have the same divisor, so are proportional.

For the first identity take $x=\jmath(t)$ and $y=\jmath(w)$.
The polarization of two rank-one matrices vanishes exactly
when their first factors are proportional or their second
factors are proportional. By \eqref{eq:linear-matrix} the four
possibilities are
\begin{equation}\label{eq:four-tests}
          t-w=\pm(r-r'),\qquad t+w=b\pm(r+r').
\end{equation}
They are unchanged on interchanging $r,r'$. Fix $w\in T_1$.
The four values of $t$ are distinct and different from $w$:
$2(r\pm r')\ne O$, and $t-w$ and $t+w$ always have the same
class modulo $T_0$ whereas $b\notin T_0$. The difference of the
two sides of \eqref{eq:polar} is a linear form in $x$ vanishing
at all four points and also at $x=y$ by symmetry of $B_0$.
A nonzero plane section of the quartic has degree four. Five
distinct zeros force the form to vanish identically. Finally,
$\jmath(T_1)$ spans the ambient space for the same reason,
since $|T_1|>4$ by Hasse's bound. This proves \eqref{eq:polar}.

\subsection{Coincident projectivities and special pairs}

Here the reversal of $r$ and $r'$ on the right is essential.
\begin{lemma}\label[lemma]{lem:coincidence}
For interior points $x,y\in\mathcal Q(k)$ we have
\begin{equation}\label{eq:coincidence}
        F_r(x)\sim F_{r'}(y)
        \quad\Longleftrightarrow\quad
       (x,y)=(P_{r'}(t),P_r(t))\quad\text{for some }t\in\mathcal N .
\end{equation}
Such $t$ is unique.
\end{lemma}
\begin{proof}
For $x=(x_+,x_-)$ put
\[
      U_r(x)=\tau_r f_+^*[x_+],\qquad
      \mathcal R(t)=b-\sigma t .
\]
Apply $\mathcal R$ pointwise to divisors, using $\sigma$ as the
permutation of geometric points from Galois conjugation.

First, the section in the variable $t$ obtained from
\[
              v(t)^{\mathsf T} F_r(x) v(t-R_*)
\]
has zero divisor
\begin{equation}\label{eq:matching-divisor}
                         U_r(x)+\mathcal R(U_r(x)).
\end{equation}
To verify the multiplicities, consider the whole family of plane
equations as $t$ varies geometrically. The bilinear evaluation
in \eqref{eq:linear-matrix} and the tangent plane at $P_r(t)$
give the same map to the dual projective space, by
\eqref{eq:two-rulings}. Both descriptions are base-point free:
the first uses the isomorphism $F_r$ and two nonzero pencil vectors,
and the second uses the two nonzero linear forms defining the rulings.
Thus their local equation vectors differ by units in local frames.
Evaluating the second description at $x$ gives a product. Its
zeros come from
\[
                 f_+(t-r)=x_+,\qquad
                 f_-(b-t-r)=x_- ,
\]
with their pullback multiplicities. Since $x_-=x_+^q$, the second
divisor is $\mathcal R(U_r(x))$, proving \eqref{eq:matching-divisor}.

The two pencils $v(t),v(t-R_*)$ have sums $b,b+2R_*$ and hence
distinct involutions. Their product sections are independent.
It follows that two nonzero matrices are proportional if and only
if the corresponding divisors in \eqref{eq:matching-divisor}
are equal. Indeed equality of divisors makes the two sections
proportional, and the evaluation map on bilinear forms is injective.

Suppose now that the matrices in \eqref{eq:coincidence} are
proportional. Write $U=U_r(x)$ and $V=U_{r'}(y)$. Then
\[
              U+\mathcal R(U)=V+\mathcal R(V).
\]
The sums of $U,V$ are $b+R_*+2r$ and $b+R_*+2r'$, which are
distinct. If they had no common point, the equality of divisors
would imply $U=\mathcal R(V)$, with sum $b+R_*-2r'$. This would
give $r=-r'$, impossible. Thus their common effective part has
degree one. Writing $h=r-r'$ gives
\[
              U=[P]+[w],\qquad V=[P]+[w-2h]
\]
for a unique common point $P$. After cancelling $[P]$ and
$[\mathcal R(P)]$, we get $\mathcal R(w)=w-2h$, since $2h\ne O$.
Consequently $t=w-h$ satisfies $t+\sigma t=b$ and hence
$\sigma^2 t=t$. We have $t\in\mathcal N$. The first coordinates
of $x,y$ are $f_+(t-r')$ and $f_+(t-r)$ respectively. Their
second coordinates follow by conjugation, giving the right side
of \eqref{eq:coincidence} and the uniqueness of $t$.

Conversely, for the pair on the right the same formulas for $U,V$
hold with $w=t+h$ and $P=b+R_*-t+r+r'$. As
$\mathcal R(w)=t-h$ and $\mathcal R(t-h)=w$, the two divisors in
\eqref{eq:matching-divisor} agree. This proves the lemma.
\end{proof}

\subsection{Proof of the matrix symmetry}

We verify \eqref{eq:secant-gram} entry by entry, first counting
with weight one on the grid and then giving each special pair
its additional weight $q$. Fix columns $x,y\in\mathcal P$ and
write $F=F_r(x)$, $G'=F_{r'}(y)$ and $B'=B_0(F,G')$.
The entries of $F,G'$ are in $k$ on choosing rational lifts.
The counts below are ordinary integers or rationals with
denominators powers of $\rho$ and therefore hold in $\widehat R$.

\smallskip\noindent
\textbf{Two interior points.}
A common point of the two graphs corresponds to a rational
eigenline of $F^{-1}G'$. Indeed $FE'$ and $G'E'$ must be
proportional, and then determine the same $D$.
The trace and determinant of $F^{-1}G'$ are
$B'/\det F$ and $\det G'/\det F$.
For $B'\ne0$ the number of eigenlines is the number of roots
in $k$ of
\[
                 Y^2+Y=\det F\det G'/(B')^2,
\]
by scaling the characteristic polynomial. This number is invariant
on interchanging $r,r'$ by \eqref{eq:polar}--\eqref{eq:det-cross}.
For $B'=0$ there is one eigenline, with $q$ more if $F\sim G'$,
since a repeated root in characteristic two lies in $k$.

By \cref{lem:tangency}, a special pair is on both graphs just when
$(x,y)=(P_r(t),P_{r'}(t))$ for its parameter $t\in\mathcal N$.
By \cref{lem:coincidence}, such a parameter exists exactly when
$F_{r'}(x)\sim F_r(y)$ and then is unique. This condition implies
$B'=0$ by \eqref{eq:polar}, because $B_0(B,B)=0$ in characteristic
two. Hence in the case $B'=0$ the total weighted entry is
\[
       1+q[F_r(x)\sim F_{r'}(y)]
        +q[F_{r'}(x)\sim F_r(y)] .
\]
This too is symmetric.

\smallskip\noindent
\textbf{One boundary point.}
There is no special-pair contribution. The graph of the interior
point meets each indicated row and column in
\eqref{eq:boundary-column} once, so the product sum is
$2/\rho$ minus the indicator that the graph contains their
intersection. This last indicator is $[B'=0]$. For example,
put the rank-one matrix into the form with only the top left
entry nonzero by common changes of bases. Then the intersection
has both coordinates $(0:1)$ and $B'$ is a nonzero multiple of
the bottom right entry of the other matrix. The vanishing test
is independent of bases. Apply \eqref{eq:polar}.

\smallskip\noindent
\textbf{Two boundary points.}
Write $x=z_t,y=z_w$ with $t,w\in T_1$. Let $e_+$ be the
indicator of $v(t+r)=v(w+r')$ and $e_-$ that of
$v(t-r)=v(w-r')$. Expanding \eqref{eq:boundary-column} and
summing over the grid gives
\[
                   2/\rho^2-(e_++e_-)/\rho+e_+ e_-.
\]
Again special pairs have no effect. At most one of the four
conditions in \eqref{eq:four-tests} holds. The two choices of each
sign are distinct, and if $t-w\in T_0$ then $t+w\in T_0$ as
well, while $b\pm(r+r')\notin T_0$. Thus $e_+e_-=0$ and
$e_++e_-=[B'=0]$. This proves symmetry in the last case and
establishes \eqref{eq:secant-gram}.

\subsection{Comparing lifts}

\begin{proof}[Proof of \cref{prop:comparison}]
Write $a=2r,a'=2r'$ using the bijection of $T_0$ by doubling.
For $r'=\pm r$ the conclusion holds by symmetry of the scalar
variables. Otherwise lift the two solutions arbitrarily to
$\widehat R$. The errors in \eqref{eq:secant-equation} are
multiples of $L$, so the weighted pairing of two errors vanishes.
Writing $\langle f,g\rangle_W=f^{\mathsf T}Wg$, we obtain
\[
 \begin{split}
    0&=\langle M_r p_b-d_a\Psi,\ M_{r'}p'_b-d'_{a'}\Psi\rangle_W\\
     &=\langle M_r p_b,M_{r'}p'_b\rangle_W
                           +d_a d'_{a'}\langle\Psi,\Psi\rangle_W .
 \end{split}
\]
The two mixed terms vanish by \eqref{eq:orthogonal}. Interchange
$r,r'$ and subtract. By \eqref{eq:secant-gram} the first term
cancels, while \eqref{eq:normexact} says that the coefficient
of $d_a d'_{a'}-d_{a'}d'_a$ is $L$ times a unit in $\widehat R$.
The annihilator of $L$ in this ring is exactly $L\widehat R$.
Reduction to $R$ proves \eqref{eq:minor}.
\end{proof}

\subsection{The projected solution module}\label{sec:projection}

Let $d^*$ be the projection of the true solution from
\cref{sec:circles} onto the coordinates with
$a\in T_0\setminus\{O\}$. For each $z\in\Omega_C$ take a point
$U_z\in T$ with $x(U_z)=z$. By \eqref{eq:odd-image} these
coordinates include $d^*_{\varphi U_z}$. By \eqref{eq:true-values},
\begin{equation}\label{eq:ratio-values}
     2u^{-1}\big(d^*_{\varphi U_z}-d^*_{\varphi U_{z_0}}\big)
       =\Lambda\left(\frac{\alpha+z}{\alpha+z_0}\right).
\end{equation}
The common additive constant $d_O$ has disappeared. By
\cref{thm:two} with $\beta=\alpha^{-1}$ the ratios in
\eqref{eq:ratio-values} generate $J^\times$. Since $\Lambda$
is onto, the entries of $d^*$ generate the unit ideal of $R$.

Take coefficients $c_a$ with $\sum_a c_a d^*_a=1$. For any
solution with projection $d'$ we have by \cref{prop:comparison}
\[
                  d'_{a'}=\sum_a c_a d'_{a'}d^*_a
                     =\left(\sum_a c_a d'_a\right)d^*_{a'} .
\]
Every multiple is also a projection by linearity. The scalar
projection is therefore free cyclic over $R$, with generators
exactly the unit multiples of $d^*$. This argument requires
neither an invertible individual coordinate nor any assertion
about the dimension of the auxiliary kernel.

In fact the smaller system \eqref{eq:secant-equation} on its own,
using only $d_a$ on $T_0\setminus\{O\}$ with $d_{-a}=d_a$ and the
columns $p_b$, has this same projection. It contains the true
solution, and the comparison proof used only these equations.
The algorithm may use the unmodified rows of \cref{sec:circles}.

\section{Solving the systems and the input problem}\label{sec:solution}

\subsection{Elimination over the composite ring}

The system \eqref{eq:fiber-row}--\eqref{eq:circle-row} is
homogeneous. We give a direct algorithm to compute generators of
its solution module. With $c$ columns, maintain a $c$-by-$c$
matrix $B$ whose image is the solution module of all rows processed
so far. Initially $B$ is the identity. For an incoming row $a$ form
$w=a B$.

By invertible column operations write $wU=(r,0,\ldots,0)$.
In detail, if two coordinate representatives are $a_1,a_2$, not
both zero, use the integer extended Euclidean algorithm to get
$v a_1+w' a_2=g=\gcd(a_1,a_2)$. Multiply those two columns by
\[
                  \begin{pmatrix}
                      v&-a_2/g\\ w'&a_1/g
                  \end{pmatrix}.
\]
It has determinant 1. The pair of entries becomes $(g,0)$.
Apply the same operations to $B$, reducing entries modulo $L$.
After processing the row, replace $B$ by
\[
                 B U\diag(L/\gcd(r,L),1,\ldots,1)
\]
using the original $B$ in this expression. If the row on the
current parametrization was zero there is no change. The update is
exact because the first new parameter is required precisely to be
a multiple of $L/\gcd(r,L)$. This argument requires no independence
of the columns of $B$.

Project the final columns to the scalar coordinates $d_a$ with
$a\in T_0\setminus\{O\}$. Their span is free of rank one by
\cref{sec:projection}, with a
generator whose entries generate the unit ideal. To obtain such
a generator, start with $m=L$. On encountering an entry $b$ of a
projected column, put
\[
          m'=\gcd(m,b^{\lceil\log_2 L\rceil}),
\]
computing the power modulo $m$. This retains in $m'$ all the full
prime-power factors of $m$ at primes dividing $b$. On $m/m'$
the entry $b$ is a unit, so that column generates the projection
there. Save this column on the latter modulus if it is greater
than 1, and continue with $m=m'$. Eventually $m=1$, since no prime
of $L$ divides every entry of every projected column. Assemble the
saved vectors by the Chinese remainder theorem on the coprime
moduli. This selection works also when the projection has no
coordinate that is a unit on every component.

\begin{proof}[Proof of \cref{thm:table}]
Form the circle system and take a generator $d$ of the scalar
projection by the preceding calculation. Return
\begin{equation}\label{eq:final-table}
           b_z=2u^{-1}(d_{\varphi U_z}-d_{\varphi U_{z_0}})\pmod L.
\end{equation}
By \eqref{eq:ratio-values} and \cref{sec:projection}, these are the
required logarithms to one common unit. \Cref{sec:cost} bounds
all construction and elimination costs.
\end{proof}

\subsection{Common powers and the large component}

Embed the input field in $J$ and put $\beta=\alpha^{-1}$.
The table in \eqref{eq:final-table} is independent of choices
of signs for the $U_z$ by the scalar symmetries.
Take an abstract primitive element $\gamma$ of $F^\times$.
The function
\[
           \Lambda=\log_\gamma\circ\N_{J/F}\pmod L
\]
is a surjective logarithm since the finite-field norm is onto.
Use the common unit $\kappa$ of \cref{thm:table} for this logarithm.
For either $w=g$ or $w=h$ write
$x_w=[\kappa\log_\gamma w]_L$. We have
\begin{equation}\label{eq:power-table}
 \begin{split}
     w^{S_0 b_z}
       &=\N_{J/F}\left(\frac{\alpha+z}{\alpha+z_0}\right)^{S_0 x_w}
       =\left(\frac{\alpha+z}{\alpha+z_0}\right)^{(N/L)x_w}\\
       &=(1+\beta z_0)^{-(N/L)x_w}(1+\beta z)^{(N/L)x_w}.
 \end{split}
\end{equation}
For the first equality compare logarithms in $F^\times$ modulo
$M=S_0 L$. In particular any integer representatives of the
$b_z$ may be used. The second equality uses $\N_{J/F}(t)=t^{N/M}$.

The algorithm knows the left side without $\gamma,\kappa$ or
$x_w$. By \cref{thm:two} it recovers the integer $(N/L)x_w$
in $[0,N)$. Exact division by $N/L$ gives $x_w$. Thus the
condition on the large component is the linear congruence
\begin{equation}\label{eq:large-cong}
                         x_g X\equiv x_h\pmod L .
\end{equation}
The same $\kappa$ occurs on both sides and is invertible, even
when the original base is not primitive. Set
$r=\gcd(x_g,L)$ and $e_L=L/r$, including in the failure case.
If $r\nmid x_h$ the component fails. On success, if $e_L>1$,
divide by $r$ and invert $x_g/r$ modulo $e_L$ to obtain the
residue class. If $e_L=1$ the successful component imposes
no constraint. For $L=1$ take
$e_L=1$ and no constraint.

\subsection{Small components and the least solution}

For each $p^a\parallel S_0$ project $g,h$ by raising them to
$M/p^a$, obtaining $G_p,H_p$. Let $e_p=p^b$ be the order of
$G_p$, found by successively taking $p$-th powers until reaching
one. The component fails if $H_p^{e_p}\ne1$. Otherwise $H_p$
is in the unique subgroup of order $e_p$ and we compute its
logarithm to base $G_p$ by digits~\cite{PH}.
If the first $i<b$ digits give $v\bmod p^i$, compare
\[
              (H_p G_p^{-v})^{p^{b-1-i}}
                 \quad\text{with}\quad
              (G_p^{p^{b-1}})^j,\qquad 0\le j<p .
\]
The unique match gives the next digit. The case $b=0$ imposes
no constraint.

Set $e_g=e_L\prod_{p\mid S_0}e_p$. This is $\ord g$, since these
are the orders in the corresponding cyclic projections, whose
orders are pairwise coprime. When all components succeed, the
Chinese remainder theorem gives one class modulo $e_g$, and its
least residue is the least nonnegative solution. If any component
fails, still compute all the $e_p$ and return $e_g$ with the
failure verdict. The elements killed by $e_g$ in $F^\times$
form exactly $\langle g\rangle$, proving $g^{e_g}=1\ne h^{e_g}$
in that case. This also explains the direct enumeration for
$n<4$, including the trivial group when $n=1$.

\section{Effective construction and bit bounds}\label{sec:cost}

We give a conservative implementation bound. We use $\widetilde O$
to suppress fixed powers of $\log(2+n)$. The point of this estimate
is uniformity, including the preparation of the logarithm table.

\subsection{Constructing the fields and the auxiliary point}

Find a defining polynomial for $k$ by testing binary monic
polynomials of degree $\log_2 q$ in a fixed order. Testing
divisibility by all monic polynomials up to half that degree
already suffices, at cost $\widetilde O(q^{3/2})$. A quadratic
extension to $k_2$ is obtained from $w^2+w=a$ with $\Tr a=1$.
Enumeration finds $a$. Arithmetic in both fields takes
$\operatorname{polylog}(n)$ bit time. The search in
\eqref{eq:ordinary} can test every coefficient pair and every
point in $k^2$, with group additions and order tests, in
$\widetilde O(q^5)$ bit time.

After constructing the quotient as below choose $R_*$ by enumerating
$G/K$ as at the end of \cref{sec:parameters}. Write $C=\sqrt B$
and $Z_2=(0,C)$, the unique nonidentity point of order two.
Since $d$ is even, $Z_2\in H$. For $Z=x(U)$ the horizontal
coordinate of $\varphi U$ in the model below is
\begin{equation}\label{eq:horizontal}
     R_H(Z)=Z+C/Z+
      \sum_{h\in(H\setminus\{O,Z_2\})/\{\pm1\}}
                          \frac{Z x(h)}{(Z+x(h))^2}.
\end{equation}
Indeed translation by $Z_2$ gives $C/Z$, and the addition slopes
for $h$ and $-h$ differ by $x(h)/(Z+x(h))$, giving the displayed
paired term in the sum of horizontal coordinates.
Clearing denominators in $R_H(Z)=x_1(R_*)$ gives a monic
degree-$d$ polynomial. It has a root $\alpha=x(P)$ for
$\varphi P=R_*$, of degree $d$ over $k$ by \eqref{eq:lang}.
It is therefore irreducible. Use it to present $J$ and its
residue $Z$ as $\alpha$. Either sign above $\alpha$ is available
by solving the quadratic and checking the marked image. The
algorithm only needs $\alpha$. The input polynomial in
$\F_2[T]$ splits over $J$ since $n\mid d\log_2 q$.
A root in $J$ specifies the required embedding of $F$.

Root finding here uses the following elementary procedure
in characteristic two, a version of Berlekamp's method~\cite{Berlekamp}.
In the quotient by a squarefree polynomial the equation $v^2=v$
is linear over $\F_2$. Its solutions are the independent choices of
0 or 1 in each field factor. If there is more than one factor,
some basis vector is neither 0 nor 1. Split using its gcd with the
modulus. Repeating gives the irreducible factors. The assertion
also shows that we need no search in $J$ or factorization of its
multiplicative group order.

For detail on costs, the quotient algebras used in these
factorizations have binary dimension
$O(q\log q+n d\log q)=\widetilde O(n^2)$. Use schoolbook
polynomial arithmetic and binary linear algebra. A product in these
quotients costs at most $\widetilde O(n^4)$ bits of work.
Multiplication in $J$ itself takes $\widetilde O(n^2)$ bit time
and inversion by powering takes $\widetilde O(n^3)$.
For a split, form the binary squaring matrix by columns, use
cubic elimination, and perform the polynomial gcd. In a quotient
of polynomial degree $l$ over a field of binary dimension $b_0$,
a gcd costs at most $O(l^3)$ coefficient operations by ordinary
long division, each costing at most $\widetilde O(b_0^3)$ bit
time. Thus a split costs at most $\widetilde O(n^6)$.
There are $O(q+n)$ splits, so $\widetilde O(n^8)$ bit time
suffices, including construction of the defining polynomials. This procedure
also works for constructing any of the field embeddings in
\cref{cor:shortadvice} when the defining polynomials are supplied.

\subsection{The quotient and the circle matrix}

Here is an explicit construction of $\varphi$. On $E$ form
\[
             x_1(U)=\sum_{h\in H}x(U+h),\qquad
             y_1(U)=\sum_{h\in H}y(U+h).
\]
These functions are invariant under $H$. At each pole exactly one
summand has a pole. On the quotient their only poles are at the
origin, of orders two and three respectively. By Riemann--Roch
the functions $1,x_1,y_1,x_1^2,x_1 y_1,x_1^3$ form a basis for
poles bounded by $6[O]$ on the quotient. Express $y_1^2$ in this
basis. The coefficient of $x_1^3$ is 1 by comparison at the origin.
The equation gives a Weierstrass model of $E_1$, since
$1,x_1,y_1$ form the complete system for $3[O]$.

Find the coefficients by evaluation at $6d+1$ distinct points of
$E(k)\setminus H$, available by the Hasse bound. A difference
vanishing at all those points has more zeros than the degree of
its pole divisor on $E$. This proves uniqueness even if some
sample points have the same image. The sums on $E(k)$ give $K$, with all poles assigned the origin.
This is enough to choose $R_*$ before the construction of $J$.
For a general Weierstrass equation with left side
$y^2+a_1xy+a_3 y$, use $y\mapsto y+w(a_1x+a_3)$, $w^q=w+1$,
to identify the twist over $k_2$.

List $T,T_1,G,\Gamma$ by enumerating affine coordinates over $k_2$
and using the Frobenius tests, including the origins separately.
All scalar weights in \eqref{eq:theta} are known by coset enumeration.
Enumerate $\mathcal D$ once by choosing a label $t\in\Gamma$,
forming $[t]+[b-t]$, checking rationality and discarding duplicates.
Enumerate $T_0$ by doubling. For each $r\in T_0\setminus\{O\}$
and $D,E'\in\mathcal D$ form \eqref{eq:grid}. There are at least
three distinct points, since both pairs have distinct members
and their sums differ. Any three distinct points determine the
plane: the space of sections vanishing at them is one-dimensional
by Riemann--Roch in degree one. The fourth point with its correct
multiplicity is then forced by the class of the section. Thus
a linear system with three rows and four columns suffices even
when the two pairs meet. Evaluate the pencil at its fixed
intersection using its tangent line, using projective coordinates
also at infinity. Enumerate the circle roots in $\Pj^1(k_2)$,
using the norm and trace cases of \cref{sec:circles} to keep their
correct multiplicities.

All these constructions are deterministic. Even with sequential
lists, $O(q^3)$ small-field operations per row are more than enough.
For instance, building the pencil list requires a scan of $O(q^2)$
labels and at most $O(q)$ comparisons per label. Testing a plane
requires bounded-size linear algebra and $O(q^2)$ root checks.
The $O(1)$ labels on the right can use full scans of the coset table.
Allowing $\widetilde O(n^2)$ cost per operation for modular entries
and their powers, all $O(q^3)$ rows can be supplied in
$\widetilde O(q^6 n^2)$ bit time. At no stage is it necessary to
list vector bundles, construct a function $w_E$, or find an
arbitrary point of a large isogeny fiber.

\subsection{Time and space}

Write $a=O(q^3)$ for the row count, including fiber and symmetry
equations, and $c=O(q^2)$ for the column count. Each row has at
most $p=q+5$ nonzero entries. For an $n$-bit residue, multiplication
with reduction costs $O(n^2)$ bit operations by schoolbook arithmetic.
We can charge $O(n^3)$ per extended gcd. We describe two savings
over repeatedly multiplying and updating dense matrices.

\smallskip\noindent
\textbf{Cost of all changes of generators.}
For a row with nonzero $w$ in the calculation of
\cref{sec:solution}, put
\[
       g_w=\gcd(L,w_1,\ldots,w_c),\qquad k_w=L/g_w .
\]
The row acting on the current solution module has image the ideal
generated by the $w_i$, of cardinality $k_w$. The size of the
solution module therefore drops by this factor, even if its
generators have relations. Hence
$\sum_{w\ne0}\log_2 k_w\le c\log_2 L\le cn$.

In each pair operation on this row the two nonnegative representatives
$a_1,a_2$ are original entries or gcds of entries. Both are less than
$L$ and divisible by $g_w$. For two positive entries choose
$|v|\le a_2/g$, $|w'|\le a_1/g$, by the extended Euclidean algorithm.
A zero entry needs only a swap or no operation. Thus every signed
coefficient in a pair operation has absolute value at most $k_w$,
as does the final scaling factor. Keep these coefficients as small
signed integers. A product of a standard residue by such a coefficient
with reduction costs $O(n\log k_w)$ bit operations. The product
before division is less than $L k_w$ in absolute value, so long
division needs only $O(\log k_w)$ quotient bits. Applying the
$O(c)$ pair operations and the scaling to the matrix therefore costs
$O(c^2 n\log k_w)$ on this row. Over all rows the cost is
$O(c^3 n^2)$, with an additional $O(acn^3)$ allowed for gcds.

\smallskip\noindent
\textbf{Sequential access to sparse rows.}
Precompute the products for batches of $b=n$ incoming rows.
At the start of a batch let $A$ be its sparse matrix and compute
$W=AB$. On processing a row, apply to the pending rows of $W$
every column operation and scaling made on $B$. Thus those rows
continue to equal their products with the current $B$. There are
at most $b\le c$ extra entries per updated column, so the preceding
bound still applies. When the current row in $W$ is zero, skip it
without scanning $B$.

Store both matrices by columns. To compute $AB$, sort the at most
$bp$ nonzero triples of $A$ by column index. For each column of
$B$ scan its entries against this list. Sort the resulting products
by output row index and add them. Multitape merge sort uses only
logarithmically many sequential passes on these fixed-length
records, giving cost $\widetilde O(c^2n+bpcn^2)$ per batch.
Even a complete scan of $W$ for each next row costs only
$O(bcn)$ per row. For a nonzero row the list of pair operations
can be applied in column order with the first column on a separate
work tape. These scans are covered by the update cost.

Combining the estimates gives the modular solution time
\begin{equation}\label{eq:time}
 \widetilde O\big((a/b+1)c^2 n + apc n^2 + abc n
                        + c^3 n^2 + ac n^3\big)
                    =\widetilde O(n^{14}).
\end{equation}
The final projection has at most $|T_1|c$ entries. Modular powering,
gcd tests and Chinese remainder combinations on this list take
less time than \eqref{eq:time}.

The two interpolations for each target involve $O(q^3)$ operations
on $O(d\log q)$-bit field elements. Charging $\widetilde O(n^3)$
bit time per operation gives $\widetilde O(n^9)$ time.
For a sequential implementation, find the next pivot by scanning
the rows, copy its row onto a work tape, and scan again to subtract
a multiple from each remaining row. Rewinding the pivot tape for
each row costs no more than copying that row. Back substitution
can use one scan of the matrix per pivot. This gives the same
cubic bound on record visits, also for the smaller field systems
used in the construction. The exponentiations in \eqref{eq:power-table} take polynomially
many squarings and products with $O(n\log n)$-bit exponents.
There are at most $n$ small-prime digits and at most $2q$ trials
per digit. Even charging a full exponentiation for each trial
leaves this cost below \eqref{eq:time}.

Each batch may be discarded after use. The running solution matrix
needs $O(c^2 n)=O(n^9)$ bits, the field systems need
$O(q^2d\log q)$ bits, and the other enumerations, arithmetic
and counters fit within the larger bound.

\begin{proof}[Conclusion of the proof of \cref{thm:main}]
All choices in the algorithm may use a fixed ordering of bit
representations. By \cref{thm:table} the equations give the
correct table up to a common unit. Equation \eqref{eq:power-table}
and \cref{thm:two} determine the two scaled logarithms. The
component and membership calculations of \cref{sec:solution}
then give the claimed output. Including all preparation, the
conservative bounds are $\widetilde O(n^{14})$ bit time and
$\widetilde O(n^9)$ working bits. The construction uses no
unproved hypothesis.
\end{proof}

\section{A small integer matrix and faster elimination}\label{sec:fast}

The elementary algorithm is complete. We give two optional
refinements. Both begin by adding a square matrix of particularly
simple relations. Its determinant is odd and small enough to bound
how many variables can remain after the first elimination. In the
randomized algorithm the same odd determinant permits lifting at 2.

\begin{theorem}\label{thm:fast}
On a fixed number of tapes, including the initial table construction,
the following bounds suffice for the problem of \cref{thm:main}.
Here $\omega_0>2$ is any upper bound for the rational matrix
multiplication exponent.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Algorithm & Bit time & Working bits\\
\midrule
Deterministic & $n^{\max(10,4\omega_0+1)+o(1)}$ &
$\widetilde O(n^9)$\\
Las Vegas & $n^{\max(9,4\omega_0)+o(1)}$ in expectation &
$\widetilde O(n^8)$\\
\bottomrule
\end{tabular}
\end{center}
In particular $\omega_0=9/4$ gives $n^{10+o(1)}$ and $n^{9+o(1)}$
respectively.
\end{theorem}

We use the all-fields upper bound of Amanov, van den Berg and
Zuiddam~\cite[Theorem 1.1]{AVZ}. With a fixed bilinear formula
of exponent below $19/8$, available already from~\cite{AVW},
the same arguments give $\widetilde O(n^{21/2})$ and
$\widetilde O(n^{19/2})$ respectively. Neither matrix multiplication
bound is used for the polynomial-time existence result.

\subsection{The additional relations}\label{sec:transfer}

The following convenient coordinates can always be used in the
standard parameters. In \eqref{eq:embed} arrange $c_b=R_*$.
In fact $c_b\notin 2G$, since $c_b=2V$ for $V\in G$ would imply
$\omega-V\in T_1$ and $b=2(\omega-V)$. Also $R_*\notin 2G$ by
its image in the cyclic quotient of even order $d$. The ordinary
curve has exactly two rational points killed by 2, hence $[G:2G]=2$.
Replace $\omega$ by $\omega+V$ with $2V=R_*-c_b$.
Then $F_b$ may be taken to be the horizontal coordinate $x_1$
of the quotient. In the sum model of \cref{sec:cost}, negation
sends $(x_1,y_1)$ to $(x_1,y_1+x_1)$ by permutation of the
summands. Translate $y_1$ by the coefficient of $x_1$ on the
right of the equation, removing this term. The equation now has
the form \eqref{eq:ordinary} with coefficients $A_1,B_1$.

Write $R_0=R_*$, $F_0=x_1$, $P_0=q^2+1$, and use the untwisted
coordinate $U=t-\omega$. For each $y\in\mathcal P$ form the plane
whose divisor on the quartic is
\begin{equation}\label{eq:translate-div}
             \tau_{R_0} F_0^*[y]+\tau_{-2R_0}F_0^*[\bar y].
\end{equation}
The sum is $-2R_0$ as required in this coordinate. The permutation
$U\mapsto-R_0-\pi_1 U$ exchanges the two parts, so the plane
gives a circle as in \cref{sec:circles}. Let $A_{yx}$ be the
multiplicity of $x$ in that circle. Each row has nonnegative
entries with sum $\rho=q+1$.

\begin{lemma}\label[lemma]{lem:transfer}
For the true point vector $p^*$ of \cref{sec:circles} we have
\[
      Ap^*=(q^{-1}+q^2)p^*\pmod L .
\]
The integer matrix
\[
         C_0=(q^3+1)I-qA
\]
is congruent to the identity modulo 2 and satisfies
$\log_2|\det C_0|=O(P_0\log q)$.
\end{lemma}
\begin{proof}
For these coordinates $p^*(x)$ is the sum of the weights $w$
on $F_0^*[x]$, and $p^*(\bar x)=p^*(x)$ by Frobenius invariance.
The comparison of rational functions following \eqref{eq:lift-orbit}
applies to \eqref{eq:translate-div}. All points in this divisor
and in the circle fibers lie over $k_4$, since the fibers have
degree two over $k_2$. The pole corrections agree as before.
By \eqref{eq:weight-change} the weights of the two translated
parts sum to $q^{-1}p^*(y)+q^2 p^*(\bar y)$. This proves the
relation including at repeated roots. The parity claim follows
from $2\mid q$. Each row has 1-norm at most $q^3+1+q\rho$,
so Hadamard's bound gives the determinant estimate.
\end{proof}

For clarity we give the entries without any need to work over
$k_4$. Put $a=x_1(R_0)$, $b'=x_1(2R_0)$, $h=ab'$. For a
finite $y$ use the form
\begin{equation}\label{eq:explicit-circle}
   \big(\N y+h\big)\N X+
       \Tr\big(a(a\bar y+b'y)X\big)+B_1+h\N y,
\end{equation}
and for $y=\infty$ use $\N X+h$, with trace and norm from $k_2$
to $k$. Homogenize to degree $\rho$.
To verify the formula, let $X=x_1(U)$, $Y=x_1(U+R_0)$,
$X_-=x_1(U-R_0)$, $X_+=x_1(U+2R_0)$ and $P'=XY+h$.
If $\lambda$ is the slope through $U$ and $R_0=(a,w_0)$, the
line and the addition law give
\[
 X+Y=\lambda^2+\lambda+a+A_1,\qquad
 XY=a\lambda^2+a(a+A_1)+w_0.
\]
Here $a\ne0$. Eliminating the slope gives
$(XY)^2+a^2(X+Y)^2+aXY+B_1=0$. In particular $P'$ is $a$ times
the square of the difference of $\lambda$ from the tangent slope
at $R_0$. Thus its divisor is $2[R_0]+2[-2R_0]-2[O]-2[-R_0]$.
From $X_-+Y=aX/(X+a)^2$ and $a^2 b'=a^4+B_1$ we obtain
\[
 P'X_-=a(aX+b'Y),\quad P'X_+=a(b'X+aY),\quad
 P'X_-X_+=B_1+hXY.
\]
For the second equality substitute $-R_0-U$ in the first, then
use the eliminated relation for the third. For finite $y$ the
section $P'(X_-+y)(X_++\bar y)$, with pole allowance
$2[O]+2[-R_0]$, therefore has divisor \eqref{eq:translate-div}.
Substitution of $Y=X^q$ gives \eqref{eq:explicit-circle}.
At infinity use $P'$ alone.

\subsection{Records and arithmetic}\label{sec:records}

We specify some implementation details used by both refinements.
Throughout this section, exponents of $n$ refer to bit operations
on a fixed number of tapes. Fixed-length records can be sorted
and joined in sequential passes with logarithmic overhead. In
particular one can answer a batch of table lookups by sorting
queries and table entries by key, merging, and sorting back by
query number.

The curve search takes $\widetilde O(q^4)$ bit time. Enumerate
coefficients and points, tally the group order, and test the
order of a candidate $Q$ by $dQ=O$ and $(d/p)Q\ne O$ for the
primes $p\mid d$. Trial division of the small integer $d$ is
done just once. Each scalar multiplication takes $O(\log d)$
additions. The point, quotient and field tables of \cref{sec:cost}
take $\widetilde O(q^4)$ bit time, allowing even a full scan
of $\Gamma$ for each point of $\Gamma$. To list all needed
plane equations, join the point coordinates, translated pairs,
boundary indices, and character indices $j(t)$ in batches.
Indeed each pair is selected in a list of $\rho$ elements, each
translation uses one small-field point addition, and the three-point
plane computation takes only a bounded number of small-field
operations. Thus the $O(q^3)$ descriptions, each with $O(\log q)$
bits, can be prepared within this bound.

The complete list of sparse incidences uses $O(q^4)$ small
records. Precompute the elements of norm one and an element of
relative trace one. A norm circle of nonzero radius is obtained
by scaling the norm-one list by a square root and translating.
For a trace equation, scale and translate the list of $k$ and
include infinity. A tangent is stored once with its multiplicity.
This costs $\widetilde O(q^4)$ bit time including rewinds.
The boundary modification \eqref{eq:boundary-column} affects at
most four positions per row and can be made by merging the lists.
The transfer matrix requires only $O(q^3)$ nonzero entries.
No list of $n$-bit residues is required for this preparation.

We charge $\widetilde O(b)$ bit time for a modular product at a
fixed modulus with $b$ bits, using fast integer multiplication
\cite{HH}. Precompute $\lfloor 2^{2b}/D\rfloor$ for the modulus
$D$ by long division. Multiplying a product of two representatives
by the reciprocal and dropping the low $2b$ bits gives a quotient
that is exact or one too small. Modular reductions to a smaller
modulus use the same argument with a reciprocal computed to twice
the length of the dividend. We may charge $O(b^2)$ bit time for
an extended gcd. Successive quotient bit lengths sum to $O(b)$,
by telescoping logarithms of positive remainders and the decrease
by a factor two every two steps. Each division and coefficient
update with a quotient of $j$ bits costs $O(bj)$. In the coefficient
recurrences, the product of the factors $1+|\text{quotient}|$
has $O(b)$ bits, which bounds all intermediate coefficient sizes.

Here are details ensuring uniformity in the fast matrix exponent.
For a fixed rational bilinear formula of size $v$ and rank $r$
one recurses on square blocks, with exponent $\log_v r$. A formula
can be checked by expanding coefficients of the bilinear map.
To attain the infimum up to $o(1)$, at length $n$ enumerate all
explicit formulas of description length at most
$\lfloor\log_2\log_2(n+4)\rfloor$, allowing $v$ and $r$ that are
powers of two, and including a schoolbook formula as a default.
Use an explicit list of all linear-form coefficients in binary.
Choose the smallest ratio $\log_2 r/\log_2 v$ for $v\ge2$.
For each $\epsilon>0$, the definition of tensor rank exponent
supplies a fixed such formula below $\omega_0+\epsilon$, by
taking $v$ sufficiently large and padding the rank. Eventually
it is included. Formula testing and the dimensions and coefficient
heights of the selected formula are bounded by fixed powers of
$\log n$. All denominators are units modulo divisors of $L$ for
large $n$, since each prime divisor exceeds $2q$. The finitely
many smaller cases may use schoolbook operations. For exact
small-integer matrix products use a modulus larger than twice
the maximum absolute output and congruent to one modulo the
product of the formula denominators. It has $O(\log n)$ bits
when the input entries and dimensions are polynomial in $n$.
In particular, to work modulo a small power of two, compute the
exact integer product first and then reduce. This also handles
formulas with even denominators.

For $v$-by-$v$ blocking the additions, scalar multiplications and
record moves at a node are bounded by its input and output size
times a fixed power of $\log n$. There are $r\ge v^2$ children.
Padding to a power of $v$ loses only a polylogarithmic factor.
Process children successively, accumulating each subproduct
into the output, and store pending parent blocks on a stack tape.
Copying, rewinding and permuting the active blocks by sorting costs
at most a logarithmic number of passes per permutation. Thus a
$t$-by-$t$ product at a $b$-bit modulus uses
$\widetilde O(t^\xi b)$ bit time and $\widetilde O(t^2 b)$ bits
of space, with $\xi\le \omega_0+o(1)$. We may keep $\xi$ bounded
away from 2 by taking $\max(\xi,9/4)$ for costing when
$\omega_0\ge9/4$.

\subsection{Applying all circle equations to one vector}\label{sec:walsh}

Let $H$ denote the original homogeneous system, with scalar
symmetry imposed by identifying columns. Write $c=P_0+c_1$
with $c_1=O(q)$ scalar columns. Over $\Z/D\Z$ with $1<D\mid L$,
put $\lambda_D=\log_2 D$. The time to apply $H$ to a single
vector can be reduced to
\begin{equation}\label{eq:action}
              \widetilde O(q^3\lambda_D).
\end{equation}
Indeed, for every nonzero $h\in k$, form the additive convolution
on $k_2$
\[
        y\longmapsto
        \sum_{x\in k_2}[\N(x-y)=h]\,p_b(x).
\]
For this radius all centers are computed together. In binary
coordinates the character matrix of the additive group is a
tensor power of the two-by-two matrix with rows $(1,1),(1,-1)$.
It takes convolution to pointwise product by the character law,
and its square is $q^2 I$, invertible since $D$ is odd. Applying
one two-by-two factor at a time costs $O(q^2\log q)$ operations
per radius. Each stage uses only a fixed permutation and pairwise
sums and differences. The two operands are the same point vector
and one indicator list, so rewinding for all radii has the same
cost bound.

A zero radius gives $\rho p_b(y)$. There are only the $q(q+1)$
affine lines in the trace case. Their sums, including infinity,
can be tabulated by listing $O(q^3)$ incidences. Sort the computed
answers by center and radius or by line, and join them to the
plane descriptions of \cref{sec:records}. The scalar, fiber and
tangent terms are individual lookups. This proves \eqref{eq:action},
including coefficient preparation from $j(t)$ and the known $u$
by powering modulo $D$. The small descriptions used at each call
have total length $\widetilde O(q^3)$, so a call need not scan
the full incidence list.

\subsection{Reduced precision is sufficient}\label{sec:support}

For \emph{every} divisor $D>1$ of $L$, the system $H$ modulo $D$
has the same projection onto $d_a$ for $a\in T_0\setminus\{O\}$
as the reduction of the system modulo $L$. This remains true if $C_0p_b=0$ is imposed as well.
Indeed pair the errors of a candidate modulo $D$ with those of
the true vector modulo $L$ in \cref{sec:secants}. The product
now vanishes modulo $DL$, a divisor of $L^2$. The coefficient
of the scalar minor is still $L$ times a unit. Hence the minors
vanish modulo $D$. The true vector exists at both precisions and
its projected coordinates generate the unit ideal, proving the
assertion. This use of two different precisions will let us
discard repeated factors during elimination.

Suppose that an elimination at current modulus $D$ asks for
the inverse of a nonzero nonunit $z$. Put
\begin{equation}\label{eq:split}
    g=\gcd(D,z),\qquad D_1=g,\qquad
    D_2=D/\gcd(D,g^{\lceil\log_2 D\rceil}).
\end{equation}
Discard $D_2$ if it is 1. The retained moduli are strictly
smaller, are pairwise coprime, and cover all prime divisors of $D$. Compute the power modulo $D$. Continue separately at those
moduli starting with the current operation. Earlier zero tests that
gave zero, and all earlier unit inversions, remain valid after
reduction. The same holds for all linear identities already obtained.
If the current entry becomes zero, search the current column again.
Starting at $L$, the terminal moduli are pairwise coprime and
collectively contain all its prime divisors. Their product can be
a proper divisor of $L$.

\subsection{Column elimination with a prescribed family of vectors}

Let $A'$ be a linear map and let $X$ have $t$ independent columns
in an ambient space with at most $c$ coordinates. In this argument
the columns are part of a basis. We seek an invertible change of
these columns to $[P\ Z]$, together with a list $J'$ of output
indices, such that
\[
                  A'_{J'} P=I,\qquad A' Z=0.
\]
Here $A'_{J'}$ selects the indicated output rows. Consequently
the columns of $Z$ are a basis of $\operatorname{im} X\cap\ker A'$.
For a single column $x$, if $A'x=0$ return it in $Z$. Otherwise
use the first nonzero entry of $A'x$ to normalize $x$ into $P$,
splitting by \eqref{eq:split} if necessary.

For larger $t$, divide the columns into nearly equal halves
$X_1,X_2$. Process $X_1$ recursively, obtaining $P_1,Z_1,J_1$.
Process the adjusted second half
\[
                     X'_2=X_2-P_1(A'_{J_1}X_2)
\]
to obtain $P_2,Z_2,J_2$. Return
\[
   P=[P_1-P_2(A'_{J_2}P_1)\ \ P_2],\qquad
   Z=[Z_1\ \ Z_2],\qquad J'=J_1\mathbin{\|}J_2 .
\]
Every adjustment is a triangular column operation. The new pivot
columns vanish on $J_1$ since $A'_{J_1}X'_2=0$. The stated
identities follow by multiplication, also when either pivot list
is empty. This recursion is valid on each continuation after a
split.

Use it in two stages.
\begin{enumerate}
\item Start with $A'=C_0$ and $X=I_{P_0}$. Retain $C_0X$ together
with $X$ and make every column change to both arrays. The output
row samples then only require selection, with no new applications
of $C_0$.
\item For each terminal modulus $D$ of the first stage let $h_D$
be the number of columns of $Z$. Append the $c_1$ free scalar
coordinates as separate columns, padding the point columns by
zeros. With this new $X$ of width $t_D=h_D+c_1$ take $A'=H$.
Compute a requested submatrix $H_{J_i}Y$ one column of $Y$ at a
time by \eqref{eq:action}, retaining just the selected entries.
In particular a tall dense matrix of all the outputs is never
needed. At the end obtain a primitive scalar projection from
the resulting columns as in \cref{sec:solution}.
\end{enumerate}

The key bound on the total width of the second stages is
\begin{equation}\label{eq:aggregate}
       \sum_D t_D\lambda_D
         \le \log_2|\det C_0|+c_1\log_2 L
         =\widetilde O(q^2).
\end{equation}
Indeed lift the final change-of-basis matrix $[P\ Z]$ at $D$ to
an integer matrix $U$. Its determinant is coprime to $D$, whereas
the last $h_D$ columns of $C_0U$ are divisible by $D$. Thus
$D^{h_D}\mid\det C_0$. Use coprimality across the first-stage
outputs and \cref{lem:transfer}.

\subsection{Time and space of the two stages}

First consider one path of modulus choices starting at $D$,
excluding the repeated searches charged separately below. At a
node with $t$ columns the
matrix updates take $\widetilde O(ct^{\xi-1}\lambda_D)$ bit time,
by blocking the long dimension at length $t$. At most $O(t)$
calls to the map on individual columns are needed there. Summing
over a path of modulus choices and all recursive column blocks
on that path gives, for initial width $t$,
\[
       \widetilde O\left(
       ct^{\xi-1}\lambda_D+t\lambda_D^2
          + [\text{second stage}]\, q^3 t\lambda_D \right).
\]
Here the middle term counts gcds and inversions at the leaves.
The first term sums by a geometric series, or with one extra
logarithm at exponent 2. In the second stage the total number
of individual map calls is $O(t\log(2t))$.

For the aggregate estimate, charge the work between splits by
the current weight $\lambda_D$, using $\lambda_D^2\le n\lambda_D$.
The sum of child weights is at most the parent weight. Equivalently,
send the excess weight down a dummy branch that stops immediately.
Each unit of initial weight then pays for at most one entire path
of modulus choices. Repeating a search at a split, reducing the
pending records and saving a copy for the second branch can instead
be charged to the split itself. There are $O(n)$ splits. In fact
there are at most $n$ terminal moduli, and every one-child split
loses at least one unit of weight. Each split costs at most
$\widetilde O(c^2 n)$ bit time by the reciprocal method in
\cref{sec:records}, plus a polynomial in $n$ of degree at most
three for its scalar computations.

The first stage thus costs $\widetilde O(c^\xi n+cn^2)$ before
the split charges. By \eqref{eq:aggregate} the second stages
together cost
\[
        \widetilde O\big((c^{\xi-1}+n+q^3)q^2\big).
\]
Primitive selection fits the same total bound. For example it
may scan $O(qt_D)$ entries per terminal modulus with
$\widetilde O(\lambda_D^2)$ work per entry. We process branches
depth first. At active modulus $D$ the column recursion uses
$\widetilde O(c^2\lambda_D)$ bits, including the saved parent
blocks. Waiting siblings have disjoint prime supports, and can
be stored reduced to their own moduli. Their total weight together
with the current modulus is at most $\log_2 L$. These estimates
give $\widetilde O(n^9)$ working bits and a time bound
$n^{\max(10,4\omega_0+1)+o(1)}$.

\subsection{Recovering discarded prime powers}\label{sec:digits}

Let $D$ now range over the final moduli of the second stage. Set
$B_D=\gcd(L,D^{\lceil\log_2 L\rceil})$, again using modular
powering. These coprime integers have product $L$. Write
\[
       G_z=\N_{J/F}\left(\frac{\alpha+z}{\alpha+z_0}\right).
\]
A branch gives $b_z=\kappa\log_\gamma G_z\bmod D$ with $\kappa$
a unit at all primes of $D$. Choose integers
$0\le e_z<D$ with $\sum e_z b_z=1\bmod D$ and put
$v=\prod G_z^{e_z}$. Such a
combination exists by the generation argument in
\cref{sec:projection}. Then $\kappa\log_\gamma v=1\bmod D$,
so $\log_\gamma v$ is a unit modulo $B_D$.

For $w=g,h$ find $x$ such that $\log_\gamma w=x\log_\gamma v$
modulo $B_D$. Begin at $x=0,r=1$, and maintain
$r\mid B_D$, $r\mid a$ where $a=\log_\gamma(wv^{-x})$.
Until $r=B_D$, take $E=\gcd(B_D/r,D)>1$. Compute
\[
       (wv^{-x})^{M b_z/(rE)}
         =\left(\frac{\alpha+z}{\alpha+z_0}\right)^{(N/E)t},
       \qquad t=[\kappa a/r]_E .
\]
The equality follows as in \eqref{eq:power-table}, since
$rE\mid M$ and $E\mid D$. Decode by \cref{thm:two} and divide
by $N/E$ to get $t$. Replace $x$ by $x+rt$ and $r$ by $rE$.
The invariant follows from $\kappa\log_\gamma v=1\bmod E$.
The two final coordinates modulo $B_D$ have the same unit scale.
Use Chinese remaindering to obtain the pair modulo $L$ for
\eqref{eq:large-cong}. The total number of digits per target is at
most $\log_2 L$, so \cref{sec:cost} gives at most
$\widetilde O(n^{10})$ bit time. This proves the deterministic
part of \cref{thm:fast}.

\section{A verified randomized construction}\label{sec:randomized}

We next prove the Las Vegas bound in \cref{thm:fast}. Here it
is useful to keep all matrix entries small. We solve a single
square system over the rationals. The point coordinates can
have denominators divisible by primes of $L$. A comparison over
the rationals will let us read just the scalar coordinates.

\subsection{Small integer rows}

Index $r\in T_0\setminus\{O\}$ up to sign, using one representative
for each $i=2r$ up to sign. Write $M^{(i)}=M_r$ and let $h$ be
the number of representatives. Replace each $d_i$ by $d$ variables
$w_{ij}$ indexed by $j\bmod d$. These will represent $u^{-j}d_i$.
Let $c=P_0+hd$, so $q^2\le c\le 2q^2$. Begin the integer row
matrix $H_0$ with the $c$ rows of the square system $B_0$
\begin{equation}\label{eq:odd-square}
   C_0p=0,\qquad w_{ij}-s w_{i,j+1}=0\quad(j\bmod d).
\end{equation}
In the indicated order $B_0\equiv I\bmod 2$, so it has full
rational rank. Append, for each $i$ and grid cell $(D,E')$,
\begin{equation}\label{eq:integerized}
  \rho(M^{(i)}p)_{D,E'}
       =\frac{\rho}{W_{D,E'}}(J_i(D)+J_i(E')),
   \qquad J_i(D)=\sum_{\substack{t\in\mathcal N\\v(t)=D}}
                            w_{i,[j(t)]_d}.
\end{equation}
Here $j(t)$ is the index of \cref{sec:parameters}.
This is the smaller system at the end of \cref{sec:projection}
with denominators cleared. There are $O(q^3)$ rows,
$O(q^4)$ nonzero entries, and every entry has $O(\log q)$ bits.
The matrix can be generated in $\widetilde O(q^4)$ bit time by
\cref{sec:records}. There is a true solution modulo $L$,
\[
                x^*=(p^*,(u^{-j}d_i^*)_{ij}),
\]
whose scalar coordinates at $j=0$ generate the unit ideal.

\subsection{A comparison allowing rational coordinates}

Fix a prime $\ell\mid L$ for the proof, and let
$\cO=\Z_{(\ell)}$ be the ring of rational numbers with denominator
prime to $\ell$. Put $\mathfrak a=L\cO$.
\begin{lemma}\label[lemma]{lem:rational-lift}
Let $z=(p,w)$ be a rational vector with $H_0z$ integral over
$\cO$, meaning here that each entry lies in $\cO$.
Then $b_i=Lw_{i0}\in\cO$, and $(b_i)_i$ modulo $\mathfrak a$
is a scalar multiple of $(d_i^*)_i$.
\end{lemma}
\begin{proof}
The closed chains in \eqref{eq:odd-square} give
$w_{ij}-s^{-j}w_{i0}\in\cO$ and $(s^d-1)w_{i0}\in\cO$.
Since $(s^d-1)/L$ is a unit at $\ell$, this gives the first
claim. Lift the values of $h_0$ from \eqref{eq:common} to integers
modulo $L^2$, and subtract their sum from one of the values.
The sum was divisible by $L^2$, so this gives lifts with sum
exactly zero. Use them to form $\Psi'$ as in \eqref{eq:common},
now over the rationals. Then $(M^{(i)})^{\mathsf T}W\Psi'=0$
holds exactly by the row and column sum calculation. Likewise
\eqref{eq:secant-gram} is an identity over the rationals.
The norm $(\Psi')^{\mathsf T}W\Psi'$ is $L$ times a unit
of $\cO$ since it has the same reduction modulo $\mathfrak a^2$
as in \eqref{eq:normexact}.

By \eqref{eq:integerized}, $M^{(i)}(Lp)-b_i\Psi'$ has all
entries in $\mathfrak a$. Take any integer lifts of the true
solution. Pair the preceding error with
$M^{(i')}p^*-d_{i'}^*\Psi'$, also in $\mathfrak a$ componentwise,
and subtract the pairing with $i,i'$ exchanged. The exact
rational identities cancel all terms involving $p$, regardless
of its denominators. The result gives
\[
     (b_i d_{i'}^*-b_{i'}d_i^*)(\Psi')^{\mathsf T}W\Psi'
                       \in\mathfrak a^2 .
\]
Cancel $L$ and use primitivity of the true projection.
\end{proof}

\subsection{Compression and probability of success}

Use independent fair bits. Let $b$ be the least power of two at
least $64c$. Start with $b$ zero rows. For each row of $H_0$
choose 16 independent uniform bucket indices with replacement.
For each choice add the row to the corresponding bucket times
an independent uniform integer in $[0,q)$. Call the resulting
$b$-by-$c$ integer matrix $K$. Independently choose the entries
of a $c$-by-$b$ matrix $U$ uniformly in $[0,q)$. Form
\[
                        A=B_0+2UK .
\]
It has odd determinant for every choice and its entries have
$O(\log q)$ bits. Bucket formation uses sorting of $O(q^4)$
small records and additions. Forming $A$ uses a bounded number
of square products of order $c$.

\begin{lemma}\label[lemma]{lem:random-module}
With probability $1-O(n/q)$, the row modules of $A$ and $H_0$
agree over $\Z_{(\ell)}$ simultaneously for all primes $\ell\mid L$.
\end{lemma}
\begin{proof}
Fix $\ell$ and let $\cM$ be the row module of $H_0$ over $\cO$.
It is free of rank $c$ by the structure theorem over a principal
ideal domain and the nonsingularity of $B_0$. Thus
$V=\cM/\ell\cM$ has dimension $c$. Generating $V$ suffices, since
$c$ rows that form a basis modulo $\ell$ have unit determinant
in any basis of $\cM$. Choose $c$ of the original rows that give
a basis of $V$. This reduction takes place in the row module itself,
so it detects directions that could disappear on reducing matrix
entries modulo $\ell$.

Except with probability at most $2c^{-7/2}$, every $k$ of these
basis rows hit more than $8k$ buckets, simultaneously for
$1\le k\le c$. Indeed the bound at $k$ is
\[
 \binom ck\binom b{8k}\left(\frac{8k}{b}\right)^{16k}
 \le\left(\frac{\exp(9)}{8^8}\left(\frac{k}{c}\right)^7\right)^k .
\]
Write $\xi=\exp(9)/8^8<2^{-9}$. The sum for $k\le\sqrt c$ is
at most $\xi c^{-7/2}/(1-\xi c^{-7/2})$ and the remaining
tail is at most $\xi^{\sqrt c}/(1-\xi)$. Each bound is below
$c^{-7/2}$, as $c\ge q^2$, $q\ge256$ and $\log_2 c\le2\sqrt c$.

Fix bucket indices with this property. Suppose a functional with
support $S$ of size $k$ in the chosen basis annihilates the buckets.
Take the first $8k$ buckets hit by $S$ and project their rows
to these $k$ coordinates. Some $k-1$ of them span that projection,
padding a basis by extra rows if needed. For a fixed choice of these
$k-1$ rows, expose their weights first. If possible choose a functional
on the $k$ coordinates with all coefficients nonzero annihilating
these rows. If no such functional exists this choice cannot witness
failure. If the selected rows span the $8k$ projections, this chosen
functional must annihilate the rest too. Each remaining bucket has
at least one independent coefficient from a basis row of $S$, so
the conditional probability per bucket is at most $1/q$, since
$q<\ell$. Taking a union bound gives at most
\[
       \sum_{k=1}^{c}\binom ck\binom{8k}{k-1}q^{-7k-1}
                         \le 1024q^{-6}
\]
by $c\le2q^2$ and $\binom{8k}{k-1}\le 2^{8k}$.
This argument avoids a factor depending on the number of
functionals over the possibly very large field $\F_\ell$.

Conditional on the buckets spanning $V$, expose the rows of $U$
one at a time. After $j$ independent output rows, choose $c-j$
buckets giving a basis of the quotient by those rows. After
all other coefficients in the next row have been fixed, at most
one tuple of the chosen coefficients gives zero in that quotient.
The factor 2 is a unit. The failure probability therefore sums to
less than $1/(q-1)$. There are at most $n$ distinct primes in $L$.
\end{proof}

Independently sample $y\in[0,q)^c$ and solve $Az=y$ over $\Q$.
Use the entries $Lw_{i0}$ of \cref{lem:rational-lift} modulo $L$,
rejecting a trial if any reduced denominator is not invertible.
On the success event of \cref{lem:random-module}, the lemma applies
at every prime and for every integer right side. At a fixed
$\ell\mid L$ the resulting scalar multiplier modulo $\ell$ is
a nonzero linear functional of $y$. Indeed it is linear by
integrality on every unit vector. Taking an integer lift of $x^*$
gives the integer right side $y^*=Ax^*/L$, which recovers the true
scalar projection itself. Thus, with additional failure probability
at most $n/q$, we have a unit multiple at all primes.

\subsection{Checking a candidate}

Use \eqref{eq:final-table} with the candidate scalars to obtain
$\beta_z$. Find integers $e_z$ with $\sum e_z\beta_z=1\bmod L$,
rejecting if this is impossible. For $G_z$ of \cref{sec:digits}
form $V_z=G_z^{S_0}$ and $v=\prod V_z^{e_z}$. Require
\[
                            v^{\beta_z}=V_z
                        \qquad(z\in\Omega_C).
\]
The $V_z$ generate the order-$L$ subgroup, by generation of the
ratios in $J$ and surjectivity of the norm. The check therefore
forces $v$ to generate this subgroup and all the candidate entries
to be correct up to a common unit. Conversely every correct table
up to a common unit passes. This test uses $O(q)$ field powers
and no factorization. It applies even if compression or rational
reconstruction failed.

\subsection{Solving at an odd determinant}

Here are details of the bit cost. We use the double-plus-one
lifting method of Pauderis and Storjohann as described
in~\cite[Sections 3.2--3.3]{BLS}. We include the recurrences and
the reconstruction argument. Let $U_0$ bound $q,2$ and the absolute
entries of $A$, with $\log U_0=O(\log c)$. Choose $X$ the least
power of 2 at least $8c^2U_0$. Compute $D_1=A^{-1}\bmod X$
by starting from $I$ modulo 2 and applying
$D\leftarrow D(2I-AD)$ with successively squared moduli, reducing
the final iterate modulo $X$. The
error $I-AD$ squares at each step. Put $R_1=(I-AD_1)/X$.
At $k=1,3,7,\ldots$ set
\begin{equation}\label{eq:dpo}
 \begin{aligned}
   T_k&=D_1 R_k^2\bmod X,\\
   R_{2k+1}&=(R_k^2-AT_k)/X,\\
   D_{2k+1}&=D_k(I+X^k R_k)+X^{2k}T_k .
 \end{aligned}
\end{equation}
Use standard representatives for $D_1$ and $T_k$. The division is
exact since $AD_1\equiv I\bmod X$, and substitution proves
$AD_k=I-X^k R_k$. With maximum absolute entry norm,
$\|R_1\|\le cU_0+1\le X/(2c)$ and
\[
      \|R_{2k+1}\|\le c\|R_k\|^2/X+cU_0\le X/(2c)
\]
by induction. Only $D_1,T_k,R_k$ are stored as matrices.

Put $B=c(cU_0)^c$ and take the first $K=2^a-1$ such that
$Q'=X^K>8B^2$. Then $K=O(c)$. Evaluate $z_0=D_K y\bmod Q'$
recursively from the last line of \eqref{eq:dpo}, passing
$v+X^kR_kv$ down in place of $v$ and adding $X^{2k}T_kv$
on return. Reduce all vector intermediates modulo $Q'$.
This uses $O(\log c)$ small-matrix products with long
vectors. For each one, split the vector into $K$ base-$X$ digits
per entry. Treat the resulting digits as a $c$-by-$K$ small-integer
matrix and do the multiplication before propagating carries. The
entries before carries are bounded in absolute value by $cX^2$.
Handle signs by Euclidean division and discard overflow. All
groupings and shifts use sorting and sequential passes. The time
is $\widetilde O(c^\xi)$ and the space $\widetilde O(c^2)$
bits. The result $z_0$ represents $z$ modulo $Q'$, since
$\det A$ is odd.

\subsection{Reading the scalar coordinates}

Let $z_S$ be the $h$ selected coordinates $w_{i0}$ of $z$ and
$\delta$ their least positive common denominator. It divides
$|\det A|$ and is odd. By Cramer's rule $\delta$ and all
$|\delta z_i|$ for $i\in S$ are bounded by $(cU_0)^c$.
Thus any sum of a subset of these coordinates has reduced numerator
and denominator bounded by $B$ in absolute value.

Such a fraction $a/b$ is recovered from its residue $x\bmod Q'$
by the extended Euclidean algorithm on $Q',x$, stopping at the
first remainder $v\le 2B$. Let $t$ be the coefficient of $x$
there. For $x\le 2B$ take $v=x,t=1$. Otherwise the determinant
of adjacent remainders and their coefficients is $\pm Q'$, and
the coefficients alternate in sign. Hence $0<|t|\le Q'/(2B)$.
Now $bv-at$ is divisible by $Q'$ and has absolute value at most
$2B^2+Q'/2<Q'$, so $v/t=a/b$. Reduce to coprime integers with positive denominator.
Each reconstruction costs
$\widetilde O(c^2)$ bit time by the quotient-length bound in
\cref{sec:records}.

Choose $\lceil\log_2(q(1+\lceil\log_2 B\rceil))\rceil$ independent
uniform subsets. Take the least common multiple $\delta'$ of
the reconstructed denominators. For each prime dividing $\delta$,
some $\delta z_i$ is nonzero modulo that prime. Conditional on
all other membership bits, a subset sum of the $\delta z_i$ is
zero at that prime with probability at most $1/2$. Thus with
probability at least $1-1/q$ we have $\delta'=\delta$.
Take the centered representatives $t_i$ of $\delta'(z_0)_i\bmod Q'$.
Reject if any $|t_i|>B$. In fact $\delta'\mid\delta$.
Writing $z_i=a_i/b_i$ in lowest terms, $b_i t_i-\delta'a_i$
is divisible by $Q'$ and, after this test, has absolute value
at most $2B^2<Q'$. Thus all $t_i=\delta'z_i$ are integers and
$\delta'=\delta$. For
$g'=\gcd(\delta',L)$ test that $D'=\delta'/g'$ is coprime to $L$,
and use
\[
                       (L/g')t_i(D')^{-1}\bmod L .
\]
The test succeeds when both the local integrality and reconstruction
events hold, since $Lz_i$ is then integral at every prime of $L$.
Using fast integer multiplication, all the long products cost
$\widetilde O(hc)$ bit time, and even long division for reduction
to $L$ costs only $\widetilde O(hcn)$ in total.

A trial fails with probability at most
\[
 n\left(2c^{-7/2}+1024q^{-6}+\frac{1}{q-1}+\frac1q\right)+\frac1q
                      < \frac12 ,
\]
using $q\ge256$ and $q>8n$. In fact the expression on the left is
at most
\[
   \frac nq\left(2q^{-6}+1024q^{-5}+\frac{q}{q-1}+1\right)+\frac1q
                   <3/8+1/256 .
\]
The bound on random bits per trial can be
fixed by taking $U_0$ to be a worst-case bound. All sampling ranges
are powers of two. Repeating independent trials gives constant
expected trial count. If termination on every random tape is desired,
let $r$ be the number of random bits per trial. Try up to $r$
independent seeds, stopping as soon as verification passes. Only
if all fail, scan the $2^r$ possible seeds in order, again stopping
at the first success and reusing the seed buffer. Some seed succeeds,
and the scan contributes at most one trial in expectation.
The $O(q^4)$ small records, the $O(\log c)$ lifting levels and
$r$ bits all fit in $\widetilde O(c^2)$ space. The final field
checks and the two logarithms take at most $\widetilde O(n^9)$
bit time by \cref{sec:cost}. This proves the Las Vegas assertion
of \cref{thm:fast}.

\section{A deterministic algorithm with smaller space}\label{sec:space}

A different use of the small integer system in
\cref{sec:randomized} avoids keeping a dense matrix. We describe
it separately because it trades time for space.

\begin{theorem}\label{thm:space}
On a fixed number of tapes, deterministic bit time
$\widetilde O(n^{14})$ and working space $\widetilde O(n^4)$
bits suffice simultaneously for \cref{thm:main}. These bounds
also suffice for constructing a table as in \cref{thm:table}.
\end{theorem}

We use $H_0,B_0,c$ of \eqref{eq:odd-square}--\eqref{eq:integerized}.
Recall $c=\Theta(q^2)$ and $B_0\equiv I\bmod 2$.
Only $O(c)$ rows will be needed at any one time. Each is stored
by a short description. The main idea is to solve rational linear
systems one binary digit at a time. A failed table test will supply
one replacement row, decreasing a positive integer supported on
primes of the current modulus.

\subsection{A test using at most three grids}

Use the elements $G_z$ of \cref{sec:digits}, write
$\beta_z^*=\log_\gamma G_z\bmod L$, and let $i(z)$ be the
index of $\varphi U_z$ up to sign. Define the short integer rows
\[
        f_z(p,w)=w_{i(z),0}-w_{i(z_0),0}.
\]
Then $2u^{-1}f_z(x^*)=\beta_z^*$ modulo $L$.
The $\beta_z^*$ generate the unit ideal. For a rational column
$y$ put $b_z=L f_z(y)$.
Two local consequences of \cref{lem:rational-lift} will be useful.
\begin{enumerate}
\item If the chain rows for $i(z),i(z_0)$ take integral values
on $y$, then $b_z$ is integral at every prime of $L$.
\item If the chains and the grids of \eqref{eq:integerized}
for $i(z_0),i(z),i(z')$ take integer values on $y$, then
\begin{equation}\label{eq:local-test}
        b_z\beta_{z'}^*-b_{z'}\beta_z^*=0\bmod L
\end{equation}
at the full precision of every prime power dividing $L$.
\end{enumerate}
Indeed the chain argument uses only the specified chains. The
rational error pairing for two indices uses only those two grids
and their chains. It gives vanishing of the corresponding two-row
minor modulo $L$ locally. Taking differences gives
\eqref{eq:local-test} even if the true entries on these grids
all vanish at some prime. The argument needs no integrality
assumption on the auxiliary point coordinates.

\subsection{Finding a replacement row}

At modulus $D$, initially $L$, maintain an integer matrix $P$
of order $c$ with
\[
                 P\equiv I\bmod 2,\qquad P x^*=0\bmod D.
\]
Start with $P=B_0$ and retain its exact nonzero odd determinant
$\delta$. For a nonzero integer $h$ let $\sigma_D(h)$ be the
largest divisor of $|h|$ supported on primes dividing $D$, and set
\[
   g_D(h)=\gcd\left(D,\frac{|\delta|}{\gcd(|\delta|,|h|)}\right).
\]
If $|h|<2^B$, then $\sigma_D(h)=\gcd(|h|,D^B)$.
This can be computed by modular powering. At any prime of $D$
we compare the valuations of $h$ and $\delta$. In particular
\[
 \begin{split}
   g_D(h)>1&\iff v_\ell(h)<v_\ell(\delta)
                         \text{ for some prime }\ell\mid D,\\
   g_D(h)=D&\iff D\,\sigma_D(h)\mid\sigma_D(\delta).
 \end{split}
\]
Whenever $1<g_D(h)<D$, split the current modulus as in
\eqref{eq:split} using $g_D(h)$ and retain the same $P,\delta$.
The children have disjoint prime support covering that of $D$,
although powers of primes can be discarded. Start the round
again on each nontrivial child.

Choose an index $z$ with $G_z^{M/D}\ne1$, possible by generation.
Put $f=f_z$, $S=\sigma_D(\delta)$ and $t=f\operatorname{adj}(P)$.
There is a nonintegral entry of $t/S$. Otherwise
$(t/S)P=(\delta/S)f$ is an integer equality. Applying this to
$x^*$ modulo $D$ gives $f(x^*)=0$, against the choice of $z$.
Choose an index $k$ with $t_k/S$ nonintegral. Then $t_k\ne0$ and
$g_D(t_k)>1$. After the possible split above we can suppose it
equals $D$. Put
\begin{equation}\label{eq:rational-column}
      a_0=\sigma_D(t_k),\qquad
      y=\frac{\operatorname{adj}(P)e_k}{D a_0}.
\end{equation}
Here $D a_0\mid\delta$ and $D f(y)=t_k/a_0$ is an integer
coprime to $D$.

Read the $b_j=L f_j(y)$ at all sample indices. If one is
nonintegral, its denominator has a prime dividing $D$ since
$D a_0$ has only such primes. The chain test thus supplies a row
$a$ of $H_0$ with $ay\notin\Z$.
Otherwise form
\[
              g'=\gcd(L,(b_j)_j),\qquad c_j=[b_j/g']_D.
\]
We have $g'\mid L/D$ because $b_z=(L/D)(t_k/a_0)$ and
$t_k/a_0$ is a unit at every prime of $D$. Hence the $c_j$ are
determined by the residues $b_j\bmod L$ and generate the unit
ideal modulo $D$. Test all pairs of sample indices for
\begin{equation}\label{eq:all-pairs}
             (G_i^{M/D})^{c_j}=(G_j^{M/D})^{c_i}.
\end{equation}
If they all pass we have a unit multiple of the true table modulo
$D$. In fact the pairwise minors of $c$ and $\beta^*$ vanish
modulo $D$, and each vector generates the unit ideal. A
B\'ezout combination on one vector proves proportionality, and
the other proves the multiplier is a unit. Save this table and
finish the branch. If one pair fails, some row $a$ of its local
system has $ay\notin\Z$, since otherwise \eqref{eq:local-test}
and $D\mid L/g'$ give \eqref{eq:all-pairs}. This local system has
$O(c)$ rows.

In either failure case put $h=(a\operatorname{adj}(P))_k$.
Then $Da_0\nmid h$, so $h\ne0$ and $g_D(h)>1$.
Consider replacing row $k$ of $P$ by
\[
                (B_0)_{k,:}+2\theta a,\qquad\theta=0,1.
\]
Each choice preserves both invariants. The two new determinants
$\delta_0,\delta_1$ are odd and $\delta_1-\delta_0=2h$.
At least one of them has $g_D(\delta_\theta)>1$ since $D$ is odd.
Choose it. If that gcd is less than $D$, split without changing
the row. Otherwise change the row and its stored determinant.
In the latter case
\[
          D\,\sigma_D(\delta_\theta)\mid \sigma_D(\delta).
\]
Every accepted update decreases $\log_2\sigma_D(\delta)$ by
at least $\log_2 D$. A split preserves its sum over children.
The number of splits is $O(\log L)$, since each reduces the sum
of $2\log_2 D-1$ over active branches by at least one.
Thus there are at most
$O(\log L+\log|\det B_0|)=\widetilde O(c)$ rounds.

\subsection{How to store and solve the systems}

Every row of $H_0$ has $1$-norm at most $\rho^3$. For
\eqref{eq:integerized} the point terms cost at most $\rho^2$
and the scalar terms at most $4\rho$. Put
\[
 U_1=3\rho^3,\qquad B=c\lceil\log_2 U_1\rceil+n+3,
                   \qquad K=2B+2.
\]
Every current or proposed row has norm at most $U_1$, since
a replacement uses a row from $B_0$ itself. All subdeterminants,
including those with one row replaced by $f_j$, a unit row or
an original constraint, are bounded by $U_1^c$ in absolute value.
In particular every fraction for which we test integrality has
a representation $h/s'$ with $|h|,s'<2^B$, $s'>0$ odd.
The extra $n$ bits allow multiplication of the numerator by $L$.

For such a fraction, compute the digits of $h/s'$ modulo $2^K$
in increasing order. The fraction is an integer exactly when
bits $B$ through $K-1$ are identical. Indeed in that event the
residue is represented by a signed $v$ with $|v|\le2^B$.
Then $2^K\mid h-s'v$ and $|h-s'v|<2^K$, hence $h=s'v$.
The converse is sign extension.

For a square integer matrix $Q\equiv I\bmod 2$, a bit stream
for $Qv=r$ is particularly simple. Write $r_j,v_j$ for the
vectors of bits of index $j$. With a carry vector $C$ initially
zero compute
\[
        v_j=[r_j-C]_2,\qquad
        C\ \longleftarrow\ \lfloor(C+Qv_j)/2\rfloor
\]
componentwise. Indeed $Qv_j\bmod 2=v_j$, so the new output
digit of the product is $r_j$. Induction on the digit gives
the required solution modulo $2^K$. Each carry is bounded
in absolute value by the corresponding absolute row sum.
Multiplication of a stream by another matrix uses the same
carry rule with a supplied input bit. This works for transposes
and negative coefficients as well.

A constant number of streams suffices in one round.
\begin{enumerate}
\item Solve $P^{\mathsf T}v=(\delta/S)f^{\mathsf T}$ to find
$k$ by the integrality flags. Repeat with right side
$\delta f^{\mathsf T}$ to read $t_k$.
\item Solve $P(Ly)=(L\delta/(Da_0))e_k$. Pass the output
through the short difference rows $f_j$ with carries. On the
resulting $b_j$ streams keep the integrality flags and accumulate
the residues modulo $L$ from the low bits up, using $O(q)$ entries. For a negative result
subtract $2^K$ modulo $L$ at the end.
\item On failure solve $Py=(\delta/(Da_0))e_k$ and send
its digits through the selected chains or local system. Testing each output for integrality
supplies a row $a$. Solve $Pv=\delta e_k$ and apply the two
proposed new rows to $v$. This gives the two determinants exactly.
\end{enumerate}

For the initial determinant, all successive leading blocks
of $B_0$ are identity modulo 2. When bordering $Q$ by column
$v$, row $a$ and corner $b$, let $d_Q=\det Q$. Solve
$Qz=d_Qv$ and take $b d_Q-az$ as the new determinant. The empty
block has determinant 1. The solution components are minors up
to sign and the scalar $az$ is bounded by $U_1^c$ by the row
norm bound. Multiplication of the digits of $d_Q$ by the short
vector $v$ also uses carries. Retrieve each new row and
column using $B_0^{\mathsf T}$ and $B_0$ on unit vectors.
Use zero padding and truncation for the leading blocks.
This initialization takes $O(c)$ streams.

\subsection{Sequential cost and the two final interpolations}

The geometric data in \cref{sec:records} can be restricted to
the $O(c)$ descriptions in use. Store the lists of points and
cosets of size $O(q^2)$, retaining only matching items during
enumeration. Form each needed row description by a bounded
number of scans of these lists. Each specifies a bounded number of
norm or trace circles, exceptional boundary positions, and scalar
positions with small coefficients. This needs
$\widetilde O(cq^2)$ time per round. To generate all roots
of a norm circle of nonzero radius, scale and translate the list
of $q+1$ norm-one elements as in \cref{sec:records}. All descriptions
thus expand in $\widetilde O(q)$ time per row.

Generate $q$ rows at a time. This gives $O(c)$ records per batch.
Sort and merge with the input digits, then sort by output
position and accumulate. For the transpose exchange the two
roles and update the partial sums by sequential passes between
batches. Carries and partial sums have $O(\log n)$ bits, also
for transposes, since the column sums are bounded by $cU_1$.
One digit vector therefore costs $\widetilde O(cq)$ bit time and
$\widetilde O(c)$ working bits. The $O(q)$ long accumulators
modulo $L$ cost at most $O(qn)$ bits and $\widetilde O(qn^2)$
time per digit vector. One stream costs $\widetilde O(c^2q)$
time. The $B$-bit gcds and support computations fit this bound
even with schoolbook arithmetic. So do the $O(q^2)$ tests in
\eqref{eq:all-pairs}, allowing $\widetilde O(n^3)$ per group
power in $J$. Process the smaller child first in every binary
split. A pending sibling is saved only when descending to a
modulus of at most half the previous bit length up to rounding.
Thus at most $O(\log n)$ copies are simultaneous. The tables
at all leaves together need $O(q\log L)$ bits apart from indices.
This proves the bounds for the table stage since $c^3q=O(n^{14})$.

The dense binary systems of \cref{sec:cost} for constructing
fields need only $\widetilde O(n^4)$ bits. The final two
interpolations over $J$ require a further space saving.
Maintain row and column indices of a nonsingular square minor
$P$ of order $r$ and the polynomial $p(T)=\det(I-TP)$.
Consider each new column in the required order, with restriction
$v$ to the selected rows. Compute
\[
   P^{-1}v=-\frac{[T^{r-1}]\big(p(T)\sum_{j<r}P^jv\,T^j\big)}
                       {[T^r]p(T)}
\]
by the adjugate identity. For $r=0$ use the empty combination.
Test the resulting combination on all rows. If some row has
a nonzero discrepancy, append this row $(a,b)$ and the new
column. The discrepancy is the Schur complement, so the new
minor is nonsingular. Update the polynomial by
\[
 p_{\rm new}(T)\equiv p(T)
       \left(1-bT-T^2\sum_{j<r}aP^jv\,T^j\right)
                           \pmod {T^{r+2}},
\]
by expanding $(I-TP)^{-1}$ as a power series. Regenerate the
vector sequence on this second pass, retaining only the scalar
coefficients. This procedure realizes the ordered column
selection of \cref{sec:interpolation} and also handles the right
side once the minor is complete.

Generate entries on each row by geometric progression, scanning
the selected column vector in the same order, and sorting the
outputs back into the required row order. Each of $O(q)$
candidate columns uses $O(q)$ matrix-vector products of $O(q^2)$
field operations each. The total per interpolation is
$\widetilde O(q^4 n^3)$ bit time and $\widetilde O(qn)$ bits.
Use \cref{sec:digits} on both targets or on all $O(q)$ elements
$G_z$ for the full table. Use the same B\'ezout combination
for every target at a given leaf, so all the outputs share a
unit scale after reassembly. Even the latter needs only $O(qn)$
interpolations, hence $\widetilde O(q^5n^4)=\widetilde O(n^{14})$
bit time. All other steps fit the stated bounds. This proves
\cref{thm:space}.

\section{A quadratic table for repeated queries}\label{sec:online}

The uniform algorithm so far includes construction of a table.
We now consider the cost of subsequent queries of the same
degree, allowing even the input field presentation to vary.
The main change is to translate the sample points. Their
Frobenius orbits reduce the number of logarithms to store,
and the two unknown functions can be computed over a small field.

\begin{theorem}\label{thm:online}
For each $n$ one can prepare $O(n^2)$ bits depending only on
$n$ such that each instance of \cref{thm:main} of degree $n$
then takes deterministic $n^{13/4+o(1)}$ bit time and
$\widetilde O(n^3)$ working bits. With ordinary matrix
multiplication the time is $\widetilde O(n^4)$.
Preparation takes at most $n^{10+o(1)}$ deterministic bit time
and $\widetilde O(n^9)$ working bits. All bounds use a fixed
number of tapes.
\end{theorem}

The table and the online bound can first be understood
independently of the table construction. This strengthens the advice
bound of \cref{cor:shortadvice}. Use direct enumeration for $n<4$.

\subsection{Translating the samples}

For this section take $d=n\ge4$, let $s$ be the least power of
two at least $32(d+2)$, and use
\[
      q=s^2,\quad k=\F_q,\quad J=\F_{q^d},\quad
      F_0=\F_{2^n}\subset J,\quad M=2^n-1,\quad N=q^d-1.
\]
Take $m$ as in \eqref{eq:curve-count}, so $q<m\le q+4d$.
Choose $E,Q,P$ as in \eqref{eq:ordinary} and \eqref{eq:lang}.
Only $\ord Q=d$ and $\pi P=P+Q$ are required, with either
parity of $d$. Let $H=\langle Q\rangle$ and choose $Z\in E(k)$
with $2Z\notin H$, possible since at most $2d$ points are
excluded. Define
\[
  S=\{V:\pi V=V-Q\}=E(k)-P,\qquad
  f_i(V)=x(V-iQ)+x(Z)\quad(i\bmod d).
\]
All $m$ points have distinct horizontal coordinates of degree
$d$ over $k$. Indeed $S$ and $-S$ are disjoint since $2Q\ne O$,
and the Frobenius orbits have length $d$. The divisors are
\[
     \Div(f_i)=[iQ+Z]+[iQ-Z]-2[iQ].
\]
All $2d$ zeros are distinct, and $f_i(V)^q=f_{i+1}(V)$ on $S$.

Use $E'=E^{(s)}$ for the coefficient conjugate curve and
$u:E\to E'$ for coordinatewise $s$th powering. A prime denotes
the conjugate data, so $g_i=f_i^{(s)}$ has zeros
$iQ'\pm Z'$. On $S$ we have $g_i(uV)=f_i(V)^s$ and
$g_i(uV)^s=f_{i+1}(V)$.
Use the same letter $H$ for the divisor consisting of its
points once each. Given $R(V)=f_0(V)^x$ on $S$ for an unknown
$0\le x<N$, solve over $k$ for any nonzero pair
\begin{equation}\label{eq:online-system}
  A\in L(2sH),\quad D\in L(2sH'),\qquad
                    D(uV)=R(V)A(V)\quad(V\in S).
\end{equation}
Here $L(B)$ is the space of functions with poles bounded by
$B$, together with zero. For
$x=\sum_{i<d}(sa_i+b_i)q^i$, $0\le a_i,b_i<s$, the pair
$\prod_i f_i^{s-b_i},\prod_i g_i^{a_i+1}$ works. Each
component of a nonzero solution is nonzero since $m>2sd$.

\subsection{A local order bound by the trace calculation}

Form the two functions
\[
       G=A\prod_i f_i^{b_i+1},\qquad W=D\prod_i g_i^{s-a_i}.
\]
As in \eqref{eq:WG}, $G(V)=W(uV)$ on $S$. Their poles are on
$H,H'$ respectively and have orders at most $4s$.
We claim that at $C_i=iQ+Z$ and $C_i'=uC_i$ we have
\begin{equation}\label{eq:online-order}
    [\ord_{C_i} G]_s,\ [\ord_{C_i'}W]_s\ \le\ e_0=4d+12 .
\end{equation}

Translate $V$ to $U=V+P$, now in $E(k)$. Choose a nonzero
function $b$ over $k$ with divisor bounded below by
$\sum_{i<d}[P+iQ]-(d+1)[O]$. This is possible by Riemann--Roch
since the opposite divisor is rational of degree one.
Any further zero is rational. The points $P+C_i$ are nonrational
and outside $P+H$, so $b$ is a unit there. Put
\[
   \widetilde G(U)=b(U)^{4(s+1)}G(U-P),\quad
   \widetilde W(U')=b^{(s)}(U')^{4(s+1)}W(U'-uP).
\]
Each has only a possible pole of order $\le4(d+1)(s+1)$
at the origin. On every finite rational $U$ one has
$\widetilde G(U)=\widetilde W(uU)$, since the multipliers
are either both zero or have ratio $b(U)^{4(q-1)}=1$.

Write the equation of $E$ as $y^2+Xy=X^3+A_E X^2+B_E$ and
use
\[
 z=(y+c)/X,\quad c=\sqrt{B_E},\quad z^2+z=F(X)=X+A_E+c/X,
 \quad U_s(X)=\sum_{j=1,2,4,\ldots,s/2} F(X)^j .
\]
Thus $z^s=z+U_s$. Write $\widetilde G=G_0(X)+zG_1(X)$ and
likewise $\widetilde W=W_0(X')+z'W_1(X')$. The four polynomial
degrees are at most $2(d+1)(s+1)$ by using the affine basis
$1,y$ over the polynomial ring and the pole orders $2,3$ of
$X,y$ at the origin. On $a\in k^\times$ with $\Tr F(a)=0$
the two points above $a$ have $z$ coordinates differing by one.
Adding their equations and substituting back gives
\[
      G_1(a)=W_1(a^s),\qquad
      G_0(a)+U_s(a)G_1(a)=W_0(a^s).
\]
This is the trace set in \cref{sec:interpolation} with
$\eta=1+\Tr A_E$. The polynomials
$B_1=G_1$, $B_0=X^s(G_0+U_sG_1)$ therefore match
$W_1,XW_0$ with argument raised to $s$. All four degrees are
at most $2(d+1)(s+1)+3s/2\le2(d+2)s$.

Apply the decomposition \eqref{eq:short-decomposition} with
degree parameter $d+2$. Its coefficient and support argument works
in every field containing $k$, since it is linear and uses only
the stated degree bound. The short trace differs from $U_s$
by a constant. Consequently, with
$\mathcal A=\sum_{j<2d+6}X^j\overline k[X^s,X^{-s}]$,
we have $XB_i\in\mathcal A+U_s\mathcal A$ for $i=0,1$.
Substitute $\widetilde G=X^{-s}B_0+z^s B_1$ and $U_s=z+z^s$.
This expresses $X\widetilde G$ as
\[
             \sum_{j<2d+6} X^j(a_j+zb_j)
             \qquad (a_j,b_j\in\overline k(E)^s).
\]
At $P+C_i$ the horizontal coordinate $\alpha$ is nonzero
and $X-\alpha$ is a local parameter. Remove the minimum order
of the nonzero coefficients $a_j,b_j$, a multiple of $s$.
Modulo $(X-\alpha)^s$ the resulting coefficients are constants,
not all zero. We obtain $A_0(X)+zA_1(X)$ with degrees less than
$2d+6$. Multiply by the regular $X(A_0+(z+1)A_1)$ to get
\[
                  X(A_0^2+A_0 A_1+F A_1^2).
\]
As before the simple pole of $F$ makes this a nonzero polynomial.
Its degree is at most $4d+12<s$. This proves the first bound.
For the other bound, let $v:E'\to E$ be the relative $s$th
power on $E'$. On the finite rational points $U'$ we have
$\widetilde W(U')=\widetilde G(vU')$, since $v$ inverts $u$
there. Apply the same argument to the translated functions
at $uP+C_i'$. We do not use $vuP=P$ (in fact $vuP=P+Q$).

\subsection{Recovering the binary digits}

Let $\ell=\log_2 q$, $b_*=\ell d$. For each $0\le j<\ell$
solve \eqref{eq:online-system} with $R^{2^j}$ and let $\nu_{ij}$
be the order of $D$ at $C_i'$. The high half $a_{ij}$ of digit
$i$ of $[2^j x]_N$ satisfies $[\nu_{ij}-a_{ij}]_s\le e_0$ by
\eqref{eq:online-order}. Put
\[
 h=j+\ell(d-1-i),\quad r_h=[2^h x]_N/N,\quad
 y_h=\big([\nu_{ij}]_s-(e_0-1)/2\big)/s .
\]
The index $h$ runs through $0,\ldots,b_*-1$ and is read cyclically.
Since the binary expansion of $x/(2^{b_*}-1)$ repeats the
$b_*$ bits of $x$, $a_{ij}=\lfloor s r_h\rfloor$, including
when $x=0$. Thus $y_h=r_h+k_h+\epsilon_h$ with $k_h$ integral
and $|\epsilon_h|\le(e_0+1)/(2s)$. Since $3(e_0+1)<s$,
\[
   c_h=\operatorname{round}(2y_h-y_{h+1})
                       =\lfloor 2r_h\rfloor+2k_h-k_{h+1}.
\]
Multiplying by $2^{b_*-1-h}$ and summing cancels the integer
corrections modulo $N$, leaving $x$. In particular the
$f_0(V)$ generate $J^\times$, by comparing exponent zero to
the order of a putative smaller subgroup.

\subsection{A polynomial matrix over the small field}

Here are the details giving the online time bound. Define
\[
    T(X)=\prod_{V\in S}(X-x(V)),\quad
    Y(x(V))=y(V),\quad R(x(V))=R(V),\quad \deg Y,\deg R<m .
\]
The interpolation polynomials are over $k$ by Frobenius
equivariance. Let $C(X)=\prod_{i=1}^{d-1}(X-x(iQ))$, with
repetitions. Its divisor is $2H-2d[O]$. Thus
\[
     A=\frac{A_0(X)+yA_1(X)}{C(X)^s},\qquad
     D=\frac{D_0(X')+y'D_1(X')}{C^{(s)}(X')^s},
     \qquad \deg A_t,\deg D_t\le ds-2t .
\]
Indeed multiplication by the denominator leaves only a possible
pole of order $2ds$ at the origin. The degrees follow from the
distinct pole orders of $X^j,yX^j$. Conversely all such
numerators give allowed functions. Put $I=RC^{q-s}\bmod T$.
The equations become
\begin{equation}\label{eq:online-algebra}
       D_0(X^s)+Y^sD_1(X^s)
                  = I(A_0(X)+Y A_1(X))\pmod{T}.
\end{equation}
For the next round set $R\gets R^2\bmod T$, squaring the
whole polynomial, and reapply the same factor $C^{q-s}$.

Put $U=X^s$ and write
\[
  A_t(X)=\sum_{j<s} X^j a_{tj}(U),\qquad
  D_t(X')=\sum_{i\le d}(X')^{is}d_{ti}(X').
\]
Restrict the first coefficient polynomials to degrees at most
$\lfloor(ds-2t-j)/s\rfloor$, the second to
$\min(s-1,ds-2t-is)$. Omit negative bounds. Use the representatives
of $-IY^t X^j$ and $Y^{st}X^{qi}$ of degree $<m$ modulo $T$
as their multipliers in \eqref{eq:online-algebra}. The resulting
sum has degree less than $m+q$ in $X$. Set it equal to
$T\sum_{j<s} X^j b_j(U)$ with $\deg b_j<s$. Grouping terms
by degree modulo $s$ gives $\mathcal P(U)v(U)=0$ with $s$ rows and
$O(s)$ columns. All entries have degree $\le s+3$ since
$m\le(s+1)^2$. The quotient columns introduce no spurious
solution with $A=D=0$. If $b_i^*$ are the individual degree
bounds, set $\sigma_i=s-1-b_i^*$. The problem is exactly
\[
         \mathcal P v=0\bmod U^{4s},\qquad
         \deg_\sigma v:=\max_i(\sigma_i+\deg v_i)<s,
\]
because the product degree is strictly less than $4s$.
Use $\deg 0=-\infty$.

For completeness we describe the required approximant basis
recursion~\cite[Section 3]{JNV}. At precision $h$ return a
square basis matrix $B_h$ for the module of columns satisfying
$\mathcal P v=0\bmod U^h$ and weights $\delta$ with
$\deg_\sigma(B_h z)=\deg_\delta z$. At precision one, order
the columns of $\mathcal P(0)$ by $(\sigma_i,i)$ and take the earliest
independent columns. For a pivot $j$ output $Ue_j$. For each
other column output $e_j$ minus the combination expressing its
value in earlier pivots. The weights increase by one just for
pivots. Eliminate each nonpivot coordinate of any solution
using the corresponding column. Independence at zero forces
the remaining entries to be multiples of $U$, proving generation.
The matrix of leading coefficients after shifting row $i$
by $U^{\sigma_i}$ is unit upper triangular in this order, so
highest shifted terms cannot cancel.

At $h=2h'$ retain $\mathcal P$ modulo $U^h$ and pass a
copy modulo $U^{h'}$ to the first child to compute $B_1,\delta_1$.
Use weights $\delta_1$ and the residual from the retained input
$U^{-h'}\mathcal P B_1\bmod U^{h'}$ to compute $B_2,\delta_2$ at
precision $h'$. Return $B_1 B_2,\delta_2$. Substitution proves
both the module property and the degree equality. The ordinary
degrees in $B_h$ are at most $h$ by induction. At the root,
existence of the particular solution implies that some basis
column has shifted degree less than $s$. Any such column suffices.

\subsection{Table contents and preprocessing}

Choose $\theta\in J$ of binary degree $n$ and take
$F_0=\F_2[\theta]$. For every coset of $H$ in $E(k)$ keep
one representative $U_j$. Put
\[
      V_j=U_j-P,\qquad B_j=f_0(V_j)^{N/M}\in F_0^\times .
\]
The $V_j$ represent the Frobenius orbits on $S$. Since conjugates
are powers, the $f_0(V_j)$ already generate $J^\times$, hence
the $B_j$ generate $F_0^\times$. Fix one group isomorphism
$\chi:F_0^\times\to\Z/M\Z$ and store $b_j=\chi(B_j)$.
The table contains the field polynomials of $k,J/k,F_0/\F_2$,
the image of $\theta$ in $J$, the curve, $P,Q,Z$ and the pairs
$(U_j,b_j)$. Its total bit length is
\[
        O(n\log n)+(m/d)(n+O(\log n))=O(n^2).
\]
For $w\in F_0^\times$ we have
\[
         w^{b_j}=B_j^{\chi(w)}=f_0(V_j)^{(N/M)\chi(w)}.
\]
Complete the table of powers by taking successive $q$th powers.
The recovery just proved and exact division by $N/M$ give
$\chi(w)$ in its standard range. Apply to both inputs and solve
$\chi(g)X=\chi(h)\bmod M$ as in \cref{sec:solution}.

For preparation use the quotient construction of \cref{sec:cost}.
If $d$ is odd omit the term $C/Z$ in \eqref{eq:horizontal}.
Choose the sign of $P$ for which $\varphi P=R_*$ and label
the generator $Q=\pi P-P$ before fixing the samples.
To obtain $\theta$, for each $p^a\parallel n$ find an element
of $\F_{2^{p^a}}$ outside $\F_{2^{p^{a-1}}}$ by binary linear
algebra on powers of Frobenius in $J$. Take their sum. For
each $p\mid n$, the $2^{n/p}$th power changes precisely one
summand. The sum therefore lies in no proper subfield of $F_0$.
Its powers give the binary polynomial and the change of basis.
These calculations and the $O(n)$ norms are covered by the field
and group bounds of \cref{sec:cost,sec:records}.

The logarithms $b_j$ can all be prepared with one use of the
common table stage of \cref{thm:fast} for degree $n$. Express
all $B_j$ in the same power basis of $\theta$. Use the original
parameters of \eqref{eq:params}, including extension degree
$2n$, and a single embedding of $F_0$ into that extension.
On the large part of $M$ use the same branch tables and the
same elements $v$ of \cref{sec:digits} for all $B_j$. This
gives a common isomorphism on that component. There are
$O(n^2)$ digit recoveries in total. One takes
$\widetilde O(q^3 n^2+qn^3)=\widetilde O(n^8)$ bit time,
where $q$ here may also be the size from \eqref{eq:params}.
Indeed ordinary elimination uses $O(q)$ inversions, normalizing
once per pivot, and $O(q^3)$ field additions and multiplications.
The linear factors for polynomial division can be made monic
once. For each extracted prime power $p^a$ use any projected
$B_j$ of order $p^a$ as the common base for that component.
Such a projection exists by generation and is recognized by
powering. Apply \cref{sec:solution} and combine the coordinates
by Chinese remaindering. This constructs a common $\chi$ on
all the required elements and gives the claimed preparation cost.

\subsection{Online bit cost}

A polynomial of length $l$ over $k$ can be multiplied or reduced
modulo a monic polynomial of comparable degree in
$\widetilde O(l)$ bit time, and over $F_0$ or $J$ in
$\widetilde O(ln)$. Here and below all lengths are polynomial
in $n$. For multiplication, use Kronecker substitution with a
separate variable for each power basis. Leave slots for the full
product degrees in each variable, with $O(\log n)$ bits for the
integer counts in each slot. Apply fast integer multiplication
\cite{HH}, take parities and reduce in each variable in turn.
For division reverse the monic divisor and double the precision
of its power series reciprocal. If $AB=1\bmod U^h$, then
$A(AB^2)=1\bmod U^{2h}$ in characteristic two. This proves the
stated bounds beginning with the innermost variable. Inversion
in a large field takes $\widetilde O(n^2)$ time by powering.

First embed an arbitrary input presentation in $F_0$. Keep a
monic factor $f_*$ of the input polynomial, starting with the
whole polynomial. If its degree is at least two, compute
\[
     p_j=W^{2^j}\bmod f_*\quad(j<n),\qquad
     H_c(W)=\sum_{j<n}c^{2^j}p_j(W).
\]
The coefficient of $W$ as a polynomial in $c$ is nonzero since
$p_0=W$. Its degree is less than $2^n$ and it is additive, so
some binary basis element $c$ gives a nonzero coefficient.
Find one by scans of just the list of linear coefficients.
On the roots of $f_*$, $H_c$ takes values in $\F_2$ by the trace
formula. It is nonconstant and has degree below $\deg f_*$,
so the values include both bits. Use $\gcd(H_c,f_*)$ and keep
the smaller of the two factors. After $O(\log n)$ splits a
linear factor gives the desired root. Evaluate both input
polynomials at this same root. Per split there are $n$
modular squarings of cost $\widetilde O(n^2)$ each. The scans,
construction of $H_c$ and ordinary Euclidean gcd need $O(n^2)$
field additions and multiplications and $O(n)$ inversions.
Indeed the sum of the lengths of the quotients is $O(n)$.
This step costs $\widetilde O(n^3)$ time and bits.

For each orbit use $O(1)$ inversions and $O(n)$ products in
the large fields to construct $V_j,w^{b_j}$ in $J$.
Generate the $m$ conjugate records and reconstruct $T,Y,R$
by product, remainder and interpolation trees on their distinct
horizontal coordinates. Each level costs $\widetilde O(mn)$
bit time. For interpolation, weight each value by the reciprocal
of the derivative of the root polynomial at that point, then
combine the two numerators at a node after multiplying each by
the opposite root polynomial. All derivative reciprocals use
one inversion by forward and backward product scans. Read the
coefficients, known to lie in $k$, from the constant coordinate
of the $J/k$ basis. Forming $\mathcal P$ from
\eqref{eq:online-algebra} takes $O(s)$ further small-field polynomial operations of length
$O(q)$ by successively multiplying by $X^q\bmod T$ or by $X$.

For the numerical matrix products use \cref{sec:records} over
$\F_2$. A binary bilinear identity holds over all extensions,
and the bound in~\cite[Theorem 1.1]{AVZ} applies to $\F_2$.
Thus we may take exponent $\xi=9/4+o(1)$. Ordered pivoting
at precision one also costs $\widetilde O(s^\xi)$.
Split the ordered columns in half. Take independent columns
and matching rows of the left half, with the inverse of their
intersection. On the remaining rows of the right half subtract
the multiples given by this inverse and recurse. This is Schur
elimination, preserving the earliest independent columns. The
block inverse formula combines the inverses and the final
inverse gives the column expressions. For width $r$ the work
outside the two children costs $\widetilde O(sr^{\xi-1})$
by blocking the long dimension at $r$. Summing by levels proves
the bound.

At precision $h$ multiply polynomial matrices by evaluating
each entry at $2h+1\le q$ distinct elements of $k$, multiplying
numerical matrices and interpolating by trees as above. The cost
is $\widetilde O(hs^\xi)$ time and $\widetilde O(s^2 h)$ bits.
The sum of precisions at each depth is $4s$ and on a single
path is less than $8s$. Extract $D_0,D_1$ from a single
admissible column once per round. Rewind only this copy of
$O(q)$ coefficients for each local expansion.
For reading orders, $X'-a$ is a local
parameter at each $C_i'=(a,b)$ since $a\ne0$. The denominator
is a unit. The numerator has total pole degree at most $2ds$,
so use $2ds+1$ terms. Taylor shift polynomials by splitting in
halves of power-of-two length $l$ and using
$(a+X)^l=a^l+X^l$. If $b_j$ are the coefficients of the
vertical series with $b_0=b$, and $r_j$ those of the translated
right side of the curve equation, use
\[
     b_j=(r_j+b_{j-1}+[2\mid j]b_{j/2}^2)/a\qquad(j>0),
\]
omitting the last term at odd indices. On the interval
$2^i\le j<2^{i+1}$, the required half-indices can be scanned
in the preceding interval. This gives $\widetilde O(q)$ time
per point and $\widetilde O(dq)$ per round.

All rearrangements of indexed records can be made by merge
sorting on sequential tapes, including the transpositions
between evaluations and matrix products. Process the recursions
depth first with saved parent data on a stack tape. A pass or
rewind over the current block has time linear in its size.
Thus the $O(\log n)$ rounds together use
$\widetilde O(s^{1+\xi}+n^3)$ time and $\widetilde O(n^3)$
working bits. This proves \cref{thm:online}.

\subsection{Checking a table and obtaining a primitive element}

The preparation also solves the generator problem for binary
fields. For comparison, Huang and Narayanan~\cite{HN} give a
small-characteristic method with a heuristic success condition.
Here the following certificate only needs the generation part
of the proof in this section.

\begin{corollary}\label[corollary]{cor:verify}
The table of \cref{thm:online} can include a primitive element
$\gamma$ of $F_0$. Its validity, including primitivity and every
one of the logarithms, can be checked in deterministic
$\widetilde O(n^3)$ bit time without factoring $2^n-1$.
For a given irreducible input polynomial of degree $n$, one can
also return a primitive element in that presentation within this
time bound once the table is available.
\end{corollary}
\begin{proof}
Use direct enumeration if $n<4$. Since the $B_j$ generate
$F_0^\times$, their images generate $\Z/M\Z$. Compute integers
$c_j$ with $\sum_j c_j b_j=1\bmod M$ by successive extended gcds
with $M$, reducing the coefficients modulo $M$. Then
\[
               \gamma=\prod_j B_j^{c_j}
             \qquad\text{satisfies}\qquad \chi(\gamma)=1 .
\]
This takes polynomially many operations within the preparation
bound. For example one may keep a running element mapping to
the current gcd and update it by two powers per step.
Add the $n$ bits of $\gamma$ to the table.

Given a proposed table, check the format, sizes, field definitions
and the image of $\theta$. For a monic polynomial $f$ of degree $a$
over a field of size $Q_0$, check that $X^{Q_0^a}=X\bmod f$ and
$\gcd(f,X^{Q_0^{a/p}}-X)=1$ for every prime $p\mid a$.
These conditions force irreducibility because the first polynomial
has distinct roots and its irreducible factors have degrees dividing
$a$. The three tests for $k,J/k,F_0/\F_2$ use successive modular
squarings and ordinary gcds in $\widetilde O(n^2)$ bit time.
Evaluate the polynomial of $\theta$ at its proposed image in $J$.

Check the ordinary equation, all point memberships, the exact
order $d$ of $Q$, $\pi P=P+Q$ and $2Z\notin H$. Verify that the
lists $U_j+H$ enumerate $E(k)$ without repetitions by sorting
and comparing with an enumeration using the trace criterion.
At nonzero abscissae one can solve for both ordinates by binary
linear algebra. Include the point of order two and the origin.
These checks take $\widetilde O(n^2)$ bit time. Finally check
$\gamma\in F_0^\times$, $0\le b_j<M$ and
\begin{equation}\label{eq:advice-certificate}
               \gamma^{b_j}= f_0(U_j-P)^{N/M}\quad\text{in }J
                         \quad\text{for all }j .
\end{equation}
There are $O(n)$ equalities. Each uses $\widetilde O(n)$
multiplications and a bounded number of inversions in $J$,
costing $\widetilde O(n^2)$ bit time in total per equality.
The right sides generate $F_0^\times$ by the preceding proof
for the checked data. Hence $\langle\gamma\rangle=F_0^\times$,
and every $b_j$ is the correct logarithm to that base. This
argument verifies the table without replaying its construction.

For an input polynomial, use the root in $F_0$ constructed in
the online algorithm. Express $\gamma$ in powers of this root
by solving an $n$-by-$n$ binary system. The change of basis
preserves the multiplicative order.
\end{proof}

The same coordinates also give all solutions of $z^a=h$ for
$a>0$, $h\ne0$. With $c=\gcd(a,M)$ there are none when
$c\nmid\chi(h)$. Otherwise solve $a j=\chi(h)\bmod M$ for
$j_0\bmod M/c$. The complete set has the compact description
$\gamma^{j_0}\langle\gamma^{M/c}\rangle$, transported back to
the input presentation if needed.

\section{Parallel evaluation after preparation}\label{sec:parallel}

The degree-dependent table has a further consequence. It isolates
the part of an online query that uses integer congruences.
Here the table is an input to a uniform computation. Preparing
it is a separate, deterministic polynomial-time task.

Write $\oplus\mathrm L$ for the class of predicates computed by
the parity of the number of accepting paths of a nondeterministic
logarithmic-space, polynomial-time machine. For an output string
we give such a predicate for each indexed bit, with the bit
index as part of the input.

\begin{theorem}\label{thm:parallel}
For each $n$ one can prepare $O(n^2)$ bits in deterministic
polynomial time with the following property. On input of this
table and a valid instance $f,g,h$ of degree $n$, one can
return a generator $\gamma_f$ of $F^\times$ and two integers
$a,b\in[0,2^n-1)$ such that
\[
                      g=\gamma_f^a,\qquad h=\gamma_f^b .
\]
The generator depends just on the table and $f$. These output
bits, input validation and verification of the table are in
$\oplus\mathrm L$. In particular all can be computed by
logarithmic-space uniform Boolean circuits of polynomial size
and depth $O(\log^2 n)$ with bounded fan-in.
\end{theorem}

\subsection{Parallel algebra in characteristic two}

We record the details to specify the uniformity and the use of
rank in small characteristic. A constant number of successive
computations of this kind can be composed. When a bit of an
intermediate result is requested, guess the bit and multiply
the path count by the number of accepting paths of its
verification. For a zero guess add one path to the count for
the bit. Modulo two, exactly the correct guess contributes one.
The suspended configuration and the bit index cost logarithmic
space, and a constant number of levels keeps time polynomial.
In particular one can make polynomially many adaptive indexed
bit requests at a given level. To obtain the circuit bound,
pad accepting paths uniquely to a common polynomial length.
Their parity is an entry of a power of a polynomial-sized
configuration matrix over $\F_2$, with transition multiplicities.
Repeated squaring with binary XOR trees gives the asserted
uniform depth.

\smallskip\noindent
\textbf{Products and powers.}
An entry of an iterated binary matrix product is a path parity,
obtained by guessing the intermediate indices. This also works
over binary polynomials in a fixed number of variables with
polynomially bounded degrees, by guessing monomials and
accumulating their exponents. All matrix dimensions, numbers
of factors and degrees below are polynomial in $n$.

In an explicit algebra over $\F_2$ with a binary basis, replace
an element by its multiplication matrix. Its entries are
linear combinations of structure constants. Recover a product
by applying the matrix product to the unit. For a monic polynomial
quotient, multiplication by the variable is the companion
matrix. Its powers give all products of basis monomials.
This constructs the structure constants even for a constant
number of successive monic quotients, by working over the
preceding algebra and using composition. In particular no
advice about matrix products is needed. In a commutative binary
algebra the squaring matrix is linear and can be obtained from
the structure constants. Its powers give all iterated squarings
up to a polynomial index. For a power with polynomially many
exponent bits, take the product selected by those bits.
In fields this also gives inversion of nonzero elements.

\smallskip\noindent
\textbf{Rank and a nonzero kernel vector.}
For a binary matrix $A$ let $D_r$ and $D_c$ be diagonal
matrices on the row and column indices with $i$th entry $Z^i$.
The rank is the degree in $T$ of
\[
                   \det(I+T D_c A^{\mathsf T}D_r A).
\]
By principal minor expansion and Cauchy--Binet the coefficient
at $T^j$ is a sum over minors of size $j$, each squared and
weighted by $Z$ to the sum of its row and column indices.
At the true rank every pair of a row basis and a column basis
gives a nonzero minor, by rank factorization. The earliest
independent rows in increasing order have componentwise
minimal indices among row bases, and likewise for columns.
Thus the least weight occurs just once among the nonzero
terms. Higher coefficients vanish.

For a division-free determinant calculation use the
Samuelson--Berkowitz recursion~\cite{Berkowitz}. In block form
with $u$ scalar,
\[
 \det\left(I-X\begin{pmatrix} u&R\\ C&B\end{pmatrix}\right)
  =\det(I-XB)\left(1-Xu-\sum_{j\ge0} X^{j+2} RB^j C\right)
\]
as power series, by the Schur complement at $X=0$. Truncate
through the matrix dimension and iterate on all trailing
principal blocks. All the factors on the right attached to the
successive blocks can be formed independently. Their product
is computed by iterated multiplication, and the top coefficient
is the determinant in characteristic two. Thus this calculation
takes a constant number of parity computation levels.

Ranks for all row and column prefixes select the two earliest
bases. Cramer's rule on the resulting nonsingular submatrix
solves any consistent system with the free variables set to zero.
For a homogeneous system with a free variable, set its first
free variable to one and the others to zero before solving.
This works at rank zero as well. Linear systems over any of the
binary fields may first be expanded to binary systems, including
when equations and unknowns use different fields.

\subsection{Choosing a common embedding}

Use the table in \cref{cor:verify}. Its size, degree tests and
all operations on polynomially bounded indices can be checked
in logarithmic space. In the irreducibility tests, check
coprimality by invertibility of the multiplication matrix
modulo the monic polynomial. For the test involving
$X^{Q_0^a}-X$ use the squaring matrix. This also checks the
input modulus $f$. The elements of the small field $k$ use
$O(\log n)$ bits, so its curve can be enumerated. Multiples
of $Q$ can be found by following translations on the finite
list of rational points, or by direct iteration using
logarithmic space. The remaining curve, orbit and norm checks
of \cref{cor:verify} are products, comparisons and field powers
of the preceding kind. No integer factorization of $M$ enters
these checks.

We give an explicit way to choose a root of $f$ in $F_0$.
It avoids a serial sequence of factor splits. In
$\mathcal A=F_0[X]/(f)$ form the $n$ elements
\[
        T_i=\sum_{j=0}^{n-1} (\theta^i X)^{2^j}
                          \qquad (0\le i<n).
\]
Here $\theta$ is the power-basis element of $F_0$. Evaluating
these elements at each root of $f$ gives an $n$-bit word.
Different roots give different words by nondegeneracy of
the trace pairing. Indeed the trace polynomial has degree
$2^{n-1}$, so the trace is nonzero on at least one element,
and multiplication by a nonzero difference is bijective.

Choose a binary field $k'$ of size strictly between $n^3$ and
$4n^3$ by exhaustive tests on logarithmic-length polynomials.
For $t\in k'$ the map from words to $k'$ given by
$\sum_i v_i t^i$ is binary linear. Some $t$ separates all
the words, since each pair collides for at most $n-1$ values.
Try every $t$ and every output $b'\in k'$. For each coordinate
of this map take the corresponding binary combination $H_j$
of the $T_i$. In $\mathcal A$ put
\[
           P=\prod_j (1+H_j+b'_j),\qquad b'_j\in\F_2 .
\]
On roots of $f$ it is the indicator of that output. For a
singleton fiber $P\ne0$ and $XP=\alpha P$, where $\alpha$
is the selected root, since $f$ splits with distinct roots.
Use any nonzero coefficient of $P$ to read the candidate
$\alpha$ by division. Check $f(\alpha)=0$ and take the first
successful candidate in a fixed order. This process depends
only on $f$ and the table.

Evaluation at $\alpha$ embeds the entire input field into
$F_0$, and one binary linear solve expresses the certified
generator in powers of $\alpha$. It gives the required
$\gamma_f$.

\subsection{The two coordinates}

\begin{proof}[Proof of \cref{thm:parallel}]
Use the presentation and the preprocessing in \cref{sec:online}
and the certificate of \cref{cor:verify}. Bounded degrees
$n<4$ are immediate. For a target $w$ in the chosen copy
of $F_0$ form all $w^{b_j}$ and their conjugates to obtain
the values on $S$. The exponent in the recovery problem is
$x=(N/M)\chi(w)$. Use the full homogeneous systems
\eqref{eq:online-system}, one for each required power of two
of the values. They are independent. The numerator bases and
denominators displayed before \eqref{eq:online-algebra} give
the entries by field products, evaluations and powers. Expand
each equation in $J$ and each unknown in $k$ in binary bases
and select any nonzero kernel vector as above.

Read the required orders by Taylor expansion through $2ds$,
as at the end of \cref{sec:online}. The equation for each
vertical series coefficient $b_j$, $j>0$, is a linear equation
in binary coordinates, since $b_{j/2}\mapsto b_{j/2}^2$ is
linear and all multipliers are known. The system is triangular
with invertible diagonal. Use one solve and then products of
truncated series to get every coefficient of the numerator.
The denominator is a unit at each point in question. Select
the first nonzero coefficient.

The rounding operations for the cyclic word involve only
logarithmic-length integers. In particular $|y_h|<1$ gives
$|c_h|\le3$. To sum the resulting small signed
coefficients times powers of two, one may accumulate positive
and negative parts separately with logarithmic-length carries.
Reduction modulo $2^{\ell d}-1$ and taking the canonical
representative use a constant number of comparisons and
subtractions with logarithmic workspace. Finally,
$N/M=1+2^n+\cdots+2^{(\ell-1)n}$ because $d=n$ here. Thus
the low $n$ bits of $x$ are already $\chi(w)$.
Applying this construction to $g$ and $h$ completes the proof.
\end{proof}

\subsection{Which integer task remains}

For $M=2^n-1$ define the congruence problem on $a,b\in[0,M)$
to return $M/\gcd(a,M)$ and the least nonnegative solution of
$aX=b\bmod M$, or a failure flag in place of that solution.
\Cref{thm:parallel} gives a single-call reduction of the
arbitrary-base problem to this integer problem. Conversely,
use the field $F_0$ and certified generator $\gamma$ from the
table and give the field problem the pair
$(\gamma^a,\gamma^b)$. The returned period and answer are
exactly the required ones. Powers use the same parity
computation. Thus both reductions have polynomial-time
preparable $O(n^2)$-bit tables. The field computation before
the congruence also works as a uniform table verifier.

\begin{corollary}\label[corollary]{cor:inverse}
With unrestricted $O(n^2)$-bit advice per degree, the arbitrary-base
problem is equivalent under single-call $\mathrm{NC}^2$ reductions
to inversion of a unit modulo $2^n-1$. With the same advice the
order and the decision whether a logarithm exists need no
inversion call.
\end{corollary}
\begin{proof}
For this corollary only, include in the advice the prime powers
$p^e\parallel M$ and their CRT idempotents $E_p$, equal to $1$
modulo $p^e$ and $0$ at all other components. This fits in
$O(n^2)$ bits. We may also list each $p^i$, $1\le i\le e$, since
$\sum e\le n$. Test divisibility by all these powers to find
$r=\gcd(a,M)$ by multiplying the largest contributing powers.
Products and integer division are available in uniform
constant-depth threshold circuits~\cite{HAB}, hence within
the stated bound. Return the period $D=M/r$ and fail if $r$
does not divide $b$. If $D=1$ and the test passes, return zero.

For $D>1$ and $r\mid b$, put
\[
       z=a/r,\qquad u=z+(1-z)\sum_{p\nmid D} E_p \pmod M .
\]
For each prime dividing $D$ we have $p\nmid z$, and $u$ equals
$z$ on that full prime-power component of $M$. On every other
component $u=1$. Thus $u$ is a unit and $u\equiv z\bmod D$.
A single inverse modulo $M$ gives
$X=[(b/r)u^{-1}]_D$.

Conversely a unit $u$ gives a full-order base $\gamma^u$.
Its logarithm problem with target $\gamma$ returns the inverse
of $u$. Handle $n=1$ directly. This proves both directions.
\end{proof}

The extra advice in \cref{cor:inverse} is a nonuniform choice.
We have not used a polynomial-time method for factoring $M$.
In particular this corollary gives no unconditional parallel
algorithm for the remaining modular inverse.

\section{A faster randomized algorithm in small space}\label{sec:fold}

We can improve the randomized bound while reducing the space
to nearly the number of columns in the circle matrix. The
following argument needs no fast matrix multiplication.

\begin{theorem}\label{thm:fold}
There is a uniform Las Vegas algorithm for \cref{thm:main}
using $n^{8+o(1)}$ expected bit time and $n^{4+o(1)}$ working
bits on a fixed number of tapes. The same bounds suffice for
preparing the full table of \cref{thm:table} at the parameters
used in this section.
\end{theorem}

Here is the idea. The rational comparison of
\cref{lem:rational-lift} lets us solve just one square system
of order $c=\Theta(q^2)$ over the rationals. We will read the
answer one binary digit at a time, using $c^{1+o(1)}$ such
steps. Each step needs one integer matrix-vector product.
The relevant matrix has $c^{3/2+o(1)}$ original rows before
compression. We describe two tools to avoid even listing those
rows during a product.

\begin{enumerate}
\item An exact evaluation method for polynomial conditions
over a small field computes many sums in nearly the time needed
to read the input and write the output. A distance argument
keeps the total polynomial degrees manageable when lifting to
a power of two.
\item Random signed sums along affine lines preserve the rank
needed over odd residue fields. The signs and the output
indices are simple enough to include in the first method.
\end{enumerate}

\subsection{Parameters}

In this section $b,H$ are binary and relative degrees.
We write $Z$ for the point of order two formerly denoted by $b$
and $\langle Q\rangle$ for the kernel of $\varphi$.
Put $l_0=\lceil\log_2((32d)^2)\rceil$ for $d=2n$ and take
\[
 b=\max(2,\lfloor(\log_2 l_0)/3\rfloor),\quad a=2^b,\quad
 H=2\left\lceil l_0/(2b)\right\rceil,\quad l=bH .
\]
Let $q=a^H=2^l$ and $s=2^{l/2}$. Thus $s\ge32d$,
$q=\widetilde O(n^2)$, $a=\Theta(l^{1/3})$ and
$H=\Theta(l/\log l)$. We use $k_0=\F_a$ inside $k=\F_q$.
We take full small prime powers through $q^3$ in place of $2q$.
All unit and divisibility arguments of \cref{sec:parameters}
still apply. If $L=1$ we need only the small components.
Any bounded list of exceptional degrees can use enumeration.

\subsection{Exact sums defined by polynomial conditions}

\begin{lemma}\label[lemma]{lem:coded}
Let $x,y,t$ be lists of coordinates over $k_0$, of total
length $O(H)$. The lengths of $x$ and $y$ are each at most
$2H+o(H)$. Let $P_j(x,y,t)$ be $O(H)$ polynomials over $k_0$
of bounded total degree, and let $v$ be an integer array on
the $x$ coordinates with entries of $O(l)$ bits. All the sums
\[
        w(y)=\sum_{x,t} v(x)\,[P_j(x,y,t)=0\text{ for all }j]
\]
can be computed exactly in deterministic $q^{2+o(1)}$ bit time
and working bits. The same holds with an extra sign
$(-1)^{\Tr_{k_0/\F_2}\theta(x,y,t)}$ for any polynomial $\theta$ of
bounded total degree.
\end{lemma}
\begin{proof}
For a sign use
\[
   (-1)^{\Tr_{k_0/\F_2}\theta}
        =\#\{z\in k_0:z^2+z=\theta\}-1
\]
and subtract two unsigned sums. Choose $\tau=O(l)$ large enough
that every unsigned-transform result with signed input is
strictly between $-2^{\tau-1}$ and $2^{\tau-1}$. For example
multiply the largest absolute input by the number of $(x,t)$
and use two more bits than its bit length. We work in
\[
       S=(\Z/2^\tau\Z)[T]/(\widetilde f)
\]
where $\widetilde f$ is a monic lift of a degree-$b$ binary
polynomial defining $k_0$. The constant ring embeds, reduction
modulo 2 gives $k_0$, and each operation takes
$\operatorname{poly}(l)$ bit time.

Let $\langle z\rangle$ be the multiplicative lift of a nonzero
$z\in k_0$. One construction takes an arbitrary lift $z_0$ to
$z_0^{2^{b\tau}}$. Its reduction is $z$ and its $(a-1)$st power
is 1, since $z_0^{a-1}\in1+2S$ and each squaring adds at least
one bit of precision. Uniqueness follows by dividing two lifts.
Their ratio is in $1+2S$, a group of power-of-two exponent.
Put $\langle0\rangle=0$.

\smallskip\noindent
\textbf{Encoding simultaneous tests.}
For $m_0$ conditions, regard their values as the coefficients
of a polynomial of degree less than $m_0$ over $\F_{a^6}$.
Evaluate it at $m_0+H$ distinct points of that field, possible
for all sufficiently large $l$, and write each result in six
$k_0$ coordinates. If any input value is nonzero, at least
$H$ of the new coordinates are nonzero by the polynomial root
bound. Conversely, all the new coordinates are zero when all
conditions hold. Denote these new polynomials by $B_1,\ldots,B_m$.
This elementary evaluation code has $m=O(H)$ and preserves
the degree bound. The field of relative degree six can itself be constructed
by trial in $\operatorname{poly}(l)$ time.

Write $X=(x,y,t)$. From each $B_j$ form $B_{ji}$ by raising
its coefficients to $2^i$ in $k_0$ and lifting them arbitrarily
to $S$. Define
\[
    Z_j(X)=\prod_{i=0}^{b-1}B_{ji}(X^{2^i}),\qquad
    r=\lceil\tau/H\rceil,\qquad p=\lceil\tau/b\rceil .
\]
Powers of a list apply to each coordinate. At lifted arguments
$Z_j$ reduces to $B_j^{a-1}$. Moreover when $B_j$ vanishes,
\emph{every} factor of $Z_j$ reduces to zero, so $Z_j\in2^b S$.
Consequently the following expression is exactly the required
indicator in $S$.
\begin{equation}\label{eq:coded-mask}
 \prod_{j=1}^{m}(1-Z_j)^r
       \sum_{\substack{\nu_j\ge0\\\sum_j\nu_j<p}}
          \prod_{j=1}^m\binom{r+\nu_j-1}{\nu_j} Z_j^{\nu_j}.
\end{equation}
On failure at least $H$ factors $1-Z_j$ are even and
$rH\ge\tau$. On success the sum is the inverse of the product,
since all terms of total degree at least $p$ in the $Z_j$
vanish. This proves the formula in both cases.

Expand each power $(1-Z_j)^r$ by a single binomial expansion.
There are at most
\[
            (r+1)^m\binom{m+p}{m}=q^{o(1)}
\]
terms in all, using $r=O(b)$ and $p=O(H)$. In each term the
sum of the $Z_j$ exponents is $O(l)$. Apart from a scalar, the
term is therefore
\begin{equation}\label{eq:coded-layers}
              \prod_{i=0}^{b-1} C_i(X^{2^i}),
              \qquad \deg C_i\le D=O(l).
\end{equation}
In $u=O(H)$ variables even the full list of coefficients of
each $C_i$ has length at most
$\binom{D+u}{u}=\exp(O(H\log(2+b)))=q^{o(1)}$.
Enumerate nonnegative exponent lists recursively by the
remaining total degree budget. Ordinary polynomial products
and coefficient joins on these lists cost $q^{o(1)}$ bit
time and space. The same enumeration works for the
carry vectors used below.

\smallskip\noindent
\textbf{Converting values to powers.}
Partition the arguments by the set of coordinates that are
zero, using $2^{O(H)}=q^{o(1)}$ cases. Substitute zero for
those coordinates and now let $X$ run over nonzero entries.
For the input array compute all power sums
\[
                \widehat v(e)=\sum_x v(x)\langle x\rangle^e,
       \qquad 0\le e_j<a-1,
\]
with multi-index notation. Apply the one-coordinate power
matrices in succession. Even ordinary dense multiplication
by these matrices costs just $\operatorname{poly}(l)$ per
entry per axis. A monomial of \eqref{eq:coded-layers} with
exponent vector equal to $(e,f,g)$ modulo $a-1$ contributes
$\widehat v(e)\langle y\rangle^f$ times its coefficient and
$\sum_t\langle t\rangle^g$. The last factor is zero unless
every index of $g$ is zero, in which case it equals
$(a-1)^{\#t}$ for the nonzero internal coordinates. Indeed,
a multiplicative generator gives a geometric series whose
denominator is a unit whenever its reduction is nonzero.
Summing on the output indices $f$ is another sequence of
one-coordinate power matrices.

\smallskip\noindent
\textbf{Computing the intervening linear map.}
It remains to sum the coefficients with prescribed residue
indices while applying them to $\widehat v$. For a monomial
path in \eqref{eq:coded-layers}, let $\alpha_i$ be the vector of
exponents chosen in $C_i$ and $z_i$ the vector of $i$th bits of
$(e,f,0)$. Use nonnegative integer carries $s_i$ satisfying
\[
       \alpha_i+s_i=z_i+2s_{i+1},\qquad s_b=s_0,\qquad
                         \|s_i\|_1\le D .
\]
In one coordinate the cyclic equations give
\[
              \sum_i2^i(\alpha_i-z_i)=(2^b-1)s_0 .
\]
Conversely, for the least residue on the left before subtraction,
the quotient $s_0$ is nonnegative and unique. Ordinary binary
addition starting with it produces the prescribed bits and closes
the carry cycle. The initial vector has 1-norm at most $D$ by
summing the quotients, since $\|\alpha_i\|_1\le D$. The recurrence
preserves this bound. Thus only $\binom{D+u}{u}=q^{o(1)}$ possible
carry vectors are needed. In any one coordinate, an all-ones bit string is the duplicate
representative of zero. Fill an input slot with zero if any
coordinate has this form. Discard such output slots. For the internal indices use only
the all-zero bits.

Fix $s_0$. Process the $b$ positions from low to high, retaining
the current carry, the output bits already produced and the input
bits still to be read. At a step consume the next input bits,
try all new output bits and next carries, and multiply by the
coefficient of $X^{z_i+2s_{i+1}-s_i}$ in $C_i$, taking an absent
coefficient as zero. Add records with equal new indices. At the
end retain only $s_b=s_0$. This implements the desired sum by
distributivity, counting each monomial path once.

If the input and output dimensions are $d_x,d_y$, after $i$
steps there are at most
$2^{(b-i)d_x+i d_y}\le q^{2+o(1)}$ index strings before
including the carry. The number of choices per transition, the
number of initial carries and all the other outer loops above
are $q^{o(1)}$. Records may be sorted and joined sequentially,
as in \cref{sec:records}. At each output the result lies in the
constant ring by \eqref{eq:coded-mask}. Take the signed integer
representative there. This gives the claimed exact values and
costs on a fixed number of tapes.
\end{proof}
\subsection{Signed sums that preserve column rank}

Let $\mathbb K$ be a field of characteristic different from two.
All vector spaces and ranks in this subsection are over $\mathbb K$.
Only the indices use the small binary field $k_0$. Write
$\psi(z)=(-1)^{\Tr_{k_0/\F_2}z}$.

\begin{lemma}\label[lemma]{lem:fold}
Let $\mathcal X=k_0^j$ have size $N_0=a^j$ with $j\ge1$.
Take $v\ne0$ uniformly in $\mathcal X$, $u$ uniformly in
$v^\perp$, and $\lambda$ independently uniformly in $k_0$.
Choose a linear complement of $k_0v$ and identify it with
$k_0^{j-1}$. For $z$ in this complement, put
\[
             (Pf)(z)=\sum_{t\in k_0}
                       \psi(t(\lambda+u\cdot z)) f(z+tv) .
\]
For any fixed $r$-dimensional $V\subseteq\mathbb K^{\mathcal X}$,
\[
       \mathbf E\big(r-\dim PV\big)
                   \le 10a r (r/N_0)^{1/(a-1)} .
\]
\end{lemma}
\begin{proof}
Put $\mathcal E=\mathbb K^{\mathcal X}$,
$\mathcal Y=\mathcal X\oplus\mathcal X$. For
$x=(v,u)\in\mathcal Y$ use the signed translation
\[
              (g_x f)(z)=\psi(u\cdot z) f(z+v).
\]
Then $g_x g_y=\pm g_{x+y}$, hence $g_xg_y A=g_{x+y} A$ on
subspaces. Initially sample $x$ uniformly on all of
$\mathcal Y$, without restrictions.

First, for any two subspaces $A,B$,
\begin{equation}\label{eq:fold-intersection}
     \mathbf E_x\dim(A\cap g_x B)\le\frac{\dim A\dim B}{N_0}.
\end{equation}
For fixed $B$ let $f(A)$ be the left side. This function is
supermodular, meaning
$f(A)+f(A')\le f(A+A')+f(A\cap A')$. Indeed for any fixed $W$
the sum of $A\cap W$ and $A'\cap W$ lies in $(A+A')\cap W$.
We also have $f(g_y A)=f(A)$. Among nonzero $A$ maximize
$f(A)/\dim A$, which takes only finitely many values.
The dimension identity and supermodularity show that the sum
of two maximizers is a maximizer. Thus there is a unique largest
one, invariant under all the $g_y$. Linear combinations of the
sign operators $g_{(0,u)}$ include each single-coordinate projection
by character orthogonality, since $N_0$ is invertible. Translations
act transitively, so the largest maximizer is $\mathcal E$.
Evaluating there proves \eqref{eq:fold-intersection}.

To deal with one common direction for all $a$ translates,
consider a family $\mathcal U=(U_t)_{t\in k_0}$ of subspaces
and define
\[
   \Phi(\mathcal U)=\mathbf E_x\left(
           \sum_t\dim U_t-\dim\sum_tg_{tx}U_t\right).
\]
This is jointly supermodular for componentwise sum and
intersection. For fixed $x$ the expression is the intersection
dimension of $\bigoplus U_t$ with the kernel of the fixed map
$(w_t)\mapsto\sum_t g_{tx}w_t$. Choose a label $i\in k_0$.
Set $U'_t=g_{(t-i)y}U_t$ for any $y\in\mathcal Y$. Then
$\Phi(\mathcal U')=\Phi(\mathcal U)$ by replacing $x$ by $x+y$
and factoring out $g_{-iy}$ on subspaces. In particular,
\[
  2\Phi(\mathcal U)\le\Phi(\mathcal U+\mathcal U')
                              +\Phi(\mathcal U\cap\mathcal U').
\]
The $i$th component stays fixed. In any kernel relation that
component is determined by all the others. Thus the last term
is at most $\sum_{t\ne i}\dim(U_t\cap g_{(t-i)y} U_t)$.
For uniform $y$, each $(t-i)y$ with $t\ne i$ is uniform.
By \eqref{eq:fold-intersection} there is a common $y$ making
this bound at most $\sum_{t\ne i}(\dim U_t)^2/N_0$.

Start with $U_t=V$ for every $t$, replace $\mathcal U$ with
$\mathcal U+\mathcal U'$ at each step using such a $y$,
and cycle through all $a$ choices of $i$. Let $\Phi_s$ and
$R_s$ denote the resulting value of $\Phi$ and the largest
component dimension after $s$ steps. Every component at most
doubles and stays fixed once per cycle, giving
\[
 R_s\le r\,2^{s-\lfloor s/a\rfloor},\qquad
 \Phi_s\le \tfrac12\Phi_{s+1}+\frac{a-1}{2N_0}R_s^2 .
\]
Assume $r>0$, the other case being immediate. Take
$m=\lfloor\log_2(N_0/r)/(a-1)\rfloor$. Iterate for $am$
steps and use $\Phi_{am}\le aR_{am}$. Since $a\ge4$,
\begin{align*}
 \frac{\Phi_0}{a}
 &\le r\,2^{-m}+
       \frac{(a-1)r^2}{2aN_0}
                 \sum_{s=0}^{am-1}2^{s-2\lfloor s/a\rfloor}\\
 &=r\,2^{-m}+
       \frac{(a-1)r^2}{2aN_0}
                (2^a-1)\frac{2^{(a-2)m}-1}{2^{a-2}-1}
 \ \le\ 5r(r/N_0)^{1/(a-1)} .
\end{align*}
For the last inequality use $(2^a-1)/(2^{a-2}-1)\le5$.

Now condition on $v\ne0$ and $u\cdot v=0$. This event has
probability $(1-1/N_0)/a\ge1/(2a)$. The operators $g_{tx}$
then represent the additive group of $k_0$. The maps
$P_\lambda=a^{-1}\sum_t\psi(t\lambda)g_{tx}$ are mutually
orthogonal idempotents summing to the identity. Fourier inversion
gives
\[
             \sum_{t\in k_0}g_{tx}V
                     =\bigoplus_{\lambda\in k_0}P_\lambda V .
\]
On each affine line parallel to $v$, a vector in the image
of $P_\lambda$ is determined by its value on the complement.
Consequently $\dim PV=\dim P_\lambda V$. The mean loss over
$\lambda$ is precisely $r-a^{-1}\dim\sum_tg_{tx}V$.
This last expression is nonnegative for every $x$, with
unconditional mean $\Phi_0/a$. Dividing its upper bound by
the probability of the conditioning event proves the lemma.
\end{proof}

\begin{corollary}\label[corollary]{cor:stack-fold}
For an array indexed by at most $6H$ coordinates over $k_0$,
there is a random integer matrix $S_*$ with $q^{2+o(1)}$ rows
which is injective on any fixed subspace of dimension
$r\le c\le 2q^2$ over $\mathbb K$ with probability
$1-O(q^{-6})$. The matrix stacks $O(l)$ blocks. Each block has
one nonzero entry per column $x$, at row $Jx$ with sign
$\psi(\theta(x))$, for a $k_0$-linear map $J$ and a polynomial $\theta$
of degree at most two.
\end{corollary}
\begin{proof}
Apply \cref{lem:fold} successively, stopping when the number
of coordinates reaches the least nonnegative integer $d_*$ with
\[
              a^{d_*}\ge c(240aH)^{a-1}.
\]
If already at or below $d_*$ use the identity. We have
$d_*\le2H+o(H)$. Each step, conditional on the earlier choices,
loses at most an expected fraction $1/(24H)$ of the current
dimension. Thus the total expected loss is at most $r/4$.
Each column follows a unique path through the linear projections
on the index sets. The eliminated line coordinate and the
representative $z$ are linear functions of the original index.
The signs therefore multiply to the indicated quadratic phase.

Stack $5l$ independent copies of the whole sequence. Conditional
on the previous blocks, apply the same estimate to their
remaining kernel inside $V$. Its final expected dimension is
at most $r4^{-5l}$. This bounds the failure probability.
To sample $v$ with a fixed budget of random bits, draw $10l$
candidates at each step, taking the first nonzero one and
using a fixed nonzero one if none succeeds. The exceptional
probability is at most $30lH\,4^{-10l}$. The conditional $u$
is sampled by solving one equation using a nonzero coordinate
of $v$. All parameters together use $\operatorname{poly}(l)$
random bits, padding unused choices.
\end{proof}

\subsection{Compressing the integer rows without listing them}

Use the small integer system $H_0$ of \cref{sec:randomized}.
The integer $c$ denotes the number of columns as there. Retain
the square part $B_0$. For the other rows use a padded array
$H_1$ with the following indexing. Let $A$ range over finite
points of $X(k)=T_1$, using two $k$ coordinates, and put
$r=2A$. Use the row \eqref{eq:integerized} for $r$ when $r\ne O$,
using its actual plane $H_r(D,E')$ and the scalar chain
indexed by $2r$ up to sign. Allow both signs of $r$.
The two pencil coordinates $D,E'$ are in $\Pj^1(k)$.
For each use one $k$ coordinate and a $k_0$ flag for infinity,
setting the coordinate to zero in that case. Set all invalid
rows to zero. This gives $4H+2$ coordinates over $k_0$.
Every $r\in T_0\setminus\{O\}$ occurs, since $2T_1=T_0$.
Each such $r$ has two finite preimages $A$.
Changing the sign of $r$ just exchanges the two pencils,
$M_{-r}(D,E')=M_r(E',D)$ as row vectors. The special pairs
are also closed under exchange, by $t\mapsto\sigma t+R_*$.
Thus each original grid constraint has four labeled copies.
All copies are retained during compression.

Take $S_*$ from \cref{cor:stack-fold} and form implicitly
\[
                            K=\begin{pmatrix}B_0\\ S_* H_1\end{pmatrix}.
\]
We claim that a product of $K$ with a binary column can be
computed over the integers in $q^{2+o(1)}$ bit time and space.
All output entries have $O(l)$ bits. The same assertion holds
for the transpose and for inputs with $O(l)$-bit entries.

\smallskip\noindent
\textbf{Field conditions.}
Use fixed $k_0$ bases of $k$ and $k_2$. A bounded number of
field operations, equality tests and branches in these fields
can be expressed by $O(H)$ equations of bounded total degree
over $k_0$ with $O(H)$ internal coordinates and unique witnesses.
Indeed multiplication is bilinear in the coordinates.
To take a reciprocal with a zero case, use
\[
        \epsilon^2=\epsilon,\quad z\epsilon=0,\quad
                  zv=1-\epsilon,\quad \epsilon v=0.
\]
This uniquely records both the test and the reciprocal, set to
zero at zero. Frobenius over $k$ on $k_2$ is $k_0$-linear.
The group law, projective coordinates and all infinity cases
can therefore be used in these equations. Fix all unused registers
to zero in each branch, or handle finitely many disjoint charts
separately.

The bases and multiplication tables are inexpensive. Construct
the small fields by enumeration as in \cref{sec:cost}. Find the
image of a defining root of $k_0$ in $k$ by search. A generator
of $k^\times$ can be found by enumeration, factoring the small
integer $q-1$ by trial division. Its first $H$ powers starting
with 1 give a relative basis, since the generator is in no proper
subfield. Change of coordinates uses binary linear algebra of
dimension $O(l)$. Extend the basis to the quadratic tower.
This also gives the fixed linear maps used in the equations.

\smallskip\noindent
\textbf{The varying plane.}
In the following, use the horizontal choice of
\cref{sec:transfer} and the ordinary model of $X$ over $k$.
For the $k$-rational quadric in \eqref{eq:embed} take a rational
basis of ambient coordinates, for example the coordinates
\[
  1,\quad x+x^q,\quad z x+z^q x^q,\quad x^{q+1}
                    \qquad (z\in k_2\setminus k)
\]
at a finite label $x$, with the last coordinate alone at infinity.
Select five points of $\jmath(T_1)$ forming a projective frame.
First choose four independent lifts. Each of the four coordinate
planes in this basis meets the quartic in at most four points,
so one can choose a fifth point outside all four planes since
$|T_1|>16$.

At a variable $r$, the images of these five points under
$F_r$ in \eqref{eq:linear-matrix} are known projectively from
the five products $\ell(t+r)\otimes\ell(t-r)$.
The pencil $v$ and its vanishing forms are found by the
degree-two maps in \cref{sec:circles}. In particular, for
$p$ in the cubic model the pencil label is the line through
$p,-Z$, using the tangent if $p=-Z$. These constructions use
a bounded number of operations, including the change between
the twisted and untwisted models. The five images form a frame
because $F_r$ is an isomorphism. Express the fifth point in
the first four on each side. Scaling the first four images by
the ratios of the two lists of nonzero coordinates gives $F_r$
up to scale. More explicitly, write $P,V$ for the matrices
of the first four source and image columns, $p_5,v_5$ for
the fifth lifts and $e=P^{-1}p_5$. Use
$V\diag((V^{-1}v_5)_i/e_i)P^{-1}$. This is constant-size
linear algebra.
Hence the test
\[
                     D^{\mathsf T}F_r(x)E'=0
\]
has the required field description for every valid $r$ and $x$.

\smallskip\noindent
\textbf{Point and scalar contributions.}
For each block of $S_*$ use the full row index
$\zeta=(A,D,E')$ as \emph{internal} coordinates of
\cref{lem:coded}. In every sum enforce the valid point and flag
conditions, including the unique encoding of infinity. Add
the output condition $y=J\zeta$ and sign $\psi(\theta(\zeta))$
of \cref{cor:stack-fold}. For point coordinates the input
label $x\in\Pj^1(k_2)$ uses $2H+1$ coordinates, with a flag
as above. By \cref{lem:coded} the signed sums of the plane
indicators applied to all $p_Z(x)$ have the required cost.
Multiply by $\rho$. On a boundary column $z_t$ the unmodified
indicator is $I+J'-IJ'$ in the notation of
\eqref{eq:boundary-column}. Thus we must subtract $q(I+J')$.
For each of these two terms make the input an array indexed by
$t\in X(k)$, storing $p_Z(z_t)$ in ordinary point coordinates.
Allow one extra flag for $O$. Test $D=v(t+r)$ or $E'=v(t-r)$
in the signed sum. This gives exactly the correction, including
both terms at an intersection.

For the chains construct at each application a short array indexed by the
horizontal coordinate of $r$ on $X$ and a pencil coordinate
$D$, with entry $J_i(D)$ for $i=2r$ up to sign, as defined in
\eqref{eq:integerized}. This is well defined since $r,-r$
give the same chain. Form the array by enumerating
$\mathcal N$ and the indices $i$ and joining on the pencil
labels, in $\widetilde O(q^2)$ time and bits. Count both
summands even when their chain indices agree. It accounts for
the arbitrary lookups $j(t)$ without requiring a low-degree
formula for these indices. Read from this array in two signed
sums by equating the input coordinates with the horizontal
coordinate of $r$ and respectively $D$ or $E'$. Multiply the
sum by $-\rho$. On the special pairs the desired multiplier is
$-1$, so add back $q$ times the corresponding terms. There are
only $O(q^2)$ valid combinations of $A$ and a special pair,
and their contributions can be sorted directly by signed output
index.

Finally, $B_0$ consists of the short chains and $C_0$.
Use \eqref{eq:explicit-circle} and \cref{lem:coded} for the
ordinary transfer incidences. The coefficient $a$ of that
formula means $x_1(R_*)$. For each tangent plane add $q$
extra copies of its root to the transfer sum, before applying
the factor $-q$ of $C_0$. The rank-one bilinear form identifies
this root. There are at most $q^2+1$ such corrections. The
sparse correction lists and input arrays have $\widetilde O(q^2)$
records. Joining them with the compressed outputs takes
$q^{2+o(1)}$ bit time. To transpose, reverse
the short operations, accumulating all repetitions, and
interchange input and output lists in the integer sums. This proves the claim. No set of $q^3$ plane
rows needs to be stored.

\subsection{One small square system}

Let $b_*$ be the row count of $K$. Choose $b_*+c-1$ independent
uniform integers $t_i\in[0,q^3)$ and take a $c$-by-$b_*$ Toeplitz
matrix $U_{ij}=t_{j-i}$. Put
\[
                   A=B_0+2UK .
\]
All entries have magnitude $q^{O(1)}$, and $A\equiv I\bmod 2$.
Every row kills $x^*$ modulo $L$. A product of $A$ with a
binary vector costs $q^{2+o(1)}$ time and space. Indeed
multiplying by $U$ is one integer convolution. Use positive and
negative parts and base-$2$ slots of $O(l)$ bits to avoid
cross-slot carries, then apply integer multiplication~\cite{HH}.
All parameters used by a product can be retained for reuse.

\begin{lemma}\label[lemma]{lem:fold-module}
With probability $1-O(n/q)$ the rows of $A$ generate the row
module of $B_0,H_1$ over $\Z_{(\ell)}$ simultaneously for all
primes $\ell\mid L$.
\end{lemma}
\begin{proof}
Work at one such $\ell$. As in \cref{lem:random-module}, use a
basis of the free local row module $\mathcal M$ of rank $c$.
All reductions for this proof are in $\mathcal M/\ell\mathcal M$,
using coordinates in that basis. Apply \cref{cor:stack-fold}
over $\F_\ell$ to the column space of the coordinate matrix
of $H_1$. Injectivity preserves its rank and hence the entire
row space, since each new row is a linear combination. Thus the
coordinate matrix $\bar K$ of $K$ has rank $c$ except with
probability $O(q^{-6})$.

Conditional on this, the degree-$c$ homogeneous part of the
determinant of the new rows in these coordinates is
$2^c\det(U\bar K)$. This polynomial is nonzero. To see it,
give the variable $t_j$ weight $(c+j)^2$ and apply
Cauchy--Binet. For any row set $s_1<\cdots<s_c$ of $\bar K$ with
nonzero minor, the corresponding determinant of $U$ has unique
minimum weight term pairing $i$ with $s_i$. Indeed, uncrossing
any inversion strictly decreases the sum of the squares.
The greedy earliest independent rows of $\bar K$ have their
$i$th index at most $s_i$ for every such set. As $c+s_i-i>0$,
the greedy set gives the unique overall minimum. Its coefficient
is a nonzero minor. The determinant is consequently a nonzero
polynomial of degree $c$.

The sampling range has distinct residues since $\ell>q^3$.
The probability of a zero is at most $c/q^3\le2/q$ by the
polynomial root bound in several variables. For example, use
induction on the variables, first testing the leading coefficient
in the last variable and then applying the univariate bound.
A nonzero determinant gives a basis of the local row module.
Take the union bound over at most $n$ primes.
\end{proof}

\subsection{Two passes through the low-order bits}

Draw $y\in[0,q^3)^c$ independently and write $z=A^{-1}y$
over $\Q$. Under \cref{lem:fold-module}, every original row
takes integral values on $z$ locally at every prime of $L$.
By \cref{lem:rational-lift} the selected coordinates
\[
                    b_i=Lz_{i0}
\]
are integral at those primes and reduce to a common multiple
of $d_i^*$. As in \cref{sec:randomized}, the multiplier at
each prime is a nonzero linear functional of $y$ after
reduction. Indeed the integer input $Ax^*/L$, using any
integer lift of $x^*$, would give the true projection.
Thus, except with additional probability at most $n/q^3$,
the multiplier is a unit at every prime of $L$.

Let $\Delta$ be the least common denominator of the $b_i$.
It is odd and, on the row-module success event, coprime to $L$.
If $U_0\ge q^3$ bounds the absolute entries of $A$, take
\[
        B=cL(cU_0)^c,\qquad
        e=\lceil\log_2(16B^2)\rceil,\qquad P=2^e .
\]
For example one can use $U_0=3(q+1)^3(1+2q^3 b_*q^4a^2)$.
Indeed the padded array $H_1$ has $q^4a^2$ rows, the entries
of $B_0,H_1$ are bounded by $3(q+1)^3$, and $S_*$ has entries
$0,\pm1$. Cramer's rule bounds $\Delta$
and every $|\Delta b_i|$ by $B$ and also bounds the numerator
and denominator of any subset sum in lowest terms by $B$.
We have $e=\widetilde O(c)$.

For an integer multiplier $t$ equal to $L$ or to a product
specified below, compute the successive bit vectors $v_j$ of
$tz\bmod P$ by
\begin{equation}\label{eq:fold-carry}
    r_0=0,\qquad v_j=[r_j+t_j y]_2,\qquad
                r_{j+1}=(r_j+t_j y-A v_j)/2
                      \quad (0\le j<e),
\end{equation}
where $t_j$ are the bits of $t$ and the residues are
componentwise. The division is exact since $A\equiv I\bmod2$.
Multiplying by $2^j$ and summing gives
$A\sum 2^jv_j=ty\bmod P$. Each $r_j$ is bounded in maximum norm
by $\|y\|_\infty$ plus the largest absolute row sum of $A$.
Each step thus uses $q^{2+o(1)}$ bit time and space.

In the first pass set $t=L$. Accumulate only
$\lceil\log_2(q(1+\lceil\log_2 B\rceil))\rceil$ uniform independent
subset sums of the selected coordinates modulo $P$, using carries.
Each sum needs a short carry and an append-only stream of bits.
They can be interleaved by bit position and sorted at the end.
Recover the sums as rational numbers and take the least common
multiple $\Delta'$ of their denominators, exactly as in the
rational reconstruction argument of \cref{sec:randomized}.
Thus $\Delta'\mid\Delta$ and
$\Pr(\Delta'=\Delta)\ge1-1/q$. There are only $O(l)$ sums.
Ordinary long division and extended gcds use
$\widetilde O(c^2)$ bit time and $\widetilde O(c)$ bits.

In the second pass set $t=L\Delta'$. Retain, for each of the
$O(q)$ selected entries, the residue of its centered representative
modulo $L$. Add each successive bit times $2^j\bmod L$ and
subtract $P\bmod L$ if the high bit is one. This needs $O(qn)$
bits and $\widetilde O(qn)$ bit time per step. On success these
entries represent precisely $\Delta b_i$ modulo $L$, since
$|\Delta b_i|\le B<P/2$. The common scale remains a unit. Use these entries directly
in place of the $d_i$ in \eqref{eq:final-table}, with no further
factor of $L$. Use the candidate test of \cref{sec:randomized},
including its B\'ezout and power checks, and retry on failure.
Keep all B\'ezout coefficients reduced modulo $L$ throughout
since the tested group elements have $L$th power one. The test guarantees
a correct table on every accepting trial, whatever happened in
either pass. The total failure probability is $O(n/q)<1/2$
for sufficiently large $n$. Sample the folds, Toeplitz diagonals, $y$ and subsets
independently. The two passes use the same $A$ and $y$.
The random-bit budget is $\operatorname{poly}(l)$ for the folds,
$3l(b_*+2c-1)$ for the diagonals and $y$, and $O(ql)$ for the
subsets. The bounded-seed fallback of \cref{sec:randomized}
again gives termination on every random tape if required.

\subsection{Field and interpolation costs}

The field, group and geometric data used above can be prepared
in $\widetilde O(q^4)$ time and $\widetilde O(q^2)$ bits.
Use the enumeration in \cref{sec:records}, retaining just the
point labels, a projective frame, the short lists and special pairs.
The full incidence lists of that section are unnecessary.
The field construction in \cref{sec:cost} needs at most
$\widetilde O(n^8)$ bit time and $\widetilde O(n^4)$ bits,
with polylogarithmic changes in $q$ absorbed. Trial division
through $q^3$ uses $\widetilde O(nq^3)$ time since each divisor
has $O(l)$ bits. To find a small-prime digit in
\cref{sec:solution}, write $j=i+v\lceil\sqrt p\rceil$,
$i,v<\lceil\sqrt p\rceil$. Equate the baby powers indexed by
$i$ with the target multiplied by the inverse giant powers
indexed by $v$, by sorting both lists. Reduce a match modulo
$p$. Each list of length $O(\sqrt p)$ is generated by repeated
multiplication. Even schoolbook field products take only
$\widetilde O(n^2)$ each. At most $n$ digits give total
$\widetilde O(n^3 q^{3/2})$ time and
$\widetilde O(nq^{3/2})$ bits including the ordinary powers.

For the last two targets use the order estimates of
\cref{sec:interpolation} and the cyclic rounding argument of
\cref{sec:online}. Here we only need homogeneous solutions
of $D(z^s)=R(z)A(z)$ on $\Omega_C$ with the same degree
bounds. Both entries of a nonzero solution are nonzero by
$|\Omega_C|>ds$ and the nonzero multiplier. The estimates
\eqref{eq:short-estimates} hold unchanged, since their proof
does not use the normalization. Take $l$ rounds of successive
squaring and use the orders of $D$ with $e_0=4d+4$.
The multiplier in each round is still nonzero, and
$3(e_0+1)<s$. The rounding formula therefore recovers the
exponent. This avoids minimum-degree selection.

For the space bound, let $T(X)$ be the monic root polynomial
of $\Omega_C$ and let $R$ also denote the polynomial interpolating
the table, of degree below $\deg T$. Put $U=X^s$,
\[
          A(X)=\sum_{j<s}X^j a_j(U),\qquad
          D(Y)=\sum_{i\le d}Y^{is}d_i(Y).
\]
As in \cref{sec:online}, enforce the individual upper degrees
$\lfloor(ds-j)/s\rfloor$ and $\min(s-1,ds-is)$ respectively.
Since $X^q=X\bmod T$, solve
\[
       \sum_{i\le d} X^i d_i(U)-R(X)\sum_{j<s}X^j a_j(U)
                     = T(X)\sum_{j<s}X^j b_j(U),
                  \qquad \deg b_j<s.
\]
Indeed the left side has degree less than $\deg T+q$.
Grouping by degree modulo $s$ gives a polynomial matrix with
$s$ rows, $O(s)$ columns and degree at most $s+1$. Use the
shifted approximant basis at precision $4s$ as before, now
over $J$, taking ordinary numerical matrix products. A column
of shifted degree below $s$ exists and cannot consist solely
of quotient entries. This takes $\widetilde O(s^4)$ field
operations and $\widetilde O(s^3)$ field elements of storage,
using polynomial products, evaluation and interpolation as
in \cref{sec:online}. The field $k$ already contains more than
$8s+1$ distinct evaluation points. Even allowing
$\widetilde O(n^2)$ time per field operation suffices. Ordinary
interpolation of $R$ by successively adding one sample uses
$O(q^2)$ operations and $O(q)$ field elements. The multiplicities
in a polynomial of degree at most $ds$ can be read by successive
divisions by the distinct monic linear factors, also within
these costs. All operations can use sequential scans and sorting.

\begin{proof}[Conclusion of the proof of \cref{thm:fold}]
Each of the two passes has $\widetilde O(c)$ steps costing
$q^{2+o(1)}$ each, with $c=\Theta(q^2)$. The preparation,
rational reconstruction, final field operations and table
verification are within $q^{4+o(1)}$ time and $q^{2+o(1)}$
bits. Trial count has constant expectation. Since $q=n^{2+o(1)}$
the claimed bounds follow.
\end{proof}

\begin{corollary}\label[corollary]{cor:fold-advice}
One can prepare the $O(n^2)$-bit table and its generator in
\cref{thm:online,cor:verify} by a Las Vegas algorithm in
$n^{8+o(1)}$ expected bit time and $n^{4+o(1)}$ working bits.
\end{corollary}
\begin{proof}
Construct the orbit representatives and the field $F_0$ with
the original parameters of \cref{sec:online}, in particular
$d=n$. The enumerations can use the searches from
\cref{sec:records} with the restricted storage of \cref{sec:space}.
The binary linear algebra in the ambient field for constructing
$\theta$ has dimension $O(n\log n)$. These steps and the
$O(n)$ norms fit the bounds.

Use a single preparation of \cref{thm:fold}, now with $d=2n$,
and a common embedding of $F_0$ as before. For all $O(n)$
elements $B_j$ use the same large-component table, and for each
small component choose one full-order projection of a $B_j$
as in \cref{sec:online}. The last interpolation bound above is
$n^{6+o(1)}$ per element, as is the small-component bound.
Reuse the working storage and combine the coordinates to compute
the generator as in \cref{cor:verify}. The product of the
bounds for the number of targets and for their individual costs
is smaller than the cost of preparation.
\end{proof}

\section{Products on selected rows}\label{sec:mixed}

Two deterministic improvements will use products with a prescribed
subset of the planes. In the small-space calculation the subset
changes after a row replacement. In the faster calculation we will
store an invertible minor by just its row and column indices and
some auxiliary matrices.

Use the parameters of \eqref{eq:params}, and in this section put
$Q=q^2$. An unweighted incidence row is the indicator that a
point of the nonsplit quadric lies in the plane, counting a
point of tangency just once.

\begin{lemma}\label[lemma]{lem:mixed}
Given $O(Q)$ planes over $k$, a product of the unweighted
incidence matrix or its transpose with a binary vector, over
the integers, takes $Q^{13/10+o(1)}$ bit time and
$\widetilde O(Q)$ working bits. Without fast matrix
multiplication the exponent $13/10$ can be replaced by $4/3$.
On one grid $M_r$, or for the transfer $C_0$, the ordinary
incidences take $\widetilde O(Q)$ bit time.
With inputs and outputs modulo a $\lambda$-bit integer,
the corresponding times are multiplied by
$\widetilde O(\lambda)$ and the space bound becomes
$\widetilde O(Q\lambda)$. The weights, boundary corrections
and scalar positions of the grid or transfer can then be
included when their denominators are units.
\end{lemma}

We will give a proof with short polynomial expansions and
small auxiliary primes. The calculation uses the same
multiplicative lift and carry rule as the signed sums of
\cref{sec:fold}. The new feature is that the plane list can be
arbitrary. Each entry of the list has three parameters over
the base field, while a point of the quadric has only two.

\subsection{The incidence indicator}

Write $q=2^\ell$, $K=\F_{q^2}$. For finite points write the
plane condition as
\[
 B=cX\bar X+uX+\bar u\bar X+w=0,\qquad
     X\in K,\quad c,w\in k,\quad u\in K.
\]
Here a bar means $q$th powering. Divide by $c$ if $c\ne0$,
so that $c$ is now $0$ or $1$. We treat these two cases
separately. The row parameters in each case are $u,\bar u,w$.
A point at infinity just tests $c=0$.

On a single grid use instead
$D^{\mathsf T}F_r(X)E'$ from \cref{sec:secants}, with the
two pencil coordinates in $k$. In affine charts the condition
has degree at most one in each of $X,\bar X,D,E'$ separately
and takes values in $k$. Indeed the quadric coordinates can be
taken to be
\[
            1,\quad X+\bar X,\quad \xi X+\bar\xi\bar X,
                  \quad X\bar X,\qquad \xi\in K\setminus k .
\]
The two middle coordinates are obtained by a nonsingular
change of basis. The transfer in \eqref{eq:explicit-circle}
has the same property with outputs $Y,\bar Y$.
Use a bounded number of additional charts for zero and
infinite values, fixing the corresponding parameters.
The coefficients for a grid can be retained after the
constant-size construction in \cref{sec:fold}. They can
also be recovered by imposing the projective identities
of \eqref{eq:linear-matrix} at nine distinct rational
curve points. The exterior product of a proposed and the
true image has degree eight on the curve, hence vanishes
identically if it vanishes there. The true map has no base
point, so the proportionality factor is regular on the
whole curve and constant. The curve spans the ambient space.

Choose $\tau=3\ell+O(1)$ with $2^\tau$ strictly larger than
the number of rows and columns. Use
\[
           \mathcal R=(\Z/2^\tau\Z)[T]/(f)
\]
for a monic integral lift $f$ of a binary defining polynomial
of $K$ of degree $2\ell$. Denote the multiplicative lift by
$[x]$. It can be computed by $2\ell\lceil\tau/(2\ell)\rceil$
squarings of any representative, since each squaring increases
the precision of agreement by at least one bit, and the final
residue is $x$. A primitive element of $K$ and the change of
basis can be obtained in $\widetilde O(Q)$ time by trial
division of $Q-1$, enumeration and small binary linear systems.

Let $B_j$ denote the same expression with coefficients and
variables lifted individually and raised to $2^j$. Then
$Z=\prod_{j=0}^{\ell-1}B_j$ reduces to $B^{q-1}$ in $K$,
which is zero or one since $B$ takes values in $k$. The
indicator of $B=0$ is exactly
\[
       1-\sum_{h=\tau}^{2\tau-1}
                   \binom{2\tau-1}{h} Z^h(1-Z)^{2\tau-1-h}
                 \quad\text{in }\mathcal R .
\]
If $Z$ is even the displayed sum vanishes. Otherwise the
omitted terms of the full binomial expansion vanish. It
suffices to handle $\prod_j B_j^v$ for one $0\le v<2\tau$
at a time. At the end the sums are integer counts in the
constant ring, with no ambiguity by the choice of $\tau$.
Internal contributions need not be constant elements.

\subsection{One grid or the transfer}

First transform the input to power sums
$\sum_{x\in K^\times}p_x[x]^a$ for $0\le a<Q-1$.
A matrix with entries $\zeta^{ij}$ for a multiplicatively
lifted generator of order $N_0=q-1$ or $Q-1$ acts by a
single cyclic convolution and two diagonal scalings, since
\[
              ij=\binom{i+j}{2}-\binom i2-\binom j2
\]
and $\binom{i}2\bmod N_0$ has period $N_0$. The convolution
uses $\widetilde O(N_0)$ bit time by packing the coefficients
of $T^i$ at location $j$ in slots $4\ell j+i$ in two integers.
A slot of $2\tau+\lceil\log_2(2\ell N_0+1)\rceil+2$ bits
suffices. After multiplication, unpack and reduce in
$\mathcal R$ and cyclically in the outer index.
Use the analogous power matrices at the output.

For each $j$ expand the constant number of terms of $B_j$
to power $v$ in the lifted variables before the exponent
shift by $2^j$. Each individual exponent $e_j$ lies in
$[0,v]$. This uses polynomial time in $\ell$ by combining
like terms at every multiplication. Join the low and high
halves of the exponent of $[x]$, using $\ell$ positions for
$X$ and the next $\ell$ for $\bar X$. This gives one chain
of length $2\ell$. Do the same on the transfer output.
The two grid variables instead have separate chains of
length $\ell$. In each chain of length $r$ impose
\[
        e_j+c_j=\epsilon_j+2c_{j+1},\qquad c_r=c_0,\quad
        0\le c_j\le v,\quad \epsilon_j\in\{0,1\}.
\]
Here $c_j$ denotes a carry. Exclude the all-ones word separately
on each chain. The unique allowed word gives the least residue
of $\sum 2^j e_j$ modulo $2^r-1$. Indeed the initial carry is
the quotient, at most $v$, and ordinary addition starting with
it gives that word and the same final carry.

Read the corresponding two input bits at each step and produce
the two output bits, retaining only the unread input bits,
the written output bits and the carries. For the two halves
of one chain retain the initial and middle carries to verify
both joins at the end. The all-ones condition can be tracked
by flags, or the corresponding input can be zeroed and the
output discarded. There are at most $2\ell$ data bits and
only polynomially many states and transitions in $\ell$.
The updates multiply by the expansion coefficients and add at
equal indices by sorting. Thus all steps together take
$\widetilde O(Q)$ bit time. Transposing reverses the linear
steps and the direction of the power sums.

\subsection{An arbitrary list of planes}

For selected planes retain the input carry chains only.
There is no requirement on the distribution of the parameters.
We give details because a direct expansion in all three
parameters would have about $q^3$ coefficients.

\smallskip\noindent
\textbf{Short products.}
Cut the $\ell$ steps into successive intervals of length at
most $l=\lceil\sqrt\ell\rceil$ and write $H=2^l$.
Use full lengths except at a bounded number of specified
cuts. Fix the states at all interval boundaries. There are
only $\exp(O(\sqrt\ell\log\ell))=Q^{o(1)}$ choices. For the
interval starting at step $j$, the three variables become
\[
          [u]^{2^j},\qquad [\bar u]^{2^j},\qquad [w]^{2^j}.
\]
For fixed boundary states and fixed input bits of this
interval its contribution is a polynomial in these variables
of individual degrees at most $v(H-1)$. The factor $2^j$
has been absorbed in the three variables. One can tabulate
all such polynomials in $Q^{o(1)}$ time by the preceding
carry computation, merging terms with equal exponents. The
number of choices of the input bits of one interval is at
most $H^2$.

With $J_0=O(\sqrt\ell)$ intervals, the required linear map
for a fixed choice of boundary states has entries
\begin{equation}\label{eq:short-product}
       T_{i,h}=\prod_{\nu=1}^{J_0}
                  B_\nu(h_\nu,\xi_{i,\nu}).
\end{equation}
Here $i$ is a row index, $h$ an input power sum index with
a fixed permutation of its bits, $h_\nu$ the indicated
substring, and $\xi_{i,\nu}$ the triple just defined for
row $i$. We zero the all-ones input as before.

\smallskip\noindent
\textbf{Reduction to short keys.}
Make the substitutions defining $\xi_{i,\nu}$ inside
$\mathcal R$. Now take representatives in $\Z[T]$ for
these parameters, the polynomial coefficients and the input
vector. Each degree is below $2\ell$ and each coefficient
is in $[0,2^\tau)$. For the entire product and sum in
\eqref{eq:short-product} postpone reduction to the end.
This integer construction also works with the input on
the plane side, giving the transpose.

To see the bounds set $D=2\tau H$ and
$R=1+J_0(1+3D)$. Each expanded term involves at most $R$
representatives. Its degree is less than $2\ell R$, and the
sum of its coefficients is at most $(2\ell\,2^\tau)^R$.
At most $O(Q)(D+1)^{3J_0}$ terms contribute per output.
Thus the degrees and the coefficient bit lengths are below
a common $B_*=H\operatorname{poly}(\ell)$, with a sufficiently
large fixed polynomial. Use primes $B_*<p\le H\operatorname{poly}(\ell)$
whose product exceeds $2^{B_*}$. For instance the upper endpoint
$M_*=2\lceil4B_*\log_2(B_*+2)\rceil$ suffices for large $\ell$.
Indeed $\binom{M_*}{M_*/2}$ divides the least common multiple
of $1,\ldots,M_*$, by the prime power formula for factorials.
After discarding the repeated prime powers and the small primes
the logarithm of the product is at least
\[
 M_*-\log_2(M_*+1)-\sqrt{M_*}\log_2 M_*
                     -B_*\log_2 B_*>B_* .
\]

For each such prime use $B_*$ distinct specializations of $T$
over $\F_p$, interpolate in $T$, recover each integer coefficient
by the Chinese remainder theorem, and then reduce. The primes
can be found by trial division. There are $Q^{o(1)}$ specializations
in all, and the reconstruction per output has this cost too.
Each specialized triple is now in $\F_p^3$. We can even tabulate
all specialized local functions on all possible triples within
$Q^{o(1)}$ time. Only the specialized map will use fast
matrix multiplication.

\smallskip\noindent
\textbf{Three consecutive parts.}
Put cuts after $3\ell/5$ and $4\ell/5$ steps, up to rounding.
In one specialization let $g_i$ be the list of triples for the
first part in row $i$. Since $\log_2 p\le l+O(\log\ell)$, there
are at most
\[
          p^{3(3\ell/(5l)+O(1))}=Q^{9/10+o(1)}
\]
possible such keys. Partition $h$ into indices $a,b,c'$ in
these three parts, ranging over $Q^{3/5+o(1)}$, $Q^{1/5+o(1)}$
and $Q^{1/5+o(1)}$ values. Write the corresponding three
products in \eqref{eq:short-product} as
$A(g_i,a),B(i,b),C(i,c')$. On input $X$ compute
\[
 \begin{aligned}
          Y_{g,b,c'}&=\sum_a A(g,a)X_{a,b,c'},\\
          Z_{i,c'}&=\sum_b B(i,b)Y_{g_i,b,c'},\\
          U_i&=\sum_{c'} C(i,c')Z_{i,c'} .
 \end{aligned}
\]
For the first line process intervals one at a time, replacing
their input bits by triples. After $j$ steps at an interval
boundary there are at most
$2^{3j+O(\sqrt\ell\log\ell)}Q/2^{2j}$
records. They are updated by copying, multiplying by the
tabulated entries and adding at equal keys. This uses at most
$Q^{13/10+o(1)}$ time.

For the second line, sort by $g_i$ and split large groups
into batches of at most $\lceil Q^{1/10}\rceil$ rows.
The total number of batches is still $Q^{9/10+o(1)}$,
since there are $O(Q)$ rows. For each batch use matrix
multiplication with exponents $1/10,1/5,1/5$ relative to $Q$.
By \cite[Theorem 1.2]{AVZ} this takes $Q^{2/5+o(1)}$ time.
Use the uniform recursion of \cref{sec:records} with basic
dimension ratios $1:2:2$. The small prime exceeds the
polylogarithmic denominators in the formula search for all
sufficiently large $Q$. The powers in these ratios refer to
the sizes of blocks. Padding the last batch, constructing
the entries, and copying $Y$ once per batch fit the same
bound. The last line takes $Q^{6/5+o(1)}$ time. The transpose
uses these three operations in reverse, adding contributions
at the common keys before reversing the first line.

\smallskip\noindent
\textbf{Storage.}
Here are details to keep the space overhead polylogarithmic.
Work on one specialization and one set of boundary states at
a time. In the first part fix the triples for its first
\[
               \ell/5+C_*\sqrt\ell\log_2\ell
\]
steps up to rounding to an interval boundary, for a sufficiently
large constant $C_*$. Process each of the $Q^{3/10+o(1)}$
choices separately, scanning the original input and row list
for each choice. When the triples are fixed the first operations
only shrink the index set. In the remainder, after $j$ steps
the record bound for this choice is at most
\[
       Q\,2^{\,j-3(\ell/5+C_*\sqrt\ell\log_2\ell)
                                   +O(\sqrt\ell\log\ell)} .
\]
It is at most $Q$ since $j\le3\ell/5+O(1)$. Even during the
expansion of a single interval the extra factor is
$2^{O(\sqrt\ell)}$, absorbed by the same slack.

Take one middle batch at a time, rewinding just the matching
subarray of $Y$ when a group has several batches. The work
for any such batch is $o(Q)$. Accumulate the final result
sequentially, sorting into row order as needed. In the transposed
procedure sum the batch contributions for the current key before
moving to the next key. Reversing the first line has the same
intermediate sizes. Add the final vector for each fixed choice
to a length-$O(Q)$ accumulator. The scans for this schedule take
$Q^{13/10+o(1)}$ time.

To avoid storing $Q^{o(1)}$ specializations of an entire
vector for reconstruction, keep only a block of output positions
at a time. Bound the storage per position for the schoolbook
interpolation and CRT by a fixed polynomial in $B_*$ and the
largest prime. Divide the $O(Q)$ positions into that many
nearly equal blocks. Recomputing the specialized maps for each
block costs another $Q^{o(1)}$ factor, and the total storage
is $\widetilde O(Q)$.

For the version without fast matrix multiplication, use two
parts of lengths $2\ell/3,\ell/3$ up to rounding. In the first
line above the keys have at most $Q^{1+o(1)}$ possible values,
and each key has $Q^{1/3+o(1)}$ remaining input positions.
Process the final sum separately for each row. Fix the first
$2\ell/9+C_*\sqrt\ell\log_2\ell$ steps of the key in the space
argument. The same estimates give $Q^{4/3+o(1)}$ time.

\begin{proof}[Completion of the proof of \cref{lem:mixed}]
For a grid row subtract $q/\rho$ times the two boundary
indicators of \eqref{eq:boundary-column} from ordinary incidence.
A point satisfying both indicators is corrected twice.
Each row has at most four such corrections. A tangent grid
row counts its single point once. In the transfer instead
add $q$ copies at a tangent point to obtain $A$ before forming
$C_0$. For a finite tangent its coordinates satisfy
$c\ne0$ and $cw=u\bar u$, and its point is $\bar u/c$.
The tangent at infinity has $c=u=0$, $w\ne0$.

For the scalar and boundary entries, tables indexed by the
grid and a single pencil coordinate have only $O(Q)$ entries.
The two indicators, special pairs and $h_0$ can therefore be
looked up in sorted batches. Repeated rows contribute with
their given multiplicities on transposition. Process the input
bits one at a time, recombine the counts by carries, and apply
the sparse corrections. This gives the asserted bounds.
\end{proof}

\begin{corollary}\label[corollary]{cor:mixed-space}
For the problem of \cref{thm:main}, one can retain
$\widetilde O(n^4)$ working bits in deterministic
$n^{66/5+o(1)}$ bit time, or $n^{40/3+o(1)}$ without
fast matrix multiplication.
\end{corollary}
\begin{proof}
Use the determinant replacements and streams of \cref{sec:space}.
One stream has $\widetilde O(Q)$ digit steps. At each step
the densely described part consists of $O(Q)$ specified planes.
In a row of an integerized grid the plane may have to be
scaled by $\rho$, with the integer boundary and chain terms
then added. For a transpose, partition rows by their bounded
number of ordinary incidence multipliers, apply the transpose
and multiply the results by those constants. Thus the input
to the incidence calculation is still binary. Additional
short terms and the closed chains use only sorted sums.
Use \cref{lem:mixed} also for the leading blocks in determinant
initialization, by zero padding. With $\widetilde O(Q)$ streams
the combined bit time is at most
\[
                    Q^{2+13/10+o(1)}=n^{66/5+o(1)} .
\]
Replacing $13/10$ by $4/3$ gives the other bound.
Carry updates, long accumulators, descriptions, gcds and
group tests fit by \cref{sec:space}.

Finally use the last interpolation procedure of
\cref{sec:fold} with the original $q=s^2$ in \eqref{eq:params}.
Its shifted polynomial matrix needs $\widetilde O(s^4)$ field
operations and $\widetilde O(s^3)$ field elements per recovery.
Even for all $O(qn)$ recoveries to extend a full table, the
total is $\widetilde O(qn\,s^4 n^2)=\widetilde O(n^9)$ bit time.
Storage is reused and one field element has $\widetilde O(n)$ bits.
\end{proof}

\section{Selecting equations by their scalar projection}\label{sec:adaptive}

The previous sections give all ingredients of the basic deterministic
algorithm and of the Las Vegas algorithm. We now reduce the deterministic
time bound. A candidate column can be tested in the multiplicative
group before evaluating any grid. When this test fails, at most three
grids suffice to locate a row that removes the column. We shall also
need to apply an inverse repeatedly as the list of such rows grows.

\begin{theorem}\label{thm:adaptive}
For the problem of \cref{thm:main}, including all preparation, there is
a deterministic algorithm on a fixed number of tapes using
\[
       n^{10-\alpha+o(1)}\ \text{bit time},\qquad
       \widetilde O(n^9)\ \text{working bits},
       \qquad
       \alpha=\frac{24+10(5-\sqrt{13})}{108+3(5-\sqrt{13})}.
\]
Here $10-\alpha=9.6617636348\ldots$. Fixed rational dimension
ratios suffice for the slightly weaker exponent $9.6618$.
The space bound is sharpened in \cref{cor:panels,thm:condensed,cor:projector}.
\end{theorem}

This is a bit bound proved by mathematical analysis. The kernel-checked
polynomial-time theorem in \cref{sec:checks} is independent of this
refinement. We retain the original parameters \eqref{eq:params}. We
use the comparison in \cref{sec:secants}, the transfer $C_0$ from
\cref{sec:transfer} and the products of \cref{sec:mixed}. Here $c$ is
a bound of order $q^2=\Theta(n^4)$ on the number of variables, rounded
up to a power of four. We allow a fixed constant multiple of $c$ in
matrix dimensions. A grid index $r$ means a representative up to sign in
$T_0\setminus\{O\}$. Use only
\begin{equation}\label{eq:adapt-system}
             C_0p_b=0,\qquad M_rp_b=d_{2r}\Psi .
\end{equation}
The second equation denotes an entire grid. The true vector satisfies
these equations. Their scalar projection is unchanged by
\cref{sec:projection,sec:support}. Write $\pi$ for the linear map
from the variables to the $O(q)$ differences in \eqref{eq:ratio-values},
including the factor $2u^{-1}$. Write $\beta^*$ for the image of the
true vector. The entries of $\beta^*$ generate the unit ideal.

\subsection{A test and a local witness}\label{sec:witness}

Fix a current modulus $D>1$ dividing $L$. Let $G_z$ be as in
\cref{sec:digits} and put $V_z=G_z^{M/D}$. For $x$ with
$\beta=\pi x$ and a unit coordinate $\beta_w$, test
\begin{equation}\label{eq:adapt-test}
                    V_w^{\beta_z}=V_z^{\beta_w}
                       \quad\text{for every }z.
\end{equation}
In the order-$D$ subgroup, the logarithms of the $V_z$ are
$\beta_z^*$ up to a common unit. Thus success implies
$\beta_w^*\beta=\beta_w\beta^*$ modulo $D$. Primitivity of
$\beta^*$ implies that $\beta_w^*$ is a unit. We have the required
table. If the test fails at $z$, take the grids of the three scalar
indices for $z,w,z_0$. Were all three satisfied by $x$, comparison
with the true vector modulo $L$ would give zero for every scalar minor
on these indices, modulo $D$. Subtraction would imply the failed
equality. Thus one of the three grids has a nonzero residual.

In a column known to have primitive projection we can find a unit
coordinate by scanning and splitting at nonzero nonunits as in
\eqref{eq:split}. We use the same rule on a nonzero residual before
normalizing the column. At a changed modulus recompute the $V_z$
and repeat the test if necessary. The fields and $G_z$ are fixed.
With quasi-linear multiplication in the input field the test costs
$\widetilde O(qn\log D)$ bits of time after preparing $V_z$, whose
cost is $\widetilde O(qn^2)$ per modulus. One grid costs
$\widetilde O(c\log D)$ by \cref{lem:mixed}. The scalar terms, powers
in $h_0$, boundary and tangent terms can be prepared by sorting as in
\cref{sec:records}.

\subsection{Selecting batches of rows}\label{sec:batches}

On a branch, let $k$ denote the initial number of parameters, the
nullity of $C_0$ plus the free scalar coordinates. Here and in the
complexity analysis $k$ is an integer. Write $V$ for the solution
module of the rows imposed so far. Maintain a matrix $Z$ mapping onto
$V$. It can have redundant columns. It is sufficient to be able to
multiply by $Z$ and its transpose. The initial $V$ contains the true
vector, as does every restriction we impose.

Fix a width $p\le q$. Retain a list of coordinates of $\pi$, initially
all of them. Inspect at most the first $2p$ retained rows of $\pi Z$ by
one transpose product. If their rank is below $p$, keep just the pivot
rows among them. The discarded rows are linear combinations of the
kept rows on $V$, a property preserved upon further restriction or
reduction. Unless the whole list was inspected, this deletes at least
$p$ coordinates. If the whole list was inspected, proceed to the small
projection case below. All ranks here and below are obtained by
elimination with unit pivots, splitting as needed.

Otherwise choose $p$ columns indexed by $I$ whose images on the
inspected rows have a left inverse. Obtain $X=ZE_I$, where $E_I$
denotes the corresponding coordinate columns. Use the recursive
column procedure of \cref{sec:fast} on $X$, with the test
\eqref{eq:adapt-test} at each leaf. Every column offered to that
test has primitive projection. Indeed it is an original column
minus a combination of earlier columns, and a left inverse recovers
a coefficient equal to one. Either return a table or use the witness
to select a genuine row of \eqref{eq:adapt-system} with unit pivot.
At an internal node the first half returns normalized columns $U_1$
and rows $R_1$. Process $X_2-U_1R_1 X_2$ in the second half, and return
\[
       U=[U_1-U_2 R_2 U_1,\ U_2],\qquad
       R=\begin{bmatrix}R_1\\R_2\end{bmatrix}.
\]
Here $R_1 U_2=0$, so $RU=I$. The columns of $U$ and $X$ span the
same free module. In particular the successive leading minors of
$RX$ are units, since column elimination in leaf order gives the
successive unit pivots. Replace $Z$ by
\begin{equation}\label{eq:adapt-update}
                        (I-UR)Z .
\end{equation}
Its image is $V\cap\ker R$. In every remaining residue field the
dimension decreases by $p$. Thus at most $k$ pivots are selected in
completed batches. Including unsuccessful inspections, there are
$O(1+q/p+k/p)$ batches.

\smallskip\noindent
\textbf{Small projection.}
When the rank is $s'<p$, recompute $\pi Z$ once and take $s'$ pivot
coordinates. Restriction to them is injective on $\pi V$ and has
a linear left inverse there. The restricted $\beta^*$ is still
primitive. Impose just the grids of these $s'$ indices and the
anchor $z_0$. Pairwise comparison gives vanishing minors of the
restricted projections with the restricted $\beta^*$. By primitivity
and the left inverse, the new image under $\pi$ is precisely the full
line generated by $\beta^*$. Compute its generator by the ordinary
column procedure of \cref{sec:fast} on these grids. Redundant columns
cause no difficulty. One can append identity coordinates to the
parameters, ignore them in the equations and discard them afterwards.

For this final computation use an explicit spanning matrix of
width at most $k$. In the implicit representation below one can
obtain such a matrix by one elimination on the selected rows.
At an internal node only the selected rows must be applied.
Writing a row as a dense vector of length $O(c)$ costs
$\widetilde O(c)$ ring operations. At width $v$ the adjustments
cost $c v^{5/4+o(1)}$ operations by square blocking. Summed over
the tree this is $c k^{5/4+o(1)}$. At a leaf we can apply the
$s'+1$ grids separately, at cost $\widetilde O(cp)$ per column.
For narrower initial kernels \cref{sec:dual} will reduce this last
cost. The same internal-node bound with $p$ replacing $k$ applies
to a batch of the preceding procedure.

\subsection{Arithmetic and restarts}\label{sec:rounds}

In the proofs of the next bounds put $\omega=9/4$ and, sorting
$x,y,z$ in decreasing order, let
\begin{equation}\label{eq:avz-shape}
 f(x,y,z)=x+y+\frac{((x+y)z-xy)_+^2}{4xyz},
                       \qquad t_+=\max(t,0).
\end{equation}
For positive rational ratios this is an admissible exponent for
matrix products of dimensions $n^x,n^y,n^z$ by
\cite[Theorem 1.2]{AVZ}. Clear the denominators of the three ratios
in the formula search of \cref{sec:records}, and use powers of two in
the resulting proportions. The recursion, with sequential access to
its active operands, uses space at most their total size and the
output size times a polylogarithm. In particular a product of shape
$N,N,\sqrt N$ takes $N^{2+o(1)}$ ring operations. The arguments
also apply with a fixed multiple or a polylogarithmic factor on a
dimension, by cutting it into pieces. We suppress factors $n^{o(1)}$
in operation counts in this and the following sections, retaining
the distinction between $n^{o(1)}$ and polylogarithms for space.

A product of polynomial matrices of degree at most $u$ costs
$\widetilde O(u+1)$ times the corresponding ring-operation count.
Indeed the rational bilinear formulas work over the polynomial
ring, with all denominators units at the current modulus. For one
polynomial product pack the nonnegative representatives in integer
slots of $2\lambda+\lceil\log_2(u+1)\rceil+1$ bits, where $\lambda$
is the modulus bit length. Unpack and reduce. The time per coefficient
is $\widetilde O(\lambda)$. Reciprocals for a fixed modulus can be
precomputed as in \cref{sec:records}. Exact small integer matrix
products with larger entries can use that same construction with a
modulus exceeding twice the absolute output bound. Multipoint
evaluation of degree $u$ at $v$ scalars takes $\widetilde O(u+v+1)$
ring operations by a balanced tree of monic factors. Division uses
reversal and the truncated inverse of a polynomial with constant
term one. All trees can be evaluated level by level using sorted
coefficient records.

We use \eqref{eq:split}, with a schedule that avoids a long matrix
copy at each split. A round starts at $D_0$. Keep the arrays over
$\Z/D_0$ throughout that round. Track the current divisor $D$.
Test entries after reduction to $D$, and lift inverses of units
modulo $D$ arbitrarily to the storage ring. All linear identities
hold after reduction. Polynomial shifts and truncations select
coefficient positions. In particular a degree test takes place
modulo $D$. An earlier unit or zero remains one of the same kind
at every subsequent divisor.

Continue the round only on a child exceeding $\sqrt{D_0}$, of which
there is at most one. Queue the others to restart this stage from
its original data. A pivot search continues from the failed
entry, as previous zeros persist. A failed group test may have
to be repeated at the new modulus. There are $O(n)$ splits, and
the total starting bit length of all rounds below an initial
$D_i$ is $\widetilde O(\log D_i)$. Indeed starts at the same
restart depth are pairwise coprime and depth is $O(\log n)$.
The cost per operation in a round of starting bit length $\lambda$
is $\widetilde O(\lambda)$, with $O(\lambda^2)$ allowed for each
pivot inverse or gcd. Total scalar split work is
$\widetilde O(n^3)$. Retrying even $q$ whole grids on a column
at every split costs at most $\widetilde O(c q n^2)$.

To supply restart data, collect the small children of a round
before making copies. For each original residue, reduce first to
the product of their moduli and then down a balanced remainder
tree. Reciprocal approximations to twice the parent bit length
suffice, computed once per edge. Use sorted records indexed by
node and matrix position. Total bit length at each level is at
most a constant times the starting length per entry. For arrays of
$O(c^2)$ residues these copies therefore cost $\widetilde O(c^2 n)$
over all rounds. If a stage also needs a common array of short
integers of total size $\widetilde O(c^2)$, even a complete reread
at every restart fits this bound. There are only $O(n)$ starts.
One may work depth first, retaining only input arrays for pending
rounds and the active workspace. Their aggregate starting bit
length is $\widetilde O(n)$.

\subsection{Storing a growing pivot matrix}\label{sec:cache}

When the parameter matrix is too wide to update explicitly,
take actual pivot rows $H_J$ of the imposed equations and pivot
columns $S$ in elimination order. Initially these rows span the
rows of $C_0$ extended by zero scalar positions. With
$T=H_J E_S$ we can take
\[
                    Z=I-E_S T^{-1}H_J .
\]
It maps onto the current solution module and its columns in $S$
are zero. The leading minors of $T$ are units. After one batch,
append $R,I$ in leaf order to the row and column lists. The new
Schur complement is $R Z E_I=RX$, so its leading minors and hence
all the extended leading minors are units too. The new projector
is \eqref{eq:adapt-update}.

Let $Z_0$ be the projector at the last construction of such an
inverse. For the $j$ newly appended rows $R$ and columns $I$,
keep their indices and a square inverse of order $j$. Then
\begin{equation}\label{eq:cache}
           Q_j=(R Z_0 E_I)^{-1},\qquad
           Z=Z_0-Z_0 E_I Q_j R Z_0 .
\end{equation}
For a new batch $R',I'$ put $C'=RZ_0E_{I'}$,
$B'=R'Z_0E_I$ and $\Xi=R'Z E_{I'}$. The first cross block uses a
forward product, the second a transpose product with $(R')^{\mathsf T}$.
The updated inverse is
\[
       \begin{bmatrix}
         Q_j+Q_j C'\Xi^{-1}B'Q_j & -Q_j C'\Xi^{-1}\\
         -\Xi^{-1}B'Q_j & \Xi^{-1}
       \end{bmatrix}.
\]
The formulas follow by direct multiplication. Empty blocks are
omitted. In particular one need never store the two long arrays
$Z_0E_I$ and $RZ_0$. Each batch requires only a constant number
of products by $Z_0,Z_0^{\mathsf T}$ with $O(p)$ columns, and
products involving $Q_j$ with the same short dimension. This is
why a representation of $T^{-1}$ for multiple right hand sides
will suffice.

\section{One set of coordinates for all grids}\label{sec:dual}

The cost of the final column elimination in \cref{sec:batches}
depends on the number of grid cells one has to inspect. We show
that every residual belongs to the kernel of the same small integer
matrix, whose determinant is odd. Here $k=\F_q$ again. Use the
coordinates of \cref{sec:transfer}.

Let $\partial=\{z_t:t\in T_1\}$ be the boundary, let
$\Delta=I+q\diag([\partial])$ on the points and retain the diagonal
weights $W$ on grid cells. Denote by $P$ the projection of a grid
onto the subspace of zero row and column sums, subtracting both
means and adding back the grand mean. It has denominator dividing
$\rho^2$, with $\rho=q+1$. Write $A_r$ for ordinary unweighted
incidence between grid cells and points. Let $A$ be the transfer
in \cref{lem:transfer}, with multiplicities.

\begin{lemma}\label[lemma]{lem:dual}
There is a symmetric zero-one matrix $K'$ on the grid, common
to all $r$, such that on $\mathbf 1^{\mathsf T}\Delta^{-1}x=0$
\[
         M_r A x=-P K' W M_r x,\qquad PM_r x=M_r x .
\]
Consequently the matrix
\begin{equation}\label{eq:dual-matrix}
 D_0=(q^3+1)I+q P K'W,\qquad
 D_1=\rho^4\big(D_0P+I-P\big)
\end{equation}
satisfies $D_1(M_r p_b-d_{2r}\Psi)=0$ modulo any $D\mid L$
whenever $C_0p_b=0$ modulo $D$. Its entries are integers of
$O(\log q)$ bits and $D_1\equiv I\bmod 2$. Both $D_1$ and its
transpose have the single-grid product cost of \cref{lem:mixed}.
\end{lemma}

\subsection{Two polarities}

Write $Q_X,Q_Y$ for the nonsplit and split quadratic forms,
$B_X,B_Y$ for their polar forms and $X_0,Y_0$ for their rational
projective zero sets. Thus $X_0=\mathcal P$ and $Y_0=\mathcal D^2$.
Use $B_Y$ to identify the matrix in \eqref{eq:linear-matrix}
with a vector on the grid side. Write $F=F_r$ for this isomorphism
and $F^*$ for its adjoint under the polar forms. Then
\[
  A_r(y,x)=[B_Y(y,Fx)=0],\qquad
  F\jmath(t)\sim(v(t+r),v(t-r))
\]
where a pair denotes its Segre image. The adjoint here concerns
four-dimensional spaces in characteristic two. Products of
incidence matrices will count points over the integers.

In coordinates $(r_0,s_0,x,\bar x)$ use
$Q_X=r_0s_0+x\bar x$ and represent a finite point as
$(1,x\bar x,x,\bar x)$. Put $R_0=R_*$ and take $a,b',h$ from
\eqref{eq:explicit-circle}. Define $L_0$ by the two diagonal blocks
\[
             \begin{pmatrix}h&1\\ B_1&h\end{pmatrix},
            \qquad a\begin{pmatrix}a&b'\\b'&a\end{pmatrix}.
\]
It is self-adjoint under $B_X$. Both blocks are invertible.
Indeed $b'=a$ would give $2R_0=\pm R_0$, and $h^2=B_1$ would give
$2R_0=\pm(R_0+Z)$ by the addition formula
$x_1(U+Z)=\sqrt{B_1}/x_1(U)$. Here $Z$ is the point of order two,
and the order of $R_0$ is a multiple of $d=2n\ge8$.
The ordinary transfer is
$K_0(x,z)=[B_X(L_0x,z)=0]$. By the identities following
\eqref{eq:explicit-circle}, $L_0$ sends
$(x_1(U),x_1(U+R_0))$ to $(x_1(U-R_0),x_1(U+2R_0))$
on the quadric. Verification on the open set of finite coordinates
suffices by extension of the projective maps.

As the quadrics cutting out the quartic on $Q_X$ restrict to
proportional sections, for $S=F^*F$ there are $\mu,\nu\in k$ with
\begin{equation}\label{eq:forms-dual}
 Q_X(L_0x)=\mu Q_X(x)+\nu Q_Y(Fx),\qquad
                    L_0^2=\mu I+\nu S .
\end{equation}
The second identity follows by polarization. We have $\mu\ne0$
because the quadrics have different types. Also $\nu\ne0$ since
the two block scalars of $L_0^2$ differ by
$h^2+B_1+a^2(a+b')^2=a^2 b'\ne0$. Thus $L_0$ commutes with $S$.
It follows that $L'=F L_0 F^{-1}$ is self-adjoint under $B_Y$
and $F^*L'=L_0F^*$. Substituting $y=Fx$ and using
$B_X(x,Sx)=0$ gives
\begin{equation}\label{eq:forms-other}
                   Q_Y(L'y)=\mu Q_Y(y)+\nu Q_X(F^*y).
\end{equation}
Indeed compute $Q_X(L_0^2x)$ by the two identities
\eqref{eq:forms-dual}.

\smallskip\noindent
\textbf{Independence of the grid index.}
For a different representative $s$ set $H=F^{-1}F_s$.
By \eqref{eq:polar}, $H$ is self-adjoint for the form with
matrix $F^{\mathsf T}B_Y F$. The two forms $Q_Y(F_s x)$ and
$Q_Y(Fx)$ are proportional modulo $Q_X$. The coefficient of
$Q_X$ in their difference after scaling is nonzero, since otherwise
the rulings would give the same unordered pair of pencil sums
$b\pm 2s$ and $b\pm 2r$. Polarization then gives
$H^2=\mu' I+\nu' S^{-1}$ with $\nu'\ne0$. Thus $H$ commutes with
$S$ and preserves the two blocks of $L_0^2$.

On $X$ the involutions $t\mapsto b-t$ and $t\mapsto t+Z$ act
on the ambient space by
\[
 \begin{split}
   J_1(r_0,s_0,x,\bar x)&=(r_0,s_0,\bar x,x),\\
   J_2(r_0,s_0,x,\bar x)&=(s_0/\sqrt{B_1},\sqrt{B_1}r_0,\bar x,x).
 \end{split}
\]
These follow from $2\omega=b+R_0$ and the addition formula for $Z$.
Under every $F_r$ they induce the swap of the pencil factors
and the simultaneous translation of their arguments by $Z$,
respectively. These projectivities are independent of $r$.
Equality on the image of the quartic suffices, since an irreducible
spanning curve fixed pointwise by a projectivity lies in a single
eigenspace. In characteristic two the linear representative of a
projective involution whose square is $I$ is unique. Thus $H$
commutes with both $J_i$. On the first block $L_0=h I+\sqrt{B_1}J_2$,
and on the second $L_0=a^2 I+ab'J_1$. Hence $H$ commutes with
$L_0$ itself, proving that $L'$ is common to all the grids.

\subsection{Counting intersections on both sides}

Define $K'(y,z)=[B_Y(L'y,z)=0]$. By \eqref{eq:forms-dual},
\eqref{eq:forms-other} and \cref{lem:tangency}, the exceptional sets are
\[
 \begin{aligned}
   X_0\cap L_0^{-1}X_0 &=X_0\cap F^{-1}Y_0=\partial,\\
   Y_0\cap (L')^{-1}Y_0 &=Y_0\cap (F^*)^{-1}X_0=\mathcal S .
 \end{aligned}
\]
We use projective notation for invertible maps. Thus $A=\Delta K_0$.
An ordinary row of $K'$ is a graph with $\rho$ cells. At a special
cell the row is the union of two rulings with $2q+1$ cells.

For $x=z_t\in\partial$ the first coordinate of $L_0x$ is
$x_1(U-R_0)$, where $U=t-\omega$ satisfies $U+\pi_1U=-R_0$.
The point trace of $U-R_0$ is $-3R_0$. For $y_t\in\mathcal S$
the first coordinate of $F^*y_t=P_r(t)$ comes from
$t-\omega-r$, of point trace $2(t-\omega)\in2G$.
Equal horizontal coordinates give equal or opposite traces.
Since $R_0\notin 2G$, the two images are disjoint.
Also $-3R_0\ne\pm R_0$ implies $L_0\partial\cap\partial$
is empty, and $F^*\mathcal S$ consists of interior points.
In particular
\begin{equation}\label{eq:dual-disjoint}
         B_Y(L'y,Fx)=B_X(F^*y,L_0x)\ne0
                \qquad(y\in\mathcal S,\ x\in\partial),
\end{equation}
since distinct points on a nonsplit quadric here cannot lie
on a rational line contained in it. Neither coordinate of
$L'y$, $y\in\mathcal S$, can be a pair of rational points.
Indeed each such pair occurs in the corresponding coordinate of
$F\partial$ and sharing a coordinate contradicts
\eqref{eq:dual-disjoint}.

For fixed $y,x$ consider $(A_r K_0)_{yx}$ and $(K'A_r)_{yx}$.
These count zeros in the polar complements of the spans of
$F^*y,L_0x$ and $L'y,Fx$, respectively. The polar products
are equal and
\[
      Q_X(F^*y)Q_X(L_0x)=Q_Y(L'y)Q_Y(Fx).
\]
When the polar product is nonzero the two spans have the same
type, by the binary quadratic criterion
$\Tr_{k/\F_2}(Q(v)Q(w)/B(v,w)^2)=0$ for splitting.
Their orthogonal complements have opposite types. To see this,
the sum of $(-1)^{\Tr Q}$ on a nondegenerate plane is $q$ or
$-q$ according as it is split or nonsplit. The sums on the two
ambient spaces are $-q^2,q^2$. These values follow by counting
zeros, since all nonzero levels have the same size. The sums
multiply on orthogonal direct sums. Thus the two counts total
two. If the polar product vanishes for independent poles, the
span is its own polar complement and the form on it is a square.
It cannot vanish identically on the nonsplit side, and on the split
side that would contradict \eqref{eq:dual-disjoint}. Each such
count is one.

Proportional poles on the first side occur precisely at
$(y,x)=(L't,F^*t)$, $t\in\mathcal S$. Indeed put
$t=(F^*)^{-1}x$ and use \eqref{eq:forms-other} and $\mu\ne0$.
On the second side they occur at $(y,x)=(Ft,L_0t)$,
$t\in\partial$, by \eqref{eq:forms-dual}. The parameter is unique
in each case. The common pole is off the corresponding quadric,
by the disjointness facts above applied to $L_0F^*t$ or to
$F L_0t$, respectively. Each such count is therefore $q+1$.

Let the columns of $E'$ and $E_r$ be coordinate vectors at
$L't$ for $t\in\mathcal S$ and at $Ft$ for $t\in\partial$,
respectively. We have proved
\[
       A_r K_0+K'A_r
          =2\mathbf1\mathbf1^{\mathsf T}
            +qE' A_r[\mathcal S,:]+qE_r K_0[\partial,:].
\]
Indeed the indicated tangent rows are coordinate rows.
Project by $P$. A union of rulings projects to the negative
of its intersection, so $P E'=-P K'[:,\mathcal S]$ and
$P E_r=-P A_r[:,\partial]$. Moving both terms to the left gives
\[
                 P A_r\Delta K_0=-P K'W A_r.
\]
Both occurrences of $A_r$ may be replaced by $M_r$. On the left
this follows from \eqref{eq:boundary-column}. On the right a
difference column is the sum of a row function and a column
function, each supported on rational point pairs in its own
coordinate. It vanishes on $\mathcal S$ and $W$ leaves it
unchanged. Summing over any graph gives a constant. A union of
rulings at $L't$ gives that same constant because both functions
vanish at the respective coordinates of $L't$. Applying $P$
therefore gives zero.

\begin{proof}[Conclusion of \cref{lem:dual}]
By its column sums, $M_r$ carries
$\mathbf1^{\mathsf T}\Delta^{-1}x=0$ into the image of $P$.
The transfer preserves this condition since $K_0$ is symmetric
and $A\mathbf1=\rho\mathbf1$. Also
$\mathbf1^{\mathsf T}\Delta^{-1}C_0=(q-1)^2\rho
\mathbf1^{\mathsf T}\Delta^{-1}$, with a unit eigenvalue.
Thus $\ker C_0$ satisfies the condition, and
$D_0 M_rx=M_r C_0 x$ there. Apply this to the true vector and
use primitivity of its scalar coordinates to obtain $D_1\Psi=0$.
This proves the residual assertion. Clearing the two projections
gives the stated parity and size. The polar condition for $K'$
is separately of degree at most one in each of four pencil
coordinates. The grid calculation of \cref{lem:mixed} works with
four carry chains of length $\log_2 q$, consuming and producing
two bits at each step. The projections use sorted sums, and $W$
is diagonal. These operations and their transposes have the
claimed cost.
\end{proof}

\section{Block moments and the two initial kernels}\label{sec:blocks}

We need a linear solve that tolerates singular matrices and reduction
to smaller moduli. We give the details for equal square blocks.
For background on approximant bases and structured systems over fields
see \cite{JNV,KN}. In this section $b$ denotes a block width,
$t$ the number of blocks and $N=bt$. Arithmetic is over the current
residue ring with the rule of \cref{sec:rounds}.

\subsection{A linear solve even at deficient rank}

Let $W_0$ be block Toeplitz with $(i,j)$ block $F_{t-1+i-j}$,
$0\le i,j<t$. A block Hankel matrix takes this form upon reversing
the block columns. Set
\[
 F(T)=\sum_{i=0}^{2t-2}F_iT^i,\qquad
 \mathcal M=\{v\in(\Z/D\Z)[T]^{2b}:
                 [F(T),-I_b]v=0\bmod T^{2t-1}\}.
\]
Use the shift $\sigma=(0^b,1^b)$, giving a vector shifted degree
$\max_i(\deg v_i+\sigma_i)$, with the last maximizing index
as leading position. Compute a column basis $U$ of $\mathcal M$
whose $j$th column has leading position $j$ and leading coefficient
one. If $\delta_j$ are its shifted degrees, then
\begin{equation}\label{eq:predictable}
   \deg_\sigma(Uz)=\max_j(\delta_j+\deg z_j).
\end{equation}
Indeed the last leading position contributing at this maximum cannot
cancel, also over a ring with zero divisors.

For completeness, at order one, take the constant coefficient matrix
and pivot greedily in order of shift, breaking ties by column index.
For each pivot column take $T e_j$, for each dependent column take
$e_j$ minus its expression in earlier pivot coordinates. These
vectors span exactly the required module, since they give the constant
kernel and generate all $T e_j$. Their determinant is a power of $T$.
For order $u+v$, first compute a basis $U_1$ to order $u$ of the
input $S$. Solve to order $v$ for
$T^{-u}S U_1\bmod T^v$, with shifts the shifted degrees of $U_1$.
Return $U_1U_2$. Applying the leading-position argument twice proves
the asserted normalization. Ordinary polynomial degrees are bounded
by the order of the subproblem. Halving orders and using column
elimination gives $\widetilde O(b^\omega t)$ ring operations and
$O(bt)$ pivot inversions. Every conclusion survives reduction to any
remaining residue field. All operation estimates here continue to
allow the $n^{o(1)}$ factor of \cref{sec:rounds}.

Writing vectors as block polynomials, $W_0x=0$ means that for a
unique $v$ with $\deg v<t-1$ we have $(x,v)\in\mathcal M$ and
$\deg x<t$. By \eqref{eq:predictable} the nullity is
\[
                      h=\sum_j (t-\delta_j)_+ .
\]
A free kernel basis is obtained by projecting $T^i U_{*,j}$ onto
its first $b$ coordinates for $0\le i<t-\delta_j$. We can determine
the nullity from the degrees alone.

Let $U_x$ be the top $b$ rows of $U$ and $V$ the last $b$ columns of
$U^{-1}$ at infinity. Use $[\,\cdot\,]_+$ for the polynomial part.
Define a linear operator on all right hand sides by
\begin{equation}\label{eq:toeplitz-solve}
          G y= U_x [ V T^{t-1}y]_+ \bmod T^t,\qquad
                         W_0 G W_0=W_0 .
\end{equation}
To verify the identity, put $z=T^{-1}$. The matrix
\[
        U^\#(z)=\diag(z^{-\sigma_i}) U(z^{-1})\diag(z^{\delta_j})
\]
is polynomial with unit upper triangular constant term. Thus
\[
       U^{-1}(z^{-1})=\diag(z^{\delta_j})(U^\#)^{-1}
                              \diag(z^{-\sigma_i}).
\]
If $y=W_0 x$, the vector $w=(0,-T^{t-1}y)$ differs from a vector
$u=(x,v)$ of shifted degree below $t$ by a member of $\mathcal M$.
In coordinate $j$ the negative-power part of $U^{-1}w$ equals that
of $U^{-1}u$, of degree less than $t-\delta_j$. Hence
$w-U[U^{-1}w]_+$ is polynomial of shifted degree below $t$, in the
same class modulo $\mathcal M$ as $w$. Its top block is $Gy$ and
satisfies $W_0 Gy=y$.

Computing $(U^\#)^{-1}$ modulo $z^{2t+1}$ by triangular inversion
and Newton doubling costs another $\widetilde O(b^\omega t)$
operations. The stored coefficients use $\widetilde O(b^2t)$
ring elements. Applying $G$ to $p$ columns uses two degree-$O(t)$
polynomial matrix products of shape $O(b),O(b),p$. The transpose
has the same cost. We transpose each convolution by reversing the
coefficient order at its input and output and transposing its blocks,
with the corresponding zero padding and coefficient selection.

There is also an economical dense expansion. Write
$U_x=\sum D_iT^i$, $V=\sum V_jT^j$. Then
\[
   G_{ij}=\sum_{\nu=0}^i D_{i-\nu}V_{\nu-t+1-j},\qquad
   G_{ij}-G_{i-1,j-1}=D_iV_{1-t-j}\quad(j\ge1),
\]
where $G_{-1,j}=0$. Only $V$ in degrees $2-2t$ through zero is
needed. Obtain the first block column by polynomial convolution.
One $N$-by-$2b$ times $2b$-by-$N$ product and diagonal prefix sums
give the rest. No assumption about leading minors of $W_0$ is used.

\subsection{A parity argument for the initial matrices}\label{sec:initial}

Append identity blocks to $C_0\oplus D_1$ to reach order $c$.
Call the result $A_0$. Choose a power of two $t=\Theta(n^{1/2})$
and $b=c/t$. Let $\Pi$ cyclically advance a coordinate by one,
$B=A_0\Pi$ and $E=[e_0,e_t,\ldots,e_{c-t}]$. Put
\[
 \begin{aligned}
 K&=[B^{t-1}E,\ldots,BE,E],\\
 Y&=[(E^{\mathsf T}B)^{\mathsf T},\ldots,
                 (E^{\mathsf T}B^t)^{\mathsf T}]^{\mathsf T},
 &W_0&=YK .
 \end{aligned}
\]
Modulo two both $K$ and $Y$ are permutation matrices, since
$B\equiv\Pi$. Thus $W_0$ is block Toeplitz with odd determinant.
The entries have $O(t\log n)$ bits, giving
$\log_2|\det W_0|=O(ct\log n)$. Compute these integer matrices by
doubling the lists of powers, squaring the power that advances the
current list, and one final product. This costs $\widetilde O(c^\omega t)$
bit time up to $n^{o(1)}$ and $\widetilde O(c^2t)$ bits. The distinct
blocks of $W_0$ occupy only $\widetilde O(c^2)$ bits.

Apply \eqref{eq:toeplitz-solve} and its dense expansion. For each
resulting modulus of bit length $\lambda$ and nullity $h$,
the determinant argument of \eqref{eq:aggregate} yields
\begin{equation}\label{eq:weight-h}
                       \sum h\lambda=\widetilde O(ct).
\end{equation}
Indeed the kernel columns stay independent over all residue fields.
One can complete them to an invertible change of basis modulo the
modulus by completion in each residue field and Chinese remaindering.
Only existence of the completion is needed.

Form $P_0=I-KGY$ over the residue ring. It fixes $\ker B$ because
$Y$ has right factor $B$. Also
\[
            P_0 K G W_0=0,\qquad Y K G W_0=W_0.
\]
Thus $P_0$ has rank at most $h$ over every remaining residue field.
Compute $GY$ by applying $Y^{\mathsf T}$ to $G^{\mathsf T}$, then
apply $K$. The two operations use block Horner evaluation with $O(t)$
products by $B$ or $B^{\mathsf T}$ per column. By
\cref{lem:mixed,lem:dual} these cost
$\widetilde O(c^2t\lambda)$ bits of time. Retain $P_0$ for the next
stage. Take an image basis $Z'$ of $P_0$, compute the kernel of
$BZ'$ and map it back by $Z'$. This gives exactly $\ker B$. Apply
$\Pi$, then project onto the two original matrices and take image
bases. Select $g$ coordinates injective on the second kernel, of
dimension $g$. Reduction to any further divisor gives full kernel
bases because the solve identity, the identity on $\ker B$ and
the unit-pivot decompositions all reduce. Recovering separate bases
is valid since the direct sum kernel projects onto each summand.

\smallskip\noindent
\textbf{Cost of the final eliminations.}
For an array of at most $O(c)$ rows and columns with at most $h$
pivots, split its rows recursively. Maintain the projector onto the
kernel of the processed rows in the form $I+FJ$, with inner
dimension the number of pivots. At a nonzero row $w$ with pivot
$w_j$ use $I-e_j w/w_j$. Apply the first projector to the right of
the second group of rows, process that group and return the product
\[
 (I+F_1J_1)(I+F_2J_2)=
 I+[F_1,F_2]\begin{bmatrix}J_1+(J_1F_2)J_2\\J_2\end{bmatrix}.
\]
The pivot columns become zero in this product. On the remaining
coordinates its principal submatrix is the identity, proving that
the remaining columns give a kernel basis and the original pivot
columns an image basis. For a node of height $v$ with $r_v$ pivots,
the product dimensions are bounded by $O(c),O(v),O(r_v)$ in some
order. An empty thin dimension requires only copying.

Set $\nu=7/8$ and $\epsilon=(\nu-1/2)^2/\nu=9/56$.
Cut the long dimension into lengths $v$ and the thin one into
lengths $v^\nu$, padding upward as needed. With a fixed shape
$8,8,7$ in \eqref{eq:avz-shape}, the cost is bounded by
\[
                      O(c v^{1+\epsilon}(1+r_v/v^\nu)).
\]
There are $O(c/v)$ nodes of comparable height at each level and
$\sum r_v\le h$. Summing gives $c^{2+\epsilon+o(1)}(1+h/c^\nu)$.
The remaining thin products obey this bound too, by cutting the
dimension bounded by $h$ into lengths $c^\nu$. In the second
kernel elimination one dimension is already at most $h$.
Taking image bases after separating the two factors uses at most
the same budget. This computation can restart from $P_0$ with
the inherited bound $h$ at all children, as in \cref{sec:rounds}.

Summing over the rounds gives the bit exponents
\[
\begin{array}{lc}
\text{integer matrices and two Horner evaluations}
      &9+1/2\\
\text{approximant basis and truncated inverse}
      &1+1/2+(7/2)\omega=75/8\\
\text{dense expansion of }G
      &1+f(4,4,7/2)=135/14\\
\text{rank-sensitive eliminations}
      &9+4\epsilon=135/14 .
\end{array}
\]
For the last line use \eqref{eq:weight-h},
$c^\nu=\Theta(ct/n)$ and $\sum\lambda=\widetilde O(n)$.
The dominant storage bound is $\widetilde O(c^2n)$ bits.
The two original determinants have logarithmic size
$\widetilde O(c)$, and adding $O(q)$ free scalars costs at most
$O(q n)$ in total weighted dimension. Including the later restarts
of the selection algorithm, we thus have
\begin{equation}\label{eq:budget-width}
        \sum_{\rm rounds}\lambda=\widetilde O(n),\qquad
        \sum_{\rm rounds}\lambda(k+g)=\widetilde O(c).
\end{equation}
By \cref{lem:dual} the same $g$ grid positions suffice to test all
residuals in each round. The argument requires no comparison of
$k$ with $g$.

\section{Compact inverses and their extension}\label{sec:compact}

We now construct the inverse used in \cref{sec:cache}.
Its matrix $T$ is a selected square submatrix with unit leading
minors, padded with an identity. Padding does not change the
desired product if the new coordinates are set to zero.
First pad to $c$ and subsequently append the actual pivot rows
and columns after the padding, with zero cross terms at the
dummy positions. Thus the old matrix is always a leading
submatrix and the order never exceeds $2c$.

\subsection{Interleaving with diagonal shifts}\label{sec:shift}

Take a block size $b$ dividing the orders to be used. We will use
ordinary block leading minors and the minors with the row blocks
advanced by one. A unit lower bidiagonal block matrix $L_0$ makes
both kinds units for $T'=L_0T$. Its subdiagonal blocks $C_i$ may
be chosen diagonal. Here $L_0$ is unrelated to the polarity.

First, for any square matrix $U$ over $\Z/D$ with $D$ odd, one
can choose an invertible diagonal $C$ with $U+C$ invertible.
For a scalar $x$ put
\[
        h=\gcd(D,(x+1)^{\lceil\log_2 D\rceil}).
\]
Choose the shift two modulo $h$ and one modulo $D/h$, ignoring
modulus one. The moduli are coprime and both the shift and the
new scalar are units. For example, at $x=8$ modulo 15 the shift
is 11. For a matrix, first shift the leading half. Apply the rule
recursively to the Schur complement on the remaining half. The
second shift is also a diagonal shift of the original trailing
block. This proves the assertion and gives cost $O(b^\omega)$
operations and $O(b)$ scalar gcd computations at order $b$.
This construction needs no factorization. The assertion about the
existence of $C$ is also proved in \file{extra/DiagonalShift.lean}.

Number blocks from zero. From block elimination obtain
\[
 H_{i,:}=T_{i,[0,i)}T_{[0,i),[0,i)}^{-1}\qquad (i>0).
\]
These rows, with a minus sign, are the strictly lower blocks of
the unit lower triangular elimination multiplier, so they can be
computed together in $O(c^\omega)$ operations. Put $D_0'=I_b$,
$D_i'=-C_iD_{i-1}'$. Choose $C_i$ successively to make
\begin{equation}\label{eq:offset}
           C_i+\left(\sum_{j<i}H_{ij}D_j'\right)(D_{i-1}')^{-1}
\end{equation}
invertible by the preceding rule. In fact on inputs supported on
the first $i$ blocks let $u_j=(Tx)_j$. The first $i$ values
$u_0,\ldots,u_{i-1}$ are independent coordinates. Vanishing of
$(T'x)_j$ for $1\le j<i$ forces $u_j=D_j'u_0$. The last condition
$(T'x)_i=0$ is precisely \eqref{eq:offset} times $D_{i-1}'u_0$
equal to zero. This proves the shifted minor claim in every residue
field. Unshifted leading block determinants are unchanged. Each
choice depends only on the prefix then present and persists after an
extension. Forming the sums costs $O(c^2)$ operations, since the
$D_j'$ are diagonal. Keep the rows of $H$ in order, replaying the
list of earlier diagonal blocks as each new block is read.

Form the symmetric matrix
\[
              B=\begin{bmatrix}0&T'\\(T')^{\mathsf T}&0\end{bmatrix}
\]
in the interleaved block order $X_0,Y_0,X_1,Y_1,\ldots$.
After deleting the first block row, every leading square block
minor is a unit. Indeed the first $j$ remaining rows of blocks
against the first $j$ columns of blocks use, up to permutations,
an ordinary leading block minor of length $\lceil j/2\rceil$ and
a shifted one of length $\lfloor j/2\rfloor$. To recover $T^{-1}v$
solve with right hand side $(L_0v,0)$ and take the $Y$ part.
All additional factors and their transposes cost linear time up to
logarithms for one vector.

\subsection{Using a deficient Krylov matrix}\label{sec:correction}

Let $t=c/b$ and let $u$ be the current number of interleaved
blocks, so $2t\le u\le4t$. For a matrix $S$ and a block of
columns $E$ write
$\mathcal K_v(S,E)=[E,SE,\ldots,S^{v-1}E]$.
Take $E$ to be the first coordinate block and $R$ block diagonal
with unit scalar blocks, the first one equal to the identity.
Set
\[
 \begin{gathered}
 A=RB,\qquad K=\mathcal K_u(A,E),\qquad
 \Lambda=K^{\mathsf T}R^{-1},\\
 W_0=\Lambda A K=K^{\mathsf T} B K,\qquad
 (W_0)_{ij}=E^{\mathsf T}A^{i+j+1}E .
 \end{gathered}
\]
The moment formula follows from $A^{\mathsf T}R^{-1}=R^{-1}A$.
If the corank of $K$ is at most $h$ over each residue field,
the corank of $W_0$ is at most $2h$. Here corank means dimension
minus rank. Apply \eqref{eq:toeplitz-solve} after reversal,
including the reverse permutation on its output. Put
\[
           Q=KG\Lambda,\qquad C_1=I-QA,\qquad C_2=I-AQ .
\]
Since $C_1 K G W_0=0$ and $\Lambda A K G W_0=W_0$, the rank of
$C_1$ is at most $2h$. Select pivot indices $I,J$ of $A C_1$
with invertible $U=E_J^{\mathsf T} A C_1 E_I$. Then
\begin{equation}\label{eq:fix-inverse}
             A^{-1}=Q+C_1 E_I U^{-1} E_J^{\mathsf T} C_2 .
\end{equation}
Indeed $A C_1=A C_1 E_I U^{-1}E_J^{\mathsf T} A C_1$ by
elimination. Multiplying the proposed inverse on the left and
right by $A$ proves the formula since $A C_1=C_2 A$.
Omit a correction of width zero.

Once the scales are selected, the dense preprocessing costs
$O(c^\omega)$ ring operations. Use doubling for the constant
Krylov matrix, the dense expansion of $G$ and ordinary products
and unit-pivot eliminations. During batches retain the labels,
the scales, the compact coefficients of $G$ and the small inverse
in \eqref{eq:fix-inverse}. Horner evaluation and its transpose
use $O(t)$ applications of $A$ or $A^{\mathsf T}$ per block of
right hand sides. All other long operations in $Q$ are the two
polynomial products of \eqref{eq:toeplitz-solve}.

There is a useful economy when only the initial projector is needed.
Let $T^{-1}=P_L A^{-1}P_R$ denote the embeddings, scaling and
extraction just described, including $B^{-1}=A^{-1}R$. Denote
the initial rows by $H_{\rm old}$ and let $F_0$ index the $k$
free columns of $Z_0=I-E_S T^{-1} H_{\rm old}$ in
\cref{sec:cache}. Its other columns
vanish. In place of the square $U^{-1}$ retain
\begin{equation}\label{eq:free-fix}
                U^{-1}E_J^{\mathsf T} C_2 P_R H_{\rm old} E_{F_0},
\end{equation}
of area at most $2hk$. To apply $Z_0$ take the free input
coordinates, use $Q P_R H_{\rm old} E_{F_0}$ for the first part and apply
$C_1 E_I$ after \eqref{eq:free-fix} for the correction. Then
extract and subtract as in the definition of $Z_0$. The transpose
reverses these operations. All products forming the retained
matrix can be made during the dense preprocessing.

\subsection{Combining intervals of scales}\label{sec:merges}

The following lemma is the main selection argument. Its extra
first block row is used only during a rank test. All claims about
generic rank can be checked over a single residue field at a time.

Delete the first block row of $B$. More generally let $C$ have
$u$ block rows and $u+1$ block columns of width $b$, with all
leading square block minors units. Include any scales already
chosen in its rows. Its Krylov matrix is formed by adjoining an
arbitrary first block row and using input $E$ and $u+1$ powers
starting at zero. Its rank is independent of that row. In fact
replacing a matrix $A$ by $A+EV$ adds to each power block
$A^jE$ only combinations of earlier ones.

Cut the $u$ rows of $C$ into nonempty consecutive intervals of
lengths $u_i$, $0\le i<g$. The local problem for an interval is
formed by eliminating the preceding square prefix of $C$ and
retaining its next $u_i$ block rows and $u_i+1$ block columns.
It still has unit leading block minors. Row scalings before the
interval cancel in the Schur complement. Suppose the local Krylov
coranks are at most $h_i$.

\begin{lemma}\label[lemma]{lem:merge}
Multiply row blocks of interval $i$ by $z^i$. Over the rational
function field, the combined Krylov corank is at most $\sum_i h_i$.
One can choose a constant first block row and a constant block row
$F$, with $O(((u+1)b)^\omega)$ ring operations, so that for the
augmented and scaled matrix $A(z)$ the block Hankel matrix
\[
             [F A(z)^{j+l} E]_{0\le j,l\le u}
\]
has generic corank at most $2\sum_i h_i$. At any tested value its
corank is an upper bound on the right Krylov corank.
\end{lemma}
\begin{proof}
Write $C=L'V$, where $L'$ is invertible block lower triangular
and $V$ is block upper echelon, with identity pivot blocks and an
extra last column. Take as first row $P$ the sum of the block
rows of $V$ plus $I_b$ in the last block. Denote the augmented
constant matrix by $B'$. For every $j=0,\ldots,u$,
\[
        P_j-P_{[0,j)} C_{[0,j),[0,j)}^{-1} C_{[0,j),j}=I_b .
\]
Indeed the term subtracted is the sum of the first $j$ blocks in
column $j$ of $V$. This proves invertibility of every leading
block submatrix of $B'$.

Group the extra block with interval zero, giving sizes
$v_0=u_0+1$, $v_i=u_i$ for $i>0$. Use a block factorization
$B'=L\,\diag(D_i)\,U$ in these groups with $L,U$ unit triangular.
Write $H=L^{-1}E$. Then $\mathcal K_{v_i}(D_i,H_i)$ has corank at
most $h_i$. For $i=0$ this follows from first-row independence.
For $i>0$ eliminate the preceding rows of $C$ first. Write the
local problem as $[G_i,S_i]$, with initial block $G_i$.
The remaining first row on these positions is $[I_b,Y_i]$.
Eliminating its initial identity gives
$D_i=S_i-G_iY_i$ and $H_i=-G_i$. Adjoining a zero first row
to $[G_i,S_i]$ gives, after removing the initial identity in its
Krylov matrix, precisely $\mathcal K_{u_i}(S_i,G_i)$.
The same invariance under input feedback proves the claim.

We pass from powers to shifted inverses. For any square matrix
$T$ and $m$ distinct shifts $x_l$ with $T-x_lI$ invertible, the
matrices $(T-x_lI)^{-1}$ have the same linear span as
\[
          P(T)^{-1}T^j,\quad 0\le j<m,\qquad
          P(X)=\prod_l (X-x_l).
\]
Indeed $P(X)/(X-x_l)$ form a basis of polynomials of degree
below $m$, by evaluation at the shifts. All matrices commute
with $P(T)$. Consequently the horizontal concatenation of
$(T-x_lI)^{-1}E$ has the rank of $\mathcal K_m(T,E)$, and stacking
$F(T-x_lI)^{-1}$ gives the analogous left rank. These statements
use a common invertible multiplier on the outside and an
invertible change of polynomial basis on the inside. The span
calculation is verified in \file{extra/Resolvent.lean}.

Choose $v_i$ shifts $x=z^i\lambda$ per group $i$, using independent
indeterminates $\lambda$. This field extension is for the proof
only. For a shift in group $i$ write
\[
 A(z)-z^i\lambda I=\diag(z^{\min(j,i)}I)_j\,N_i,\qquad
 N_i=\diag(z^{(j-i)_+}I)_j B'
                    -\lambda\diag(z^{(i-j)_+}I)_j.
\]
At $z=0$ the rows of $N_i$ before group $i$ are unchanged
from $B'$, the diagonal block of group $i$ is reduced by
$\lambda I$, and the rows below it come from $-\lambda I$.
Eliminating the preceding groups gives the invertible block
$D_i-\lambda I$. Thus $N_i^{-1}$ is regular at zero. Moreover
\[
      (A(z)-z^i\lambda I)^{-1}E=N_i^{-1}E .
\]
At zero this has no entries below group $i$ and has group $i$
equal to $(D_i-\lambda I)^{-1}H_i$, by the same elimination.
Concatenate the columns in group order. At zero the result is
block upper triangular and its diagonal blocks have ranks
at least $b v_i-h_i$ by the local change of basis. Choosing
minors on the diagonal proves the right rank bound. Specializing
a matrix of rational functions regular at zero cannot raise rank.
Extending the field of scalars has not changed the rank of the
original Krylov matrix.

To choose a left block row for a local pair $D_i,H_i$, retain
independent columns of its Krylov matrix greedily in power order,
breaking ties by input index. On each input $j$ these form a prefix
of length $\ell_j$. Indeed multiplying a dependence by $D_i$
gives a dependence on earlier columns at the next power.
For row $j$ of $F_i$ take the row of a left inverse on the
retained columns dual to the last retained power of $j$, or zero
for an empty prefix. The rows
$(F_i)_{j,:}D_i^{\ell_j-1-u'}$ for $0\le u'<\ell_j$ pair with
the retained columns in a unit upper triangular matrix in order
of $(u',j)$. A column at an earlier power or earlier input of the
same power has zero pairing, by the greedy order. Consequently
the corresponding left Krylov matrix has corank at most $h_i$ too.
Take $F=[F_0,\ldots,F_{g-1}]U$. For the left test use
\[
 z^i F(A(z)-z^i\lambda I)^{-1}
            = F N_i^{-1}\diag(z^{(i-j)_+}I)_j .
\]
The row scaling is invertible at the generic point. At zero all
blocks before $i$ vanish. Block $i$ is
$F_i(D_i-\lambda I)^{-1}$ because eliminating the preceding
columns replaces $F$ in this block by $(F U^{-1})_i=F_i$.
Stacking the rows now proves the left bound in exactly the
same way. The product of the two Krylov matrices is the stated
Hankel matrix. Constant power doubling, block elimination and
the local left inverses fit the claimed cost. No auxiliary
indeterminate or shifted inverse is needed in the computation.
\end{proof}

\subsection{A binary tree of rank tests}\label{sec:binary}

We detail the allowance for rank loss. In particular the smallest
intervals will not need exact polynomial determinant computation.
In a family of square matrices of order $N$ and entry degree $d'$
over a field, an excess corank of $e$ at a point, relative to
generic corank, makes any nonzero maximal generic minor vanish
there to order at least $e$. Apply constant row operations on that
minor to make $e$ rows zero at the point. Thus among $J$ distinct
points the smallest excess corank is at most $Nd'/J$.
A proof over an arbitrary field, given a nonzero minor, is in
\file{extra/RankLoss.lean}.
The stopping test can use any known upper bound on generic corank,
plus $\lfloor Nd'/J\rfloor$. A failure of that test after unit-pivot
elimination persists in every remaining residue field. Consequently
the same trial count suffices along each path, even if different
prime divisors need different successful points. The procedure
splits at nonunit pivots, without ever assuming a simultaneous
good point in advance.

Use a balanced binary tree on $U$ block rows of a local problem.
For any $1\le w\le t$ we can make its right Krylov corank
$O(bU/w)$ using
\begin{equation}\label{eq:binary-cost}
    \widetilde O\big((bU)^\omega U^{2/3}
                         +b^\omega U^2 w\big)
\end{equation}
ring operations for the ranges below. A single block row needs
only scale one, since its first block is a unit matrix in the
sense of invertibility. At each internal node of length $u$ apply
\cref{lem:merge} with two children, using a common number
$J=\lceil 16 Uw\log_2(2U)\rceil$ of nonzero test points.
Their number will be less than every remaining characteristic.
With $N=(u+1)b$ the entry degree of the Hankel matrix is at most
$2u$. Give the parent twice the sum of its children's allowances
plus $\lfloor 2Nu/J\rfloor$. Contributions from depth $i$
are amplified by $2^i$, but there are at most $2^i$ nodes there
and each has $u=O(U/2^i)$. Hence the total allowance at the root
is $O(bU^2\log(2U)/J)$, as claimed. After the test retain just
the chosen scales for the next merge.

Here is how to achieve \eqref{eq:binary-cost}. The different
moments of the test are $FA(z)^jE$, $0\le j\le2u$, with $A(z)$
affine in $z$. Put $l=\lceil u^{2/3}\rceil$ and suppose
$l^2=O(N)$, as will hold here. By polynomial matrix doubling
form $A(z)^l$. Form the blocks $A(z)^jE$ for $0\le j<l$ by
successive multiplications. At one step stack their current
coefficient columns, at most $O(bl)=O(N)$, and use the two
constant coefficient matrices of $A(z)$. These operations cost
$\widetilde O(N^\omega l)$ in total.

Form the left blocks $F A(z)^{il}$ successively, up to
$i=\lfloor2u/l\rfloor$. Cut each polynomial row into pieces of
length $l$ and stack them, obtaining $O(bu/l)=O(N/l)$ rows.
Multiply this stack by $A(z)^l$ and shift and add the overlapping
pieces. A constant-coefficient product of shape $N/l,N,N$
costs $O(N^\omega/\sqrt l)$ using outer block counts $l,l^2,l^2$
with exponent four by \eqref{eq:avz-shape}, and inner square
products of size $O(N/l^2)$, with rounding. Polynomial coefficients
cost another $\widetilde O(l)$. With $O(u/l)$ steps this is
$\widetilde O(N^\omega u^{2/3})$. Finally stack all left pieces
at once, of total height $O(b(u/l)^2)=O(N)$, and multiply by
the short right blocks. Recombining their coefficients gives
all the moments. Space is $\widetilde O(N^2u^{2/3})$ ring
elements. This computation uses only the affine dependence of
the rows and the stated dimensions.

Evaluate the distinct blocks at all $J$ points by monic remainder
trees, and test each Hankel corank by the shifted degrees in
\cref{sec:blocks}. This costs $\widetilde O(b^\omega u J)$ operations
at the node, including evaluation since $J\ge u$, and
$\widetilde O(b^2 u J)$ elements for the tables. At each tree
level node lengths sum to $U$. The dense Schur complements and
left rows can be formed within the first term of
\eqref{eq:binary-cost}. Summing levels proves that bound with
$\widetilde O((bU)^2 U^{2/3}+b^2 U^2 w)$ elements of storage.

\subsection{A short appended interval}\label{sec:short-merge}

One further speedup concerns a merge at total length $O(t)$ with
only $O(t/G_0)$ new blocks, $1\le G_0\le\sqrt t$. The right
interval rows alone are multiplied by the parameter, so the
trial matrix has form $A(z)=A_0+zUV^{\mathsf T}$ with inner
dimension $r=O(c/G_0)$. One can pad that dimension to
$\Theta(c/G_0)$. To obtain the moments put
$H=(I-xA_0)^{-1}\bmod x^e$ with $e=O(t)$ large enough for all
the powers required. Over this truncated ring the resolvent
identity gives
\begin{equation}\label{eq:resolvent}
 \sum_{j<e} x^j F A(z)^j E =
 FHE+\sum_{i=1}^{e-1}(xz)^i FHU(V^{\mathsf T}HU)^{i-1}V^{\mathsf T}HE .
\end{equation}
This follows by expanding in the number of occurrences of
$zUV^{\mathsf T}$.

First obtain all four series involving $H$ as constant-matrix
moments between blocks of width $O(r)$. Take $\lceil\sqrt e\rceil$
short powers on the right and the corresponding giant steps
on the left, concatenating by doubling. The largest concatenation
has width $O(r\sqrt t)$. Cutting it into lengths $c$ costs
$\widetilde O(c^\omega (1+r\sqrt t/c)^2)=
\widetilde O(c^\omega t/G_0^2)$ operations, including the final
product forming all pairs. Next work over the truncated ring
with the fixed matrix $V^{\mathsf T}HU$ of order $r$, using
the same construction on blocks of width $b$. Now
$b\sqrt t=O(r)$, so the cost including polynomial arithmetic is
$\widetilde O(r^\omega t)$, no larger. The working space is
$\widetilde O(c^2t/G_0^2)$ elements, including the $O(b^2t^2)$
output coefficients. Together with the general affine computation
of \cref{sec:binary} this gives the time
\begin{equation}\label{eq:two-moments}
         \widetilde O\big(c^\omega
                       \min(t/G_0^2,t^{2/3})\big).
\end{equation}

\section{Time and space of the adaptive algorithm}\label{sec:budget}

We give the full accounting for \cref{thm:adaptive}. In particular
we count the first construction and each subsequent modification
of a compact inverse. Continue to use $c=\Theta(n^4)$ rounded
up to a power of four, $k$ initial parameters, $g$ selected cells
and $\lambda$ bits at the start of the current round. Take $c$
large enough for both initial matrices and all variables.
A ring-operation bound is multiplied by $\widetilde O(\lambda)$
and summed over rounds according to \eqref{eq:budget-width}.
All finite decimal constants below are exact rationals unless
an approximation sign or ellipsis is used.

\subsection{Products for many columns}\label{sec:many}

For $O(c^w)$ specified planes, $1\le w\le 3/2$, and a batch
of $\Theta(c^\delta)$ columns, the proof of \cref{lem:mixed}
gives a per-column cost $c^{E+o(1)}$ in ring operations, with
\begin{equation}\label{eq:many}
 E(w,\delta;x,y,z)=
 \tfrac32 x+ f(w-\tfrac32x,y,z+\delta)-\delta,
 \qquad x+y+z=1,\quad 0<x<2w/3,\quad y,z>0.
\end{equation}
Here $x,y,z$ are the fractions of the bit positions in the three
parts. Indeed the first part of \eqref{eq:short-product} gives
at most $c^{3x/2+o(1)}$ keys. Split each group into batches of
size at most $\lceil c^{w-3x/2}\rceil$. This still gives at most
$c^{3x/2+o(1)}$ batches, even for repeated planes. The middle
matrix product has dimensions with exponents $w-3x/2,y,z+\delta$.
The first transformation, middle table preparation and last
transformation have respective total exponents
$1+x/2+\delta,w+y,w+z+\delta$. Each is covered since $f$ is at
least the sum of any two of its arguments. The bit length of the
integer counts in the transpose is still $O(\log q)$, increasing
the lifting precision by $O(\log q)$ if necessary.
Apply this calculation one input bit at a time, combine the counts,
and handle the diagonal, boundary and scalar terms by sorted sums.
This works for both directions of a product with arbitrary mixtures
of grid and transfer rows. The ordinary incidence multiplier takes
only a bounded number of values. For a transpose split by this
multiplier before recombining. Multiplicities and short terms may
also be transposed directly.

\subsection{Explicit columns}\label{sec:narrow}

When $k\le K_*=\lceil c n^{-1/2}\rceil$, keep $Z$ explicitly
and use $p=\lceil n^{1.85}\rceil$ in \cref{sec:batches}.
Computing the selected rows times $Z$ and updating $Z$ by
\eqref{eq:adapt-update} need only products of shape $c,K_*,p$
or smaller. In particular the selected rows can be expanded before
multiplication. Cut the long dimension into lengths $K_*$ and use
\eqref{eq:avz-shape} on dimensions with exponents $3.5,3.5,1.85$.
The per-batch cost is at most
$c K_* n^{0.10^2/1.85+o(1)}$ ring operations. The weighted batch
count is $\widetilde O(n^{2.15})$ by \eqref{eq:budget-width}, so
the bit exponent is at most
$9.65+0.10^2/1.85<9.656$.

At small projection rank take the required $s'+1$ grids, but in
each grid use only the $g$ cells of \cref{sec:initial}. Partition
these cells into groups of at most $K_*$, giving $O(c^{1.3375})$
rows per group. Stop the column recursion when the block width
is at most $B_*=\lceil c^{1/4}\rceil$. At such a leaf compute all
its residuals by groups, padding the width to $B_*$ for products.
Eliminate the resulting dense array by ordinary column elimination.
Here \eqref{eq:many} gives the per-column exponent
\[
 E(1.34,1/4;0.80,0.19,0.01)=60804/43225<1.40669 .
\]
The dense elimination exponent per column is at most
$1.34+1/16=1.4025$, by cutting the long dimension into lengths
$B_*$. Internal nodes use the actual selected rows as before.
On each path the padded widths sum to $O(k+B_*)$. Moreover
\[
      \sum_{\rm explicit}\lambda(k+B_*)(1+g/K_*)
          =\widetilde O(c)
\]
by \eqref{eq:budget-width}, $k,B_*\le K_*$ and $B_* n=O(c)$.
The summed leaf exponent is below $4+4\cdot1.40669<9.627$.
Even an array with $O(cq)$ rows for one such leaf fits in
$\widetilde O(cq B_* n)$ bits. A split during dense elimination
needs no new plane products on the continuing path.

\subsection{The initial compact representation}\label{sec:firstcompact}

For all $k>K_*$ put $a=2\alpha$, with either $\alpha=0.3382$
or the value of \cref{thm:adaptive}. Thus $0.6764\le a\le0.67648$.
Take $t$ to be a power of four within a constant factor of $n^a$.
The block size, batch width and number of added pivots between
reconstructions will be
\begin{equation}\label{eq:widths}
               b=c/t,\qquad p=\sqrt b,\qquad s=c/\sqrt t .
\end{equation}
These are integers and $s/p=\sqrt c$. Take
$w=tk/c$, so $1\le w\le t$ for large $n$. The target initial
Krylov corank is $O(c/w)=O(s^2/k)$. The useful weight bounds are
\begin{equation}\label{eq:weight-w}
        \sum_{k>K_*}\lambda=\widetilde O(n^{1/2}),\qquad
        \sum_{k>K_*}\lambda w=\widetilde O(t).
\end{equation}
Both follow immediately from \eqref{eq:budget-width}.

Recover the pivot rows and columns of $C_0$ by unit-pivot
elimination, pad to $c$, and make the interleaved matrix of
\cref{sec:shift}. This initial matrix is built exclusively
from the transfer, the diagonal shifts and permutations. It
therefore admits the quasi-linear single-column product of
\cref{lem:mixed}. Split the $2t-1$ scale positions into
$O(t/U)$ intervals of lengths comparable to $U=t^\eta$ with
$\eta=0.774$. Compute the local Schur complements by balanced
splitting at interval boundaries, at cost $\widetilde O(c^\omega)$
operations. Apply \cref{sec:binary} with this $w$ to each
interval. Their total corank allowance is $O(c/w)$.
The two terms of \eqref{eq:binary-cost} across the intervals are
\[
   \widetilde O\left(
      c^\omega t^{-5/4} U^{23/12}
             + b^\omega t U w\right).
\]
The condition $l^2=O(N)$ used there holds even for a length
$O(t)$, since $t^{1/3}=O(b)$. By \eqref{eq:weight-w} the
two total bit exponents are at most
\[
 \begin{aligned}
    9.5+(23\eta/12-5/4)a&<9.6580,\\
    9+(\eta-1/4)a&<9.355 .
 \end{aligned}
\]

For the top merge multiply interval $i$ by $z^i$ as in
\cref{lem:merge}. Use the true first block row and test the
symmetric construction $W_0=K^{\mathsf T}BK$ of
\cref{sec:correction}. Its generic corank is $O(c/w)$ by the
right Krylov assertion and invertibility of $B$. Its entry degree
is $O(t^2/U)$ by the moment formula. The root multiplicity
argument gives a successful value within $O(t^2w/U)$ trials for
a further allowance $\lceil c/w\rceil$. Both this count and the
binary test counts are at most $\widetilde O(t^{3-\eta})=o(q)$.
Hence the required nonzero points are available without a larger
prime cutoff. One may take the entry degree bound times the matrix
order divided by the extra allowance, rounded up and increased by
one, as the trial limit. In all tests only the achieved corank is
needed.

At this top merge process points one at a time. Form the moments
by $O(t)$ applications to $b$ columns at cost $\widetilde O(c^2)$
per point. The corank test uses $\widetilde O(b^\omega t)$,
which dominates this bound since $t^{5/4}\le O(c^{1/4})$.
Across rounds the exponent is thus at most
\[
                      9+(7/4-\eta)a<9.6603 .
\]
The remaining dense preprocessing and the final transition back
to explicit columns cost at most $n^{9.5+o(1)}$ bit time by
\eqref{eq:weight-w}. For initial space, the two binary-tree
terms in elements are bounded by
$\widetilde O((bU)^2 U^{2/3}+b^2 U^2 w)$ per interval.
Here $\lambda=\widetilde O(n^{1/2})$ and
$\lambda w=\widetilde O(t)$, so both occupy fewer than
$\widetilde O(n^9)$ bits. Only one interval is active at a time.

\subsection{Long sequences of pivots}\label{sec:prefix}

For $K_*<k\le s$ retain the rectangular correction
\eqref{eq:free-fix}. Its area is at most $O(s^2)$ and all subsequent
pivots fit into the cache \eqref{eq:cache}. For $k>s$ use the
square correction \eqref{eq:fix-inverse}. Whenever $s$ new pivots
have accumulated, rebuild the inverse on the extended prefix
and empty the cache. The following argument avoids paying the
initial selection cost at every extension.

Let $j$ denote the number of completed extensions of length $s$.
For $j\ge1$ let $2^i$ be the largest power of two dividing $j$.
Merge the saved prefix numbered $j'=j-2^i$ with the appended part
of length $2^i s$. Put $G_0=\sqrt t/2^i$. This new interval
has $2t/G_0$ interleaved block rows. Under the ordering of
\cref{sec:shift}, the earlier leading submatrix, including its
diagonal shifts, is unchanged. Save each prefix's scales
separately. The right child problem is the Schur complement
after eliminating all preceding block rows of the rectangular
problem of \cref{sec:merges}. Use \cref{sec:binary} on it with
$U=2t/G_0$ and $w=U$, giving right corank $O(b)$.
The binary construction applies verbatim for $w\le 2t$.

Apply the two-interval case of \cref{lem:merge}, giving the
additional allowance $bG_0$. The required $O(t^2/G_0)$ points
and the right-child trial count are $o(q)$. A bound on the
right Krylov corank satisfies
\[
       h_0=O(s^2/k),\qquad
       h_j=2(h_{j'}+O(b))+bG_0 .
\]
To see the effect of repeated doubling, write $j$ as a sum of
$v$ distinct powers of two in decreasing order. Then
$2^v\le j+1\le1+k/s$. A summand added at bit $i$ is amplified by
at most $2^i$. Thus the initial contribution is $O(s)$ and each
subsequent one is also $O(s)$, giving $h_j=O(s\log(2t))$.
Restore the true first row and use the symmetric construction.
The correcting square has at most $\widetilde O(s^2)$ entries.

At fixed $i$ there are at most $k/(s2^i)$ such extensions on
a path. By \eqref{eq:budget-width} the sum of their starting
bit lengths, with repetitions, is $\widetilde O(G_0)$. There is
no additional first-construction term in this count.
The following table gives total costs at this level after weighting,
in multiples of $c^{\omega+o(1)}$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Operation & Factor\\
\midrule
Constant matrices, dense decompositions and corrections & $G_0$\\
Right interval, \eqref{eq:binary-cost}
 & $t^{2/3}/G_0^{23/12}+t^{3/4}/G_0^2$\\
Merge moments, \eqref{eq:two-moments}
 & $\min(t/G_0,G_0t^{2/3})\le t^{5/6}$\\
Merge evaluation and rank tests & $t^{3/4}$\\
\bottomrule
\end{tabular}
\end{center}
For example the last line uses $O(t^2/G_0)$ tests, each with
$\widetilde O(b^\omega t)$ operations. Thus all extensions
together have bit exponent at most $9+5a/6<9.564$.

In this level the round has already selected at least $c/G_0$
pivots, so $\lambda=\widetilde O(G_0)$. The evaluation table
has $O(b^2 t^3/G_0)=O(c^2 t/G_0)$ entries, hence
$\widetilde O(c^2t)$ bits. For the moments one may bound the
space by $\widetilde O(c^2t^{2/3}\lambda)$ bits, using
\eqref{eq:resolvent} only when $t/G_0^2\le t^{2/3}$.
As $G_0\le\sqrt t$, this fits the claimed bound.
The binary tree on the right interval obeys the same space
bound or the evaluation-table bound, by substituting $U=2t/G_0$
and $w=U$ in \cref{sec:binary}. Only logarithmically many levels
occur. Prefix lists themselves need at most $O(t\sqrt t)$
scalars and can be read sequentially.

\subsection{The three largest costs}\label{sec:balance}

It remains to account for the batches between constructions.
For $p=\sqrt b$ all the polynomial products in
\eqref{eq:toeplitz-solve} cost $\widetilde O(tb^2)$ ring
operations up to $n^{o(1)}$. The square correction, cache and
its updates cost $\widetilde O(s^2)$ by the same rectangular
bound. For the rectangular correction of height $O(s^2/k)$ and
width $k$ cut the height into lengths $k$. Here $s^2/k\ge k$
and $k\ge b$, so $p\le\sqrt k$. This again costs $O(s^2)$.
All three estimates are of order $c^2/t$ up to the allowed
factors. The batches have total weight
$\widetilde O(c/p)$ by \eqref{eq:budget-width}. Thus this part
has bit exponent $10+\alpha-a=10-\alpha$.

The other batch cost is $O(t)$ products on $O(p)$ columns with
arbitrary selected rows, in either direction. Put
$\delta=(2-\alpha)/4$ so $p=\Theta(c^\delta)$.
Equation \eqref{eq:many} gives a total bit exponent
$4+4E(1,\delta;x,y,z)+a$. Finally the small projection
calculation with $p$ separate grids has cost bounded by
$\widetilde O(\sum \lambda c k p)=\widetilde O(c^2p)$,
of exponent $10-\alpha$. The internal nodes cost at most
$n^{9+o(1)}$ in that calculation. During batches, selecting
columns on $O(p)$ inspected coordinates costs at most
$O(c q^{5/4})$ operations per batch by square blocking. The
same bound covers the internal nodes within a batch. The
witness tests at the leaves cost $\widetilde O(c)$ operations
per pivot plus the split costs of \cref{sec:rounds}. Scanning
and forming the necessary geometric descriptions uses
\cref{sec:records}. In particular no product scans the list
of all grid rows.

For fixed rational ratios, take $\alpha=0.3382$ and use groups
of $\lceil c^{0.4154}\rceil$ right hand sides, padding the last
group. Since $0.4154<\delta$, the per-column bound applies to
the batch as a whole. Direct substitution gives
\[
 E(1,0.4154;0.459,0.478,0.063)
       =\frac{8877880545249}{7123232480000}<1.246328 .
\]
Hence $4+4E+a<9.661712<10-\alpha$.

To obtain the stated limit choose $y=z+\delta$ and put
$u=1-3x/2$, $x=2(1-u)/3$, $y=(1-x+\delta)/2$. On
$y/2<u<y$ the expression for $E$ becomes
\[
 E=\frac43-\frac{5(1+3\delta)}{36}+
              \frac{13u}{36}+\frac{(1+3\delta)^2}{144u}.
\]
Take $u=(1+3\delta)/(2\sqrt{13})$. Then
$0.311<u<0.312$, $0.478<y<0.479$, and $z>0$. This gives
\[
 E=\frac43-\frac{(5-\sqrt{13})(1+3\delta)}{36}.
\]
Equating $4+4E+2\alpha=10-\alpha$ gives exactly the value
in \cref{thm:adaptive}. No global optimality is needed.
For another purely rational choice, take
$\alpha=0.33823636519666258943$ and $u=0.31150891423856$,
with $\delta,x,y,z$ as above. Direct rational substitution
still gives $4+4E+2\alpha<10-\alpha$, now with
$10-\alpha=9.66176363480333741057$.
The fixed-ratio arithmetic is checked in \file{extra/Budget.lean}.

For uniformity in the limiting case approximate $\alpha$ and $u$ to within
$1/\lceil\log_2(n+2)\rceil$ by rational comparisons after squaring.
Round positions to the nearest bits, so the two long sides have
the same size up to constant factors. For the short ratio $u/y$
search the short explicit formulas of \cref{sec:records} whose
ratio is at least the required one, minimizing the exponent per
long dimension. Padding fits any fixed rational ratio strictly
above the limit for all sufficiently large $n$. Continuity of
\eqref{eq:avz-shape} gives the limiting upper bound, with only
subpolynomial overhead. All comparisons of rational powers can
be implemented by raising integers to the cleared powers.

\begin{proof}[Conclusion of \cref{thm:adaptive}]
The initial kernels use exponent $135/14$, explicit branches
less than $9.656$, compact preparation less than $9.6603$ and
extensions less than $9.564$. The three costs just analyzed
give the bound. Pivot inversions do not change it. For example
each rank trial on $u$ blocks uses $O(bu)$ inversions. At
each level the block counts sum to $O(t)$, and the number of
trials at any node is $O(t^3)$, including the top merge with
$O(t^{3-\eta})$ trials. Even the coarse allowance
$\widetilde O(ct^3)$ per tree or merge, $O(\sqrt t)$ extensions
per round and $\sum\lambda^2=\widetilde O(n^2)$ give total bit
exponent at most $6+7a/2<8.37$. Batches use $O(q)$ pivot
inversions each and a final column elimination uses $O(c)$.
Even $O(c)$ batches per round fit for these inversions.
The constant-matrix decompositions in the selection trees use
$O(c)$ pivots per level. Sorted products and stack tapes as in
\cref{sec:records} suffice throughout. The dense arrays use
$\widetilde O(c^2 n)$ bits. For a mixed batch the time of one
product, even at full bit length, bounds its temporary space by
$n^{4E+2-\alpha+1+o(1)}$, below $n^9$. For a narrow leaf the
same check gives $n^{4(60804/43225)+1+1+o(1)}$ per group.
We process groups consecutively.

Every terminal branch gives the correct table up to a unit.
Apply the digit recovery of \cref{sec:digits} and the field and
interpolation costs of \cref{sec:fold} with the original
$q=s^2$ of \eqref{eq:params}. At most $O(qn)$ recoveries suffice
even to extend the full table, each in $\widetilde O(n^6)$
bit time with reused space. The field constructions and small
prime computation also fit. This proves the deterministic
bound for arbitrary bases, including the no-solution output.
\end{proof}

\subsection{Saving space in the initial kernel computation}\label{sec:panels}

The largest working array in the preceding proof has order $c$
in both dimensions and entries of up to $n$ bits. In the initial
solve only the image of $P_0=I-KGY$ is needed. We can obtain a
basis of this image one panel at a time.

\begin{corollary}\label[corollary]{cor:panels}
The time bound of \cref{thm:adaptive} holds with
$\widetilde O(n^{8.975})$ working bits.
\end{corollary}
\begin{proof}
Use the following fixed exponents for the initial step only:
\[
     \sigma=1/40,\qquad \gamma=0.519,\qquad
     R=4-\sigma,\qquad H=3+\gamma .
\]
Start a round of \cref{sec:initial} as before if its initial bit
length $\lambda$ is at most $n^{1-\sigma}$. Otherwise take the
number $t_0$ of blocks of the parity construction to be a power
of two of order $n^\gamma$, put $b_0=c/t_0$, and use panels of
width $m=\Theta(n^R)$ rounded up to a multiple of $b_0$.
Use the same block count throughout that round, including on
any continuing child. The two choices require only two integer
moment computations. These cost at most $n^{9+\gamma+o(1)}$
bits of time and $\widetilde O(n^{8+\gamma})$ bits of space.
Their distinct moment blocks occupy $\widetilde O(c^2)$ bits.

Consider just the rounds with larger $\lambda$. For these the
determinant bound \eqref{eq:weight-h} gives
\[
     \sum\lambda h=\widetilde O(n^{4+\gamma}),\qquad
     h=\widetilde O(n^{H+\sigma})=o(m).
\]
Here $h$ is known upon completing the approximant basis. Its
bound persists under further reductions within the round.
A round restarted from the integer moments includes the cost of
recomputing this basis. The sum is valid even for a round that
later terminates at a split. Charge the modulus present at
completion of the basis, whose logarithm is comparable to the
starting bit length. The charged moduli at each restart depth
are pairwise coprime. The approximant basis and truncated inverse
use bit exponent $1+\gamma+(4-\gamma)\omega<9.36$ and
$\widetilde O(c b_0\lambda)$ bits of space.

\smallskip\noindent
\textbf{Generating one panel.}
For a panel $J$ of output columns compute $(GY)_{*,J}$ as
follows. Run over consecutive panels $I$ of block rows of $G$.
The displacement formula after \eqref{eq:toeplitz-solve} needs
the first block column, available by convolution, and the last
block row of the preceding panel. For the other entries form
the products $D_i V_{1-t_0-j}$ for $i$ in the current panel and
all $j\ge1$ by one rectangular product of shape $m,2b_0,c$.
Diagonal prefix sums starting from the saved boundary give
$G_{I,*}$. Its product with $Y$ is obtained by applying
$Y^{\mathsf T}$ to the transposed rows by Horner evaluation.
Keep only columns $J$ of the result. Having processed all $I$,
apply $K$ to the assembled columns and subtract from the
corresponding identity columns. This gives exactly $(P_0)_{*,J}$.
One panel at a time and a constant number of arrays of $O(cm)$
entries suffice. We recompute the rows of $G$ for each new $J$.

There are $O(n^{2\sigma})$ pairs of panels. The total bit
exponent for their dense products is at most
\[
          1+2\sigma+f(4,R,4-\gamma)<9.66045.
\]
At each $J$ the Horner passes use $\widetilde O(c^2 t_0)$
ring operations. Including all $J$, their bit exponent is at
most $9+\gamma+\sigma=9.544$. The repeated scans, boundary
operations and layout changes fit these bounds.

\smallskip\noindent
\textbf{Merging the image bases.}
Append each new panel to a basis selected so far and keep
independent original columns by applying the row recursion of
\cref{sec:initial} to the transpose. Row pivots in the recursion
select original rows because each residual row differs from
its original by a combination of the earlier pivot rows.
The retained columns form a basis of the accumulated image and
there are at most $h$ of them. All decompositions use the same
unit-pivot and split rule. The order of the rows presented to the
recursion is $O(m)$.

At a node of height $v$, cut the long dimension into lengths
$v^\rho$ and the rank dimension into lengths $v^\nu$, with
$\rho=4/R$ and $\nu=H/R$. With
$\epsilon=f(\rho,1,\nu)-\rho-1$, the cost is at most
\[
          O\big(c v^{1+\epsilon}(1+r_v/v^\nu)\big)
\]
up to subpolynomial factors, where $r_v$ counts the node's
pivots. This follows by applying one fixed rectangular shape to
each padded product. At a level the pivot counts sum to at most
$h$. Summing levels and panels uses
$O(n^\sigma c m^{1+\epsilon}(1+h/m^\nu))$ operations up to
subpolynomial factors. Since $m^\nu=\Theta(n^H)$, weighting by
$\lambda$ gives the bit exponent
\[
                1+\sigma+f(4,R,H)<9.66112 .
\]
After this pass, for the image basis $Z'$ the elimination on
$BZ'$ and all further thin products have at most $h$ columns
or inner dimension, with at least two sides bounded by $O(h)$.
Square blocking bounds their cost by
$O(c(1+h)^{\omega-1})$ up to subpolynomial factors, of bit
exponent at most $5+(H+\sigma)(\omega-1)<9.44$. Applying $B$
itself uses the single-column procedure. All these operations
again fit in $\widetilde O(cm\lambda)$ bits.

\smallskip\noindent
\textbf{Space on the other branches.}
In the initial computation, restart from the shared integer
moments and keep only the active large workspace. The data passed
to the later selection rounds consist of bases of width $O(k+g)$
and short labels. Their aggregate size, including pending copies,
is $\widetilde O(c^2)$ bits by \eqref{eq:budget-width}.
Explicit selection uses $O(c K_*)$ residues and the leaf
storage of \cref{sec:narrow}. On compact branches
$\lambda=\widetilde O(n^{1/2})$. The initial interval tables
of \cref{sec:firstcompact} have bit exponents at most
$8+1/2+(8\eta/3-2)a$ and $8+(2\eta-1)a$.
The extension tables of \cref{sec:prefix} have bit exponents at
most $8+a$ and $8+7a/6$. Each of these is below $8.8$.
The mixed products, field and interpolation steps use less space
as well. Thus the maximum storage is
$\widetilde O(n^{4+R+1})$ bits. Both new time exponents lie
strictly below $10-\alpha$.
\end{proof}

\section{Recovering an image in smaller space}\label{sec:condensed}

We can save more space by using a deterministic rank condenser on
both sides of a matrix. The large products will now take place over
auxiliary moduli. The point of choosing the condenser carefully is
that it too admits a fast product over \emph{each} auxiliary modulus,
even though its rank guarantee is over the original residue fields.

\begin{theorem}\label{thm:condensed}
For binary discrete logarithms as in \cref{thm:main}, the deterministic
time bound of \cref{thm:adaptive} holds with
$\widetilde O(n^{17/2})$ working bits.
\end{theorem}

We keep the fast selection algorithm, with a different initial
kernel computation in place of \cref{sec:panels} and changes in the
scheduling of polynomial products in \cref{sec:compact}.
We take full small prime powers through $\max(2q,12c)$, still
$O(q^2)$. This fits even the larger cutoff and small-prime
budget of \cref{sec:fold}. Replacing $L$ by the remaining
cofactor preserves the lift argument of \cref{lem:extra} because
the additional factors removed are coprime to it.

\subsection{A short list of two-sided measurements}\label{sec:windows}

Use the folded Wronskian construction of
\cite{FS,FG}. We include the needed estimate because its use for
the row and column spaces simultaneously, and the treatment of
nonreduced residue rings below, are important here.

Fix $1\le h\le c$ and put $J=\lceil 4c/h\rceil$. Let $V$ have
$2hJ\le10c$ rows and $c$ columns with entries
\[
              V_{ij}=\theta^{ij},\qquad i,j\ge0.
\]
Denote its consecutive blocks of $2h$ rows by $V_l$,
$0\le l<J$. Work first over a field where the multiplicative
order of $\theta$ is at least $12c$.
\begin{lemma}\label[lemma]{lem:windows}
If $T$ has order $c$ and rank $r\le h$, some matrix
$V_l T V_l^{\mathsf T}$ has rank at least $r/2$.
\end{lemma}
\begin{proof}
We may suppose $r>0$. For an $r$-dimensional subspace identify
its vectors with coefficient columns of polynomials of degree
below $c$. Eliminate from the constant term upwards and normalize
the pivots to choose a basis $f_j=X^{d_j}g_j$ with $g_j(0)=1$
and distinct $d_j$. The polynomial
\[
             \det[f_j(X\theta^i)]_{0\le i<r,\ 1\le j\le r}
\]
is nonzero. Indeed after factoring $X^{d_j}$ out of column $j$
and setting $X=0$ we obtain the transpose of the Vandermonde
matrix on the distinct $\theta^{d_j}$. The original determinant
has degree at most $r(c-1)$.
If block $l$ loses $e_l$ dimensions on the subspace, each
of the $2h-r+1$ windows of $r$ successive rows inside that
block loses at least $e_l$. Each starting point gives a distinct
power of $\theta$. By the multiplicity bound of \cref{sec:binary},
\[
                     \sum_l e_l\le\frac{r(c-1)}{2h-r+1}.
\]
Apply this to the image and transpose image of $T$. For each $V_l$, the dimension lost on the subspace
$\operatorname{im}(T V_l^{\mathsf T})$ is at most that lost
on $\operatorname{im} T$, by intersecting with $\ker V_l$.
Consequently the two one-sided losses sum to an upper bound for
the two-sided rank loss. Their mean sum is below $r/2$ since
$J(2h-r+1)>4(c-1)$.
\end{proof}

\smallskip\noindent
\textbf{Choosing the ratio.}
We need this order condition in every remaining residue field
of $\Z/D$. Put $m=12c$. Maintain an element with the same known
order $e<m$ in every such field, initially $1$ of order one.
Scan the integers $a=2,\ldots,m$. Skip $a$ if $a^e=1$.
Otherwise compute its order up to $m-1$ by successive powers.
Use the split rule of \eqref{eq:split} whenever a difference
from one is a nonzero nonunit. If no power tested equals one,
use $a$ as $\theta$. Otherwise, for the new order $e'$, replace
the maintained element by one of order $\operatorname{lcm}(e,e')$.
Indeed, assign each prime power in this least common multiple to
one of the two orders containing it. Power the two elements down
to the assigned relatively prime orders and multiply. Factoring
the small integers $e,e'$ by trial is sufficient.
Return when the order reaches $m$. Each replacement at least
doubles the order. If the scan ended without success, all the
$m$ distinct nonzero residues $1,\ldots,m$ would be roots of
$X^e-1$ with $e<m$ in a remaining residue field, which is
impossible. One can even start this search afresh at every split.
With $O(n)$ starts, $\widetilde O(c)$ scalar tests per start and
$\widetilde O(n^2)$ bits of time per test the cost fits easily.
This search does not factor the working modulus.

\subsection{Successive extraction over a residue ring}\label{sec:extract-image}

Return to the construction of \cref{sec:initial}. Write
$t_0=\Theta(\sqrt n)$, $b_0=c/t_0$ and let $h$ be the nullity
given by the approximant basis. Put $T=P_0=I-KGY$ initially.
Every subsequent residual $T$ will satisfy
\begin{equation}\label{eq:invisible}
                     T Z=0,\qquad Z=K G W_0 .
\end{equation}
In every remaining residue field $Z$ has rank at least $c-h$,
since $YZ=W_0$. If $h=0$ the initial $T$ is zero.

Otherwise compute the list of $J$ measurements
$V_l T V_l^{\mathsf T}$ over the current ring. Perform elimination
with unit pivots, splitting as in \cref{sec:rounds}. Completed
decompositions and the ratio condition on $\theta$ persist on
a continuing child. Choose a measurement of greatest achieved
rank $s$. If $s>0$, take its pivot rows and columns. This gives
a selection $A$ of $s$ rows of $V_l$ and a selection $B$ of
$s$ columns of $V_l^{\mathsf T}$ with $U=ATB$ invertible. Retain
\[
                   X=TB,\qquad Y'=U^{-1}AT,
                   \qquad T\ \gets\ T-XY' .
\]
All old factors are retained. The update preserves
\eqref{eq:invisible}. In each residue field the rank decreases
by exactly $s$, by splitting the image into the span of $X$ and
the kernel of $A$ on that image. The chosen $s$ is at least half
the current rank in each field by \cref{lem:windows}. Hence there
are only $O(\log(2c))$ positive updates on a continuing path and
the sum of their widths is at most $h$.

It remains to justify the stopping test $s=0$. In that case all
measurements are zero in the current ring. This must imply that
$T$ itself is zero, even modulo prime powers. If $T$ is nonzero
at a component $p^e$ of $D$, let $p^a$, $a<e$, be the largest
common power dividing its entries there. Divide by $p^a$ before
reducing modulo $p$. The resulting nonzero matrix $\bar T$
still satisfies $\bar T\bar Z=0$, so has rank at most $h$.
All its measurements vanish, contradicting \cref{lem:windows}.
This use of \eqref{eq:invisible} avoids inferring a ring identity
from a field rank bound alone.

At termination $P_0=\sum XY'$. The collected $X$ columns span
its image, since they all belonged to that image. They are
independent with a left inverse. Indeed the selected rows $A$
from previous updates annihilate the later columns, with diagonal
blocks $U$ on the matching columns. Thus we have exactly the image
basis needed for the two final eliminations.

\subsection{Computing the measurements without the full matrix}\label{sec:short-width}

If the round starts at bit length $\lambda\le\sqrt n$, use
\cref{sec:initial} as written. Its dense arrays already fit.
Otherwise store the compact coefficients of $G$ and its first
block column. A round begins with the integer moments. Smaller
children restart from these moments. As in \cref{sec:panels},
\[
               \sum\lambda=\widetilde O(n),\qquad
               \sum\lambda h=\widetilde O(c t_0).
\]
For a large round both $c b_0\lambda$ and $c h\lambda$ are
$\widetilde O(c^2\sqrt n)$. We describe two passes per positive
update. One obtains all measurements, the other the two thin
arrays $TB,AT$. At the last update only the first pass is needed.

\smallskip\noindent
\textbf{Integer representatives.}
Take bounded nonnegative representatives of $D_i,V_j$ from
the dense expansion of $G$ in \cref{sec:blocks}, as well as of
its first block column. Here $V_j$ are the Laurent coefficients
in that formula, distinct from the evaluation matrix $V$ in
\cref{sec:windows}. Use the displacement recurrence over the
integers, producing a representative $\widetilde G$ without
intermediate modular reductions. The entries have
$O(\lambda+\log n)$ bits, as they are sums of polynomially many
products. Use the exact integer $K,Y$ and representatives of the
retained factors to give
\[
               \widetilde T=I-K\widetilde GY
                                    -\sum\widetilde X\widetilde Y'.
\]
The entries have $O(\lambda+t_0\log n)$ bits. This formula
represents the residual modulo the current divisor even when
earlier data came from larger moduli.

To represent the evaluation matrix use
\[
          ij=\binom{i+j}{2}-\binom{i}{2}-\binom{j}{2}.
\]
Take integer representatives of the three corresponding powers
of $\theta$ separately, using its inverse for the two minus signs.
Their ordinary product is an integer representative of $V_{ij}$.
This particular lift is essential. It has two diagonal scalings
and a Hankel product over the integers and therefore admits
quasi-linear multiplication by convolution over every auxiliary
residue ring. There is no need for the order condition, or even
invertibility of these lifted coefficients, in those rings.
The same assertion holds for the transpose.

Consequently all the requested entries of one pass are bounded
in absolute value by $2^B$ for an effectively computable
$B=O(\lambda+t_0\log n)$. For instance bound each matrix
product by the inner dimension times the product of the entry
bounds, using the sum of absolute values for each displacement
sum. For the powers defining $K,Y$ use $(c\max(1,\|B_0\|_\infty))^{t_0}$
where $B_0=A_0\Pi$ and the norm here is the maximum absolute entry.

\smallskip\noindent
\textbf{One auxiliary modulus at a time.}
Choose distinct small primes not dividing $2\rho$, raising each
to a power of bit length $\Theta(t_0\log n)$ until the product
exceeds $2^{B+1}$. The total bit length is
$O(\lambda+t_0\log n)=\widetilde O(\lambda)$.
Primes of $O(\log n)$ bits suffice. One may precompute primes
up to $n^3$ by trial division, using the elementary lower bound
on the prime product in \cref{sec:mixed}. For the finitely many
small sizes use the elementary algorithm.

Over each auxiliary modulus form the whole $\widetilde G$ by
its displacement formula. Apply $Y$ on the right and $K$ on the
left by Horner evaluation, using the single-column procedure
for the integer matrix $B_0$ and its transpose. The denominators
in the projected transfer divide powers of $\rho$ and are units.
Subtract the retained products and perform the required evaluation
transforms on the full residual. Retain only the entries of the
diagonal blocks of the two-sided transform on the first pass, or
the selected columns and rows of the one-sided transforms on the
second. There are $O(ch)$ retained entries in either case. Use
centered Chinese remaindering on these entries, then reduce the
reconstructed integers to the working modulus. One must not test
a rank over the auxiliary moduli in place of a rank over the
working modulus.

\smallskip\noindent
\textbf{Cost of the initial step.}
At auxiliary bit length $\ell'$ the dense expansion costs
$n^{f(4,4,7/2)+o(1)}\ell'$ in bit time. The retained products
cost at most this times $O(1+h/b_0)$ by cutting the common
dimension into lengths $b_0$. The rational formulas may use
integer products first as in \cref{sec:records}, with $O(\ell'+
\log n)$ bits per temporary residue. The two Horner passes cost
$\widetilde O(c^2 t_0\ell')$ and the evaluation transforms
$\widetilde O(c^2\ell')$. Reuse the large workspace after each
auxiliary modulus. It has size $\widetilde O(c^2\sqrt n)$ bits.
Splitting the compact data and reconstructing the retained
entries takes at most $\widetilde O(c(b_0+h)\lambda^2)$ bit
time per pass, even with schoolbook conversion and sorted records.
The total exponent of this last bound is at most $9.5$.

The ranks, inverse and application of $U^{-1}$, and the final
thin eliminations, cost $O(c h^{\omega-1})$ ring operations per
pass when $h>0$, by square blocking. There are $O(c)$ pivots
per pass. Summing the operation counts with their bit lengths
uses $\sum\lambda h^{\omega-1}\le c^{\omega-2}\sum\lambda h$,
so gives bit exponent at most $9.5$. The larger products have
total exponent at most $1+f(4,4,7/2)=135/14$, since
$\sum\lambda(1+h/b_0)=\widetilde O(n)$. The initial kernel
step therefore keeps its previous time exponent.

\subsection{Space for the selection steps}\label{sec:condensed-end}

We give the remaining changes to \cref{sec:budget}.
First evaluate the trial polynomials in groups no larger
than their degree bound plus one, testing each group before
the next. With degree bound $O(u)$ and $J\ge u$ this leaves
the total evaluation time unchanged up to logarithms. The
evaluation tables in \cref{sec:binary} now require only
$\widetilde O(b^2u^2)$ elements per node. The same change
applies in \cref{sec:short-merge}. The top merge of
\cref{sec:firstcompact} already works one point at a time.

For the affine moments of \cref{sec:binary} take $l=\lceil u^r\rceil$
with $r=18/31$. A product of shape $N/l,N,N$ costs
$O(N^\omega/l^{13/18})$ ring operations, up to subpolynomial
factors. Indeed use outer block counts $l^9,l^{10},l^{10}$
and square products of order $O(N/l^{10})$ inside, since
\[
           10\omega-f(10,10,9)=13/18 .
\]
Rounding is allowed since $l^{10}=O(N)$ for $N=(u+1)b$ and
$u=O(t)$. Indeed $u^{10r-1}=O(t^{10r-1})=O(b)$ by
$10ra<4$. The cost of constructing the short powers
is $\widetilde O(N^\omega l)$. The successive left products
cost $\widetilde O(N^\omega u/l^{13/18})$, counting $O(u/l)$
steps at $\widetilde O(l)$ times the constant product cost.
The final concatenation of height $O(b(u/l)^2)$ still fits in
one product as $r>1/2$. Thus the former exponent
$2/3$ on $u$ becomes $18/31$ in both time and space. In
particular the initial interval space has bit exponent at most
\[
               8+\tfrac12 + a\big((2+18/31)\eta-2\big)
                  < 8+\tfrac12
\]
since $\eta=0.774$. The right intervals in \cref{sec:prefix}
use at most $\widetilde O(c^2t^{18/31})$ bits as
$\lambda=\widetilde O(G_0)$ and their order is $O(c/G_0)$.

For a short extension merge with $G_0\ge t^{4/15}$ use
\eqref{eq:resolvent} with $\widetilde O(c^2 t/G_0^2)$ elements.
For $G_0<t^{4/15}$ use the affine computation with $r=7/15$.
Now the final stack of left pieces can exceed $N$ rows.
Process it in consecutive groups of at most $N$ rows, storing
only the current left power and the short right powers. There
are $O(1+u/l^2)$ groups and the final cost is
$\widetilde O(N^\omega(l+u/l))$. This fits the construction cost
$\widetilde O(N^\omega(l+u/l^{13/18}))$. Coefficients are
accumulated by sorted indices, with $O(b^2u^2)$ output slots.
Thus on both sides of the threshold the space in bits is at
most $\widetilde O(c^2 t^{11/15})$, since
$\lambda=\widetilde O(G_0)$. At one level the sum of starting
bit lengths is also $\widetilde O(G_0)$. In units of
$c^{\omega+o(1)}$ the two total costs are bounded by
\[
     t^{11/15},\qquad
     t^{\,1-(7/15)(13/18)+4/15}=t^{251/270},
\]
respectively. The second bound gives exponent $9+251a/270<9.63$.
The remaining extension terms have the same time bounds as before.

\begin{proof}[Conclusion of \cref{thm:condensed}]
Both $11a/15<1/2$ and $18a/31<1/2$. All dense arrays on compact
branches have $\lambda=\widetilde O(n^{1/2})$. The explicit
branches use at most $O(c K_*)$ residues apart from the leaf
workspace, which also fits. The pending restart data, initial
integer moments and field operations are covered by the preceding
bounds and \cref{sec:panels}. The largest arrays now use
$\widetilde O(c^2\sqrt n)$ bits. The two-sided measurements and
the revised affine products preserve the time bound, proving the
theorem.
\end{proof}

\section{Expanding only a basis of the kernel}\label{sec:projector}

The image used in \cref{sec:extract-image} can be considerably
larger than the kernel we seek. We can do the large image
calculation twice with just the selected indices and short
square inverses. This lets us store the full columns only for
the final kernel.

\begin{corollary}\label[corollary]{cor:projector}
The deterministic time of \cref{thm:adaptive} is attainable with
$\widetilde O(n^{8.486})$ working bits on a fixed number of tapes.
\end{corollary}

\subsection{Two extractions}\label{sec:two-extractions}

Write $B_0=A_0\Pi$ as in \cref{sec:initial}, and let
$P=P_0=I-KGY$. Both $P$ and $S=B_0P$ annihilate
$Z=KGW_0$ on the right. Use the blocks of \cref{sec:windows}.
For a square matrix $T$ with $TZ=0$ we can realize the
successive extractions of \cref{sec:extract-image} in the form
\begin{equation}\label{eq:indices}
          T_{\rm rem}=T-TF(ETF)^{-1}ET .
\end{equation}
Here $E$ lists all chosen evaluation rows, and $F$ all chosen
transposed evaluation rows as columns. Empty lists mean zero
correction. To append new lists $A,B$, the Schur complement of
the previous $ETF$ in the enlarged matrix is $AT_{\rm rem}B$,
a unit-pivot submatrix of the chosen measurement. The block
inverse formula gives precisely the next residual in
\cref{sec:extract-image}. This proves \eqref{eq:indices} by
induction. At termination
$T=TF(ETF)^{-1}ET$, and $(ETF)^{-1}E$ is a left inverse
of the columns $TF$. In each extraction the order of the
retained square is at most the original bound $h$.

First do this for $S$. From the resulting lists $E_1,F_1$ put
\[
     U_1=E_1 S F_1,\qquad
     R=P-P F_1 U_1^{-1}E_1 S .
\]
Now $B_0R=0$ by the identity at termination. Moreover $R$ fixes
$\ker B_0$, since $P$ does and $S$ vanishes there. Thus $R$ is
a projection onto exactly $\ker B_0$ and $RZ=0$ still holds.
The identities also hold after reduction to every later divisor,
including the assertion about fixing the kernel, which follows
directly from the right factor $B_0$ of $Y$.

Do the second extraction for $R$. If its final lists are
$E_2,F_2$, expand just $R F_2$. Its columns form a free basis
of $\ker B_0$. In particular if their number is $v$, then
$\lambda v=\widetilde O(c)$ by the determinant bound for $A_0$,
using the modulus at completion as in \cref{sec:panels}.
This last bound is for $v$, and need not hold for $h$.
Multiplication by $\Pi$ and taking the two separate images
give the required bases. If $h=0$, both lists are empty and
$P=0$.

\subsection{A schedule for the two extractions}\label{sec:group-schedule}

Set
\[
          \tau=0.486,\qquad \gamma=1-\tau=0.514,\qquad
          \sigma=\gamma-\tau=0.028 .
\]
At starting length $\lambda\le n^{2\tau}$ use block count
$t_0=\Theta(n^\tau)$, and otherwise use $t_0=\Theta(n^\gamma)$.
Use powers of two and $b_0=c/t_0$. For each of these two choices
we prepare the distinct integer moments once. Starting with the
coordinate block in \cref{sec:initial}, successively apply $B_0$
and keep just the requested rows of each power. Compute each
step by the single-column procedure at a modulus exceeding twice
the absolute entry bound, chosen coprime to $2\rho$. Such a modulus
is obtained by adding one to a large enough multiple of $2\rho$.
There are $O(t_0b_0)=O(c)$ column products, each costing
$\widetilde O(ct_0)$ bits of time. At most one current block
and the moment list are needed, using $\widetilde O(c^2)$ bits.

Write $t_0=\Theta(n^d)$ with $d=\tau$ or $\gamma$, local to
this calculation. As before, for each choice of $d$ we have
\[
             \sum\lambda=\widetilde O(n),\qquad
             \sum\lambda h=\widetilde O(c n^d).
\]
Restarting from the appropriate integer list preserves these
estimates. The compact coefficients cost
$\widetilde O(c b_0\lambda)$ bits of space, within the target
because $\lambda\le n^{2\tau}$ for $d=\tau$ and $1-\gamma=\tau$
for $d=\gamma$. Their time exponent is at most
$1+d+(4-d)\omega\le9.3925$.
If $\lambda\le n^\tau$ use the dense procedure of
\cref{sec:initial}. Its space fits, and the rank-sensitive
elimination bound with $\nu=7/8$ still applies since
$\sum\lambda h=\widetilde O(c n^\tau)$ and $\tau<1/2$.
The time exponent of the dense expansion in these rounds is
$1+f(4,4,4-\tau)<9.65231$.

For larger lengths let $G_*=1$ when $d=\tau$ and
$G_*=\lceil n^\sigma\rceil$ when $d=\gamma$. Make consecutive
groups of at most $\lceil J/G_*\rceil$ windows. They have
$O(c/G_*)$ rows per group. Indeed in the second case
$h=\widetilde O(c n^{\gamma-2\tau})=O(c/G_*)$.
In either case
\begin{equation}\label{eq:group-size}
          (ch/G_*+h^2)\lambda=\widetilde O(c^2 n^\tau).
\end{equation}

We specify the entries needed for one group. For every window
$V_l$ in it, the first extraction needs
\[
        V_l S V_l^{\mathsf T},\qquad V_l S F,\qquad
                   E S V_l^{\mathsf T},
\]
as well as the common $ESF$. These matrices give the
measurements of \eqref{eq:indices}. The second extraction needs
the same rectangles for $R$. For every such rectangle compute
\[
      A R B=A P B-(A P F_1)U_1^{-1}(E_1 S B).
\]
Every left or right list in these requests has length $O(h)$.
For updated inverses use the same rule on the enlarged lists.
Thus we only need entries of the transforms of $P$ and $S$,
in total $O(ch/G_*+h^2)$ per group. Recompute the required
rectangles for each group, retaining just the best choice and
the previous lists and inverses between groups. In a final
pass $A$ may instead consist of coordinate rows to output
$A R F_2$. Divide these rows into groups of size
$O(c/G_*)$ and then into pieces of length $O(h)$.
The assembled final basis needs $\widetilde O(c^2)$ bits.

Use the integer representatives and auxiliary moduli of
\cref{sec:short-width} to form these rectangles, with auxiliary
bit lengths now $\Theta(n^\tau\log n)$. Only the products involving
$P$ and $S$ go through this step. Form $\widetilde P$ by the
displacement expansion and Horner passes, and
$\widetilde S=B_0\widetilde P$ by one more application to each
column. Over each auxiliary modulus form the two full evaluation
transforms, or the required one-sided transforms for the final
pass. Read off just the entries for the current group. The bit
length for signed reconstruction is $O(\lambda+t_0\log n)$,
which is $\widetilde O(\lambda)$ in these rounds. In particular
the bit length of the auxiliary moduli need not reach $t_0$.
Only after reconstruction and reduction to the working modulus
do we apply the short inverses and form the corrections.
This order avoids a full dense product with inner dimension
$h$ at each auxiliary modulus.

Including all repetitions, the bit exponents for the large
displacement products are at most
\[
 \begin{aligned}
  1+f(4,4,4-\tau)&<9.65231,\\
  1+\sigma+f(4,4,4-\gamma)&<9.66145 .
 \end{aligned}
\]
The Horner and evaluation passes have total exponent at most
$9+\gamma+\sigma=9.542$. By \eqref{eq:group-size} the conversions
per group even at quadratic cost per long integer take
$\widetilde O(c^2 n^\tau\lambda)$ bit time, including conversion
of the compact coefficients. Summing gives exponent at most
$9+\tau+\sigma=9.514$. Across all groups of an extraction step,
multiplication, pivoting and inversion on the small squares cost
$O(c h^{\omega-1})$ operations up to subpolynomial factors.
Indeed there are $O(c/h)$ windows or row pieces and
$G_*=O(c/h)$. The weighted exponent is at most $9+\gamma$
as in \cref{sec:short-width}. The $O(c)$ pivot inversions
per step fit too. The logarithmic number of steps,
the separate image computations and restarts are all covered.

\subsection{Changing the selection thresholds}\label{sec:group-end}

Use $K_*=\lceil c n^{-\tau}\rceil$ for the explicit branches and
$p=\lceil n^{1.864}\rceil$ there. The high-rank exponent from
\cref{sec:narrow} becomes
\[
         4-1.864+\tau+f(3.514,3.514,1.864)<9.65615.
\]
To keep the actual width $k$ in space, on branches with $k\ge p$
cut the long dimension into lengths $k$ and the batch into widths
of order $k^\theta$, where $\theta=1.864/3.514$. The cost per batch
is at most $c k^{1+\epsilon}(1+p/k^\theta)$ up to subpolynomial
factors, with $\epsilon=f(1,1,\theta)-2$. Both powers of $k$
are positive. Substituting $K_*$ gives the bound just displayed.
There are no full batches for $k<p$. The arrays of shape $c,k$
take $\widetilde O(c^2)$ bits by \eqref{eq:budget-width}.
For low rank we have $(3.514+1.864)/4<1.345$. Use this last
upper bound as $w$ in \cref{sec:narrow}, keeping $B_*$ and the
three fractions there. The per-column exponent
$16145609/11460800$ exceeds $1.345+1/16$, so includes elimination.
The total exponent is below $9.636$. The leaf arrays and the
smaller batch products fit in the target space.

On the compact branches $\sum\lambda=\widetilde O(n^\tau)$.
The initial selection and the right intervals thus fit by
\cref{sec:condensed-end}, since $(2+18/31)\eta<2$ and
$18a/31<\tau$. For the short extension merge switch to the
resolvent at $G_0\ge t^{0.282}$ and otherwise use $r=0.435$
with grouped left pieces. The space multiplier on $c^2$ has
exponent at most
\[
        a\max(1-0.282,\,0.282+0.435)\le0.48571264<\tau.
\]
The time exponent for these merges is at most
$9+a(1+0.282-0.435\cdot13/18)<9.655$.
The other time estimates in \cref{sec:balance} are unchanged.
This proves \cref{cor:projector}. The rational comparisons
for both space reductions are included in \file{extra/Budget.lean}.

\section{Recovering scalars from a singular grid}\label{sec:stationary}

There is another use of the precision $L^2$ in the comparison
argument. Suppose we solve just one grid, with right hand side
$\Psi$. Reading the other scalars from an arbitrary preimage can
give wrong answers. We give linear conditions that correct this
problem. This section is independent of the time bound in
\cref{thm:adaptive}.

Index the grids by $i$, using $M_i$ for the map and $d_i$ here
for its true scalar, so $M_i v=d_i\Psi\bmod L$ for the true point
vector $v$. Put $R=\Z/L$, $\widehat R=\Z/L^2$ and write
$\langle x,y\rangle=x^{\mathsf T}Wy$. Retain the actual lift
$\widehat\Psi$ and a unit $\kappa$ modulo $L$ such that
$\langle\widehat\Psi,\widehat\Psi\rangle=L\kappa$ in $\widehat R$.
The two other inputs to the argument are
\eqref{eq:orthogonal} and \eqref{eq:secant-gram}. We do not assume
that the kernel of any grid is free.

\subsection{A divided pairing}

Fix an anchor $C=M_j$ and put $r=d_j$. More generally the same
calculation works with a linear combination of grids and the same
combination of scalars. Use
\[
 \mathcal V_C=\{(x,a):Cx=a\Psi\bmod L\},\qquad
 K_C=\{t:Ct=0\bmod L\}.
\]
For $z=(x,a)$ and $z'=(y,b)$ in $\mathcal V_C$ put
\begin{equation}\label{eq:div-pair}
       B_i(z,z')=
       \frac{\langle C\widetilde x,M_i\widetilde y\rangle}{L}
                           \pmod L.
\end{equation}
Division means the canonical map $L\widehat R\to R$.
The numerator is divisible by $L$ by orthogonality.
Changing the lift of $y$ leaves the result unchanged for the same
reason. The cross identity makes the numerator symmetric, which
proves independence of the first lift too. The $B_i$ are therefore
symmetric bilinear forms over $R$. To compute them one needs
only the lifted matrix entries, the weights and the two point
vectors.

Let $z_*=(v,r)$. An exact identity is
\begin{equation}\label{eq:paired-true}
                      B_i(z,z_*)=-\kappa a d_i .
\end{equation}
Indeed write $C\widetilde x=a\widehat\Psi+L u$.
Orthogonality to $\widehat\Psi$ gives
$\langle u,\widehat\Psi\rangle=-a\kappa\bmod L$.
The term in $\widehat\Psi$ pairs to zero with
$M_i\widetilde v$, leaving $d_i\langle u,\widehat\Psi\rangle$
after division. In particular $B_j(z,z)=-\kappa a^2$.

\begin{prop}\label[prop]{prop:stationary}
Impose the homogeneous linear conditions
\begin{equation}\label{eq:stationary}
       z\in\mathcal V_C,\qquad
       B_i((t,0),z)=0\quad(t\in K_C,\ \text{all }i).
\end{equation}
The true vector $z_*$ satisfies them. Every solution satisfies
\[
              r B_i(z,z)=-\kappa a^2 d_i \qquad(\text{all }i).
\]
On every divisor of $L$ where $a$ is a unit, $r$ is also a unit
and the ratios $B_i(z,z)/B_j(z,z)$ give exactly $d_i/r$.
\end{prop}
\begin{proof}
The first claim follows by setting the first scalar to zero in
\eqref{eq:paired-true}. Take $t=rx-av\in K_C$. By linearity,
\[
    0=B_i(rz-a z_*,z)=rB_i(z,z)+\kappa a^2 d_i .
\]
Since the $d_i$ generate the unit ideal, so do the right hand
sides $-\kappa a^2d_i$ on the indicated divisor. Their common
factor $r$ is a unit there. This proves the ratio formula.
\end{proof}

The conditions require just a generating set of $K_C$. For a
generator $t$ the row applied to $x$ is
$((C\widetilde t)/L)^{\mathsf T}W M_i\bmod L$. The division is
entrywise. Equivalently, after a normalized preimage $z_0$
is available, \eqref{eq:stationary} solves for the correction
$z=z_0+(t,0)$ inside the anchor kernel. The terminology
\emph{stationary} refers to setting all directional derivatives
of $B_i(z,z)$ along the kernel to zero. Two is a unit.

For a factorization-free algorithm, process the individual anchors.
For each one compute generators of \eqref{eq:stationary} using
\cref{sec:solution}. For a generator with last coordinate $a$ and
remaining modulus $D$, take
$D'=D/\gcd(D,a^{\lceil\log_2 D\rceil})$. Use the ratios on $D'$
and replace $D$ by $D/D'$. Skip $D'=1$. All discarded or retained
components are full prime powers. For each prime of $L$ some $d_j$
is a unit locally. For that anchor some generator must have a last
coordinate nonzero at the prime, since the solution module contains
$z_*$. Thus the procedure finishes. Chinese remaindering the
ratios gives all scalars up to a common unit, sufficient for
\eqref{eq:ratio-values}. The algorithm uses only polynomially
many rows, including when generators are redundant. This supplies
an alternative deterministic construction with no new general
speed assertion.

\subsection{Dual row equations at reduced precision}\label{sec:stationary-dual}

One can also dispense with the weights and the lift in the
\emph{computation}. We give a second system whose unknowns are
rows $\ell_i$ on the grid. All equations in the system are over
$R_D=\Z/D$ for an arbitrary divisor $D>1$ of $L$.
\begin{prop}\label[prop]{prop:dual-rows}
The projection $y_i=\ell_i\Psi$ of the solutions of
\begin{equation}\label{eq:dual-rows}
                     \ell_j M_i=\ell_i M_j\qquad(i,j\ \text{arbitrary})
\end{equation}
is precisely $R_D d$. If we retain only the equations incident
with a fixed $j$, the ideal of possible $y_j$ is exactly $(d_j)$.
Whenever $y_j$ is a unit the full list $y_i/y_j$ equals $d_i/d_j$.
\end{prop}
\begin{proof}
Choose one lift $\widetilde v$ of the true vector and write
$M_i\widetilde v=d_i\widehat\Psi+L u_i$ modulo $L^2$.
For any column $t$, symmetry and orthogonality give
\[
 L u_j^{\mathsf T} W M_i t
 =\langle M_j\widetilde v,M_i t\rangle
 =\langle M_i\widetilde v,M_j t\rangle
 =L u_i^{\mathsf T} W M_j t\pmod {L^2}.
\]
Also $u_i^{\mathsf T}W\widehat\Psi=-\kappa d_i\bmod L$.
Cancel $L$ first and then reduce to $D$. Thus the rows
$u_i^{\mathsf T}W$ solve the system and give a unit multiple
of the whole true vector.

In the other direction apply each retained equation to $v$.
This gives $d_i y_j=d_j y_i$. Fix coefficients $w_i$ such that
$\sum_i w_i d_i=1$. For a retained center $j$ it follows that
\[
                       y_j=d_j\sum_i w_i y_i .
\]
This proves the ideal assertion, and imposing all pairs gives
one and the same multiplier for all $j$. The ratio assertion
follows from the individual identities.
\end{proof}

\smallskip\noindent
\textbf{Keeping just the central row.}
Let $C=M_j$ and $r=d_j$. We need only solve for a single row $\ell$
in the space
\begin{equation}\label{eq:dual-test}
 \mathcal L_j=\{\ell:\ell M_i t=0
                 \text{ for all }t\in\ker(C\bmod D)\text{ and all }i\}.
\end{equation}
Again its possible values on $\Psi$ form exactly $(r)$.
Indeed the lifted row just constructed is in $\mathcal L_j$,
including on kernel directions that do not lift to the kernel
modulo $L$. Conversely take $b=D/\gcd(D,r)$ using any integer
representative of $r$. Since $bv$ belongs to the indicated
kernel, $b d_i\ell\Psi=0$ for all $i$. Primitivity gives
$b\ell\Psi=0$, which says precisely $\ell\Psi\in(r)$.
This argument needs no extension of a linear map from a submodule.

Thus $r$ is a unit if and only if some $\ell\in\mathcal L_j$
satisfies $\ell\Psi=1$. In that case $Cx=\Psi$ has a solution,
since $v/r$ is one. For \emph{every} such preimage we obtain
\[
                    \ell M_i x=d_i/r ,
\]
by applying the test to $rx-v$. More generally compute generators
of $\mathcal L_j$, retain the full prime powers where each
$\ell\Psi$ is a unit by the gcd rule above, and normalize there.
Only on these factors is the preimage needed. Reduction to a
coprime factor projects the kernel onto the full kernel by the
Chinese remainder theorem. Repeat with the other anchors on the
uncovered part. This computes the ratios without any factorization.

Solvability of $Cx=\Psi$ alone can give a false positive. For
example take $L=9$, $W=\diag(1,8,1)$, $\widehat\Psi=(1,1,0)^{\mathsf T}$,
$a=(-8,1,0)^{\mathsf T}$ and $e_3=(0,0,1)^{\mathsf T}$. The two grids
$C=[9e_3,a]$ and $M=[a,-e_3]$ obey the pairing identities modulo
$81$, with $v=(1,0)^{\mathsf T}$ and $d=(0,1)^{\mathsf T}$.
The second coordinate column solves the primal equation modulo
nine. The first belongs to its kernel and maps to $\Psi$ under
$M$, so no dual row can be normalized at this anchor.

\subsection{One test direction over a field}

Suppose $L$ is prime and $r\ne0$. Write $H_i$ for the symmetric
matrices of $B_i$ on $K_C$ in a common basis.
Suppose $H=\sum u_i H_i$ attains the generic rank of the pencil
$\sum T_i H_i$ over the rational function field in independent
variables. It suffices to impose stationarity for
$\sum u_i B_i$ alone, with $a=1$.

To see this, split off a nonsingular block of $H$ by a change of
basis, leaving its radical. Every $H_i$ vanishes as a bilinear
form on that radical. Otherwise an enlarged minor of $H+z H_i$
using the nonsingular block and one extra row and column would
have nonzero linear coefficient, contradicting generic maximality.
The difference of the computed point and $z_*/r$ is in the
radical. Its self-pairings vanish for every $i$, and its cross
terms with $z_*/r$ vanish by \eqref{eq:paired-true}. Hence all the
readings are correct. This criterion assumes the indicated rank
condition. The full linear system \eqref{eq:stationary} requires
no such choice.

\subsection{A failure of arbitrary choice and its correction}

The following small grid tests the linear correction. It does
not require the general interpolation size bound. Use
$\F_{64}=\F_2[T]/(T^6+T+1)$ with the coefficient bits as labels,
$E_1$ of \eqref{eq:ordinary} with coefficients $0,33$ and
$R_*=(48,31)$ of order 60. Encode the quadratic extension by
$w^2+w=32$, writing $x+wy$ as $x+64y$. Work modulo $331$,
a factor of $2^{30}-1$. Take the grids of $(38,2450)$ and
$(47,3012)$ respectively, with the former as anchor.
Scale the grids and common vector by $65$. Use orbit sums
on the point columns under conjugation and translation by $Z$.
The two actions correspond to interchanging the two grid coordinates
and translating them both by $Z$, so the positive orbit space
is preserved. The products in \eqref{eq:div-pair} still use every
grid cell.

On these 1,057 point variables the anchor has corank one.
For a correct normalized preimage $x_*$ and kernel generator $t$
with first nonzero coordinate one, the readings for the partner
using $x_*+j t$ are
\[
                  112+279j^2/60\bmod331.
\]
Thus $j=1$ gives 67 and $j=2$ gives 263. The linear condition
on the kernel direction has slope 279. Starting from any
preimage $x$, subtract
$B_i((t,0),(x,1))/279$ times $t$ to obtain the corrected point.
The check in \file{tests/check_singular.py} computes the correction
before an independent solve with the partner matrix. All 331
preimages give 112 after correction. The reverse ratio is 133,
with $112\cdot133=1\bmod331$. For all 17 labels together the
images of the anchor kernel span one dimension. A dual row with
just two nonzero entries recovers all 17 ratios. The same script
checks another instance modulo 151, where the image span contains
$\Psi$ and the anchor has no normalized preimage. These rank
and sparsity observations are specific to the tested inputs.

The Lean module \file{extra/Stationary.lean} proves the algebra of
\cref{prop:stationary}, including lift independence and reduction
to divisors, assuming the displayed pairing identities and the
existence of a primitive true projection. It also proves the lifted
row identities, the divisibility and the ratio calculation in
\cref{prop:dual-rows}. Its proofs do not depend on the
experimental matrices. The tests in
\file{tests/check_stationary.py} include composite rings with
nonfree kernels and five small elliptic examples.

\section{Smaller parameters with the same circle equations}\label{sec:shortparams}

The following change only affects how we interpolate the powers.
We retain the nonzero parameters of the single grid in
\cref{sec:circles,sec:secants}. The saving comes from combining
both signs of a trace term and trying a few upper bounds on the
degrees before and after a single shift.

\begin{prop}\label[prop]{prop:shortparams}
Fix a positive integer $h$. The recovery and generation conclusions
of \cref{thm:two} hold for powers of two
\begin{equation}\label{eq:sp-size}
                  s\ge (4+4/h)d+8 .
\end{equation}
There are at most $h$ first interpolations, each followed by
at most $\lceil h/2\rceil$ second interpolations.
The total cost is $O(h^2q^3)$ operations in $J$, including the
case of an unknown multiplier.
\end{prop}

For $d=2n$ the choices $h=1,2,4$ give thresholds $16n+8$,
$12n+8$, $10n+8$ before rounding to a power of two.
The first choice still needs just two systems.
For every fixed $\epsilon>0$ we can thus take
$s\ge(8+\epsilon)n+8$ by choosing $h\ge8/\epsilon$.
The constants in the cost depend on that choice.
Alternatively $h=\lceil\log_2 n\rceil$ for $n\ge4$ gives
the threshold $(8+o(1))n$ with $O((\log n)^2)$ systems.

\subsection{Using the two half-period terms}

Keep $q=s^2$, $k=\F_q$, $J=\F_{q^d}$, $N=q^d-1$ and
$\Omega_c$ as in \cref{sec:interpolation}. Intervals in the
next proof include both endpoints.

\begin{lemma}\label[lemma]{lem:sp-order}
Let $m\ge2$ and $s\ge4m+4$. Suppose $W,G\in J[T]$ have degrees
at most $m(s+1)$, $W\ne0$ and $W(t)=G(t^s)$ on $\Omega_c$.
For every $\xi$ outside $k$ in the algebraic closure of $J$,
\[
                         [\ord_\xi W]_s\le 2m+2 .
\]
\end{lemma}
\begin{proof}
Use $U,V$ and \eqref{eq:short-indicator} from
\cref{lem:interpolate}. As there, replace $T^{js+1}$ by
$T^{is+a+1}$ for $j=as+i$, $0\le i<s$, on the right side,
leaving $U$ untouched. Denote the result by $Z=UA+B$, with
$A$ from $TG(T^s)$ and $B$ from $TV(T^s)G(T^s)$.
Since $-s/2\le j\le m(s+1)+s/2<(m+1)s$, the exponent residues
of $A,B$ modulo $s$ lie in $[1,m+1]$, $[0,m+1]$ respectively.
In $A$ the terms of residue $m+1$ have degree at most
$ms+m+1$, since then $a=m$ and $i\le m$.

On the left of \eqref{eq:short-indicator} the terms shifted
by $q/2$ and $-q/2$ combine modulo $T^{q-1}-1$ to give
\[
 Z_* = T^{q/2}(T+\sqrt c)W,\qquad
 \supp Z_*\subseteq[q/2,q/2+m(s+1)+1].
\]
All other shifts have absolute value at most $q/4$, and $Z$
has exponents in $[-s/2,q-s/2+m+1]$. The latter upper end
is below $q-1$, and negative exponents on either side wrap
to at least $3q/4$. Consequently in ordinary Laurent degrees,
\[
 \supp(Z-Z_*)\subseteq
 (-\infty,q/4+m(s+1)+1]\ \cup\ [3q/4,\infty).
\]
These ranges miss $\supp Z_*$ since $ms\le q/4-s$.

With $\operatorname{pr}$ denoting projection by residue as in
\cref{lem:interpolate}, put
\[
 \mathcal P=\operatorname{pr}_{[0,m+1]},\qquad
 \mathcal Q=T^{-s/2}\operatorname{pr}_{[s/2+1,s/2+m+1]},
 \qquad \delta=1+c^{s/2}T^{-s}.
\]
Only the shifts $\pm s/2$ in $U$ can move a residue of $A$
into the indicated interval, since $m+1\le s/4$. Thus
$\mathcal Q Z=\delta A$ and
$\mathcal D Z=0$ for $\mathcal D=(1-\mathcal P)(\delta-U\mathcal Q)$.
This operator moves exponents by amounts in $[-s,0]$.
The two resulting support bounds for $\mathcal D Z_*$
and $\mathcal D(Z-Z_*)$ can overlap only in the intervals
\[
          [q/2-s,q/2-s+m+1],\qquad
          [3q/4-s,3q/4-s+m+1].
\]
Both consist of residues removed by $1-\mathcal P$.
So $\mathcal D Z_*=0$, including when $s=4m+4$.

Moreover $\mathcal Q Z_*$ has no term of residue $m+1$.
The projection and fixed shift preserve disjointness,
and the terms of that residue in $\delta A$ have degree
at most $ms+m+1<q/2-s/2$. Removing $T^{q/2}$ gives
\[
         \delta(T+\sqrt c)W=UA_1+B_1
\]
with residues in $[1,m]$ for $A_1$ and $[0,m+1]$ for $B_1$.
Expand $A_1$ and $B_1$ separately by residues with coefficients
in $J[T^s,T^{-s}]$. Across both lists let $w$ be the least
order in the variable $T^s$ at $\xi^s$. After division by
$(T-\xi)^{sw}$ the result is $UP+Q$ modulo $(T-\xi)^s$.
Here $P,Q$ are not both zero,
$T\mid P$, $\deg P\le m$, $\deg Q\le m+1$.
Writing $f=T+c/T$ and multiplying by $(U+1)P+Q$ gives
\[
       Q^2+PQ+(f(\xi)^s+f)P^2 .
\]
This is a polynomial of degree at most $2m+2<s$, nonzero
by the simple pole argument there. The factor
$\delta(T+\sqrt c)$ is a unit at $\xi$, proving the bound.
\end{proof}

\subsection{Two rounds of degree bounds}

\begin{proof}[Proof of \cref{prop:shortparams}]
Take $\beta$ of degree $d\ge2$ over $k$ and
$R(z)=\lambda(1+\beta z)^x$ on $\Omega_c$, with
$\lambda\ne0$ and $0\le x<N$. The Hasse estimate in
\cref{sec:interpolation} gives
$|\Omega_c|\ge(q-1-2s)/2>ds$.
Use the homogeneous system $D(z^s)=R(z)A(z)$ with separate
degree bounds $U_0,V_0\le ds$. A nonzero solution has both
components nonzero. Write $D_*,A_*$ for \eqref{eq:canonical},
$u=\deg D_*$ and $v=\deg A_*$, so $d\le u,v\le ds$.

Put
\[
      m=s/4-2,\qquad e=2m+2=s/2-2,\qquad
      B=(m-d)(s+1)\ge d(s+1)/h .
\]
We use the estimates for any nonzero solution satisfying
\begin{equation}\label{eq:sp-box}
            \deg D\le u+B,\qquad \deg A\le v+B .
\end{equation}
In fact the two polynomials of \eqref{eq:WG} then satisfy
\[
 \deg W=d(s+1)+\deg D-u\le m(s+1),\qquad
 \deg G=d(s+1)+\deg A-v\le m(s+1).
\]
Applying \cref{lem:sp-order} in both directions, with $c$ or
$c^s$, gives \eqref{eq:short-estimates} with $e_0=e$.
All relevant roots are outside $k$.

First we check uniqueness independently of the choice of
bounds. If the ratios generated a proper subgroup, some
$0<x<N$ would give a constant table of powers. The same is
true after any cyclic rotation of the $2d\log_2 s$ binary
digits, by raising to a power of two. The word has both a
zero and a one. Rotate it so that the two leading bits are
$01$, making $1\le a_{d-1}<s/2$. Allow the multiplier to
make the table identically one. At the true degrees the
solution $D=A=1$ gives $[-a_{d-1}]_s\le e$, a contradiction.
This proves generation, and hence at most one exponent can
pass a check of the ratios.

In the first round take $U_0=ds$ and try
\[
                  V_0=\min(ds,d+jB),\qquad 1\le j\le h .
\]
Skip systems having only the zero solution. In each other
system choose a nonzero solution minimizing $\deg D$.
Since $hB\ge d(s+1)$, for some trial $v\le V_0\le v+B$.
The particular pair is feasible there, so $\deg D\le u$
and \eqref{eq:sp-box} holds for every such minimizer.
Using its orders $\nu_i,\mu_i$ from
\cref{sec:interpolation}, form
\[
      u_i=[e-\nu_i]_s,\qquad v_i=[s/2+\mu_i+1]_s,
      \qquad H=\sum_{i<d}(su_i+v_i)q^i .
\]
Multiply the table by $(1+\beta z)^H$.
For the successful choice of bounds the shifted exponent
$x'=[x+H]_N$ has digits
\[
             0\le a'_i\le s/2-1,\qquad
             s/2\le b'_i\le s-1 .
\]
Indeed before the incoming carries the high residue equals
$e-[\nu_i-a_i]_s$ and the low residue equals
$s/2+[\mu_i+b_i+1]_s$. Each receives at most one as in
\cref{sec:interpolation}, including the carry from the last
digit to the first. Neither interval can wrap.

For a successful first trial the shifted particular degrees
are now in $[d,ds/2]$. Take $U_0=ds/2$ and try
\[
          V_0=\min(ds/2,d+jB),\qquad 1\le j\le\lceil h/2\rceil .
\]
Skip empty kernels and again minimize $\deg D$. Since $\lceil h/2\rceil B\ge d(s+1)/2$,
some trial satisfies \eqref{eq:sp-box} for the shifted exponent.
At each relevant root the order of the new $W$ is at least
$s-a'_i\ge s/2+1$ and that of $G$ is at least
$b'_i+1\ge s/2+1$. Both exceed $e$, so all these orders
are at least $s$. The two divisions after \eqref{eq:centered}
still apply, since they preserve the matching and only decrease
the degrees. An order exactly $s$ would give a new order $s-1>e$.
Thus $D_*$ divides $D$ and $A_*$ divides $A$ for the shifted
particular pair. Minimality forces $D$ to be a scalar multiple
of $D_*$, and the equations at more than $ds$ points force the
same scalar for $A$.

Read the shifted digits by multiplicity as before, discard
invalid digits and the all-ones word, subtract $H$ modulo $N$,
and check the ratios on the original table. At least one
trial succeeds and generation proves uniqueness. Each trial
needs just one elimination by the ordered column method of
\cref{sec:interpolation}, putting $A$ first and then $D$ in
increasing degree, and using the first dependence.
The power and order calculations and checks also fit the
claimed bound.
\end{proof}

\subsection{Using the smaller field}

For $n\ge4$ keep $d=2n$ in \cref{sec:parameters} and take the
least power of two meeting \eqref{eq:sp-size}. The choice
\eqref{eq:curve-count} still gives $q<m\le q+4d$ and
$(q+1-m)^2<q$, since $s>4d$. Thus the curve existence
argument, the odd-order subgroup and all circle equations
are unchanged. There are more than $6d$ points outside the
kernel for the quotient construction. The unit arguments of
\cref{lem:extra} apply verbatim. Generation in
\cref{sec:projection} and every use of the selected linear
factors for large-component recovery now follow from
\cref{prop:shortparams}.

One can also reduce the relative degree without a parity
split. For $s=2^j$ take any even $6\le d\le2n$ with $n\mid jd$
and \eqref{eq:sp-size}. For example one can scan $j$ upwards,
trying the smallest such even degree before testing the size
condition. The choice $2n$ guarantees termination.
Now $s^d=(2^n)^{jd/n}$, so $(s^d-1)/L\equiv S_0(jd/n)\pmod L$
is a unit since $1\le jd/n\le2j<2q$. Also $F\subset J$ and
$q^{d/2}=s^d\equiv1\pmod L$. These are the only changes in
the parameter checks. In this search $q=O_h(n^2)$ and
$n\le jd$, so $q=n^{2+o(1)}$. In both searches $s>2d$ and
$j=\log_2 s\ge4$, giving $q\ge256$ and $q>2ds\ge8n$ as used
in \cref{sec:randomized}.

\smallskip\noindent
\textbf{Absolute values from the ratio table.}
For $L>1$ no extra grid at the origin is needed. Put
$w_0=\N_{J/F}(\alpha+z_0)$.
Apply \eqref{eq:power-table} once with $w=w_0$ and divide
the recovered exponent by $N/L$. This gives
$y_0=[\kappa\log_\gamma w_0]_L$. Thus $b_z+y_0$ is the
absolute label $\kappa\Lambda(\alpha+z)$ for the norm
logarithm of \cref{sec:solution}. The label at $z=0$ vanishes.
Indeed
the point $(d/2)Q$ is the nonzero point of order two, so
$\alpha^{q^{d/2}}=C/\alpha$ by the addition law.
Applying $\Lambda$ gives $2\Lambda(\alpha)=0$ since
$q^{d/2}\equiv1\bmod L$ and $\Lambda$ kills $k^\times$.
As $L$ is odd this gives $\Lambda(\alpha)=0$. Consequently
for $x_w$ as in \cref{sec:solution},
\[
    w^{S_0(b_z+y_0)}
       =(\alpha+z)^{(N/L)x_w}
       =(1+\beta z)^{(N/L)x_w}.
\]
One can then append the row $D(0)=A(0)$ in both rounds.
Every factor used to shift the powers equals one at zero.

\smallskip\noindent
\textbf{Cost and smaller space.}
Each system uses the same operations regardless of $h$.
Ordered column selection also works in \cref{sec:space}.
For \cref{sec:fold} start the rounding of the binary field
degree at $l_0=\lceil\log_2(((4+4/h)d+8)^2)\rceil$ using
$d=2n$. Keep the small-prime threshold of that section.
Use the two rounds above in place of cyclic rounding in the
last interpolation step. In its polynomial matrix impose
each trial's bounds by replacing $ds$ in the two coefficient
bounds by $V_0$ for $A$ and $U_0$ for $D$, omitting negative
bounds. For the optional absolute table include zero in the
sample set defining both the root polynomial and the interpolant.
The same precision
$4s$ works. Existence is detected
by a basis column of shifted degree below $s$, since a solution
cannot consist of quotient entries alone. In each round
find the least feasible $U_0$ at fixed $V_0$ by binary search.
This adds at most a logarithmic factor. All bounds on time
and working bits are therefore preserved, including the
preparation of \cref{cor:fold-advice}. The separate translated
samples for subsequent queries in \cref{sec:online} keep their
original parameters.

\section{A smaller field using two Frobenius graphs}\label{sec:shortgraph}

We give a variant of the two interpolations in
\cref{sec:interpolation}. The circle equations, their comparison
and the algorithms for solving them stay the same. The proof uses
a product of elliptic curves. Recovery uses univariate polynomials
on the original samples.

\begin{prop}\label[prop]{prop:sg}
Keep $d\ge2$, $s$ a power of two, $q=s^2$, $k=\F_q$,
$J=\F_{q^d}$, $N=q^d-1$, and the table \eqref{eq:two-data}
of \cref{thm:two}, including the degree condition on $\beta$.
For an integer $r\ge2$ suppose
\begin{equation}\label{eq:sg-size}
                 g=s-2d>0,\qquad g^2\ge 5rs .
\end{equation}
The ratios in \cref{thm:two} generate $J^\times$.
One can recover $x$ with an unknown common multiplier using
$O((s/r)^4)$ systems of $O(q)$ rows and columns over $J$,
in $O((s/r)^4q^3)$ field operations.
\end{prop}

For $d=2n$ take the least power of two $s$ satisfying
\begin{equation}\label{eq:sg-search}
           g=s-4n\ge s/\log_2 s,\qquad g^2\ge10s ,
           \qquad r=\left\lfloor g^2/(5s)\right\rfloor .
\end{equation}
The threshold before rounding is $(4+o(1))n$ and the number
of systems is polylogarithmic. For a constant number depending
only on $\epsilon>0$, replace the first test by $s\ge(4+\epsilon)n$.
In particular the rounded size in \eqref{eq:sg-search} is at
most $(8+o(1))n$. These choices preserve the bit bounds,
as detailed below.

\subsection{Extending a matching pair}

Write $b=d+r$. By \eqref{eq:sg-size}, $g\ge5r$ and $2b<s-1$.
For $c\in k^\times$ and $\eta\in\F_2$ defining $\Omega_c$ take
the elliptic curve
\[
        Y:\quad y^2+zy=z^3+A z^2+c^2,\qquad
                        \Tr_{k/\F_2}(A)=1+\eta .
\]
Its nonzero finite horizontal coordinates over $k$ are
$\Omega_c$. Write $t=\#Y(k)$. Then
$|\Omega_c|=(t-2)/2>ds$ by $t\ge(s-1)^2$ and $g\ge10$.
Let $Y'=Y^{(s)}$, with horizontal coordinate $z'$, and write
$u:Y\to Y'$ and $v:Y'\to Y$ for the relative $s$-power
Frobenius maps. We work over an algebraic closure.

\begin{lemma}\label[lemma]{lem:sg-section}
Suppose $G(z)=W(z^s)$ on $\Omega_c$, with $G,W$ nonzero
polynomials of degrees at most $(b-1)(s+1)$.
On the graphs $(P,uP)$ and $(vP',P')$, respectively,
\[
                    zG(z),\qquad (z')^s W(z')
\]
are restrictions of a common section of
$\cL=\cO_Y(2b[O])\boxtimes\cO_{Y'}(2b[O'])$.
If the matching also holds at zero, one may instead use
$G,W$ themselves with degrees strictly below $b(s+1)$.
\end{lemma}
\begin{proof}
The graphs $\Gamma_u,\Gamma_v$ intersect transversely in $t$
points since both differentials vanish and $vu$ is $q$-power
Frobenius. On each graph $\cL$ allows a pole of order
$2b(s+1)$ at the origin. In both versions the two polynomials
have degrees strictly below $b(s+1)$, so both sections vanish
there. At finite intersections the first version matches
since $(z^s)^s=z$, including at zero. Because the intersection
is reduced these pointwise equalities suffice to glue sections on
the union. Equivalently, the kernel of the difference of the two
restrictions to the intersection is the sheaf of sections on
the union.

Put $\cM=\cL(-\Gamma_u-\Gamma_v)$. Each graph has self-intersection
zero, being a fiber of $P'-uP$ or $P-vP'$. Also
$\cL\cdot\Gamma_u=\cL\cdot\Gamma_v=2b(s+1)$. Hence
\[
 \tfrac12\cM^2=t-4b(s+1)+4b^2
  \ \ge\ (10r-8)d+(r-2)g+(2r-1)^2>0 .
\]
Here we used $t\ge(s-1)^2$ and $g^2\ge5r(2d+g)$.
We give the vanishing argument explicitly.
Put $a=s+1-2b$, a positive odd integer, and
$\theta=\widehat u+v:Y'\to Y$ with $\widehat u$ the dual
isogeny. The restriction of $\cM$ to $Y\times\{P'\}$ has
degree $-a$ and point sum $-\theta P'$. Indeed $u^*[P']$
consists of the one preimage with multiplicity $s$, of sum
$\widehat uP'$ by $\widehat u u=[s]$
(\href{https://math.mit.edu/classes/18.783/2025/LectureNotes6.pdf\#page=3}%
{Sutherland, Theorem 6.7}). The other graph cuts out $[vP']$.

Pull back by $\mu(P,P')=(P+\theta P',[a]P')$.
This is a shear followed by multiplication on the second
factor, hence finite locally free of degree $a^2$
(\href{https://stacks.math.columbia.edu/tag/0BFG}{Stacks, 0BFG}).
On a fiber of the second projection the point sum becomes
$-\theta([a]P')+[a]\theta P'=O$. Thus
\[
             \mu^*\cM\simeq\cO_Y(-a[O])\boxtimes\mathcal B
\]
for a line bundle $\mathcal B$ on $Y'$. Indeed after removing the
first factor the geometric generic fiber is trivial by the
degree and point sum. Triviality descends to the generic fiber
since sections commute with field extension. A trivializing
section there has divisor supported on whole fibers, giving
the second factor
(\href{https://stacks.math.columbia.edu/tag/0BD7}{Stacks, 0BD7}). The
\href{https://stacks.math.columbia.edu/tag/0BET}{projection formula}
multiplies intersection numbers by $a^2$ on pullback. Thus
$-a\deg\mathcal B=a^2\cM^2/2>0$.

Both factors have negative degree, so the
\href{https://stacks.math.columbia.edu/tag/0BEC}{K\"unneth formula}
gives $H^1(\mu^*\cM)=0$.
The \href{https://stacks.math.columbia.edu/tag/0BVH}{trace}
splits the inclusion $\cO\to\mu_*\cO$ since $a^2$ is odd.
Tensoring by $\cM$ and using finiteness shows $H^1(\cM)=0$.
The restriction sequence for the union of the two graphs
now gives the extension.
\end{proof}

\subsection{Orders and removal of fibers}

Use the $f_i,g_i$ and the digit notation of
\cref{sec:interpolation}, with indices modulo $d$.
For $W,G$ as in \cref{lem:sg-section}, set
\[
   w_i=\ord_{\beta_i^{-s}} W,\quad
   l_i=\ord_{\beta_i^{-1}}G,\qquad
   I=\{i:w_i<s\},\quad K=\{i:l_i<s\}.
\]
Both horizontal coordinates are unramified at all points over
these roots since the roots are finite and nonzero.
The extra factors in the first version of the lemma are units there.
We claim
\begin{equation}\label{eq:sg-ord}
 \begin{aligned}
 [w_i]_s&\le 2b,& [l_i]_s&\le 2b,\\
 [w_i]_s&\le 2(r+|K|)+1,& [l_i]_s&\le 2(r+|I|)+1 .
 \end{aligned}
\end{equation}
For the first graph, take a basis of the first factor's
sections adapted to vanishing order at a given point. Its
orders are distinct in $[0,2b]$ since the successive quotients
have dimension at most one. Expand the common section in this
basis. Each term has order equal to the basis order plus $s$
times the order of its coefficient section on $Y'$. These are
distinct modulo $s$, so the lowest order survives. The second
graph gives the other bound in the first line.

If $l_i\ge s$, all coefficient sections vanish at the image
under $u$ of each point above the root of $f_i$. Thus the
section vanishes on both fibers over the two points of $Y'$
above the root of $g_i$. This removes a factor $g_i(z')$
and lowers the second degree by two. Similarly $w_i\ge s$
removes $f_{i+1}(z)$, lowering the first degree by two.
All these fibers are distinct prime divisors, so the factors
can be removed simultaneously. The new degrees are
$2(r+|I|)$ and $2(r+|K|)$. On each graph the removed factors
from the other coordinate contribute multiples of $s$ to
the order, and those in its own coordinate contribute at most
one. Applying the same basis argument proves the second line.

\smallskip\noindent
\textbf{Degree bounds.}
Use homogeneous systems
\[
        D(z^s)=R(z)A(z)\quad(z\in\Omega_c),\qquad
                  \deg D\le U,\quad\deg A\le V .
\]
Let $u_*,v_*$ be the degrees of the particular pair
\eqref{eq:canonical}. They lie in $[d,ds]$. Take
$B=(r-1)(s+1)$. Try
\begin{equation}\label{eq:sg-grid}
       U=ds,\qquad V=\min(ds,d+jB),\qquad
                     1\le j\le\lceil d/(r-1)\rceil .
\end{equation}
For some trial $0\le V-v_*\le B$. The particular pair is
then feasible and every nonzero solution minimizing $\deg D$
has $\deg D\le u_*$. Both components are nonzero because
$|\Omega_c|>ds$. More generally, any nonzero solution with
$\deg D\le u_*+B$ and $\deg A\le v_*+B$ has auxiliary
polynomials \eqref{eq:WG} meeting \cref{lem:sg-section}, since
\[
 \deg W=d(s+1)+\deg D-u_*,\qquad
 \deg G=d(s+1)+\deg A-v_* .
\]
In particular with $\nu_i,\mu_i$ as in \cref{sec:interpolation},
\begin{equation}\label{eq:sg-digits}
               w_i=s-a_i+\nu_i,\qquad l_i=b_i+1+\mu_i .
\end{equation}

\smallskip\noindent
\textbf{Generation by ratios.}
Suppose the ratios generate a proper subgroup. A nonzero
$x<N$ then gives a constant table of powers. Cyclically
rotate the binary word of $x$ so its two leading bits are
$01$, possible since both bits occur. This amounts to raising
the powers to a power of two. At $i=d-1$ now
$1\le a_i\le s-2$. For each of $x$ and $N-x$ choose the
multiplier making the table identically one.

For $x$ take $k_1=\min(d-1,\lfloor v_*/s\rfloor)$.
Choose any $k_1$ indices $j\ne i$ and use
$D=\prod_j g_j$, $A=\prod_j f_j^s$. This is a solution
within the particular degrees, and $l_j\ge s$ at the
chosen indices. Removing just those $k_1$ pairs of fibers
does not affect $w_i=s-a_i$. The basis argument on the
second graph gives $s-a_i\le2(b-k_1)$.
For the complementary word the same argument gives
$1+a_i\le2(b-k_2)$ with the corresponding $k_2$.
The two values of $v_*$ sum to $d(s+1)$, so
$k_1+k_2\ge d-1$ even with truncation at $d-1$.
Adding gives $s+1\le2d+4r+2$, contradicting $g\ge5r$
and $r\ge2$. This proves generation.

\subsection{A preliminary translation and two interpolations}

Try the translations
\[
  C_0=\sum_{i<d}(s h_1+h_0)q^i,\qquad
  h_0,h_1\in\{0,r,2r,\ldots,\lfloor(s-1)/r\rfloor r\},
\]
each time multiplying the table by $(1+\beta z)^{C_0}$.
All additions use canonical residues modulo $N$. At each
base-$s$ digit the extra incoming carry is zero or one,
including from the last digit to the first, as in
\cref{sec:interpolation}. We show that for some translation,
for any trial of \eqref{eq:sg-grid} with $0\le V-v_*\le B$
after translation, every nonzero solution minimizing $\deg D$
satisfies
\begin{equation}\label{eq:sg-small}
        \max(|I|,|K|)<T,\qquad T=g/2-2r-1 .
\end{equation}
Here $T>0$ since $g^2\ge5r(2d+g)$ implies
\begin{equation}\label{eq:sg-gap}
               gT\ge(r/2-1)g+5rd>(3r+1)d .
\end{equation}

Suppose $j=\max(|I|,|K|)\ge T$. If $|K|=j$ then
\eqref{eq:sg-ord} and \eqref{eq:sg-digits} imply that at
least $j$ low digits after translation are at most $2(r+j)$.
Before the incoming carries the corresponding residues must
be in $[-1,2(r+j)]$ modulo $s$. If $|I|=j$, at least $j$
high digits before the carries lie in $[s-2-2(r+j),s-1]$.
Thus in one of the lists of $d$ original digits, counted with
repetitions, the chosen offset places at least $j$ marks in
an interval of $2j+2r+2$ consecutive residues. For each list
one endpoint is fixed as $j$ varies.

In each list an offset avoiding all these events exists.
Indeed view the offsets as possible starting positions of
intervals on the circle, oriented from the fixed endpoint.
The available starts have successive gaps at most $r$.
If every available start failed, every start would witness
some $j\ge T$ marks in length $2j+3r+1$, by extending the
next failing interval backwards. This length is at most
$K_0j$, where $K_0=2+(3r+1)/T$ satisfies $K_0d<s$ by
\eqref{eq:sg-gap}. Repeat the circle periodically, starting
at any position and taking consecutive witnessing intervals
until covering $p$ periods. The disjoint intervals cover
at most $p+1$ periods since each has length below $s$.
Hence $ps\le K_0(p+1)d$ for every $p$, a contradiction.
Choose the two offsets independently. The intervals already
account for either carry, proving \eqref{eq:sg-small}.

For this translation take such a trial of
\eqref{eq:sg-grid} and a minimizing solution. By
\eqref{eq:sg-ord} and \eqref{eq:sg-small} the two estimates
in \eqref{eq:short-estimates} hold with
$e_0=e=2(r+T-1)+1=s-2b-3$.
Make one more shift by
\[
  H=\sum_{i<d}(su_i+v_i)q^i,\qquad
  u_i=[e-\nu_i]_s,\quad v_i=[s-e-2+\mu_i+1]_s .
\]
Before the carries, the new high and low residues are
$e-[\nu_i-a_i]_s$ and $s-e-2+[\mu_i+b_i+1]_s$,
where $a_i,b_i$ here belong to the translated exponent.
Allowing the carries, no wrap occurs and the final digits satisfy
\[
            0\le a'_i\le e+1,\qquad s-e-2\le b'_i\le s-1 .
\]
The new particular degrees are at most $d(e+2)$. In
\eqref{eq:sg-grid} replace $ds$ by $d(e+2)$ and stop at
$j=J_2=\lceil d(e+1)/B\rceil$.
Again there is a trial with $0\le V-v_*\le B$ for the
new degrees. At that trial every nonzero solution minimizing
$\deg D$ has $w_i,l_i\ge s-e-1>2b$. The first line of
\eqref{eq:sg-ord} forces $w_i,l_i\ge s$. As in the two
divisions after \eqref{eq:centered}, equality would yield
a smaller matching pair with some order $s-1>2b$, impossible.
Thus both particular polynomials divide the corresponding
components. A solution minimizing $\deg D$ is the particular
pair up to a common scalar, since more than $ds$ evaluations
then determine $A$.

Perform these two rounds at all indicated offsets and degree
bounds, skipping empty kernels and minimizing $\deg D$ in both
rounds. For each final pair read the
digits by multiplicity, discard invalid digits and the
all-ones word, subtract $H+C_0$ modulo $N$, and check the
original ratios. Some trial succeeds and generation proves
uniqueness. In each system one elimination suffices by taking
the first column dependence with $A$ first and $D$ in order
of increasing degree. There are at most
$\lceil s/r\rceil^2\lceil d/(r-1)\rceil(1+J_2)$
systems. Forming powers, reading
orders and checking fit within $O(q^3)$ operations per trial
as in \cref{sec:interpolation}. This proves \cref{prop:sg}.

\subsection{Application to the circle construction}

For $n\ge4$ first take $d=2n$. In this variant replace
\eqref{eq:curve-count} by
\[
               m=2d\left(\left\lfloor q/(2d)\right\rfloor+1\right).
\]
For even $d$ this gives $4\mid m$, $d\mid m$ and
$q<m\le q+2d$. Since $s>2d$ we have $|q+1-m|<s$,
so \cref{prop:cm} applies. There are more than $6d$ rational
points off the kernel since $m-d>q-d>6d$. The twist order
is $2\bmod4$. The circle construction and comparison are
unchanged. Use \cref{prop:sg} for generation and recovery
in \cref{sec:projection,sec:solution,sec:cost,sec:digits}.

One can also scan $s=2^j$ upwards using the least even
$d\ge6$ with $n\mid jd$. This $d$ is at most $2n$. Apply
the tests in \eqref{eq:sg-search} with $g=s-2d$.
Now $s^d=(2^n)^{jd/n}$ and $1\le jd/n\le2j<2q$, so
$(s^d-1)/L\equiv S_0(jd/n)\pmod L$ is a unit.
Also $F\subseteq J$ and $q^{d/2}\equiv1\pmod L$.
This search terminates no later than that for $d=2n$.
Since $n\le jd$ it still gives $q=n^{2+o(1)}$. As in
\cref{sec:shortparams}, both searches give $q\ge256$ and
$q>8n$ for the bucket probability bound.

\smallskip\noindent
\textbf{Absolute tables.}
If the multiplier is known, include $R(0)=\lambda$ and
impose the additional homogeneous row $D(0)=\lambda A(0)$.
All shift factors equal one at zero. Now $G(0)=W(0)$,
so the second version of \cref{lem:sg-section} allows
$B=r(s+1)-1$ in both rounds. In the first round
$\lceil d/r\rceil$ bounds on $\deg A$ suffice, while the
second uses $J_2$ with the larger $B$. Both divisions in
the second round preserve matching at zero.

For $L>1$ obtain this absolute table by the additional
recovery at $w_0$ in \cref{sec:shortparams}. This uses only
the ratio version just proved and $q^{d/2}\equiv1\bmod L$.

\smallskip\noindent
\textbf{Costs.}
Under \eqref{eq:sg-search}, $s/r\le10(\log_2 s)^2$.
With the fixed $\epsilon$ test it is at most
$10(1+4/\epsilon)^2$. In both cases $J_2=O(g/r)=O(s/g)$
so even the first search uses only $O((\log s)^7)$
systems. All trials can reuse storage and the
ordered column method of \cref{sec:space} works unchanged.
For \cref{sec:fold} retain $d=2n$ and start its binary degree rounding at
$l_0=2\log_2 s$ with the $s$ of \eqref{eq:sg-search}.
Recompute $r$ after rounding. Both size tests persist since
$(s-4n)/s$ increases. Retain its small-prime threshold.
Use the two rounds here in place of the final cyclic
rounding. In the polynomial matrix impose each trial's
degree bounds by replacing $ds$ by $V$ for $A$ and $U$
for $D$, dropping negative coefficient bounds. If using
the absolute table, include zero in the sample set defining
the root polynomial and the interpolant. The precision
$4s$ still suffices, and a nonzero solution exists exactly
when a basis column has shifted degree below $s$. A solution
with only quotient entries is impossible. In each round
find the smallest feasible $U$ at fixed $V$ by binary
search, at logarithmic extra cost. Thus the bit bounds of
the main algorithms and \cref{cor:fold-advice} persist.
The separate translated samples in \cref{sec:online} keep
their original parameters.

\clearpage
\section{A reproducible 40-bit calculation}\label{sec:40}

We give a small instance in which one can check every plane equation
and certify recovery without an exhaustive search for a logarithm.
The example uses the single grid of \cref{sec:circles} and a variant
of \cref{sec:interpolation} with degree constraints. Its smaller
parameters are justified here by \emph{finite} rank checks. In
particular $d=5$ is odd, and $s=16$ is below the sufficient bound
of \cref{thm:two}. The large component after removing primes at
most $2q$ is nontrivial.

\subsection{Field, marked fiber and grid}

Use least significant bit first for binary polynomial coefficients.
Take
\[
 \begin{split}
    F&=\F_2[T]/(T^{40}+T^5+T^4+T^3+1),\\
    k&=\F_2[t]/(t^8+t^4+t^3+t+1),\qquad q=256,\quad J=F,\\
    M&=2^{40}-1=3\cdot5^2\cdot11\cdot17\cdot31\cdot41
                     \cdot61681,\qquad L=61681 .
 \end{split}
\]
In $k$ use $E:y^2+xy=x^3+2$ and $H=\langle(89,152)\rangle$,
of order five. The integers here encode polynomials in $t$.
The quotient in normalized coordinates is
$E_1:y^2+xy=x^3+229$. Its group $G$ has order $240$ and is
generated by $R_*=(33,100)$. Thus $|T_1|=274$. Clearing the
denominators of the horizontal sum for $H$, now with no order-two
term, gives
\[
               \alpha^5+33\alpha^4+231\alpha^3
                          +50\alpha^2+62\alpha+6=0 .
\]
The embeddings used in the test give the encodings
$t=\texttt{0xCA748254}$ and $\alpha=\texttt{0x260C134CF7}$ in
$F$. One checks that the lift of $\alpha$ over $R_*$ has
Frobenius increment $(183,246)$ generating $H$.

Set $u=-16\bmod L$, which satisfies $u^2=q$ and $u^5=1$ in $R$.
Use the grid for $b=Z$ and the 68 representatives of nonzero
$a=2r\in T_0$ up to sign. We may choose $\omega$ so that
$c_b=R_*$, in which case $F_b$ is the horizontal coordinate.
The program checks this choice by enumeration. It uses
$k_2=\F_2[Y]/(Y^{16}+Y^5+Y^3+Y^2+1)$, sending $t$ to the
element encoded by $16493$. The 138 scalar coordinates with signs
identified and the remaining point variables after substitution
of the fiber rows give 32,794 columns.

The program \file{tests/binary40.py} checks that in this example
the \emph{whole} kernel is a line. In coordinates $U=t'-\omega$
on the untwisted quotient, the two commuting involutions are
$U\mapsto\pi_1 U$ and $U\mapsto U+Z$. They fix the scalar
variables, permute the grid equations and act on the horizontal
coordinate by conjugation and $x\mapsto\sqrt{229}/x$.
For the first involution the two point sums $-R_*\pm a$ are
interchanged, and for the second both are fixed. The weights
in \eqref{eq:theta} are unchanged because $j(\pi_1 U)=j(U)$,
$j(Z)=0$, and the scalar indices are unchanged up to sign.
The two involutions thus act on the solution space even after
the fiber substitutions.

As $4$ is a unit, taking the two signs for each involution splits
the space into four parts. Using 9,100 selected rows, the program
computes and checks inverses of the following minors. The selected
rows alone need not be closed under the involutions, since the
decomposition is applied to the kernel of the full system.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Part & Columns & Order of invertible minor\\
\midrule
Both signs positive & 8,302 & 8,301\\
Each of the other three parts & 8,164 & 8,164\\
\midrule
Total & 32,794 & 32,793\\
\bottomrule
\end{tabular}
\end{center}
The invariant solution with $d_O=1$ is checked against every
fiber row and all $68\cdot257^2=4{,}491{,}332$ plane rows.
Of these, 18,632 have a repeated intersection and 16,320 are
tangent planes. All matrix products for the minors use integer
representatives with the sum of absolute products and an addend
bounded by $8302(L-1)^2+L<2^{53}$, so binary64 represents the
integer multiply-adds exactly.

For this odd $d$ the projection argument \eqref{eq:odd-image}
need not supply all labels. Instead use the full kernel just
certified. Applying the left side of \eqref{eq:true-values}
gives $c_z$ for 137 coordinates, including $c_0=55842$.
As a separate check, with $S_0=M/L$ the program verifies
\[
        B_*=\alpha^{S_0[c_0^{-1}]_L},\qquad
        \ord B_*=L,\qquad
        (\alpha+z)^{S_0}=B_*^{c_z}\quad\text{for all 137 labels}.
\]
In particular the calculation of the $c_z$ did not use a logarithm
as input.

\subsection{A fixed certificate for the smaller interpolation}

There are 136 nonzero coordinates in $\Omega_C$ with $C=\sqrt{2}$
in our encoding. Put $s=16$. For this example consider the linear
space
\[
 \mathcal V=\{(W,G'): W(z^{16})=G'(z)\ (z\in\Omega_C),\
                         \deg W,\deg G'\le85\}.
\]
The 136-by-172 matrix of evaluations has rank 120. For each
$\xi=\alpha^{q^i}$, $0\le i<5$, append in order the coefficient
rows of $W(\xi^{16}+Y)$, or in a separate calculation those of
$G'(\xi+Y)$. In all ten calculations the indices increasing
the rank are exactly
\begin{equation}\label{eq:finite-orders}
          \bigcup_{j=0}^3[16j,16j+9]\ \cup\ [64,69]\ \cup\ [80,85]
\end{equation}
with integer endpoints included. These are reproducible scalar
rank tests, independent of both the target and the labels $c_z$.
The coefficient of column $i$ at order $j$ for a root $x$ is
$\binom ij x^{i-j}$ for $i\ge j$ and zero otherwise, with the
other polynomial's columns zero. The program equivalently restricts
these rows to a basis of the original 52-dimensional kernel.
Rank increases at order $j$ exactly when some pair can have
that order, since the previous rows impose vanishing of all
lower coefficients. Thus each relevant order modulo $16$ is
at most $9$.

For an input $w$ the table $w^{S_0 c_z}$ has the form
$\lambda(\alpha+z)^x$ with $x$ a multiple of $S_0$ in $[0,M)$.
Indeed $w^{S_0}$ is a power of $B_*$. An additional unknown
multiplier $\lambda$ can be allowed. Take $\beta=1/\alpha$ and
absorb the constant $\alpha^x$ into the multiplier. In the notation
of \cref{sec:interpolation}, the canonical pair has multiplicities
\[
        p_i=a_i+1,\qquad t_i=16-b_i,\qquad
        x=\sum_{i<5}(16p_i-t_i)256^i .
\]
For each possible pair of total degrees $U=\sum_i p_i$ and
$V=\sum_i t_i$ solve the homogeneous equations
$D(z^{16})=R(z)A(z)$ with $\deg D\le U,\deg A\le V$.
There are just 18 pairs in $5\le U,V\le80$ with
$16U-V\equiv0\pmod{255}$, a necessary condition since
$255\mid S_0$. All spaces can be obtained from the kernel for
$U=V=80$. Reduce a basis to distinct $D$ degrees, then process it
in increasing $D$ degree, cancelling equal leading $A$ terms
using earlier vectors. The resulting basis has distinct degrees
in each component, so either degree bound selects a subset of it.

For the true degree pair, the polynomials $W,G'$ of
\eqref{eq:WG} have degrees at most $5(16+1)=85$.
For each root take the set $S$ of attainable orders in $[1,16]$
of its component $D$ or $A$, again by coefficient rows.
The true multiplicity $p$ belongs to $S$ by the canonical pair.
For every $j\in S$, the auxiliary order is $16+1+j-p$,
so \eqref{eq:finite-orders} implies $[1+j-p]_{16}\le9$.
Keep just the $p\in S$ satisfying all these inequalities.
Two distinct retained values differ by $1,8$ or $15$ modulo 16,
since both signed differences plus one have residues at most 9.
No three values can have all pairwise differences in this set.
Thus at most two possibilities remain at each of the ten roots.

Enumerate these short lists, checking the degree totals,
$0\le x<M$, the divisibility $S_0\mid x$ and the table up to a
constant multiplier. The true value survives. It is unique since
$(\alpha+8)/(\alpha+2)$ has order $M$, checked by powering with
$M/p$ for each prime divisor $p$ of $M$. This proves recovery
in this instance for every allowed exponent and multiplier,
conditional only on the displayed finite computations.

\subsection{Outputs}

In the binary input basis $T$ is primitive. Two results are
\[
             \log_T(T+1)=5{,}290{,}992{,}207,\qquad
             \log_T(T^{19}+T^{14}+1)=77{,}465{,}632{,}428 .
\]
The large coordinates for $T$ and $T+1$ are $44874$ and $35369$
modulo $61681$. The full results use the small-prime projections
of \cref{sec:solution}. Sixteen elements used as both bases and
targets give $127$ least logarithms and $129$ nonmembership
witnesses. Each answer was checked by powering and also by
solving the single congruence between the two logarithms to base
$T$. A second run with two full grids gave identical labels.
The files \file{tests/binary40_single.json} and
\file{tests/binary40_results.json} record the two runs.
As a further test, the program decoded the 61,681 tables for
$w=T^i$, $0\le i<L$, each multiplied by $3^i$ in the binary
field. These exercise every projected exponent since $T$ is
primitive. All were recovered correctly. The digest and histograms
are in \file{tests/binary40_all.json}.

\section{Paired samples in degrees 128 and 256}\label{sec:paired}

These two finite calculations use $q=256$ and work with samples
over $K_2=\F_{q^2}$ in conjugate pairs. They demonstrate a
different use of \cref{lem:transfer}. In particular we can
work directly with the weights $w$ even when $q$ has no square
root of order dividing $d$ in the coefficient ring. We give
the certificates for the tables and a proof that the resulting
interpolation works for every input in the two presentations.
The computations use smaller fields than the uniform choice
\eqref{eq:params}.

\subsection{Curves and two finite matrices}

Here $k=\F_q$ and $K_2$ have binary moduli $283$ and $65581$
in the convention of \cref{sec:40}. We use $F=\F_{q^d}$,
$N=q^d-1=2^n-1$ and $S=N/L$. The curve and quotient have
equations $y^2+xy=x^3+B$ and $y^2+xy=x^3+B_1$. The entries
for $B,B_1,Q,R_*$ in the next table use the power basis of $k$.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & $n=128$ & $n=256$\\
\midrule
Binary modulus & $T^{128}+T^7+T^2+T+1$ & $T^{256}+T^{10}+T^5+T^2+1$\\
$d$ & 16 & 32\\
$B,\ B_1$ & $2,\ 94$ & $92,\ 225$\\
$m=\#E(k)$ & 240 & 288\\
$Q=\pi P-P$ & $(211,246)$ & $(39,206)$\\
$R_*=\varphi P$ & $(34,138)$ & $(34,30)$\\
$L$ & $67\,280\,421\,310\,721$ & $2^{128}+1$\\
\bottomrule
\end{tabular}
\end{center}
The programs check the displayed fields, the marked fibers,
the order $d$ of $Q$ and the order $m$ of $R_*$. They give the
embeddings and the value of $\alpha=x(P)$ in
\file{tests/binary128.json} and \file{tests/binary256.json}.
The first $L$ is prime. The second factors as
\[
        59\,649\,589\,127\,497\,217\ \cdot\
        5\,704\,689\,200\,685\,129\,054\,721 .
\]
The primes here exceed $2q$, and $q^{d/2}=-1\bmod L$.
Since $m/d$ is odd, $q^{-m/2}=-1\bmod L$.

Take the horizontal pencil $F_0=x_1$ in \cref{sec:transfer}.
We detail the substitutions before solving $C_0p=0$ modulo $L$.
For each point $U\in E_1(K_2)$ use
\[
    w(\pi_1 U)=w(U),\qquad w(U+jR_*)=q^{-j}w(U).
\]
These rules are available directly from \eqref{eq:weight-change}
since $q^d=1\bmod L$. On the class $\pi_1 U=U+Z$ put $w(U)=0$,
as forced by $Z=(m/2)R_*$. Index the remaining weights by
orbits of these operations, taking $O$ first.
At a label $y=x_1(U)$ substitute
$p(y)=w(U)+w(-U)$, counting multiplicities at $0,\infty$.
For labels without such a point take one variable per orbit
under $y\mapsto y^q$ and $y\mapsto\sqrt{B_1}/y$, with signs
$+1,-1$ respectively. The signs follow from the two weight rules,
applied to the lifts over the quartic extension of $k$.

For the counts put $h_1=2(q+1)-m$. Both curves have $mh_1$
points over $K_2$. The map $U\mapsto\pi_1 U-U$ indexes the
$h_1$ classes modulo rational translations on $E_1(K_2)$.
Frobenius acts by negation, fixing $O$ and $Z$ in this image.
The latter class gives zero weight, so there are $h_1/2$
weight variables. There are $q^2-mh_1/2$ labels without a lift
over $K_2$, by counting the other labels in pairs of opposite
points with two singletons. Each orbit on these remaining
labels has size four. Indeed a fixed label of a nonidentity
operation would imply $\pi_1 U=\pm U$, $2U=Z$ or
$\pi_1 U=\pm U+Z$. Each would give $\pi_1^2 U=U$.
In the middle case use $\pi_1 U-U\in\{O,Z\}$.

To see why the true vector survives, use the proof of
\cref{lem:weight} and \eqref{eq:norm-form}. These use only the
units $4m,q-1$, the degree $d>4$ of the marked point, the
rational kernel and $q^d=1\bmod L$. The argument with the two
functions for \eqref{eq:translate-div} then gives $C_0p=0$,
without using the scalar columns involving $u$.
The two computations take one matrix row per orbit outside
$x_1(E_1(K_2))$ and 512 further rows. In the latter set the
representative of an orbit is its least binary label, with
$\infty$ last. For a sorted list of length $l$, use indices
$\lfloor i l/512\rfloor$, $0\le i<512$. The same convention
for the least label applies to the other orbits.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & $n=128$ & $n=256$\\
\midrule
Weight variables & 137 & 113\\
Other variables & 8,164 & 8,248\\
Selected rows & 8,676 & 8,760\\
Unit pivots & 8,300 & 8,360\\
All rows checked & 65,537 & 65,537\\
Tangent planes & 274 & 226\\
Trace lines & 257 & 257\\
\bottomrule
\end{tabular}
\end{center}
Each calculation gives one free column. A generator normalized
by $w(O)=1$ satisfies every row, including the unselected ones.
Even over the composite ring, the selected unit pivots express
all other coordinates in terms of the free one. Its value in the
normalized solution must be a unit since $w(O)=1$.
The 128-bit calculation uses five products of 16-bit digit
polynomials with integer-exact binary64 operations. The 256-bit
calculation obtains all the indicated pivots over the composite
ring using 43-bit digits and $2^{129}=-2\bmod L$. It also checks
the selected equations by arbitrary-precision integer dot products.

\subsection{The paired table and its direct certificate}

The map $\nu$ has odd kernel $\langle dR_*\rangle$ of order
$m/d$. Its horizontal map $y\mapsto z$ is
\[
             y+\sum_{V\in(\ker\nu\setminus\{O\})/\{\pm1\}}
                         \frac{y\,x_1(V)}{(y+x_1(V))^2},
\]
with poles sent to infinity. Indeed this is the sum construction
of \eqref{eq:horizontal} for an odd kernel. The resulting model
has the stated coefficient $B$, as one checks by the construction
of \cref{sec:cost}. An origin-preserving isomorphism between
normalized ordinary equations of this form fixes the horizontal
coordinate, by comparison of the coefficients of $xy$ and $y$.

For a finite image $z=\nu_x(y)$ put
\[
     B_z=(\alpha+z)(\alpha+z^q),\qquad
     b_z=2\big(p(y)-p(\infty)\big)\pmod L .
\]
For the true vector, \eqref{eq:weight-ev} on
$(x+z)(x+z^q)$ gives $\Lambda(B_z)$, since conjugating the
two points above $z$ preserves their weights. The computed vector
gives consistent values on every fiber. Since $\nu$ has odd
kernel, $\nu_x(0)=0$. Also $p(\infty)=2w(O)$ and
$p(0)=2w(Z)=-2w(O)$, hence $b_0=-8w(O)$. In the normalization
above $b_0=-8$.
The programs form $V=(\alpha^2)^{S[-8^{-1}]_L}$ and verify
\begin{equation}\label{eq:paired-cert}
             \ord V=L,\qquad V^{b_z}=B_z^S
                         \quad\text{for every computed label}.
\end{equation}
This is a certificate for using the table independent of the
matrix computation. It involves 34,848 and 36,608 labels respectively.

Put $a=\sqrt B$, $\xi=\sqrt a$ and
\[
       \Omega=\{z\in K_2^\times:
                     \Tr_{K_2/\F_2}(z+a/z)=1\}.
\]
The table contains $\Omega\cup\{0,\xi\}$. Indeed a point $U$
over $z\in\Omega$ satisfies $\pi^2 U=-U$. For any lift $Y$
under $\nu$, $\pi_1^2Y+Y\in\ker\nu$. Correct $Y$ by the
unique kernel element whose double cancels this sum. Its new
horizontal coordinate lies in $K_2$. The points $(0,a)$ and
$(\xi,a)$ have orders 2 and 4, respectively. Each has a unique
lift killed by 4, because $4$ is invertible on the kernel. These
lifts are rational. The same count of nonsplit labels on $E$
gives $|\Omega|=q^2-mh_1/2$, namely $32\,656$ and $32\,992$.
The split images arise from the $dh_1$ points in
$\nu(E_1(K_2))$. Pairing opposite points and omitting infinity
gives $dh_1/2$ finite labels. Hence there are exactly
$|\Omega|+dh_1/2$ labels, also checked by enumeration.

\subsection{A multiplicity estimate at these sizes}

For the two values of $d$, let $W,G$ have degree at most
$d(q+1)$ with $W\ne0$ and $W(z)=G(z^q)$ on $\Omega$.
For every $\zeta$ outside $K_2$ we claim
\begin{equation}\label{eq:pair-order}
                 [\ord_\zeta W]_q\le 2d+2.
\end{equation}
Here is the variation of \cref{lem:interpolate} needed at degree 32.
Use that proof's $s=q$, field size $q^2$, $c=a$ and $\eta=0$.
In \eqref{eq:short-indicator} make the same monomial replacements
and write the resulting right side as $Z=U A+B'$. The exponents
of $A$ have residues in $[1,d+1]$ modulo $q$, those of $B'$ in
$[0,d+1]$. Indeed $-q/2\le j\le d(q+1)+q/2<(d+1)q$.
Moreover the terms of $A$ of residue $d+1$ have degree at most
$dq+d+1$, since for these $j=dq+i$ with $i\le d$.

The shifts by $\pm q^2/2$ on the left combine modulo $T^{q^2-1}-1$
to give
\[
                 Z_*=T^{q^2/2}(T+\xi)W .
\]
The rest of $Z$ is supported in degrees at most
$q^2/4+d(q+1)+1$ or at least $3q^2/4$. This follows by the
remaining shifts, all of absolute value at most $q^2/4$.
The possible negative exponents of $Z$ start at $-q/2$ and
its upper end is below $q^2-1$, so wrapping misses the middle.
Here $q^2/4-d(q+1)-1>q$.

Using the projections of \cref{lem:interpolate} now modulo $q$, put
\[
 \mathcal P=\operatorname{pr}_{[0,d+1]},\qquad
 \mathcal Q=T^{-q/2}\operatorname{pr}_{[q/2+1,q/2+d+1]},
 \qquad \delta=1+a^{q/2}T^{-q}.
\]
Only the two shifts $\pm q/2$ in $U$ reach the indicated
interval from $[1,d+1]$. Thus $\mathcal Q Z=\delta A$ and
$(1-\mathcal P)(\delta Z-U\mathcal Q Z)=0$. This operator moves
exponents within $[-q,0]$, so it annihilates $Z_*$ separately.
The terms of $\delta A$ of residue $d+1$ have degree at most
$dq+d+1<q^2/2-q/2$. Since $\mathcal Q$ only truncates and shifts,
none occurs in $\mathcal Q Z_*$. On removing $T^{q^2/2}$ we
obtain
\[
    \delta(T+\xi)W=U A_*+B_*,
\]
where $A_*$ has residues in $[1,d]$ and $B_*$ in $[0,d+1]$.
The local argument of \cref{lem:interpolate} now gives
$U P+Q$ with $T\mid P$, $\deg P\le d$, $\deg Q\le d+1$.
Its product with $(U+1)P+Q$ modulo $(T-\zeta)^q$ is a nonzero
polynomial of degree at most $2d+2$. The factor $T$ used in
the earlier proof is unnecessary because $T\mid P$. Also
$\delta(T+\xi)$ is a unit at $\zeta$. This proves
\eqref{eq:pair-order}.

\subsection{Decoding every exponent in the two examples}

For $w\in F^\times$ the table $w^{S b_z}$ has the form $B_z^{S t}$
by \eqref{eq:paired-cert}, with $w^S=V^t$, $0\le t<L$.
Allow an arbitrary extra multiplier $\lambda\in F^\times$ and put
$R(z)=\lambda B_z^e$, $e=St$. The half-orbit shift is the point
of order two, so $\alpha^{q^{d/2}}=a/\alpha$.
Now $(\alpha+\xi)^2/\alpha=\alpha+\alpha^{q^{d/2}}$ lies in
the field of size $q^{d/2}$, and $q^{d/2}-1\mid e$. Hence
\[
      R(0)=\lambda\alpha^{2e},\qquad
      R(\xi)=\lambda\alpha^e,\qquad
      \lambda=R(\xi)^2/R(0).
\]
The element $\alpha^S$ has order $L$ by \eqref{eq:paired-cert}
and $b_0=-8$. Thus $R(0)=R(\xi)$ detects $t=0$.

For $0<e<N$ divisible by $q^{d/2}-1$, write
$e=\sum_{i<d}e_i q^i$. The shift by $d/2$ base-$q$ digits
gives $N-e$, so $e_{i+d/2}=255-e_i$ for $0\le i<d/2$
and the sum of digits is $l=255d/2$. Write
\[
    \alpha_i=\alpha^{q^i},\qquad f_i=T+\alpha_i,\qquad
    f=\prod_i f_i,\qquad H=\prod_i f_i^{e_i}.
\]
Since $B_z^{q^i}=(\alpha_i+z)(\alpha_i+z^q)$, we have
$R(z)=\lambda H(z)H(z^q)$. Solve for a nonzero pair $D,A$ of
degrees at most $l$ with
\[
              D(z^q)=R(z)f(z)^{1-q}A(z)\qquad(z\in\Omega).
\]
One can include the other computed labels as well.
A solution is $H,\lambda^{-1}f^{q-1}/H$. Since $|\Omega|>l$,
conjugation is injective and the multiplier is always nonzero,
both components of a nonzero solution are nonzero. Set
\[
             W=D f^{q+1}/H,\qquad G=\lambda A H f^2.
\]
Both are polynomials of degree at most $d(q+1)$ and satisfy
$W(z^q)=G(z)$, using $1-q+q(q+1)=q^2+1$ and $f(z)\in K_2^\times$.
Apply \eqref{eq:pair-order} in both directions, using the
invariance of $\Omega$ under conjugation. With
$t_i=\ord_{\alpha_i}D$ this gives
$[t_i+1-e_i]_q\le2d+2$.

Take $c_0=128$ for $d=16$, $c_0=160$ for $d=32$.
Set $h_i=[c_0-t_i]_q$ for $i<d/2$, complete by complementary
digits, and form $h=\sum_i h_i q^i$. Then $q^{d/2}-1\mid h$.
In both cases $[e_i+h_i]_q$ is between 95 and $c_0+1$ for
$i<d/2$, so $e+h\ne N$. The ordinary cyclic carries show
$e'=[e+h]_N$ is nonzero with complementary digits, all in
$[93,162]$. Repeat the homogeneous interpolation on $R(z)B_z^h$.
The formulas still apply since $q^{d/2}-1\mid e'$.
Now all orders of $W,G$ at the roots of $f$ are at least
$\min(257-162,93+2)=95>2d+2$ and hence at least $q$.
Write $W=f^q C$, $G=f^q C'$. Both remaining degrees are at most
$d$, and
\[
                     f(z) C(z^q)=f(z)^q C'(z)
\]
on $\Omega$. The degrees are at most $d(q+1)<|\Omega|$, so this
is a polynomial identity. It forces $C(T^q)$ to vanish at every
$\alpha_i$, so $C$ is a nonzero scalar times $f$. Consequently
$D$ is a scalar times the new $H$. Read the digits of $e'$ by
multiplicity, subtract $h$ modulo $N$ and divide by $S$.

The implementations exploit the identity
$T^l H(a/T)=H(0) f(T)^{q-1}/H(T)$.
Since $R(\xi)=\lambda H(0)$, one may impose
$A(T)=T^l D(a/T)/R(\xi)$, keeping $l+1$ unknowns.
For $d=32$, the substitution $T=\xi+\xi/V$ sends the roots
to $r_i=\xi/(\xi+\alpha_i)$ with $r_{i+16}=r_i+1$. Indeed
\[
     V^l H(\xi+\xi/V)=H(\xi)\prod_i(V+r_i)^{e_i}.
\]
All $r_i+r_0$ are fixed by the $q^{16}$th power.
After translating $V$ by $r_0$ the transformed particular
solution can therefore be scaled to have coefficients in the
128-bit subfield. The second
round can remove a known factor of multiplicity 93 at every
root. See \file{tests/paired128.md} and \file{tests/paired256.md}
for the implementation of these restrictions and the incremental
choice of equations. Acceptance always includes a check of all
the supplied samples.

\subsection{Results}

For $n=128$ the remaining factor $S$ is the product of
$3,5,17,257,641,65537,274177,6700417$. For $n=256$ the remaining
factor is $2^{128}-1$. Use the 128-bit algorithm on the norm
$w\mapsto w^{2^{128}+1}$ with its checked change of basis.
The two components for $w$ are each normalized by the corresponding
coordinate of $T$ and combined by the Chinese remainder theorem.
In both fields $T$ is primitive. For example the results for $T+1$
are, respectively,
\begin{center}
\small\ttfamily
338793687469689340204974836150077311399\\[3pt]
22928580326165511958494515843249267194%
111962539778797914076675796261938307298
\end{center}
In each field we used ten elements as both bases and targets.
The 128-bit example gives 59 least exponents and 41 failures of
membership. The 256-bit example gives 49 and 51, respectively.
The programs check exact orders, all positive answers by powering,
and all negative answers by the period test. The separate program
\file{tests/check_published.py} checks the displayed logarithms,
orders, irreducibility and prime certificates using Python integers.

\section{Cyclic curves in the required interval}\label{sec:cm}

Here we give the curve existence argument used in the Lean proof.
It provides an alternative to invoking the classification results
cited in \cref{sec:parameters}. This section is independent of the
cost estimates. None of its complex or valued field operations
is performed by the algorithm.

\begin{prop}\label[prop]{prop:cm}
Let $q=2^e$ with $e>0$. Let $m>q$ be an integer such that
$t=q+1-m$ is odd and $t^2<q$. There is an ordinary elliptic
curve over $\F_q$ whose group of rational points is cyclic of
order $m$.
\end{prop}

\subsection{Two complex multiplications}

Choose a valuation ring $\cO$ of $\mathbb C$ dominating
$\Z_{(2)}$~\cite{Val}. Use multiplicative valuation notation,
so membership means $|x|\le1$. The residue field is algebraically
closed, since a lifted monic polynomial splits and all its roots
are integral. Denote reduction by a bar. The roots $\mu,\nu$ of
$X^2-tX+q$ are nonreal and conjugate over $\Q$. They are integral
and reduce to 0 and 1 respectively after ordering them.
Use the lattice
\[
        \Lambda=\Z+\Z\nu=\Z+\Z\mu .
\]
Both multiplications preserve the lattice and have degree $q$
on the complex torus. The point
\[
            z_0=\frac{1}{\mu-1}=\frac{\nu-1}{m}
\]
modulo $\Lambda$ has order exactly $m$ by its two basis
coefficients. Multiplication by $\mu$ fixes this point and all
its multiples.

We use the Weierstrass parametrization
$(x,y)=(\wp,\wp'/2)$ of the complex curve of a lattice,
with $y^2=x^3+A x+B$ and origin represented by the
lattice~\cite{Uniformization}. In particular it respects addition.
The argument below also explains why good reduction at 2 can be
used here without assuming a general theorem on complex multiplication.

\subsection{Integrality of the invariant}

The lattices $\Lambda_i=\Z+\Z(\nu/2^i)$ for $0\le i\le e$
form a chain of index-two extensions, with
$\Lambda_e=\mu^{-1}\Lambda$. Thus they give a closed sequence
of $j$-invariants. At an interior lattice the two degree-two
arrows to its neighbors correspond to adjoining the half periods
$1/2$ and $\nu/2^{i+1}$. For the backwards arrow, rescaling the
enlarged lattice by 2 recovers the preceding lattice. At the
identified ends the two choices are $\mu/2,\nu/2$ modulo
$\Lambda$, distinct since $t$ is odd. This also covers $e=1$.

For one arrow let $h$ be the horizontal coordinate of the
nonzero kernel point. Put $a=3h$ and $c=3h^2+A\ne0$.
After translating $x$ by $h$, the equation is
$y^2=X^3+aX^2+cX$. The quotient has coefficients $-2a,a^2-4c$
in place of $a,c$. Indeed the map is
\[
  X\longmapsto X+a+c/X,\qquad
  y\longmapsto y(1-c/X^2).
\]
Substitution checks the equation. To identify the target
lattice, let $\Lambda'$ be the starting lattice, $w$ the
half period with $\wp_{\Lambda'}(w)=h$, and
$\Lambda''=\Lambda'+\Z w$. We have
\[
  \wp_{\Lambda''}(z)
    =\wp_{\Lambda'}(z)+\wp_{\Lambda'}(z+w)-h
    =x+\frac{c}{x-h}.
\]
The difference in the first equality is elliptic without poles
and has zero constant term at the origin. The second follows by
adding $(h,0)$ on the starting curve. Thus the displayed quotient
coordinates are $\wp_{\Lambda''}+2h$ and $\wp'_{\Lambda''}/2$.
The two invariants therefore satisfy, with
$u=16(a^2/c-4)\ne0$,
\[
                      ju=(u+16)^3,\qquad
                     j'u^2=(u+256)^3 .
\]
For two different kernel points the parameters are distinct
unless $j=0$ or $1728$. In fact equality of $h^2/(3h^2+A)$
for two distinct roots implies $A=0$ or the roots are opposite,
in which case $B=0$.

If the cycle contains a value $|j|>1$, choose the smallest such
absolute value. A parameter with $|u|>1$ gives
$|j|=|u|^2$ and $|j'|=|u|$, contradicting minimality.
Both adjacent parameters $u,v$ are thus integral and distinct.
Subtracting their equations and dividing by $u-v$ gives
\[
        j=(u+16)^2+(u+16)(v+16)+(v+16)^2\in\cO ,
\]
another contradiction. In particular the invariant of $\Lambda$
is integral.

\subsection{An integral pair of maps}

Take a complex model
\[
                   Y^2+aXY+Y=X^3 .
\]
It has discriminant $a^3-27$ and invariant
$a^3(a^3-24)^3/(a^3-27)$. Equating this to the invariant just
found gives a monic equation for $a$ over $\cO$. Any complex
root is integral. Reduction of the equation excludes $\bar a^3=1$,
so the discriminant is a unit. The curves with the same invariant
are isomorphic over $\mathbb C$, and the new horizontal coordinate
is an affine linear change of the old one.

Composing the $e$ degree-two maps along the lattice chain
and scaling the last lattice by $\mu$ gives the horizontal map
of multiplication by $\mu$. Exchanging $\mu,\nu$ gives the
other map. Both are rational functions of $X$ of degree $q$.
Write $F=(P,Q)$
and $G=(P',Q')$ for their coprime polynomial pairs, homogenized
to degree $q$. Both numerators are monic of degree $q$, and
both denominators have degree at most $q-1$ since infinity is
fixed. Their $X^{q-1}$ coefficients are $\mu^2,\nu^2$ respectively,
by the leading pole $X(z)\sim c z^{-2}$ at zero. Duplication is
the quartic pair
\[
  D(X,Z)=\big(X^4-aX^2Z^2-2XZ^3,\
        4X^3Z+a^2X^2Z^2+2aXZ^3+Z^4\big).
\]
This follows from the tangent formula. The pair has no common
zero. In the finite chart a common zero would require
$X\ne0$ and $X^3=aX+2$. Then the denominator becomes
$(aX+3)^2$, giving $X^3=-1$ and $a^3=27$, impossible.
The same calculation works on reduction.
The identities
\[
              F\circ D=D\circ F,\quad
              G\circ D=D\circ G,\quad
              G\circ F=D^{\circ e}
\]
hold as equalities of homogeneous pairs. In fact the projective
identities come from the torus, the pairs have no common zero
on the projective line, and every composition takes $(1,0)$ to
$(1,0)$.

Both $F$ and $G$ are integral. Otherwise divide one of them
by a coefficient $r$ of largest absolute value greater than one.
The result $F_0$ has integral coefficients, some a unit, and
$D\circ F_0=r^{-3}(F_0\circ D)$. Reduction would give
$\bar D\circ\bar F_0=(0,0)$. But $\bar D$ has no base point,
as is seen from $\bar a^3\ne1$. Evaluating where $\bar F_0$
does not vanish gives a contradiction.

\subsection{Frobenius and the cyclic subgroup}

Now work over the residue field, suppressing bars on the reduced
coefficients. The reduced denominator $Q'$ of $G$ has degree
$q-1$, since $\bar\nu=1$. The denominator of $D^{\circ e}$ in
the affine variable has degree at most $q^2-q$ and is nonzero.
Indeed for the pair $(U,V)$ of the preceding iterate the next
denominator is $V^2(aU+V)^2$, while the numerator stays monic
of the full degree. This also shows the denominator is 1 when
$a=0$. Consequently $Q$ cannot vanish identically. Writing
$j=\deg Q<q$, the denominator of $G\circ F$ has degree
$q(q-1)+j$. The leading term comes from $P^{q-1}Q$ because
the degrees strictly increase with the exponent of $P$. Thus
$Q$ is a nonzero constant and $a\ne0$.

Make the change
\[
     U=(X+1/a)/a^2,\qquad V=(Y+1/a^3)/a^3,\qquad
     B_0=(a^3+1)/a^{12}.
\]
We obtain $V^2+UV=U^3+a^{-3}U^2+B_0$, and duplication on $U$
is $U^2+B_0/U^2$. The map induced by $F$ is a polynomial
of degree $q$. Commuting with duplication forces its only root
to be zero, since any other root would give a finite nonzero
pole on just one side of the identity. Thus it is $cU^q$,
and comparison of the two Laurent coefficients gives $c=1$,
$B_0^q=B_0$.

Before reduction, all nonzero multiples of the point $z_0$ have
finite coordinates with $P(X)-XQ(X)=0$. The leading coefficient
$1-\mu^2$ is a unit, so these $X$ are integral and so are the
corresponding $Y$ by the monic equation. Reduction respects
addition on this subgroup. To see it directly, when two finite
points have finite sum, the line through them, with the tangent
convention, has slope $\lambda$ satisfying
$\lambda^2+a\lambda=X_1+X_2+X_3$, where $X_3$ is the coordinate
of the sum. Thus the slope and intercept $\beta$ are integral.
The identity
\[
 X^3-(\lambda X+\beta)^2-(aX+1)(\lambda X+\beta)
                      =\prod_{i=1}^3(X-X_i)
\]
reduces with all multiplicities, even if points coalesce.
Inverses and the origin reduce directly. No nonzero multiple
reduces to the origin, so the reduced subgroup still has order $m$.

The generator now has $U=U_0$ satisfying $U_0^q=U_0$ and
$U_0\ne0$, since a point with $U=0$ is its own inverse and
$m>2$. If its second coordinate is $V_0$, shear the coordinates
by adding $(V_0/U_0)U$ to $V$. The generator becomes $(U_0,0)$
and the quadratic coefficient becomes $U_0+B_0/U_0^2$ by its
equation. The curve and generator are therefore defined over
the field of $q$ elements. The rational point count is a multiple
of $m$, and is at most $2q+1<2m$ by counting over the horizontal
coordinates. This proves \cref{prop:cm}.

\section{Inputs given by field operations}\label{sec:opaque}

The input in \cref{thm:main} has an explicit modulus. For a single
base and target we can prepare such an input using only field
operations. This is related to representation in black-box
extension fields~\cite{MR}. The reduction chooses the subfield
generated by the base. It needs no additional sampled elements.

\subsection{One change of coordinates}

\begin{theorem}\label{thm:opaque}
Let $g,h$ be nonzero elements of a binary field $K$ of size $2^n$,
given as labels with operations $+$, $\times$ and equality. Put
$d=[\F_2(g):\F_2]$. Without a supplied value of $d$, modulus,
basis, or labels for zero and one, at most $3d^2+17d$ queries
and one call to \cref{thm:main} in degree $d$ suffice. The call
returns enough information to give the exact order and either the
least logarithm or a certificate of nonmembership in $K$.
With fast polynomial arithmetic the number of queries can be
reduced to $\widetilde O(d)$.
\end{theorem}

\begin{proof}
Square both labels until the first positive return of $g$.
Its return time is $d$, since its conjugates are the orbit
under squaring. Let $b$ be the bit recording whether $h$ has
also returned. Set $u=h$ if $b=1$, and $u=1$ otherwise.
We can form $0=g+g$ and $1=g^{2^d-1}$.
For $a_i=g^{2^i}$ compute
\[
       w=\prod_{i=1}^{d-1}(g+a_i),\qquad
       c=u w^{2^d-2}.
\]
All factors of $w$ are nonzero. Formation of the constants,
$w$ and $c$ needs only additions and multiplications.
The elements $g,u,w,c$ are all fixed by the $d$-fold
squaring map and $cw=u$.

Form two polynomials
\[
 P(T)=\prod_{i=0}^{d-1}(T+a_i),\qquad
 U(T)=\sum_{i=0}^{d-1}c^{2^i}
               \prod_{\substack{0\le j<d\\j\ne i}}(T+a_j).
\]
Squaring the coefficients permutes the factors or summands,
so all coefficients lie in $\F_2$. The polynomial $P$ is the
minimal polynomial of $g$, since every binary polynomial
vanishing at $g$ vanishes on the $d$ distinct conjugates.
Also $\deg U<d$ and $U(g)=cw=u$. Equality tests against $1$
now give the coefficients as bits. Call the solver with modulus
$P$, base $T$ for $d>1$ and $1$ for $d=1$, and target $U$.
Evaluation at $g$ is an embedding of the quotient into $K$.

If $b=1$, return its answer. Otherwise, keep only its order $e$
and report nonmembership. Indeed $e\mid 2^d-1$, while
$h^{2^d}\ne h$, so $h^e\ne1$. This argument also covers
the case $g=1$.

For the count, write $(P_i,U_i)$ for the polynomials restricted
to the first $i$ conjugates. Starting from $(1,0)$, update by
\[
    (P_{i+1},U_{i+1})
       =\big((T+a_i)P_i,\ (T+a_i)U_i+c^{2^i}P_i\big).
\]
Store both lists through degree $i$, allowing a zero final
coefficient. At most $6(i+1)$ field operations implement this
update. The coefficients can be scanned in order, retaining
just the preceding pair. The query counts for the different
stages are as follows.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Stage & Queries\\
\midrule
First return and target test & $3d+1$\\
Constants $0,1$ & $1+2(d-1)$\\
$w$, its inverse and the product with $u$ & $5(d-1)+1$\\
Polynomial updates including conjugate advances & $3d(d+1)+2(d-1)$\\
Reading the binary coefficients & $2d+1$\\
\bottomrule
\end{tabular}
\end{center}
The first power for the unit starts at $g$ and repeats
$x\mapsto x^2g$ exactly $d-1$ times. For the inverse of $w$ start
at $1$ and repeat $x\mapsto (xw)^2$ the same number of times.
The sum is at most the stated bound. This implementation needs
$O(d)$ live labels and polynomial time for the control and
binary computation, in addition to the cost of the oracle calls.
If $n$ is known it bounds the return loop. The unrestricted
loop stops on the same iteration.

For a faster variant, give leaf $i$ the pair
$(T+a_i,c^{2^i})$. Combine adjacent blocks by the rule
\[
      (P_1,U_1),(P_2,U_2)
        \longmapsto (P_1P_2,U_1P_2+P_1U_2).
\]
The result at the root is $(P,U)$. In a balanced tree use the
multiplication algorithm of Cantor and Kaltofen~\cite{CK}, valid
over arbitrary algebras. Subtraction is addition here. Each
level needs $O(d\log(2+d)\log\log(4+d))$ operations. A logarithmic
number of levels proves the last claim.
\end{proof}

\subsection{A query lower bound for opaque labels}

The following lower bound concerns labels that can be inspected
only by equality tests. In the standard bit model the input
coordinates can be read directly.

\begin{prop}\label[prop]{prop:opaque-lower}
Fix a generator $g$ of $\F_{2^d}^{\times}$, with $d\ge3$.
Consider a deterministic computation correct on every nonzero
target $x$. It may use arbitrary field constants independent of
$x$, free affine combinations of field registers, and arbitrary
binary computations on the equality results. Then for at least one
nonzero $x$ the combined number of products and equality tests
is at least $2d-1$. This is the optimal worst-case count even
if the only free combinations are additions with no scalar
multipliers. The constants used in the upper bound can be
prepared in polynomial time before the target is supplied.
\end{prop}
\begin{proof}
After $m$ products on a fixed path, every field register is a
polynomial in $x$ of degree at most $2^m$. Enlarge the model by
allowing a step either to double this degree allowance, or to
test any polynomial within it for vanishing. An identically zero
polynomial gives a predetermined answer. A nonzero polynomial
has at most $2^m$ roots. Thus at least one child of every test
keeps at most $2^m$ candidates. The same reasoning applies to a
tree truncated at a budget $t$ valid on all nonzero inputs,
since discarded branches are never needed on these inputs.

At a node with $m$ doublings already made and $t$ steps left,
the number of candidates distinguishable below it is at most
both $2^t$ and
\[
       B(m+t),\qquad B(0)=1,\quad
       B(s)=2^{\lfloor s/2\rfloor}
            +2^{\lfloor(s-1)/2\rfloor}\quad (s\ge1).
\]
The first bound counts leaves. For the second, induct on $t$.
A doubling preserves $s=m+t$. At a test with $t\le m+1$ the
leaf bound already suffices. Otherwise the smaller branch has
at most $2^m$ candidates and the other has at most $B(s-1)$.
Here $s\ge2$ and
\[
       B(s)-B(s-1)=2^{\lfloor(s-2)/2\rfloor}\ge 2^m .
\]
This proves the induction. A correct logarithm distinguishes
all $2^d-1$ targets, but $B(2d-2)=3\cdot2^{d-2}<2^d-1$.

There are two ways of attaining the bound. If scalar
multiplication is free, take a trace-dual basis $b_i$ to the
power basis of $g$. Compute $x,x^2,\ldots,x^{2^{d-1}}$ by $d-1$
products. The $d$ zero tests on
\[
      \Tr_{\F_{2^d}/\F_2}(b_i x)
       = \sum_{j=0}^{d-1} b_i^{2^j} x^{2^j}
\]
give exactly the power-basis bits of $x$. The trace pairing
is nondegenerate since the trace polynomial is nonzero and
of degree below $2^d$. This construction also explains why
a binary decision tree may return any prescribed function at
this depth, if unrestricted leaf data are allowed.

Here is a construction using free addition alone. In preparation
put $e_i=g^i$ for $0\le i<d$ and form linearized polynomials
by the recursion
\[
  L_0(T)=T,\qquad c_i=L_i(e_i),\qquad
             L_{i+1}(T)=L_i(T)(L_i(T)+c_i).
\]
Inductively $L_i$ is additive and its kernel is precisely the
span of $e_0,\ldots,e_{i-1}$. Indeed $c_i\ne0$, and the next
kernel is this span together with its translate by $e_i$.
Precompute the triangular array $L_i(e_j)$ for $i\le j<d$
by this recursion in $O(d^2)$ operations.

On receiving $x=\sum x_j e_j$ compute $L_i(x)$ through
$i=d-1$ by $d-1$ products. Now read $x_i$ for $i=d-1$ down
to $0$. It is zero exactly when
\[
                   L_i(x)=\sum_{j>i,\ x_j=1} L_i(e_j).
\]
These are $d$ tests with at most $O(d^2)$ free additions.
The minimal polynomial of $g$ was available in preparation
by the return loop and product in \cref{thm:opaque}. The base
has full degree since it generates the multiplicative group.
The resulting binary word can therefore be processed by
\cref{thm:main} without any further queries. Preparing the
constants and computing on bits are outside this path count.
\end{proof}

With unrestricted tree size we can replace the right side of
each comparison by a constant at the corresponding node.
Only the $d-1$ additions in the forward recurrence are left.
Thus the tree has a path cost of $3d-2$ even when additions
are charged. This version permits exponentially many constants.
The matching lower bound $2d-1$ counts just products and tests.

\section{Scope of verification}\label{sec:checks}

\subsection{One machine on all binary inputs}

The \href{https://github.com/kzoacn/math/tree/binary-dlog-v1.3/lean/binary-dlog}{Lean sources},
\href{https://github.com/kzoacn/math/tree/binary-dlog-v1.3/experiments/binary-dlog}{experiments}
and \href{https://github.com/kzoacn/math/releases/tag/binary-dlog-v1.3}{independent proof exports}
are available with release \file{binary-dlog-v1.3}. File paths in this section
are relative to the root of an extracted \file{binary-logarithms}
package. The entry point in the Lean development is
\[
 \text{\file{theorem BinaryDLP.polynomial_time : BinaryDLP.PolynomialTime}} .
\]
The file \file{formal/BinaryPT/PublicStatement.lean} states
the problem using only Mathlib imports. The proof is in
\file{formal/BinaryPT/Solve.lean}. Its quantifiers have the form
\[
 \exists\,a,s',k',M\quad\forall\,w\in\{0,1\}^*\quad
      \exists\,j\le (|w|+2)^{k'},\ q',v .
\]
Here $M$ is a deterministic Mathlib \file{TM0} machine with
$a+3$ tape symbols and $s'+1$ states. It starts in state 0
with the head at the beginning of $w$. Symbol 0 is blank, and
1 and 2 encode the two bits. Iterating the individual step function
$j$ times must produce exactly the tape of $v$ in state $q'$,
with the head at the beginning and the next step undefined.
All four initial choices are independent of $w$.

A valid input concatenates the $n+1,n,n$ coefficients of
$f,g,h$ of \cref{thm:main}, in increasing order of degree within
each block. In particular the degree is determined by the length.
For a natural number $r$, let $D(r)$ be its binary digits in
increasing order of significance, each bit $b$ represented by $1b$,
followed by $00$. Zero has no digits, so $D(0)=00$.
The output for malformed input is exactly $00$. On valid input
the result must have one of the following two forms, with spaces
for readability.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Output & Conditions in $\F_2[T]$\\
\midrule
$0101\ D(e)\ 01\ D(x)\ 0000$ &
$x<e$ is least with $f\mid g^x-h$.\\
$0101\ D(e)\ 0000$ &
No such $x$ exists, and $f\nmid h^e-1$.\\
\bottomrule
\end{tabular}
\end{center}
In both cases $e$ must be the least positive integer with
$f\mid g^e-1$. This formulation involves no intermediate
field, geometric assumption, table or algorithm-specific promise.

\subsection{How the proof is connected to the computation}

The following landmarks in the source describe the dependencies.
\begin{enumerate}
\item \file{BinaryCM.point_at_above} supplies the curve by the
argument in \cref{sec:cm}. The algorithm itself searches for it by
enumeration. The theorem \file{BinaryCM.discrete_logarithm}
establishes correctness of \file{BinarySecant.run} on input lists,
in the quotient field formed using \file{AdjoinRoot}.
The construction includes the marked fiber and the circle system,
the true weighted solution, the comparison on one grid, elimination
over the composite ring and the final order and membership tests.
\item \file{BinaryTwo.direct_correct} proves recovery with an
unknown nonzero multiplier by the two interpolations of
\cref{sec:interpolation}, minimizing the degree of $A$ on the
second call. The input to this part includes the degree condition
on $\beta$. The algorithm constructs such an element.
\item \file{BinaryPT.Algorithm.uniform} gives one finite program
with polynomial bounds on intermediate sizes and loops. Its
evaluation order allows reuse of computed data and omission of
redundant tests proved to succeed. The program computes the same
report as \file{BinarySecant.run}. The arithmetic, branching and
loop instructions are compiled to local transitions on a fixed
finite collection of binary stacks.
\item \file{BinaryPT.SingleTape.simulate_tight} realizes $t$ stack
steps on a word of length $l$ in at most $3t(l+t+3)$ single-tape
steps. The tape encodes stack contents in columns. A simulated
step takes $6+3w'$ steps where $w'$ is the new maximum stack
length. Each transition increases this maximum by at most two.
\item \file{BinaryPT.total} and \file{BinaryPT.one_tape} supply
the machine for the report on arbitrary words.
\file{BinaryDLP.transport} relabels the alphabet and control
by finite sets of integers. \file{BinaryDLP.arithmetic_correct}
translates the report into the divisibility conditions above.
\end{enumerate}

The public theorem quantifies existentially over $k'$. A separate
Lean proof in \file{priced/} gives the conservative explicit value
\[
             k'=2^{2^{1139}}.
\]
It verifies the step bound $(|w|+2)^{k'}$ for every word, and
$(3n+3)^{k'}$ on legal degree-$n$ inputs. The generated version
tracks the depth $H$ of the program and an upper bound $2^r$
for its trace exponent, separately for each certificate field.
A product adds the two logarithmic bounds, and a sum takes their
maximum plus one. The compiler contributes at most $2^{200+4H}$.
The kernel checks $H\le23911$ and
$r+200+4\cdot23911+5\le2^{1139}$ by reduction. These suffice,
including the single-tape simulation. The public specification
is checked for byte equality with the original. The audited proof uses only the three axioms
listed below. The proof generator itself is outside the final
dependency closure. This numerical variant can be rebuilt with
\file{python3 priced/run.py --jobs 2 --replay --fresh} after the
formal project has been built. The explicit theorem has a separate
text export. Its enormous exponent is of little practical use.

The multitape exponents and space bounds have separate mathematical
arguments. Seven supplementary modules under \file{extra/} check some
of their ingredients. The diagonal shift, the pairings on a
singular grid, the test at two precisions, the image after a batch,
the inverse correction, the change of polynomial basis, the bound
on total rank loss and the fixed-ratio arithmetic are included.
For \cref{sec:windows} we check nonvanishing given the normalized
basis and distinct powers, the window loss bound and the two-sided
averaging argument. We also check that a field detection criterion
on the annihilator lifts to prime powers. The two steps of
\cref{sec:two-extractions} that give a projection and an
independent generating set are checked for modules over
commutative rings.
Run \file{bash extra/deterministic.sh} to check them. These checks
do not cover the derivation of all operation counts, the complete
multitape implementation or the running times of compiled programs. The runnable Lean examples evaluate
the underlying algorithm without expanding the transition table.

\subsection{Rechecking}

The project pins Lean 4.33.1 and its Mathlib dependency.
In \file{formal/}, after preparing the dependencies, run
\begin{quote}\small\ttfamily
lake build\\
lake env lean ExamplesPT.lean\\
LEAN\_NUM\_THREADS=1 lake env leanchecker --fresh --verbose BinaryPT.Solve
\end{quote}
The last command starts replay in an empty environment, including
the imported dependencies. The script \file{verify-all.sh}
additionally audits the nine project libraries. Their 949 modules
include earlier constructions and variants. Checking only the
transitive dependencies of the final theorem reaches 78,750 names
including the standard libraries, 8,766 of them local to the project.
The only axioms encountered are \file{propext},
\file{Classical.choice} and \file{Quot.sound}. The replayer skips
\file{unsafe} and \file{partial} declarations. Neither occurs in
this dependency closure. In particular none of the 93 automatically
generated partial entries in the nine libraries is needed here.
Both checks use the same Lean kernel. The offline script
\file{verify-logs.py} checks the internal consistency of manifests
and transcripts without performing proof checking.

The directory \file{checks/} provides a second test of the
specification. Starting with the statement and Mathlib alone,
the files \file{Standalone.lean} and \file{Coverage.lean}
prove uniqueness of the output, the precise halt semantics,
and the existence of an encoding for every pair of nonzero
residue classes and every admissible modulus. There are valid
examples at every positive degree. Run
\file{lake env bash ../checks/check.sh} from \file{formal/}.
The further command \file{lake env bash ../checks/abstract.sh}
checks \file{PublicAudit.abstractPolynomialTime}. This corollary
quantifies over arbitrary abstract binary fields. One power basis
per field works for all pairs of nonzero elements, and the same
transition table works for all fields. The time bound starts with
the input already in coordinates.

\subsection{Checking a text export}

We exported the public proposition alone and the final theorem
with its dependencies using \file{lean4export} v4.33.0 built
with Lean 4.33.1. The first export, 26,989,268 bytes, is a
byte-for-byte prefix of the second, 696,379,908 bytes. The last
theorem in the latter has as its type the public constant itself.
The archive in \file{output/proof/} stores both in compressed form.
The script \file{checks/verify_export.py} compares the prefix,
theorem name, type reference and axiom inventory.

We checked this same text export with the following programs
using their standard quotient treatment~\cite{Lean}.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Program & Mode and result\\
\midrule
Nanoda 0.4.17 & Three-axiom allow list, accepted\\
\file{con-ron} and \file{con-leche} & \file{--verified}, both accepted\\
Lean 4.36.0 and its paranoid build & \file{--from-export}, both accepted\\
\file{lean4lean}, revision \file{f38a4509} & Built under Lean 4.33.1, accepted\\
\bottomrule
\end{tabular}
\end{center}
These checks share aspects of their implementations. Nanoda reports
79,692 declarations, including all constructors and recursors
exported with their inductive blocks. This differs from the count
of names reached directly by the dependency walk.
The distribution of Lean 4.36.0 also contains a newer
\file{lean4lean}. Its attempt stopped at \file{Nat.mod} with
an unknown \file{Decidable.intro}. We used the version matching
the original declarations for the last row. See
\file{checks/README.md} for the commands, exact versions and logs.

In a separate build we used the released Lean toolchain and
compiled the project and the required Mathlib dependencies
from source without reusing their compiled files. All 4,163
build jobs for the public entry point succeeded.
The standalone export was identical. The full proof exports
differed in three bytes, all in automatically generated numeric
suffixes of displayed binder names in a Mathlib calculus module.
The three indices occur as names at six binders and nowhere as
constant names. The script \file{checks/compare_builds.py}
checks this distinction. Both full hashes are recorded. We ran
all six checker configurations on each export of the main theorem.
The abstract-field corollary was checked separately in Lean.

\subsection{A specification with just bits and tape cells}

The file \file{bare/BitDLPStatement.lean} gives a second
formulation in 101 lines. All its dependencies come from Lean's
\file{Init}. A product coefficient is an XOR of pairwise ANDs.
Divisibility is a coefficientwise equality with an existential
finite quotient word. Positive degree and a unit factor in every
factorization encode irreducibility. The tape is a function on
the integers with an explicit integer head position. The four
possible actions are moving left, moving right, writing one
symbol and halting. The last is the absence of a transition.

The comparison in \file{bare/BitDLPEquivalence.lean} imports
neither solution theorem. It proves equivalence of the problems,
including equality of the input and output conditions. The
machine transformations preserve the number of transitions
in both directions. Applying the forward implication gives
\[
 \text{\file{theorem BitDLP.polynomial_time : BitDLP.PolynomialTime}} .
\]
This formulation shares the original algorithm and proof.
The export of the statement alone is 1,222,419 bytes, a prefix
of the full 697,241,833-byte proof with 79,816 declarations.
Both builds passed the six configurations above. Again only
three bytes differed, in display names of local binders.
See \file{bare/README.md} for commands and records.

\smallskip\noindent
\textbf{Export with a fixed exponent.}
The separate statement \file{SingleDLP.PolynomialTime} in
\file{priced/SingleStatement.lean} fixes the numerical exponent
above in the all-input specification. Its 26,989,673-byte export
is a prefix of the 725,330,835-byte proof from the clean build
with 82,903 declarations. The two builds differ only in three
binder name suffixes. The proof from the clean build passed
all six checker configurations listed above. The files under
\file{priced/logs/} give the individual results. The three versions can be checked
separately.

\subsection{Additional Lean results}

The directory \file{oracle/} checks the elementary reduction in
\cref{thm:opaque}, including the field query count, the standard
machine invocation and the final interpretation of its answer.
Its search takes any cap at least the return time. The full
procedure needs only the three indicated operations on field
labels. The time to implement a query depends on the external
representation. The product tree variant has a separate
mathematical proof. The same directory proves the lower bound of
\cref{prop:opaque-lower} for finite register decision trees and
matching depth by both trace tests and successive two-to-one
maps. Its upper bounds concern tree paths and allow arbitrary
constants. The polynomial preparation using a triangular array
has the separate proof in \cref{sec:opaque}. The command
\file{bash oracle/check.sh} audits 20 modules.

For the signed line estimate of \cref{lem:fold}, run
\file{bash extra/pauli.sh}. This checks the actual
sum over a line, the conditional distribution of the direction
and phase, and the expected rank loss over fields in which
$2\ne0$. The proof audits 11 modules. It concerns one projection.
The full complexity analysis of \cref{sec:fold} is a hand proof.

\subsection{Numerical checks}

Three scripts in \file{tests/} check small synthetic systems
from \cref{sec:fold}. They are \file{check_coded.py},
\file{check_folding.py} and \file{check_stream.py}. These tests
cover the lifted indicator, the degree and carry bounds on
examples, the signed projection identities in three odd
characteristics, and the integer recovery from two passes.
They do not time an end-to-end implementation of this variant.

For the deterministic variant, \file{check_dual.py} checks
1,352,709 entries of the geometric identities on 21 grids.
At $q=8$, \file{check_mixed.py} checks 819 incidences in the
lifted ring and 152 outputs of the three-part product and transpose
with repeated planes.
\file{check_blocks.py} includes singular block Toeplitz systems.
\file{check_merges.py} checks 28 mergers at 7,168 field points in
total, including eight families singular at every point tested.
The explicit-column procedure in \file{reference/adaptive.py}
was tested at three batch widths on six small elliptic examples.
All 33 component tables agreed up to units with full elimination
and passed independent power checks in the extension fields.
The panel version of the initial solve in \cref{sec:panels}
was compared with dense arrays in \file{check_panels.py}.
For \cref{thm:condensed}, \file{check_condense.py} checks
3,252 windows on 103 systems, including 24 tests with nilpotents.
In one example all the measurements initially have rank less
than twelve. Two extractions, of widths eleven and one,
recover the complete image.
For \cref{cor:projector}, \file{check_projector.py} tests the
two successive selections, with 90 input matrices, 2,908
windows and 23 branches with both selections nonempty.
\file{check_budget.py} verifies the rational inequalities and the
bracket on the limiting exponent. The checks of algebra, arithmetic
and small instances supplement the proofs of \cref{sec:adaptive,sec:budget,sec:condensed,sec:projector}.

The program \file{notes/verify_two_polynomial.cpp} constructs power tables with
known exponents and withholds those exponents from the interpolation
routine. It checks all the input equations and the returned exponent.
The parameter sizes below satisfy the hypotheses of \cref{thm:two}.
\begin{center}\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$d$ & $s$ & $q$ & Table size & Check\\
\midrule
2 & 128 & 16,384 & 8,165--8,239 & Five exponents including $0,1,N-1$\\
4 & 256 & 65,536 & 32,714 & A 64-bit example\\
8 & 256 & 65,536 & 32,736 & An elliptic presentation, $s=32d$\\
\bottomrule
\end{tabular}
\end{center}
In the last example the generated table has exponent
$7(2^{128}-1)/15$. These tests do not compute the logarithm table
by circle equations.

A separate small example runs both parts of the construction.
Use $k=\F_{128}$ in a power basis with modulus $T^7+T+1$,
encoding the constant coefficient in the low bit. Take
\[
 E:\ y^2+xy=x^3+13,\qquad \# E(k)=108,\quad
 H=\langle (58,112)\rangle,\quad |H|=3 .
\]
Here the integers in field expressions are bit encodings.
The quotient has constant coefficient $109$, and the marked point
is $(1,95)$. Work with $L=16513=7^2\cdot337$ and $u=128^2\bmod L$.
The program \file{tests/grid_hermite_d3.py} computes the two circle
systems using only the small-field data. For each representative,
after the fiber substitutions, it uses 8,360 variables. Invertible
minors in four symmetry components certify total rank 8,359.
The proposed generator is checked on all 1,264,716 plane-section
rows for each representative. These include 30,664 sections with
repeated points and 8,208 circles supported at one point.
The $O$ coordinate is $938$, divisible by 7, so normalization at
that coordinate would have missed a component. The displayed
calculation uses the point of order two for normalization.

Use the input field $J=k[\alpha]$ with
$\alpha^3+\alpha^2+96\alpha+90=0$ and generator $g=\alpha$.
It has $2^{21}$ elements. The test \file{tests/two_example.py}
uses 74 nonzero horizontal coordinates, computes the projection
modulo $L$, and adds the component of order 127. For instance
\[
             \log_g(g+1)=542354,\qquad
             \log_g(g^{19}+g^{14}+1)=1270940 .
\]
Sixteen field elements used as both bases and targets give 213
least logarithms and 43 nonmembership witnesses, each checked by
powering. The test also checks all 16,513 projected classes with
and without an unknown multiplier. A separate interpolation test
covers the full exponent range by 699,135 representatives under
the action $x\mapsto128x\bmod(2^{21}-1)$, with 127 singleton
orbits and 699,008 orbits of size three.

These are reduced parameters. In particular $q=128$ is not a square,
the isogeny has degree three, and the example retains small primes
in $L$. The interpolation uses $128=8\cdot16$ and a low-digit
shift center of zero chosen for this instance. The tests exercise
the two parts together and give no estimate for running the full
sufficient parameters of \eqref{eq:params}.

\subsection*{Provenance and availability}
Kaiyi Zhang set the research objective. OpenAI Codex contributed
substantially to the algorithm design, derivations, Lean proofs,
test programs, verification and drafting. The text is primarily
AI-generated. At the time of this version, no part of the work has
been both checked and understood by a human. The machine checks
establish the statements and finite tests described above, subject
to the stated trust assumptions. Independent examination of the
specifications and mathematical arguments is particularly important.

The preprint and its \LaTeX{} sources are distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The formalization and accompanying software use the MIT License.

\end{document}